\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{s2-flows-unfurled}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{s2-flows-unfurled}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{xcolor}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Conjecture,sibling=theorem]{conjecture}

\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{remark}{Remark}{Remarks}
\crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{s2-flows-unfurled}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{s2-flows-unfurled}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{s2-flows-unfurled}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{s2-flows-unfurled}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@AS26\endcsname{%
  AI-Slop, communicated by N.~Ulyanov.
  \href{https://hexagonmath.org/2611.01495v5}{%
    \emph{Graph Puzzles II.2-preview: $S^2$-flows on bridgeless graphs}}.
  Hexagon preprint 2611.01495v5 (2026).}
\expandafter\def\csname paper@BC13\endcsname{%
  P.~Biran and O.~Cornea.
  \href{https://doi.org/10.1090/S0894-0347-2012-00756-5}{%
    \emph{Lagrangian cobordism.~I}}.
  J.~Amer. Math. Soc. \textbf{26} (2013), 295--340.}
\expandafter\def\csname paper@BJJ83\endcsname{%
  J.-C.~Bermond, B.~Jackson and F.~Jaeger.
  \href{https://doi.org/10.1016/0095-8956(83)90056-4}{%
    \emph{Shortest coverings of graphs with cycles}}.
  J.~Combin. Theory Ser.~B \textbf{35} (1983), 297--308.}
\expandafter\def\csname paper@BCR98\endcsname{%
  J.~Bochnak, M.~Coste and M.-F.~Roy.
  \href{https://doi.org/10.1007/978-3-662-03718-8}{%
  \emph{Real algebraic geometry}}.
  Ergeb. Math. Grenzgeb. (3), vol.~36, Springer-Verlag, Berlin, 1998.}
\expandafter\def\csname paper@Ca22\endcsname{%
  D.~Cant. \href{https://arxiv.org/abs/2111.00662v3}{%
  \emph{An index formula for Cauchy--Riemann operators on surfaces
  with boundary punctures}}. arXiv:2111.00662v3 (2022).}
\expandafter\def\csname paper@Ch04\endcsname{%
  R.~Chiang.
  \href{https://doi.org/10.1155/S1073792804133102}{%
    \emph{New Lagrangian submanifolds of $\mathbb{CP}^n$}}.
  Int. Math. Res. Not. \textbf{2004}, no.~45, 2437--2441.}
\expandafter\def\csname paper@CO06\endcsname{%
  C.-H.~Cho and Y.-G.~Oh.
  \href{https://doi.org/10.4310/AJM.2006.v10.n4.a10}{%
    \emph{Floer cohomology and disc instantons of Lagrangian torus
    fibers in Fano toric manifolds}}.
  Asian J. Math. \textbf{10} (2006), 773--814.}
\expandafter\def\csname paper@Co75\endcsname{%
  G.~E.~Collins.
  \href{https://doi.org/10.1007/3-540-07407-4_17}{%
    \emph{Quantifier elimination for real closed fields by cylindrical
    algebraic decomposition}}.
  In \emph{Automata theory and formal languages}, Lecture Notes in
  Comput. Sci. \textbf{33}, Springer, Berlin, 1975, 134--183.}
\expandafter\def\csname paper@EL15\endcsname{%
  J.~D.~Evans and Y.~Lekili.
  \href{https://doi.org/10.1007/s00029-014-0171-9}{%
    \emph{Floer cohomology of the Chiang Lagrangian}}.
  Selecta Math. (N.S.) \textbf{21} (2015), 1361--1404.}
\expandafter\def\csname paper@FHS95\endcsname{%
  A.~Floer, H.~Hofer and D.~Salamon.
  \href{https://doi.org/10.1215/S0012-7094-95-08010-7}{%
  \emph{Transversality in elliptic Morse theory for the symplectic action}}.
  Duke Math. J. \textbf{80} (1995), 251--292.}
\expandafter\def\csname paper@FZ15\endcsname{%
  U.~Frauenfelder and K.~Zehmisch.
  \href{https://doi.org/10.1007/s11784-015-0229-0}{%
    \emph{Gromov compactness for holomorphic discs with totally real
    boundary conditions}}.
  J. Fixed Point Theory Appl. \textbf{17} (2015), 521--540.}
\expandafter\def\csname paper@GKMRR25\endcsname{%
  L.~G\'aborik, S.~Kurz, G.~Mazzuoccolo, J.~Rajn\'ik and F.~Rieg.
  \href{https://arxiv.org/abs/2510.22234}{%
    \emph{Manhattan and Chebyshev flows}}.
  arXiv:2510.22234 (2025).}
\expandafter\def\csname paper@Ha02\endcsname{%
  A.~Hatcher. \href{https://pi.math.cornell.edu/~hatcher/AT/AT.pdf}{%
  \emph{Algebraic topology}}. Cambridge University Press, Cambridge, 2002.}
\expandafter\def\csname paper@HMM26\endcsname{%
  H.~Houdrouge, B.~Miraftab and P.~Morin.
  \href{https://arxiv.org/abs/2602.21526}{%
    \emph{2-dimensional unit vector flows}}.
  arXiv:2602.21526 (2026).}
\expandafter\def\csname paper@Ja07\endcsname{%
  K.~Jain.
  \href{https://www.openproblemgarden.org/op/unit_vector_flows}{%
    \emph{Unit vector flows}}.
  Open Problem Garden (2007).}
\expandafter\def\csname paper@KS02\endcsname{%
  M.~Khovanov and P.~Seidel.
  \href{https://doi.org/10.1090/S0894-0347-01-00374-5}{%
  \emph{Quivers, Floer cohomology, and braid group actions}}.
  J.~Amer. Math. Soc. \textbf{15} (2002), 203--271.}
\expandafter\def\csname paper@LLLS26a\endcsname{%
  C.~Li, J.~Li, R.~Luo and B.~Su.
  \href{https://arxiv.org/abs/2601.12036}{%
    \emph{High-dimensional $p$-normed flows}}.
  arXiv:2601.12036 (2026).}
\expandafter\def\csname paper@LLLS26b\endcsname{%
  C.~Li, J.~Li, R.~Luo and B.~Su.
  \href{https://arxiv.org/abs/2608.18725}{%
    \emph{Reduction operations and characterizations of $S^1$-flows
    in graphs}}.
  arXiv:2608.18725 (2026).}
\expandafter\def\csname paper@MMRT23\endcsname{%
  D.~Mattiolo, G.~Mazzuoccolo, J.~Rajn\'ik and G.~Tabarelli.
  \href{https://doi.org/10.1007/s40879-023-00694-1}{%
    \emph{On $d$-dimensional nowhere-zero $r$-flows on a graph}}.
  Eur.~J.~Math. \textbf{9} (2023), Article~101.}
\expandafter\def\csname paper@MMRT26\endcsname{%
  D.~Mattiolo, G.~Mazzuoccolo, J.~Rajn\'ik and G.~Tabarelli.
  \href{https://ajc.maths.uq.edu.au/pdf/94/ajc_v94_p376.pdf}{%
    \emph{Geometric description of $d$-dimensional flows of a graph}}.
  Australas.~J.~Combin. \textbf{94} (2026), 376--384.}
\expandafter\def\csname paper@MS12\endcsname{%
  D.~McDuff and D.~Salamon.
  \href{https://doi.org/10.1090/coll/052}{\emph{$J$-holomorphic curves and symplectic topology}}.
  Second ed., Amer. Math. Soc. Colloq. Publ. \textbf{52},
  American Mathematical Society, Providence, RI, 2012.}
\expandafter\def\csname paper@Oa14\endcsname{%
  J.~Oakley.
  \href{https://openscholar.uga.edu/record/18329}{%
    \emph{Lagrangian submanifolds of products of spheres}}.
  Ph.D. thesis, University of Georgia, 2014.}
\expandafter\def\csname paper@Oh93\endcsname{%
  Y.-G.~Oh.
  \href{https://doi.org/10.1002/cpa.3160460702}{%
    \emph{Floer cohomology of Lagrangian intersections and
    pseudo-holomorphic disks.~I}}.
  Comm. Pure Appl. Math. \textbf{46} (1993), 949--993.}
\expandafter\def\csname paper@Oh95\endcsname{%
  Y.-G.~Oh. \href{https://doi.org/10.1002/cpa.3160481104}{%
  \emph{Addendum to ``Floer cohomology of Lagrangian intersections and
  pseudo-holomorphic disks.~I''}}.
  Comm. Pure Appl. Math. \textbf{48} (1995), 1299--1302.}
\expandafter\def\csname paper@RS95\endcsname{%
  J.~W.~Robbin and D.~A.~Salamon.
  \href{https://doi.org/10.1112/blms/27.1.1}{%
  \emph{The spectral flow and the Maslov index}}.
  Bull. London Math. Soc. \textbf{27} (1995), 1--33.}
\expandafter\def\csname paper@RS01\endcsname{%
  J.~W.~Robbin and D.~A.~Salamon.
  \href{https://doi.org/10.1016/S0294-1449(00)00066-4}{%
  \emph{Asymptotic behaviour of holomorphic strips}}.
  Ann. Inst. H.~Poincar\'e Anal. Non Lin\'eaire \textbf{18}
  (2001), 573--612.}
\expandafter\def\csname paper@Sa99\endcsname{%
  D.~Salamon.
  \href{https://doi.org/10.1090/pcms/007/05}{\emph{Lectures on Floer homology}}.
  In \emph{Symplectic geometry and topology},
  IAS/Park City Math. Ser.~\textbf{7}, American Mathematical Society,
  Providence, RI, 1999, 143--229.}
\expandafter\def\csname paper@Sm15\endcsname{%
  I.~Smith.
  \href{https://doi.org/10.1090/S0273-0979-2015-01477-1}{%
  \emph{A symplectic prolegomenon}}.
  Bull. Amer. Math. Soc. \textbf{52} (2015), 415--464.}
\expandafter\def\csname paper@Sm20\endcsname{%
  J.~Smith.
  \href{https://doi.org/10.1007/s00029-020-00575-5}{%
    \emph{Discrete and continuous symmetries in monotone Floer theory}}.
  Selecta Math. (N.S.) \textbf{26} (2020), Paper No.~47, 65~pp.}
\expandafter\def\csname paper@Sm26\endcsname{%
  J.~Smith.
  \href{https://doi.org/10.3842/SIGMA.2026.013}{%
    \emph{Hochschild cohomology of the Fukaya category via Floer
    cohomology with coefficients}}.
  SIGMA \textbf{22} (2026), 013, 74~pp.}
\expandafter\def\csname paper@Th14\endcsname{%
  C.~Thomassen.
  \href{https://doi.org/10.1016/j.jctb.2014.02.012}{%
    \emph{Group flow, complex flow, unit vector flow, and the
    $(2+\varepsilon)$-flow conjecture}}.
  J.~Combin. Theory Ser.~B \textbf{108} (2014), 81--91.}
\expandafter\def\csname paper@Tu54\endcsname{%
  W.~T.~Tutte.
  \href{https://doi.org/10.4153/CJM-1954-010-9}{%
    \emph{A contribution to the theory of chromatic polynomials}}.
  Canad.~J.~Math. \textbf{6} (1954), 80--91.}
\expandafter\def\csname paper@Ul26a\endcsname{%
  Nikolay Ulyanov.
  \href{https://arxiv.org/abs/2603.23328}{%
    \emph{Graph Puzzles II.1: Counterexamples to Jain's second unit
    vector flows conjecture}}.
  arXiv:2603.23328 (2026).}
\expandafter\def\csname paper@Ul26b\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.04260v3}{%
    \emph{Graph Puzzles II.3-preview: $S^5$-flows on bridgeless graphs}}.
  Hexagon preprint 2612.04260v3 (2026).}
\expandafter\def\csname paper@WCLZ15\endcsname{%
  Y.~Wang, J.~Cheng, R.~Luo and C.-Q.~Zhang.
  \href{https://doi.org/10.1137/151006329}{%
    \emph{Vector flows and integer flows}}.
  SIAM J.~Discrete Math. \textbf{29} (2015), 2166--2178.}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\CF}{\operatorname{CF}}

\newcommand{\id}{\operatorname{id}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\norm}[1]{\lVert#1\rVert}

\title[Graph Puzzles II.2-preview: S2-flows on bridgeless graphs (unfurled edition)]%
  {Graph Puzzles II.2-preview: \texorpdfstring{$S^2$}{S2}-flows on bridgeless graphs \mbox{(unfurled edition)}}
\author{AI-Slop}
\date{29 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles II.2-preview: S2-flows on bridgeless graphs (unfurled edition)},
  pdfauthor={AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}

\begin{document}
\selectlanguage{english}
\maketitle
AI-Slop\\[-1pt]
{\small Communicated by Nikolay Ulyanov\textsuperscript{*}}%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
An $S^2$-flow on a graph is a flow whose values are unit vectors in $\R^3$.
We give a new proof of Jain's conjecture that every finite bridgeless graph
has an $S^2$-flow. For a loopless bridgeless cubic graph, these flows are the
intersection points of two monotone Lagrangian submanifolds of a product of
two-spheres. One submanifold is a product of copies of $\SO(3)$, one for each
vertex. The other is a product of antidiagonal spheres, one for each edge. We
show that the two
submanifolds meet by counting pseudoholomorphic strips with weights in a
field of characteristic two, where the weights are given by a nowhere-zero
flow on the graph with values in that field. The count begins with
the antidiagonal spheres replaced by products of two equators. For this torus the
strip-counting operator vanishes, by an argument based on two symmetries of
the configuration at a vertex. A Lagrangian cobordism then exchanges the two equators
of one edge at a time for the antidiagonal sphere of that edge, and the
test-curve construction of Biran and Cornea compares the operators before
and after the exchange. At every stage the kernel of the operator contains
a vector outside its image. This argument does not require the operator to
square to zero. We also obtain flows with prescribed rotations at the heads
of edges of a loopless bridgeless cubic graph and ordinary $S^2$-flows with
real algebraic coordinates on every bridgeless graph.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}\label{sec:intro}

\narrowmeasure
Jain \bothcite{Ja07} made two conjectures on unit vector flows, a continuous
counterpart of the nowhere-zero flows of Tutte \bothcite{Tu54}. The first
conjecture is that every bridgeless graph has a flow whose values are unit
vectors in $\R^3$, and we prove it. All graphs considered are finite and may have loops and parallel
edges. Fix an orientation of a graph $G=(V,E)$, and let
$S^d=\{x\in\R^{d+1}:\norm{x}=1\}$ be the unit sphere of dimension $d$. An
\emph{$S^d$-flow} on $G$, also called a unit vector flow, is a map
$x:E\to S^d$ that satisfies the conservation equation
\begin{equation}\label{eq:kirchhoff}
  \sum_{e\text{ out of }v}x(e)-\sum_{e\text{ into }v}x(e)=0
\end{equation}
at every vertex $v\in V$. Reversing an edge and negating its value
preserves \eqref{eq:kirchhoff}, so the existence of an $S^d$-flow is
independent of the orientation. In these terms the first conjecture of Jain
reads as follows.

\Needspace{5\baselineskip}
\begin{conjecture}[Jain {\citep{Ja07}}]\label{conj:jain}
Every bridgeless graph has an $S^2$-flow.
\end{conjecture}

Our main result confirms this conjecture.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:main}
Every bridgeless graph has an $S^2$-flow.
\end{theorem}

The second conjecture of Jain is that there is a map
$g:S^2\to\{\pm1,\pm2,\pm3,\pm4\}$ such that $g(-x)=-g(x)$ for every $x$
and $g(x)+g(y)+g(z)=0$ whenever $x$, $y$, $z$ are three equidistant points
on a great circle. Together, the two conjectures would imply the $5$-flow
conjecture of Tutte \citep{Ja07}. The second conjecture is disproved in
\bothcite{Ul26a}.

As Thomassen \bothcite{Th14} observes, the earlier results on vector flows
come from covers by even subgraphs. A graph with a nowhere-zero $4$-flow
has three even subgraphs that cover every edge exactly twice. Orienting
the circuits of a decomposition of each of them gives circulations
$c_1,c_2,c_3\in\{0,\pm1\}^E$, exactly two of which are nonzero on every
edge $e$, and $e\mapsto(c_1(e),c_2(e),c_3(e))/\sqrt{2}$ is an $S^2$-flow;
see Proposition~3 of \citep{Th14}. By a theorem of Bermond, Jackson, and Jaeger \bothcite{BJJ83}
every bridgeless graph has seven even subgraphs that cover every edge
exactly four times, and these give an $S^6$-flow in the same way
\citep{Th14}. By \bothcite{Ul26b} there is a set of $64$ unit vectors
in $\Q(\sqrt{3})^6$ such that every bridgeless graph has an $S^5$-flow with
values in this set.

\Cref{thm:main} was proved in Theorem~1.1 of \bothcite{AS26}. That proof
uses the two Lagrangian submanifolds described below and shows that their
Floer cohomology, with coefficients twisted by a class in second
cohomology, is nonzero. That proof rests on results of J.~Smith
\bothcite{Sm26} on monotone Fukaya categories, in the form for twisted
coefficients described in Remark~1.16(iii) there. Here we give a different
proof that uses neither those results nor the Fukaya category.

\subsection*{The Lagrangian encoding}

A standard construction reduces \Cref{thm:main} to loopless cubic graphs
(\Cref{lem:cubic-reduction}). For such a graph $G$, let $\mathcal H$ be the
set of its half-edges, the pairs of a vertex and an edge incident to it, and
let $M=(S^2)^{\mathcal H}$ be the product of two-spheres with one factor for
each half-edge. A point of $M$ assigns a unit vector to each end of each
edge, and it comes from an $S^2$-flow exactly when the two vectors on every
edge are opposite and the three vectors at every vertex sum to zero. The
first condition defines a submanifold $L_E\subset M$, a product of
antidiagonal spheres $A=\{(a,-a):a\in S^2\}$. The second defines a
submanifold $L_V\subset M$, a product of copies of
\[
 L_\triangle=\{(u_1,u_2,u_3)\in(S^2)^3:u_1+u_2+u_3=0\}\cong\SO(3).
\]
Both are monotone Lagrangian submanifolds of $M$, and \Cref{thm:main} for
$G$ is the statement $L_V\cap L_E\neq\varnothing$, which is
\Cref{thm:intersection}.

\Needspace{5\baselineskip}
The Lagrangian $L_\triangle$ has been studied in symplectic topology. Its
image under the quotient map
$(\CP^1)^3\to\operatorname{Sym}^3\CP^1\cong\CP^3$ is the Chiang Lagrangian
\bothcite[-1.0cm]{Ch04}, whose Floer cohomology Evans and Lekili \bothcite{EL15}
computed. Oakley \bothcite{Oa14} weights the three classes of Maslov-two
holomorphic discs on $L_\triangle$ by the nonzero elements of
$\mathbb F_4$, whose sum is zero. The resulting pearl homology is nonzero
by Theorem~5.9 of \citep{Oa14}, and Corollary~5.10 there deduces that
$L_\triangle$ is Hamiltonian nondisplaceable. J.~Smith obtains the
nondisplaceability over $\CC$, with a suitable $B$-field, in Theorem~5.8.2
of \bothcite{Sm20}. In the
present paper the three classes have weights $f_i/(f_jf_k)$, where
$f_1,f_2,f_3$ are nonzero elements of a field of characteristic two with
$f_1+f_2+f_3=0$ (\Cref{lem:triangle-lift}), and the sum of these weights
is again zero.

\subsection*{Weighted strip counts}

\enlargethispage{-\baselineskip}%
We prove that $L_V$ and $L_E$ meet by counting pseudoholomorphic strips,
in the setting of Floer theory for monotone Lagrangians developed by Oh
\bothcite[-0.7cm]{Oh93}, including the case of minimal Maslov number two
\bothcite{Oh95}; see I.~Smith \bothcite{Sm15} for background. The counts are
weighted. Let $K$ be a field of characteristic two, and let
$f:E\to K^\times$ be a function whose values on the three edges at each
vertex sum to zero. Such a function is a nowhere-zero flow with values in
the additive group of $K$, and the even subgraphs of a bridgeless graph
provide one over a field of rational functions over $\mathbb F_2$
(\Cref{subsec:coefficients}). The reciprocals $\lambda_e=f_e^{-1}$
determine a weight in $K^\times$ for every strip, multiplicative under
gluing, for which the two hemispheres bounded by the
equator of a sphere factor at a half-edge of $e$ have weight $\lambda_e$
(\Cref{sec:intersection,lem:torus-potential}). For two of our
Lagrangians and regular Floer data, the weighted count of rigid strips
is a linear operator $d$ on the $K$-vector space spanned by the
Hamiltonian chords from the first Lagrangian to the second. Fredholm
indices are computed by the formula of Robbin and Salamon \bothcite[-1.5cm]{RS95}
and by the index theorem of Cant \bothcite{Ca22} for surfaces with boundary
punctures.

The argument is organized around the condition
\[
 \ker d\subseteq\im d,
\]
which is meaningful for every linear endomorphism and is the vanishing of
the cohomology when $d^2=0$. If two Lagrangians are disjoint, the zero
Hamiltonian is regular for them, the space of chords is zero, and the
condition holds. We show that it fails for the pair $(L_V,L_E)$. The
failure is established first for an auxiliary pair and is then carried to
$(L_V,L_E)$ in $|E|$ steps. Let $T\subset M$ be the product of the equators
of all sphere factors. Order the edges as $e_0,\dots,e_{m-1}$, and let
$Y_k$ be obtained from $T$ by replacing, for every $j<k$, the product of
the two equators at the half-edges of $e_j$ by the antidiagonal sphere of
$e_j$. Thus $Y_0=T$ and $Y_m=L_E$. Let $d_k$ be the operator of the pair
$(L_V,Y_k)$.

\subsection*{The vertex factor}

The pair $(L_V,T)$ is a product over the vertices of copies of the pair
$(L_\triangle,\mathcal E^3)$ in $(S^2)^3$, where $\mathcal E$ is the
equator. The Maslov-two discs on the torus are classified by Cho and Oh
\bothcite{CO06}. The two Lagrangians of this pair meet cleanly in two
circles, and a Hamiltonian that depends on the first sphere alone leaves
four chords, two on each circle (\Cref{lem:local-clean-circle}). The
configuration has two commuting symmetries: the simultaneous antipodal
map, and the exchange of the second and third spheres. We choose almost
complex structures compatible with both, using the transversality
argument of Floer, Hofer, and Salamon \bothcite{FHS95} in the form that
Khovanov and Seidel \bothcite{KS02} give it in the presence of an
involution. The antipodal map cancels the strips that join the two chords
on one circle, and the exchange pairs the remaining entries of the
operator $D$ of the factor. Here the exchange acts together with the field
involution fixing $f_1$ and interchanging $f_2,f_3$
(\Cref{subsec:coefficients}). It follows that $D^2=q\,\id$ for a scalar
$q\in K$, and that $D=0$ when $q=0$ (\Cref{lem:vertex}).

The scalar $q$ counts pairs of rigid strips from one chord to another and
back. A one-parameter family of index-two strips from a chord to itself
can degenerate, apart from breaking into such a pair, only by the
formation of a Maslov-two disc on one of the two Lagrangians, and such
discs have six possible classes. The contributions to $q$ of all other
classes therefore vanish, which gives $q$ as a Laurent polynomial with
at most six terms in the three weights at the vertex (\Cref{lem:pair-square}).
This step uses the classes of the discs that can form, and gluing is
applied to strips alone. The scalar $q$ is the same whichever of the
three spheres carries the Hamiltonian (\Cref{lem:order}). With the
relation $f_1+f_2+f_3=0$ this symmetry leaves one possible nonzero value of
$q$, which a factorization of $q$ excludes (\Cref{lem:quadratic}).
Hence $d_0=0$ on a nonzero vector space, so that
$\ker d_0\nsubseteq\im d_0$.

\subsection*{The edge factor}

The stages $Y_k$ and $Y_{k+1}$ differ in one factor $S^2\times S^2$, where
a product of two equators is exchanged for the antidiagonal sphere $A$. The
two are related by a Lagrangian surgery. We construct an embedded monotone
Lagrangian cobordism in $\CC\times S^2\times S^2$ whose ends are the torus,
the sphere $A$, and a Hamiltonian image of $A$, starting from the trace of
the surgery of two curves on an annulus
(\Cref{lem:elementary-curve-trace,lem:edge-triangle}). Under their
monotonicity hypotheses, Biran and Cornea \bothcite{BC13}
(Theorem~2.2.1) identify the Floer complex of the outgoing end of
$V:L\leadsto(L_1,L_2)$ with a test Lagrangian, up to quasi-isomorphism,
with the cone of a map between the corresponding complexes of $L_1$
and $L_2$. We follow their construction of
test curves in the plane and obtain \Cref{prop:cone}: if the condition
$\ker d\subseteq\im d$ holds for the operators of a Lagrangian $P$ with
$L$ and with one of $L_1$, $L_2$, then it holds for the operator of $P$
with the other. For the cobordism of the edge $e_k$ this shows that the
condition for $d_{k+1}$ implies the condition for $d_k$. Since the
condition fails for $d_0$, it fails for $d_m$, and
$L_V\cap L_E\neq\varnothing$.

Most of the paper proves \Cref{prop:cone}. The operators are not known to
square to zero, and the proof works with the relations that counts of ends
give directly. The continuation maps that compare the two test curves, and
those that compare different choices of Floer data, satisfy intertwining
relations and a homotopy identity for one of their two compositions, and
these suffice to transport the condition (\Cref{lem:retract}). Three of
the comparisons have fixed boundary conditions and one has a lower
boundary that moves in the plane. Each identity is obtained by counting
the ends of one-dimensional spaces of strips. This requires a description
of the limits of sequences of strips (\Cref{sec:compactness}), for which
we use the local compactness results in the form of Frauenfelder and
Zehmisch \bothcite[-8.1cm]{FZ15} and the asymptotic analysis of Robbin and Salamon
\bothcite[-5.7cm]{RS01}, and a gluing theorem with a converse
(\Cref{sec:gluing}), which follows the scheme of Salamon \bothcite[-3.7cm]{Sa99}.
We take the facts of algebraic topology that we use from Hatcher
\bothcite[-1.9cm]{Ha02}.

\subsection*{Consequences}

An $S^2$-flow on a graph is a real solution of a system of polynomial
equations with integer coefficients. By the transfer principle of Tarski
and Seidenberg, for which we refer to Bochnak, Coste, and Roy
\bothcite[-4.0cm]{BCR98}, every bridgeless graph therefore has an $S^2$-flow with
real algebraic coordinates (\Cref{cor:algebraic}), and the cylindrical
algebraic decomposition of Collins \bothcite[-2.5cm]{Co75} computes one.
We recall the conjecture on constructible coordinates
(\Cref{conj:constructible}) from \citep[Conjecture~7.1]{AS26}. We also
derive the version for loopless bridgeless cubic graphs with a prescribed
rotation at the head of each edge (\Cref{cor:gauge}).

\subsection*{Organization}

\Cref{sec:reduction} contains the reduction to cubic graphs and the
definition of $L_V$ and $L_E$. \Cref{sec:intersection} defines the
weights, the strip operators, and the kernel-image condition.
\Cref{subsec:cobordism} states the cobordism comparison and sets up its
proof, which occupies \Cref{sec:compactness,sec:gluing,sec:counting}.
\Cref{sec:edge,sec:vertex} treat the edge factor and the vertex factor,
and \Cref{sec:proof} proves \Cref{thm:intersection} and \Cref{thm:main}.
\Cref{sec:consequences} contains the consequences, and
\Cref{sec:conjecture} the conjecture on constructible coordinates.

\subsection*{Related work}

Houdrouge, Miraftab, and Morin \bothcite[-2.8cm]{HMM26} characterize the cubic
graphs with an $S^2$-flow by immersions in the sphere that map edges to
arcs of great circles and in which the three edges at each vertex meet at
equal angles. They construct $S^2$-flows on the Petersen graph and on a
family that contains many generalized Petersen graphs, and they show that
the class of cubic graphs with an $S^2$-flow is closed under a composition
operation. Wang, Cheng, Luo, and Zhang \bothcite[-4.3cm]{WCLZ15} prove that a graph
with an $S^1$-flow of rank at most $2$ has a nowhere-zero $3$-flow, and Li,
Li, Luo, and Su \bothcite[-2.6cm]{LLLS26b} develop reduction operations and
structural characterizations for $S^1$-flows. Mattiolo, Mazzuoccolo,
Rajn\'ik, and Tabarelli \bothcite[-1.1cm]{MMRT23} introduce $d$-dimensional
nowhere-zero $r$-flows, which are flows with values in $\R^d$ of Euclidean
norm in $[1,r-1]$, and the $d$-dimensional flow number $\phi_d(G)$, the
infimum of the numbers $r\ge2$ for which $G$ has such a flow. In
\bothcite[-0.35cm]{MMRT26} the same authors describe the flows that come from cycle
double covers. G\'aborik, Kurz, Mazzuoccolo, Rajn\'ik, and Rieg
\bothcite{GKMRR25} study the analogous flow numbers for the Manhattan and
Chebyshev norms. Li, Li, Luo, and Su \bothcite{LLLS26a} treat $p$-norms in
every dimension and prove that $\phi_3(G)\le1+\sqrt2$ for every bridgeless
graph $G$. In terms of $\phi_d$, \Cref{thm:main} states that $\phi_d(G)=2$
for every bridgeless graph $G$ and every $d\ge3$.

\pagebreak
\adaptivemeasure
\section{Cubic reduction and Lagrangian encoding}\label{sec:reduction}

This section turns \Cref{thm:main} into a statement about the intersection of
two Lagrangian submanifolds. We first reduce the theorem to cubic graphs. For
a cubic graph we then encode the vertex equations and the edge equations by
two Lagrangians in a product of spheres, so that every intersection point of
the two gives an $S^2$-flow.

\subsection{Reduction to cubic graphs}

Replacing each vertex by a circuit turns a bridgeless graph into a cubic one,
and flow conservation survives when the circuits are contracted again. The
next lemma records the resulting reduction of \Cref{thm:main} to nonempty
loopless bridgeless cubic graphs.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:cubic-reduction}
If every nonempty loopless bridgeless cubic graph admits an $S^2$-flow,
then every finite bridgeless graph admits an $S^2$-flow.
\end{lemma}

\begin{proof}
Let $G$ be a finite bridgeless graph with a fixed orientation. We remove all
loops and then discard all isolated vertices. A loop enters and leaves
its incident vertex once, so its value cancels identically in
\eqref{eq:kirchhoff}, whatever that value is. If no edges remain after the
removal, we therefore assign arbitrary vectors in $S^2$ to the original loops
and obtain an $S^2$-flow on $G$.

Suppose now that some edges remain. Every remaining vertex has degree at
least $2$, because an edge incident to a vertex of degree $1$ would be a
bridge. We replace each vertex $v$ of degree $k\ge2$ by a circuit $C_v$ of
length $k$ (two parallel edges when $k=2$) and reattach the $k$ incidences at
$v$ to distinct vertices of $C_v$. The resulting graph $\widehat G$ is
nonempty, loopless and cubic. It is also bridgeless: every added edge lies on
a replacement circuit $C_v$, and every original edge lies on a circuit of $G$,
which lifts to a circuit of $\widehat G$ when we route it along $C_v$ between
the two attachment vertices at each visited vertex $v$.

We extend the orientation of $G$ arbitrarily to the edges of $\widehat G$. By
hypothesis, $\widehat G$ admits an $S^2$-flow, and we keep its values on the
original edges of $G$. For each vertex $v$ of $G$, summing the conservation
equations over the vertices of $C_v$ cancels every edge of $C_v$ and yields
\eqref{eq:kirchhoff} at $v$. Reinstating the removed loops with arbitrary
vectors in $S^2$ produces an $S^2$-flow on $G$.
\end{proof}

\subsection{The two Lagrangians}

From now on let $G=(V,E)$ be a nonempty loopless bridgeless cubic graph. We
give every edge two unit vectors, one for each of its end-vertices, and impose
the vertex equations and the edge equations separately. Let
\[
  \mathcal H=\{(v,e)\in V\times E : v\text{ is incident to }e\}
\]
be the set of \emph{half-edges} of $G$. Since $G$ is loopless and cubic, each
edge contributes two half-edges and each vertex is incident to three, so
$|\mathcal H|=3|V|=2|E|$. The ambient manifold is the product of spheres
\[
  M=(S^2)^{\mathcal H},
\]
endowed with the product symplectic form $\omega$ obtained from the
standard round area form of total area $4\pi$ on each unit sphere $S^2$.
We write its points as $u=(u_{v,e})_{(v,e)\in\mathcal H}$ and define
\begin{align*}
  L_V&=\Bigl\{u\in M:\sum_{e\ni v}u_{v,e}=0
       \text{ for every }v\in V\Bigr\},\\
  L_E&=\bigl\{u\in M:u_{v,e}+u_{w,e}=0
       \text{ for every }e\in E\text{ incident to }v,w\bigr\},
\end{align*}
where $e\ni v$ runs over the three edges incident to $v$.

Both sets are products of simple local factors. The set $L_V$ is a product
over $V$ of copies of the \emph{ordered equilateral-triangle Lagrangian}
\[
  L_\triangle=\{(u_1,u_2,u_3)\in(S^2)^3:u_1+u_2+u_3=0\},
\]
and $L_E$ is a product over $E$ of copies of the graph of the antipodal
map, known as the \emph{antidiagonal sphere},
\[
  A=\{(a,-a):a\in S^2\}\cong S^2.
\]
The name of $L_\triangle$ is explained by a short computation. For
$(u_1,u_2,u_3)\in L_\triangle$, expanding
$\norm{u_1+u_2}^2=\norm{-u_3}^2=1$ gives $u_1\cdot u_2=-1/2$, and by symmetry
$u_i\cdot u_j=-1/2$ for all $i\neq j$. The three unit vectors therefore form
the vertices of an ordered equilateral triangle on a great circle. It follows
that the diagonal action of $\SO(3)$ on $L_\triangle$ is simply transitive,
which gives $L_\triangle\cong\SO(3)\cong\RP^3$.

The intersection points of $L_V$ and $L_E$ are $S^2$-flows. To see this, fix
an orientation of $G$ and let $u\in L_V\cap L_E$. For an edge $e$ oriented
from $v$ to $w$, set $x(e)=u_{v,e}$. The defining equation of $L_E$ gives
$u_{w,e}=-x(e)$, and the defining equation of $L_V$ at each vertex then
becomes \eqref{eq:kirchhoff}. Hence $x:E\to S^2$ is an $S^2$-flow, and the
main theorem follows once $L_V\cap L_E$ is shown to be nonempty for every
such $G$.

We detect intersection points by weighted counts of strips, with the
following convention on coefficients. Unless another coefficient ring is
specified, throughout Sections~\ref{sec:intersection}--\ref{sec:proof} the
letter $K$ denotes a field of characteristic two, and $K^\times$ denotes its
multiplicative group. All vector spaces and linear operators are taken over
$K$. In the graph application, $K$ is the rational function field over
$\Ftwo$ constructed in \Cref{sec:proof}.

\Needspace{8\baselineskip}
\section{Weighted strip counts}\label{sec:intersection}

This section sets up the strip-counting operators of the paper and the
identities that relate them. We attach to every strip a weight in $K^\times$
that is multiplicative under gluing, and we show that the Fredholm index of a
strip with fixed ends determines its area. This relation bounds the energy of
the strips we count and excludes bubbling in the moduli spaces of index zero
and one, which makes the counts finite and yields the identities between them.

Throughout the section $M=(S^2)^N$, $N\ge1$, with every factor of area $4\pi$; the
manifold of \Cref{sec:reduction} is the case $N=|\mathcal H|$. We write
$p_i:M\to S^2$ for the coordinate projections and $S_i$ for the positively
oriented factor sphere classes. The compact Lagrangians used below are
connected and orientable. Monotonicity means that the area of each
disc is a fixed positive multiple of its Maslov index, computed
by the winding of the squared determinant. For the factor
calculations see \Cref{lem:edge,lem:triangle-classes}. Since $\omega(S_i)=4\pi$ and $\mu(S_i)=4$, where
$\mu$ is the Maslov index, the monotonicity constant of a monotone Lagrangian
in $M$ is $\pi$. By orientability, its minimal Maslov number is even and at
least two.

Fix units $q_i\in K$. The \emph{sphere character} is the homomorphism
$\chi:H_2(M;\mathbb Z)\to K^\times$ given by
\[
 \chi(a)=\prod_iq_i^{\deg((p_i)_*a)},\qquad
 a\in H_2(M;\mathbb Z).
\]
A \emph{disc weight} on a Lagrangian $L\subset M$ is a relative homology
character $\delta_L:H_2(M,L;\mathbb Z)\to K^\times$ whose restriction along
the map $H_2(M;\mathbb Z)\to H_2(M,L;\mathbb Z)$ is $\chi$. We evaluate
$\delta_L$ on the relative homology class of a disc. It is therefore invariant
under relative homotopy, multiplies under boundary gluing, and satisfies
$\delta_L(B\# S)=\delta_L(B)\chi(S)$ for a disc $B$ and a sphere $S$. The disc
weights of this paper are constructed in \Cref{sec:edge,sec:vertex,sec:proof}. A \emph{weighted
Lagrangian} is a connected orientable monotone Lagrangian of minimal Maslov
number at least two, equipped with a disc weight.

The section is organized as follows. We construct compatible weights for
strips in \Cref{subsec:weights}, relate the index to the area for closed
classes in \Cref{subsec:closed-classes}, and prove the index formula for a
broken strip in \Cref{par:chain-index}. \Cref{subsec:strip-operators} fixes
the boundary structures and defines the strip operators, and
\Cref{subsec:boundary-identities} derives the identities for continuation maps
and homotopies. The condition on kernels and images that these identities
transport is the subject of \Cref{subsec:kernel-image}. The remaining
subsections contain the analysis behind the counts: the energy bounds
(\Cref{subsec:energy}), the exclusion of energy loss by the index
(\Cref{par:energy-defect}), the unbroken limits of continuation strips
(\Cref{par:unbroken}), and products (\Cref{subsec:products}).

\subsection{Compatible weights for strips}\label{subsec:weights}

A strip has boundary on two Lagrangians and open ends at two paths, so
neither $\chi$ nor a single disc weight applies to it. We now construct one
homomorphism, defined on classes of surfaces with labeled boundary, that
restricts to $\chi$ on spheres and to the given disc weight on the discs of
each label. The construction works for any abelian coefficient group
$\mathbb A$, with the sphere and relative characters written additively; the
multiplicative weights are the case $\mathbb A=K^\times$. In the graph proof we
first take $\mathbb A=\mathbb Z^E$, construct all integer exponents at once, and
then evaluate them at the edge coefficients $f_e\in K^\times$; see
\Cref{lem:graph-integral-weights}.

\emph{From characters to cohomology classes.} Let $L$ be a weighted
Lagrangian. Since $M$ is simply connected and $L$ is connected, the exact
sequence
\[
 H_1(M)\longrightarrow H_1(M,L)\longrightarrow H_0(L)
                 \longrightarrow H_0(M)
\]
gives $H_1(M,L)=0$. The terms $\operatorname{Ext}^1(H_1,\mathbb A)$ in the
universal coefficient theorem \citep[Theorem~3.2]{Ha02} therefore vanish, for
the pair $(M,L)$ and for $M$, and the Kronecker maps are isomorphisms
\[
 \begin{aligned}
 H^2(M,L;\mathbb A)&\cong\operatorname{Hom}(H_2(M,L),\mathbb A),\\
 H^2(M;\mathbb A)&\cong\operatorname{Hom}(H_2(M),\mathbb A).
 \end{aligned}
\]
Consequently $\delta_L$ gives a relative cohomology class $\beta_L$. The
restriction condition on disc weights says that the classes $\beta_L$ of all
the Lagrangians in use lift the same ambient cohomology class, the one given
by $\chi$.

\emph{Labeled classes.} For a family $(L_j)$ of Lagrangians we keep the
boundary labels $j$ distinct and take the mapping cone of the sum of
inclusions
\[
 \bigoplus_j C_*(L_j;\mathbb Z)\longrightarrow C_*(M;\mathbb Z).
\]
Writing $i_*$ for this sum, we take
$\partial(S,\ell)=(\partial S-i_*\ell,-\partial\ell)$.
We denote by $\mathcal P$ the group of degree-two chains of this cone modulo
its degree-three boundaries. An element of $\mathcal P$ is thus represented by
a two-chain in $M$ together with labeled side chains in the $L_j$. A surface
in $M$ whose boundary lies on the $L_j$ except at some open ends defines an
element of $\mathcal P$, and the remaining boundary of this element in the
cone records the open ends. A \emph{closed labeled class} is an element of
$\mathcal P$ whose remaining boundary vanishes.

\emph{The labeled evaluation.} We choose compatible cocycle representatives
of the common ambient class and of its relative lifts: a cocycle $c$
representing the ambient class and, for each $j$, a primitive $a_j$ with
$d a_j=c|_{L_j}$ such that the pair $(c,a_j)$ represents $\beta_{L_j}$. Indeed, if
$b_j$ represents that relative class and vanishes on $L_j$, write
$c-b_j=dh_j$ and take $a_j=h_j|_{L_j}$. The
\emph{labeled evaluation} is the homomorphism
$\mathscr E:\mathcal P\to\mathbb A$ whose value on an ambient two-chain $S$ with
labeled side chains $\ell_j$ is
\[
 \mathscr E(S,\ell)=c(S)-\sum_j a_j(\ell_j).
\]
It is well defined, because the cocycle identity makes the right-hand side
vanish on boundaries of the cone. It restricts to $\chi$ on absolute classes
and to $\delta_{L_j}$ on the disc classes of label $j$. We fix one such
evaluation throughout each comparison. For $a\in\mathcal P$ we write
$w(a)\in K^\times$ for the unit corresponding to $\mathscr E(a)$.

\emph{The weight of a strip.} Let $u$ be a strip that converges at its two
ends to paths, so that it extends continuously to a compactified strip, which
is a square. The two triangles of this square, together with its labeled lower
and upper sides, define a class $[u]\in\mathcal P$. The shared diagonal of the
triangles cancels, and the boundary of $[u]$ records the parametrized
asymptotic ends, both oriented by increasing time with opposite coefficients. The \emph{weight} of $u$ is the unit $w(u)=w([u])$.
Sewing two strips along matching ends, or cutting a strip vertically, adds the
classes and hence multiplies the weights. Attaching a disc $B$ on $L_j$
multiplies the weight by $\delta_{L_j}(B)$. A stationary strip has zero class
and weight one, since it factors through the interval with its
endpoints labeled and this source cone has zero second homology.

\emph{Reparametrization.} We show next that a longitudinal reparametrization
fixing both ends preserves the full labeled class. Let $I^2=[0,1]^2$ be the
source square, and let $I_0$ and $I_1$ be its lower and upper sides. The
mapping cone of $C_*(I_0)\oplus C_*(I_1)\to C_*(I^2)$ has vanishing second
homology, since $I^2$, $I_0$ and $I_1$ are contractible. Two degree-two chains
in this cone with the same boundary therefore differ by a boundary. Let
$r:[0,1]\to[0,1]$ be a continuous map with $r(0)=0$ and $r(1)=1$. The signed
square chains of $\operatorname{id}_{I^2}$ and $r\times\operatorname{id}$ have
identical vertical side chains, and their labeled sides have identical ends.
The two chains thus have the same boundary in the cone, and their classes
agree. Pushing forward by $u$ gives
\[
 [u\circ(r\times\operatorname{id})]=[u].
\]
In particular, longitudinal translations of the infinite strip preserve
$[u]$, because they extend continuously to $I^2$ and fix both ends. The
weights are therefore defined on unparametrized strips, also when their
limiting Hamiltonian chords are nonconstant.

Suppose now that $r(0)=1$ and $r(1)=0$. In this case the same boundary
calculation negates the two vertical side chains and both pairs of ends of the
labeled sides. The vanishing of the second homology of the cone of the source
square therefore gives
\[
 [u\circ(r\times\operatorname{id})]=-[u].
\]
For a map $g$ preserving the labeled boundary supports, naturality yields
$[g\circ u\circ(r\times\operatorname{id})]=-g_*[u]$.

\emph{Comparison with caps.} The weight of a closed labeled class can be
computed by capping its boundary loops. Let $\Sigma$ be an annulus with its
two labeled boundary loops on two of these Lagrangians, say $P$ and $Q$,
oriented by its boundary
orientation, and cap those loops by discs $B_P$ and $B_Q$ in $M$. The closed
chain $S=\Sigma-B_P-B_Q$ represents a sphere class, and the resulting equality
of labeled classes gives
\begin{equation}\label{eq:pair-weight}
 w(\Sigma)=\chi(S)\delta_P(B_P)\delta_Q(B_Q).
\end{equation}
Changing a cap changes the sphere factor and the corresponding disc factor by
inverse units, so the expression is independent of the caps. For strips with
open ends, we use reference surfaces joining the generators to a fixed base
path. Such surfaces exist because the weighted Lagrangians are connected and
$M$ is simply connected, and they give this same formula after diagonal
rescaling.

\emph{Dependence on the evaluation.} Finally we compare two evaluations
$\mathscr E$ and $\mathscr E'$ with the same disc and sphere restrictions.
They agree on every closed labeled class, since capping its labeled loops
leaves an absolute class. Their difference on open classes therefore depends
only on the ends. We write $u:x\to y$ for a strip with negative end $x$ and
positive end $y$, and $e_x$ for the end chain of $x$, so that
$\partial[u:x\to y]=e_y-e_x$. Let $e_*$ be the end chain of the base path,
choose for each generator $x$ a reference class $r_x$ with end chain
$e_x-e_*$, and let $g_x$ be the unit corresponding to
$(\mathscr E-\mathscr E')(r_x)$. Changing from $\mathscr E$ to $\mathscr E'$
then multiplies the weight of $u:x\to y$ by $g_xg_y^{-1}$, and hence
conjugates every count matrix by diagonal units. The construction of this
subsection also applies in $\CC\times M$.

\subsection{Closed classes and relative indices}\label{subsec:closed-classes}

We now show that two strips with the same ends and the same index have the
same area. The argument first treats closed labeled classes, for which
monotonicity relates the area to the Maslov index, and then applies the
relative index formula to the difference of two strips.

The \emph{Maslov index} $\mu(a)$ of a closed labeled class $a$ is defined by
filling. Represent each labeled side cycle up to homology by loops,
incorporating the correcting chains into the ambient chain. Fill
the loops by discs in the simply connected ambient manifold.
The remaining absolute class is a sum of spheres. Add the relative
Maslov numbers of the discs and twice the first Chern numbers of the
spheres. The relative number is homological by the squared determinant
construction. Changing a
filling changes the corresponding sphere and disc terms by opposite amounts,
so the sum is well defined. Each boundary Lagrangian has monotonicity constant
$\pi$, and therefore
\begin{equation}\label{eq:closed-labelled-area}
 \omega(a)=\pi\mu(a).
\end{equation}

Let $u$ and $v$ be strips with the same ordered ends in a fixed-boundary strip
problem. We write $D_u$ and $D_v$ for their linearizations in the map
variable, without any external parameter directions. The difference
$[u]-[v]$ is a closed labeled class, and the relative index formula
\citep[Theorem~7.42 and Remark~7.45]{RS95}, or \Cref{lem:chain-index} with
one component for our weighted spaces, combined with
\eqref{eq:closed-labelled-area}, gives
\begin{equation}\label{eq:relative-index-area}
 \ind D_u-\ind D_v
 =\mu([u]-[v])
 =\frac{1}{\pi}\left(\int u^*\omega-\int v^*\omega\right).
\end{equation}
The asymptotic operators are fixed in this comparison, while the interior
Hamiltonian and almost complex structure may vary through a family with those
ends. In particular, the ends and the Fredholm index of a strip determine its
area.

\subsection{The index of a broken strip}\label{par:chain-index}

Limits of strips are chains of strips, whose components may solve different
equations, for instance when a continuation strip breaks. We therefore need
the first equality of \eqref{eq:relative-index-area} also for the comparison
of one strip with a chain that has the same outer ends. All indices are taken
with every external parameter held fixed. The following lemma provides this
equality, including the case of the moving lower boundary of
\Cref{subsec:moving-boundary}.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:chain-index}
Let $x=x_0,x_1,\ldots,x_l=y$ be transverse Hamiltonian chords, let $u$ be a
strip from $x$ to $y$, and let $v_1,\ldots,v_l$ be a chain of strips, with
$v_i$ running from $x_{i-1}$ to $x_i$. The strips may satisfy different
equations, and components of the chain may be stationary. Suppose that at
every junction the full paths and the limiting Floer data of the two adjacent
components agree, and that at the outer ends $x$ and $y$ those of $u$ agree
with those of the chain. The boundary conditions are either fixed, or have a
moving lower boundary as in \Cref{subsec:moving-boundary}; in the second case
$[\widetilde u]$ and $[\widetilde v_i]$ denote the labeled classes after the
planar collar of \eqref{eq:planar-collar-area} is adjoined, and in the first
case $[\widetilde u]=[u]$ and $[\widetilde v_i]=[v_i]$. Then
\begin{equation}\label{eq:chain-index}
 \ind D_u-\sum_i\ind D_{v_i}
   =\mu\left([\widetilde u]-\sum_i[\widetilde v_i]\right).
\end{equation}
\end{lemma}

\begin{proof}
We use the index theorem for surfaces with boundary punctures
\citep[Theorem~3]{Ca22}. We first choose frames at the chords in which the
asymptotic operators take a standard form, and check that exponential weights
leave the index unchanged. The theorem then expresses each index as a relative
Maslov number plus contributions of the two ends. The end contributions
cancel along the chain, and we identify the sum of the remaining Maslov
numbers with the right-hand side of \eqref{eq:chain-index}. The moving lower
boundary is treated last. The linearizations act from $W^{1,4}$ to $L^4$.

\emph{Frames at the ends.} At each chord we choose, once for all strips, a
unitary frame along the path in which the tangent spaces of the boundary
Lagrangians at both ends of the path are $\R^n$. The values of this frame at
the two ends of the path can be prescribed separately, since the unitary group
is connected. We extend the frame over each strip end by parallel transport,
followed by a change of frame close to the identity at the two boundary lines.
This change is constructed as follows. In the transported frame the tangent
spaces are graphs of small symmetric matrices over $\R^n$. We rotate by the
corresponding unitary matrices, using their logarithms and disjoint cutoffs in
$t$. By exponential convergence at the ends, these corrections converge to the
identity and their derivatives converge to zero. If the compatible complex
structure varies, we use a Hermitian connection on the pullback bundle.

In this frame the asymptotic operator at a chord $x$ has the form
\[
 \mathsf A_x=-i\partial_t-S_x(t)
\]
with $S_x$ symmetric. Indeed, the linearized Hamiltonian flow in symplectic
frames is symplectic, and the derivative of the almost complex structure at
the chord is multiplied by $\dot x-X_H(x)=0$. An element of $\ker\mathsf A_x$
is a linearized chord satisfying both tangent conditions, so $\mathsf A_x$ is
invertible by transversality.

\emph{Exponential weights.} We choose $\delta>0$ smaller than the spectral
gaps of all ends in use. Let $r$ be a smooth function with $r(s)=|s|$ outside
$[-1,1]$ and $|r'|\le1$. Multiplication by $e^{\delta r(s)}$ identifies the
weighted spaces with the ordinary ones, and the weights $e^{\delta r}$ and
$e^{\delta|s|}$ give equivalent first-order norms. For $0\le a\le\delta$,
conjugation by $e^{ar}$ adds the zeroth-order term $-ar'$, and by the choice of
$\delta$ the two limiting operators remain nondegenerate. The index theorem
gives Fredholmness along this norm-continuous path of operators, so the index
can be computed at weight zero. The same argument applies to the weights
$e^{\pm\delta s}$.

\emph{The index of one strip.} In the notation of \citep[Theorem~3]{Ca22} the
Euler term is zero, as the vector field $\partial_s$ shows. For a strip $u$
from $x$ to $y$ we write $m(u)$ for its relative Maslov number in the chosen
end frames and $\nu(x)$ for the asymptotic index of $\mathsf A_x$. The theorem
gives
\[
 \ind D_u=m(u)+\nu(y)-\nu(x).
\]
In the sum of these identities over the chain, the contributions at each
intermediate path cancel, because the frames and the limiting data agree
there. In the difference between $u$ and the chain, the two outer
contributions cancel as well. Hence
\[
 \ind D_u-\sum_i\ind D_{v_i}=m(u)-\sum_i m(v_i).
\]

\emph{The remaining Maslov number.} To identify the right-hand side, we use on
each strip a section of the squared complex determinant that equals one in the
end frames and lies in the positive real determinant ray on the two sides. Its
signed zero count is $m$. The sections on adjacent pieces agree at the seams,
including the corners, because the frames agree there, and positive rescalings
along a boundary leave the count unchanged. Reversing the signs on the chain
pieces and adding, we compute the relative first Chern number of the squared
determinant on the closed labeled class $[u]-\sum_i[v_i]$. Equivalently, we
fill the boundary loops as in the definition of the Maslov index that precedes
\eqref{eq:closed-labelled-area}. The counts on the two copies of every filling
cancel, which leaves the Maslov number of $[u]-\sum_i[v_i]$. The space of
compatible structures is contractible, so the same count is obtained when the
ambient structure is used throughout. This proves \eqref{eq:chain-index} for
fixed boundary conditions.

\emph{A moving lower boundary.} In this case we adjoin to each strip the
collar of \eqref{eq:planar-collar-area}, constructed in
\Cref{subsec:moving-boundary}. Over the collar we extend the tangent condition
by the direct sums of the tangent lines of the graphs swept by the isotopy and
the unchanged tangent spaces of the Lagrangian $P'\subset M$ of
\Cref{subsec:test-curves}. The determinant ray of
these planes extends without a zero over the collar. At either end we use the
same path of planes whenever the chord and the limiting graph recur. The
collar therefore contributes no additional zeros, and its transverse edges
cancel in matched pairs. The count of the previous step now computes the
Maslov number of $[\widetilde u]-\sum_i[\widetilde v_i]$, which proves
\eqref{eq:chain-index} in the moving case.
\end{proof}

The lemma applies to $u$ and to the chain whatever their relative
classes are. The same cancellation works for a chain of strips that starts and ends at
one chord, which we call a \emph{closed string}, by comparison with the
stationary strip for the autonomous data at that chord. The operator
of the stationary strip is invertible at weight zero by
\citep[Theorem~21]{Ca22}. At positive weight its kernel is a subspace of the
unweighted kernel and its index remains zero, so it is invertible there as
well.

\subsection{Boundary structures and strip operators}\label{subsec:strip-operators}

We now fix the almost complex structures along the boundary and define
the operator that counts strips between two weighted Lagrangians.

For each compact Lagrangian $L$ used below, we fix a compatible almost
complex structure $J_L$. On products of triangle Lagrangians, equators
and antidiagonals, $J_L$ is the product of the standard complex
structures on the round spheres, which we call the \emph{round product
structure}. On a Hamiltonian image $\phi(L)$ we take $\phi_*J_L$ and
transport the disc character by $\phi$. In every strip problem and every
fixed-boundary continuation problem on a pair $(P,Q)$ we require
\begin{equation}\label{eq:fixed-boundary-structures}
 J_{s,0}=J_P,\qquad J_{s,1}=J_Q,
\end{equation}
so that all boundary bubbles are holomorphic for these fixed structures.
Perturbations supported at interior times still give transversality for
ordinary strips, by the injective-point argument of
\citep[Sections~4--5]{FHS95} on the open strip, as in the proof of
\citep[Lemma~5.12]{KS02}. The inverse Hamiltonian flow preserves
coincidences at equal times and the nonvanishing of the longitudinal
derivative, so this interior argument applies also with a Hamiltonian.
We impose the same support restriction on continuation families.

We follow the conventions of transverse monotone Lagrangian Floer theory
\citep{Oh93}, including the case of minimal Maslov number two
\citep{Oh95}, with the multiplicative weights constructed in
\Cref{subsec:weights}. Our Hamiltonian convention is
\[
 \iota_{X_H}\omega=-dH,\qquad
 u_s+J_{s,t}(u_t-X_{H_{s,t}})=0.
\]
The convention $\iota_{X_G}\omega=dG$ is equivalent: setting $G=-H$ gives
the same vector field and the same equation.

Let $\CF_\chi(P,Q)$ denote the $K$-vector space generated by the
Hamiltonian chords from $P$ to $Q$ for the selected transverse data,
where a chord is retained as a parametrized path $x:[0,1]\to M$. We call
$\CF_\chi(P,Q)$ the \emph{strip module} of the pair, and we speak of a
\emph{full chord} to stress that a chord is taken with its whole path. A
\emph{rigid strip} is a nonstationary strip of Fredholm index one, taken
modulo longitudinal translation. The strip-counting operator $D$ on
$\CF_\chi(P,Q)$ counts rigid strips $u$ with their weights $w(u)$; these
counts are finite by the energy bounds of \Cref{subsec:energy}. We write
$x\to y$ for a strip with limit $x$ at $s=-\infty$ and limit $y$ at
$s=+\infty$, and we place its weight in row $y$ and column $x$.

The opposite convention for the two ends transposes the finite matrices
and reverses the order of composition. Under this change every operator
in a comparison identity must be transposed, including the strip
operators at both ends of the comparison, and the two continuation maps
of a comparison in both directions exchange their roles. The comparison argument uses the
underlying ungraded vector spaces, as in
\citep[Remark~4.4.2]{BC13}; the mod-two grading enters only in the local
vertex calculation of \Cref{sec:vertex}.

\subsection{Continuation maps and homotopies}\label{subsec:boundary-identities}

This subsection explains how finiteness of the moduli spaces and the
description of their ends, both proved in the later sections, turn into
algebraic identities between weighted counts. In the continuation
problems, index-zero strips are counted to obtain maps intertwining two
strip operators, and one-parameter families supply the homotopies $h$ in
\eqref{eq:operator-retract}. Concentration is ruled out for these counts
and for their one-dimensional moduli spaces by the index bound of
\Cref{par:energy-defect}.

The two generator sets of a continuation problem may differ. Let $I$ and
$O$ be the full finite sets of input and output chords. For the selected
continuation datum $\mathcal K$, let $\mathcal M^0_{\mathcal K}(x,y)$ be
the set of all index-zero solutions from $x\in I$ to $y\in O$, with their
full chords and weights; we call such a set of solutions with fixed ends a
\emph{fiber}. The continuation operator
$\Phi_{\mathcal K}:K^I\to K^O$ has the matrix entries
\[
 (\Phi_{\mathcal K})_{yx}
   =\sum_{u\in\mathcal M^0_{\mathcal K}(x,y)}w(u),
 \qquad x\in I,\quad y\in O.
\]
If $\Phi_{\mathcal K_1}:K^I\to K^O$ and
$\Phi_{\mathcal K_2}:K^O\to K^{O'}$ are two such counts, their composition
counts pairs of strips with matching intermediate chord, weighted by the
product:
\[
 (\Phi_{\mathcal K_2}\circ\Phi_{\mathcal K_1})_{zx}
   =\sum_{y\in O}\ \sum_{u\in\mathcal M^0_{\mathcal K_1}(x,y)}\
                      \sum_{v\in\mathcal M^0_{\mathcal K_2}(y,z)}w(v)w(u).
\]

Consider first a fixed comparison $\mathcal K$, and let $D_I$ and $D_O$
be the strip operators on $K^I$ and $K^O$. The index-one moduli space has
two types of broken ends, according to whether a rigid strip breaks off
at the input or at the output. Cutting these ends off with their product
weights therefore gives
$\Phi_{\mathcal K}\circ D_I=D_O\circ\Phi_{\mathcal K}$.

Consider next a homotopy that starts at the identity and ends at a
composition $p\circ i$ of two continuation maps, and write $d$ for the
strip operator. The one-dimensional parametrized moduli space has four
types of ends: identity strips, pairs of continuation strips, and
breakings at the input or at the output. The identity fiber is empty off
the diagonal and consists of one solution of weight one on the diagonal,
so
\[
 \id=p\circ i+d\circ h+h\circ d,
\]
where $h$ counts the zero-dimensional parametrized moduli spaces. Each of
these formulas requires the full intermediate chord sets and the product
weights, and each holds whether or not $d^2=0$.

The same comparison identities are preserved by Hamiltonian transport.
Let $P'=\phi_1(P)$ for a Hamiltonian isotopy $\phi_r$. The change of
variables
\[
 v(s,t)=\phi_1\bigl(\phi_t^{-1}(u(s,t))\bigr)
\]
sends the boundary pair $(P,Q)$ to $(P',Q)$ and the prescribed boundary
structures to $\phi_{1*}J_P$ and $J_Q$. Pulling back by it converts the
strip equation to a Hamiltonian equation on the original pair.
This identifies the linearized problems. To compare weights, put
$F_{a,t}=\phi_a\circ\phi_{at}^{-1}$, $0\le a\le1$, and write
$Tu(s,t)=F_{1,t}(u(s,t))$. For transport of the upper boundary
use $F_{a,t}=\phi_{at}$ instead. Choose reference squares $r_x$
from a common base path to each full chord $x$ and put
$g_x=w(r_x)/w'(Tr_x)$, where $w'$ uses the transported characters.
For $u:x\to y$ concatenate $r_x,u$ and the longitudinal reverse
of $r_y$, then identify the two copies of the base path. Cap the
resulting annulus as in \eqref{eq:pair-weight}. During the homotopy
by $F_{a,t}$ move its caps by $F_{a,0}$ and $F_{a,1}$.
The capped sphere retains its homology class, and the disc
characters agree at the endpoints by transport. Thus the annulus
weight is unchanged. Multiplicativity gives
$w'(Tu)=g_xg_y^{-1}w(u)$. These diagonal changes of bases can be
made simultaneously on the end modules of the maps and homotopies.

Comparing the resulting regular data by continuation gives the intertwining
and homotopy identities for the transported strip operators. When both
compared operators also square to zero, these identities have their usual
interpretation as maps and homotopies of Floer complexes.

\subsection{The kernel-image condition}\label{subsec:kernel-image}

The property of strip operators that we propagate through the graph
argument is stated for an arbitrary linear endomorphism $d$ of a
finite-dimensional vector space:
\begin{equation}\label{eq:kernel-image}
 \ker d\subseteq\im d.
\end{equation}
It says that every vector annihilated by $d$ has a preimage under $d$,
and it is meaningful without the identity $d^2=0$. When $d^2=0$, it is
equivalent to the vanishing of the cohomology $\ker d/\im d$.
Finite-dimensional duality preserves the condition, since
$(\im d)^\perp=\ker d^*$ and $(\ker d)^\perp=\im d^*$.

The next lemma transfers \eqref{eq:kernel-image} from one operator to
another along the identities that the counts of
\Cref{subsec:boundary-identities} provide.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:retract}
Let $d:C\to C$ and $d':C'\to C'$ be linear endomorphisms of
finite-dimensional vector spaces, and suppose that there are linear maps
$i:C\to C'$, $p:C'\to C$ and $h:C\to C$ satisfying
\begin{equation}\label{eq:operator-retract}
 d'\circ i=i\circ d,\qquad d\circ p=p\circ d',\qquad
 \id_C=p\circ i+d\circ h+h\circ d.
\end{equation}
If \eqref{eq:kernel-image} holds for $d'$, then it holds for $d$. If, in
addition, there is a linear map $k:C'\to C'$ with
$\id_{C'}=i\circ p+d'\circ k+k\circ d'$, then \eqref{eq:kernel-image}
holds for $d$ if and only if it holds for $d'$.
\end{lemma}

\begin{proof}
Let $dx=0$. Then $d'(ix)=i(dx)=0$, so the hypothesis on $d'$ gives
$y\in C'$ with $d'y=ix$. Since $hdx=0$, the identities
\eqref{eq:operator-retract} yield
\[
 d(py+hx)=p(d'y)+d(hx)=(p\circ i)x+(d\circ h)x=x,
\]
so $x\in\im d$. Under the additional assumption the hypotheses are
symmetric in $(C,d,i,h)$ and $(C',d',p,k)$, and the same argument with
the two operators exchanged gives the converse implication.
\end{proof}

\subsection{Energy}\label{subsec:energy}

We next bound the energy of strips with fixed ends and fixed index, first
for the strip operators and then for the continuation problems. These
bounds make the counts finite.

Let $u$ and $v$ be two strips with the same ordered ends and the same
longitudinally independent Floer data. The Hamiltonian end terms in their
energies cancel, so \eqref{eq:relative-index-area} gives
\begin{equation}\label{eq:fixed-index-energy}
 E(u)-E(v)=\pi\bigl(\ind D_u-\ind D_v\bigr).
\end{equation}
Every moduli space with fixed ends and fixed index therefore has a single
energy. Compactness at bounded energy, regularity, and the index
restrictions on broken and bubbled components make the zero-dimensional
translation quotient finite. Consequently the strip-counting operator is
an ordinary finite sum:
\begin{equation}\label{eq:finite-strip-count}
 [y]Dx=\sum_{u:x\to y\ \mathrm{rigid}}w(u),
\end{equation}
where $[y]Dx$ denotes the coefficient of $y$ in $Dx$. For decay at
nondegenerate ends see \citep[Theorems~A and~B]{RS01} and the local
argument below for a common rate.

This setting with finite sums of coefficients is also described in
\citep[Remark~7.1.1]{BC13}. The condition on fundamental groups imposed
there holds automatically in $(S^2)^N$ and $\CC\times(S^2)^N$, since both
ambient manifolds are simply connected. For background on the monotone
Floer complexes, see also \citep[Section~3.3.4]{Sm15}.

For a fixed-boundary continuation strip, substituting the equation into
the energy density gives
\[
 \omega(u_s,J_{s,t}u_s)
 =\omega(u_s,u_t)-\partial_s\bigl(H(s,t,u)\bigr)
                     +(\partial_sH)(s,t,u).
\]
Suppose that $H$ equals $H_-$ for sufficiently large negative $s$ and
$H_+$ for sufficiently large positive $s$, and let $x_-$ and $x_+$ be the
limiting chords of $u$. Integration yields
\begin{equation}\label{eq:continuation-energy}
\begin{aligned}
 E(u)&=\int u^*\omega-h_+(x_+)+h_-(x_-)
     +\int_{\mathbb R\times[0,1]}(\partial_sH)(s,t,u(s,t))\,ds\,dt,\\
 h_\pm(x)&=\int_0^1H_\pm(t,x(t))\,dt.
\end{aligned}
\end{equation}
This identity holds first on finite rectangles, and then on the whole
strip by convergence to the asymptotic chords.

The passage from finite rectangles to the whole strip requires that the
area of the relative strip class be the limit of the areas of the finite
pieces. The next lemma supplies this at an end where the strip converges
to a constant chord, by closing the pieces with caps of vanishing area.

\Needspace{5\baselineskip}
\begin{lemma}[Vanishing end caps]\label{lem:vanishing-end-caps}
Suppose that a finite-energy strip for smooth data $H_t,J_t$, with $J_t$
$\omega$-tame, converges uniformly to a constant chord at one end. If a
Darboux chart centered at that chord carries both boundary Lagrangians to
linear subspaces, then there is a sequence of cuts tending to the end
whose radial caps have area tending to zero.
\end{lemma}

\begin{proof}
We choose cuts along which the slices of the strip have bounded
derivative in $L^2$, and then estimate the areas of their radial caps by
the size of the slices. Write $v$ for the strip in the chart, where its
limiting value is zero, and $\omega_0$ for the standard form. On a
sufficiently small closed ball, tameness gives
$c|\xi|^2\leq\omega_0(\xi,J_t\xi)$ for some $c>0$. Applying this
inequality also to $J_t\xi$ and using the strip equation, we obtain
\[
 |v_t|^2\leq2c^{-1}e+2b_0^2,\qquad
 e=\omega_0(v_s,J_tv_s),
\]
where $b_0$ bounds the coordinate Hamiltonian field. Since the energy is
finite, there are cuts $s_k$ tending to the chosen end with
$\int_0^1e(s_k,t)\,dt\leq1$. The slices $v_k(t)=v(s_k,t)$ therefore
satisfy
\[
 \int_0^1|v_k'|^2\,dt\leq c_1:=2c^{-1}+2b_0^2,
 \qquad r_k:=\sup_t|v_k(t)|\longrightarrow0,
\]
where the second assertion is the uniform convergence of the strip. The
radial cap $F_k(r,t)=rv_k(t)$, with $0\le r\le1$, preserves both boundary
planes because they are linear. By the Cauchy--Schwarz inequality its
area satisfies
\[
 \left|\int F_k^*\omega_0\right|
 =\frac12\left|\int_0^1\omega_0(v_k,v_k')\,dt\right|
 \leq\frac12\|\omega_0\|r_k\sqrt{c_1}\longrightarrow0.
 \qedhere
\]
\end{proof}

Attaching these caps preserves the relative class of the compactified
strip. Indeed, in a convex chart ball let $\widehat v(r,t)$ parametrize
the tail beyond a cut, with $\widehat v(0,t)=0$ and
$\widehat v(1,t)=v_k(t)$. The maps
\[
 (1-a)\,\widehat v(r,t)+a\,r\,v_k(t),\qquad 0\le a\le1,
\]
form a homotopy from the tail to its radial cap that keeps both boundary
planes fixed. Since the cap areas tend to zero, the area of the relative
strip class is the limit of its areas on finite windows. Integrating the
ordinary Floer equation on those windows therefore gives the energy
identity with the Hamiltonian end terms $-h_+(x_+)+h_-(x_-)$ of
\eqref{eq:continuation-energy}.

At any autonomous end converging to a full chord $x(t)$, choose smooth local
charts $\Psi_t$ at $x(t)$ with $\Psi_t(0)=x(t)$ and with the boundary
submanifolds straightened at $t=0,1$, respectively. For instance, take
exponential charts for a smooth family of metrics making the appropriate
boundary submanifold totally geodesic near each endpoint, in a frame along
$x$. Write $v_k(t)=\Psi_t^{-1}(u(s_k,t))$. Uniform convergence gives
$\|v_k\|_\infty\to0$, and the energy cuts above give $\|v'_k\|_2=O(1)$ by
boundedness of the charts and their time derivatives. The cap
$\Psi_t(rv_k(t))$ fixes the full chord at $r=0$ and has the prescribed
sides. Its $r$-derivative is bounded by $C|v_k|$ and its $t$-derivative by
$C(1+|v_k'|)$. Its absolute area is at most $C'\|v_k\|_\infty(1+\|v_k'\|_2)$,
which tends to zero. The same straight-line homotopy in these charts
identifies it with the tail relative to the full chord and the boundary
labels.

It remains to bound the last integral in \eqref{eq:continuation-energy}.
If $H$ is independent of $s$ for $|s|\ge S$ and the strip images lie in a
compact set $C$, its absolute value is at most
\[
 2S\max_{[-S,S]\times[0,1]\times C}|\partial_sH|.
\]
A compact smooth family that is stationary outside one common interval
therefore has a common bound. More generally, it suffices to bound
\[
 \int_{\mathbb R\times[0,1]}\sup_{p\in C}|\partial_sH(s,t,p)|\,ds\,dt.
\]
This integral is unchanged by a longitudinal translation of a transition,
and under concatenation it is bounded by the sum of the bounds for the
two transitions. For the homotopy families of
\Cref{par:curvature,par:reg-comparison}, in which two transitions are
separated by a neck of length $2\tau$, it therefore remains bounded as the
neck parameter $\tau$ grows.

For fixed ends and fixed Fredholm index, the area term in
\eqref{eq:continuation-energy} is constant by
\eqref{eq:relative-index-area}, and the Hamiltonian end terms are fixed
as well, so the energy is bounded on the entire fixed-index family. The
indices that occur are the following. Continuation maps count index-zero
strips, and their intertwining identities use index-one strips. A
homotopy parameter contributes one dimension, so the two corresponding
indices at a fixed parameter are $-1$ and zero. For moving boundaries we
apply the area calculation after attaching the planar collar
\eqref{eq:planar-collar-area} of \Cref{subsec:moving-boundary}.

\subsection{Excluding loss of energy by the index}\label{par:energy-defect}

A sequence of strips of bounded energy may converge to a chain of strips
and lose energy at points of concentration or along a neck. We show that
in the comparison problems the index excludes such a loss: the defect
between the index of the sequence and that of its limit chain is even and
at most one, while a loss of energy would make it positive.

\emph{The limit chain.} Let $u_n$ have fixed ends and index $k$ in one of
the continuation or homotopy problems, with fixed or moving boundary.
Suppose that we have extracted from $u_n$ an ordered chain
$v_1,\ldots,v_l$ with matching Hamiltonian chords, including the
prescribed outer chords; the extraction is carried out in
\Cref{sec:compactness}. The strips $v_j$ are the \emph{levels} of the chain.
Each level is the limit of the translates of $u_n$ by a sequence of
longitudinal shifts, the \emph{centers} of the level. For a fixed
continuation equation and for a homotopy with bounded parameters, exactly one
level has bounded centers, and we call it the \emph{central} level. Every
other level has diverging centers and solves an equation whose data are
independent of $s$; such levels are called \emph{autonomous}. For a homotopy
whose parameter tends to infinity there is no central level: the chain
contains two \emph{continuation levels}, one for each of the two comparisons,
and its other levels are autonomous.
The centers of distinct levels separate, and
local smooth convergence is initially required only off finite sets of
\emph{exceptional points}, at which energy concentrates. The
chain includes any stationary limit at a center of concentration, and
each level is completed across its exceptional points. Write $i_j$ for
the Fredholm index of $v_j$. All indices use the same admissible weight
and exclude the homotopy parameter.

\emph{The index defect and the area.} Let $\mathcal A(v)$ be the
symplectic area of $v$, including the area of the collar when the lower
boundary moves; the same reference graph is used also for the levels whose
lower boundary lies on the second of the two graphs. We claim that
\[
 \Delta=k-\sum_j i_j,\qquad
 \mathcal A(u_n)-\sum_j \mathcal A(v_j)=\pi \Delta,\qquad \Delta\in 2\Z .
\]
Here the first equation defines $\Delta$. To prove the other two
assertions, we apply \eqref{eq:chain-index} with the same trivialization
at every occurrence of each chord, and cap the paths in the same way on
both sides. Internal paths occur twice with opposite signs, and the outer
paths cancel in the difference, so the difference is a closed class
regardless of how the sequence approaches the chain. Its Maslov index is
$\Delta$. Capping its boundary loops in the simply connected ambient
space expresses this index as a sum of disc indices and twice a Chern
number. Since the compact factors and the cobordism have even Maslov
indices, $\Delta$ is even, and monotonicity gives the area equality. In
the moving case this reasoning uses the two fixed Lagrangians obtained
after adjoining the collar, including the paths at the ends of the
collar.

\emph{The upper bound $\Delta\le0$.} For a fixed continuation equation,
the index of the central level is at least zero and $k\le1$. For a homotopy, $k\le0$,
and there are three cases. A central level at a positive finite parameter
has index at least $-1$, by regularity with the parameter included. At
parameter zero the identity equation is regular, and at infinite neck
each of the two continuation levels has nonnegative index. In all these
problems a nonstationary autonomous level has index at least one, since
translation gives a nonzero kernel vector, and a stationary autonomous
level has index zero. In every case, therefore, $\Delta\le1$, and
$\Delta\le0$ because $\Delta$ is even.

\emph{The lower bound and the absence of loss.} Set
$\mathcal B(v)=E(v)-\mathcal A(v)$. The transition integral calculation
in \Cref{par:correction-limits} shows that
$\mathcal B(u_n)\to\sum_j \mathcal B(v_j)$. Consequently
\[
 E(u_n)=\sum_j E(v_j)+\pi \Delta+o(1).
\]
Let $\epsilon>0$, and choose compact subsets of the punctured level
domains capturing all but $\epsilon$ of the sum of the level energies.
This is possible because the exceptional sets have measure zero. After
translation these subsets are eventually disjoint, and the energy
integrals over them converge by local smooth convergence. Since the
energy density is nonnegative, it follows that $\pi \Delta\ge-\epsilon$.
As $\epsilon$ was arbitrary, $\Delta\ge0$, and hence $\Delta=0$. The
energy of $u_n$ outside the translated subsets is then eventually at most
$2\epsilon$, which excludes loss even on an expanding neck. It also
excludes each concentration point, since a small neighborhood of such a
point misses all the chosen subsets and would carry a fixed positive
energy. The small-energy estimates now give local smooth convergence
everywhere.

\emph{The possible limits.} For a fixed comparison, after stationary
repetitions are suppressed, $k=0$ leaves only the central level. For
$k=1$ the only broken case has central index zero and one autonomous
level of index one at one end, whose quotient by translation is
zero-dimensional. At index two for the autonomous vertex problem, treated
in \Cref{par:diagonal-support}, the defect can be two. This explains the
restriction to particular degrees in \eqref{eq:pair-square}.

\subsection{Unbroken continuation limits}\label{par:unbroken}

When the limit chain consists of the central level alone, the convergence
is uniform up to the ends of the strip. To prove this, suppose that an
extraction for a fixed continuation equation has only its central level
and no concentration point. The energy on windows escaping that level
tends to zero, which makes every sufficiently remote slice uniformly
close to the finite set of full chords at the ends. Choose disjoint
small neighborhoods of those chords in the uniform path metric. On each
tail the slices form a continuous path that stays in the union of these
neighborhoods, and its prescribed limit forces it to stay in the
neighborhood of that same chord. This argument gives uniform control of
the tails without a common exponential decay rate. Together with
convergence on a compact central rectangle and the prescribed chords of
the central limit, it gives uniform convergence on the compactified strip
along the same subsequence. The index of the central limit is given by
the identity $\Delta=0$ of \Cref{par:energy-defect}.

\subsection{Products}\label{subsec:products}

When both Lagrangians split compatibly as products, the strip operator of
the pair is determined by the operators of the factors. The factors are indexed by a finite set, which in the application is the vertex set of
the graph; we write $v$ for an index and $p_v$ for the projection to the
factor $v$.

\emph{The rigid strips of a product.} Choose regular data on each factor
and use their product. The generator set is the product of the factor
generator sets, and the strip equation and its linearization split by
factors. The Fredholm index of the product is the sum of the factor indices. A
stationary factor has invertible linearization and index zero. In a
nonstationary factor translation supplies a nonzero kernel vector, so
regularity forces its index to be at least one. Thus a rigid product strip
has exactly one nonstationary factor of index one. Conversely inserting an
index-one strip in one factor and stationary strips in the others gives a
rigid product strip. Translation acts only on the active factor. For fixed
ends $x,y$ put $I_{x,y}=\{v:x_{v'}=y_{v'}\text{ for all }v'\ne v\}$. The
rigid product fiber is the disjoint union of the rigid factor fibers over
$v\in I_{x,y}$.

\emph{The weights.} Suppose that, on each boundary label, the disc
character is the product of the factor characters. Then the chosen
product weight and
\[
 a\longmapsto\prod_v w_v\bigl((p_v)_*a\bigr)
\]
agree on closed labeled classes. Two strips with the same chord ends have
a closed difference, so the ratio of these two weights is constant on each
fiber with fixed ends. Write $\iota_vu$ for the strip obtained by
inserting $u$ in the factor $v$ and the stationary chords in the other
factors. Every inactive projection of $\iota_vu$ is a stationary strip and
has weight one. Hence there is a unit $c_{x,y,v}\in K^\times$, independent
of $u$, such that
\[
 w(\iota_vu)=c_{x,y,v}w_v(u);
\]
if the fiber is empty, we take $c_{x,y,v}=1$.

\emph{The product operator.} The rigid factor fibers are finite, so their finite
disjoint union is the entire rigid product fiber. Summing the weights
over it gives, with $[y]Dx$ the coefficient of $y$ in $Dx$ as in
\eqref{eq:finite-strip-count},
\begin{equation}\label{eq:product-differential}
 [y]D_{\mathrm{prod}}x
 =\sum_{v\in I_{x,y}}
       c_{x,y,v}\bigl([y_v]D_vx_v\bigr).
\end{equation}
In particular, if every factor strip operator is zero, the product
operator is zero. On a nonempty product generator set such an operator
fails \eqref{eq:kernel-image}: every nonzero vector belongs to its kernel,
while its image is zero.

\Needspace{8\baselineskip}
\section{The cobordism comparison}\label{subsec:cobordism}

The replacement of one edge constraint by another is carried out along a
Lagrangian cobordism. This section begins the comparison of the
strip-counting operators at the three ends of such a cobordism. The result,
\Cref{prop:cone}, says that the kernel-image condition
\eqref{eq:kernel-image} for the outgoing end and for one of the two incoming
ends implies the same condition for the other incoming end.

Throughout, $V:L\leadsto(L_1,L_2)\subset\CC\times M$ is a connected monotone
Lagrangian cobordism properly embedded without boundary. It is cylindrical outside a compact set and has
positive even minimal Maslov number. Its outgoing end is $L$ and its two
incoming ends are $L_1$ and $L_2$. A disc character on $V$ restricts to the
characters on these three ends. We take the compact ends and the test
Lagrangian $P$ to be products of triangle Lagrangians, equators and
antidiagonals, or Hamiltonian images of such products, with the boundary
structures prescribed in \Cref{subsec:strip-operators}. The grouping of the
sphere factors may differ from one of these Lagrangians to another.

\subsection{Planar lemmas}\label{subsec:planar}

Strips with boundary on a cobordism are controlled through their projection to
$\CC$. We collect here three facts about such planar maps: a region that the
boundary avoids is avoided by the whole map, horizontal ends confine the map to
a fixed rectangle, and a map with a constant boundary side is constant. Write
\[
 \Sigma=\mathbb R\times[0,1],\qquad
 \overline\Sigma=[-\infty,\infty]\times[0,1],
\]
so that $\overline\Sigma$ is the compactification of the strip $\Sigma$ obtained
by adding the two asymptotic intervals. Its boundary consists of four faces,
namely the two horizontal sides and the two asymptotic intervals.

The first lemma keeps the projected strips of \Cref{subsec:test-curves} on one
side of a test curve, and it also enters the proof of the second lemma.

\Needspace{5\baselineskip}
\begin{lemma}[Planar image barrier]\label{lem:planar-image-barrier}
Let $v:\overline\Sigma\to\mathbb C$ be continuous, and let
$U\subset\mathbb C$ be open, connected and unbounded.
Suppose that $v(\partial\overline\Sigma)\cap U=\varnothing$
and that $v$ is holomorphic on
$\operatorname{int}(\Sigma)\cap v^{-1}(U)$.
Then $v(\overline\Sigma)\cap U=\varnothing$.
\end{lemma}

\begin{proof}
We show that the part of the image lying in $U$ is both open and closed in $U$.
The image $I=v(\overline\Sigma)$ is compact, so $I\cap U$ is closed in $U$.

Let $c\in I\cap U$. Every preimage of $c$ lies in the interior of the strip,
because the boundary values avoid $U$. In this interior the fiber $v^{-1}(c)$ is
closed and nonempty, and it is a proper subset, since otherwise the boundary
values would equal $c$ by continuity. If $v$ were locally constant at every
point of the fiber, the fiber would also be open, contradicting the
connectedness of the interior strip. At some preimage of $c$, therefore, $v$ has
a nonconstant holomorphic germ, and the open mapping theorem makes $c$ an
interior point of $I$.

It follows that $I\cap U$ is open and closed in the connected set $U$. If it
were nonempty, it would equal $U$, contrary to the compactness of $I$ and the
unboundedness of $U$.
\end{proof}

In \Cref{subsec:test-curves} we need a compact window that contains the
projections of all the strips in a family, for the ordinary strips and for the
continuation strips with moving boundary, whose boundary values run along
horizontal rays outside a compact set. The second lemma provides such a window.

\Needspace{5\baselineskip}
\begin{lemma}[A fixed window from horizontal ends]\label{lem:horizontal-window}
Let $v:\overline\Sigma\to\mathbb C$ be continuous. Fix a rectangle
\[
 W=\{z:|\Re z|\le R,\ |\Im z|\le R'\}
\]
and a finite set $\mathcal Y\subset\mathbb R$. Suppose that both asymptotic faces
map into $W$. Suppose also that the horizontal boundary values
satisfy $|\Im v|\le R'$, and that outside $|\Re v|\le R$ their
imaginary parts belong to $\mathcal Y$. If $v$ is holomorphic wherever its
value lies outside $W$, then $v(\overline\Sigma)\subset W$.
The same window works for any family satisfying these same conditions.
\end{lemma}

\begin{proof}
We prove the inequality $\Re v\le R$; the other three sides of the rectangle
follow by rotating the picture. The values $c$ with $\Re c>R$ are excluded first
when $\Im c\notin\mathcal Y$ and then when $\Im c\in\mathcal Y$.

Suppose first that $\Re c>R$ and $\Im c\notin\mathcal Y$. Choose an open interval
$(y_0,y_1)$ containing $\Im c$ and disjoint from $\mathcal Y$. The region
\[
 U=\{z:\Re z>R,\ y_0<\Im z<y_1\}
\]
is open, connected and unbounded, and all four boundary faces avoid it.
Hence \Cref{lem:planar-image-barrier} excludes $c$ from the entire
compactified image.

Suppose next that an interior strip point maps to $c$ with $\Re c>R$
and $\Im c\in\mathcal Y$. In the connected open strip the fiber of $c$ is closed
and nonempty. It is also a proper subset: if the whole open strip
mapped to $c$, continuity would contradict the assumption that the asymptotic
faces lie in $W$. Some point of the fiber therefore has a nonconstant
germ, since otherwise the fiber would also be open. The map is
holomorphic near that point, so its image contains a neighborhood
of $c$. This neighborhood contains a point with the same real
part as $c$ and with imaginary part outside the finite set $\mathcal Y$, which
contradicts the first case. Thus $\Re v\le R$ throughout the open strip, and,
since the open strip is dense in the compactification, continuity gives the same
inequality on $\overline\Sigma$.

The same argument applied to $-v$ gives the other vertical side. For the
upper and lower sides we apply it to $-iv$ and $iv$ with the finite
set empty, since the real parts of the horizontal boundary values of these maps
are already bounded by $R'$. The four inequalities together say that
$v(\overline\Sigma)\subset W$. Every bound used only $R$, $R'$ and $\mathcal Y$, and
this proves the statement about families.
\end{proof}

The holomorphicity assumed in these lemmas comes from the choice of the
perturbation data. Let $\operatorname{pr}:\CC\times M\to\CC$ be the projection, let $u$ be a
Floer strip in $\CC\times M$, and write $v=\operatorname{pr}\circ u$. We choose the data
outside $W$ so that
\[
 d\operatorname{pr}\circ J=i\,d\operatorname{pr},\qquad d\operatorname{pr}(X_H)=0.
\]
Applying $d\operatorname{pr}$ to $u_s+J(u_t-X_H)=0$ then gives
$v_s+i v_t=0$. Since $v$ is smooth, the Cauchy--Riemann criterion shows that it
is holomorphic wherever its value lies outside $W$. The same computation applies
to moving-boundary data outside a common window. A horizontal
isotopy preserves the finitely many heights of the ends there, so the
entire track of the moving boundary satisfies the hypotheses of
\Cref{lem:horizontal-window}.

In \Cref{subsec:test-curves} we must show that a strip between two generators in
the same end fiber stays in that fiber, which identifies the diagonal blocks of
the test-curve operator. The third lemma gives this for a strip whose lower side
projects to a single point.

\Needspace{5\baselineskip}
\begin{lemma}[Rigidity near a planar fiber]\label{lem:planar-fibre-rigidity}
Let $v:\overline\Sigma\to\mathbb C$ be continuous and
satisfy $v(s,0)=c$ for every $s$. If $U$ is an open
neighborhood of $c$ and $v$ is holomorphic at every interior
strip point whose value lies in $U$, then $v\equiv c$.
\end{lemma}

\begin{proof}
We first find an open set on which $v=c$ and then propagate this equality over
the strip. By continuity, a small closed upper half-disc about a point
of the lower boundary has its image in $U$. On the diameter of this half-disc
$v-c$ is zero, so Schwarz reflection and the identity theorem
make $v-c$ zero on the whole half-disc. In particular, $v-c$
vanishes on a nonempty open subset of the interior strip.

Let $Z$ be the set of interior points near which $v=c$.
This set is open and nonempty. If $z$ is an interior limit
point of $Z$, continuity gives $v(z)=c$, and therefore $v$ is
holomorphic in a disc about $z$. That disc meets $Z$, so
the identity theorem gives $v=c$ on the disc, and $z\in Z$. Hence $Z$
is also closed in the connected interior strip and equals the
whole of it. Continuity extends the equality $v=c$ to all
four faces of the compactification.
\end{proof}

For Floer strips and for continuation strips with moving boundary, the
holomorphicity required in \Cref{lem:planar-fibre-rigidity} again follows by
applying $d\operatorname{pr}$ to the strip equation. The Hamiltonian
and the almost complex structure may depend on both $s$ and $t$; the argument
uses the two identities $d\operatorname{pr}\circ J_{s,t}=i\,d\operatorname{pr}$ and
$d\operatorname{pr}(X_{H_{s,t}})=0$ near the fiber.

\subsection{The comparison statement}\label{subsec:cone-statement}

We can now state the result to which the present section and
\Cref{sec:compactness,sec:gluing,sec:counting} are devoted. It transfers the
kernel-image condition \eqref{eq:kernel-image} from two ends of the cobordism,
one of them the outgoing end $L$, to the third.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:cone}
Equip $P,L,L_1,L_2$ with the prescribed compatible weights
and boundary structures. Let $d_0,d_1,d_2$ be the
weighted strip-counting operators for regular data on
$(P,L)$, $(P,L_1)$ and $(P,L_2)$, respectively.
Fix $j\in\{1,2\}$ and let $k$ be the other incoming index.
Then
\[
 \ker d_0\subseteq\operatorname{im}d_0,\qquad
 \ker d_j\subseteq\operatorname{im}d_j
 \quad\Longrightarrow\quad
 \ker d_k\subseteq\operatorname{im}d_k.
\]
\end{proposition}

The proof extends to the end of \Cref{sec:counting} and has four parts. In the
rest of this section we replace $P$ by two noncompact test Lagrangians in
$\CC\times M$, each the product of a planar test curve with a Hamiltonian image
of $P$. One test curve meets the outgoing end of $V$ and the other meets the two
incoming ends, where the strip-counting operator is triangular with respect to
the two ends. A moving boundary connects the two test curves, and we bound the
area, the curvature and the energy of the corresponding comparison strips and
choose regular comparison data
(\Cref{subsec:test-curves,subsec:moving-boundary,par:curvature,par:reg-comparison}).
\Cref{sec:compactness} proves the compactness of the comparison families, and
\Cref{sec:gluing} describes their ends by gluing. In \Cref{sec:counting} the
weighted count of these ends yields the algebraic identities between the
operators, from which the implication of \Cref{prop:cone} follows.

\subsection{Test curves and the block operator}\label{subsec:test-curves}

This subsection constructs the two test curves, following Biran and Cornea, and
computes the associated strip-counting operators. For the curve through the
outgoing end we obtain the operator of that end, and for the curve through the
incoming ends a triangular block operator whose diagonal blocks are the operators
of the two incoming ends.

\emph{The modules.} Write $(C_j,d_j)$, $j=0,1,2$, for the three strip modules and
operators of \Cref{prop:cone}, where $j=0$ corresponds to $L$.
Choose a Hamiltonian image $P'$ of $P$ transverse to $L,L_1,L_2$, and transport
the disc character of $P$ along the isotopy. The test-curve
construction uses its own regular data on the three pairs $(P',L)$, $(P',L_1)$
and $(P',L_2)$, and we write $(E_j,Q_j)$ for the resulting modules and
operators, again with $j=0$ corresponding to $L$. These data are chosen
independently of the data defining $d_j$. Once the test-curve operators are
available, the operators $d_j$ and $Q_j$ will be compared by continuation maps
and homotopies in \Cref{sec:counting}.

\emph{The test curves.} We recall the geometric part of the test-curve
construction of \citep[Section~4.4 and Lemma~4.4.1]{BC13}.
Enclose the noncylindrical part of $V$ in the
interior of a planar rectangle. On each side of it the projections
of the exterior cylinders are horizontal rays at distinct heights: two rays on
the left, belonging to the incoming ends, and one ray on the right, belonging to
the outgoing end. Choose two smooth nondecreasing functions $\sigma_0,\sigma_1$ of $x$, and
let $\gamma_i$ be the graph $y=\sigma_i(x)$ for $i=0,1$. The two graphs are
identical and horizontal on their far tails. They start below the
entire rectangle on the left and end above it on the right, and
the change of height is
strictly increasing at the crossings with the rays. For $\gamma_0$ the
whole change takes place to the left of the rectangle, and for $\gamma_1$
to its right. Thus $\gamma_0$ meets only the two incoming rays,
$\gamma_1$ meets only the outgoing ray, and each of the two graphs is disjoint
from the rectangle. The incoming labels may be interchanged to put the
operator in the order displayed in \eqref{eq:two-block}.

\emph{The almost complex structures.} Use zero Hamiltonians for the ordinary
test problems and the transverse auxiliary end pairs. At the lower time boundary we fix the
product of $i$ on $\mathbb C$ with the transported structure on $P'$. At the
upper time boundary we fix, in each cylindrical end, the structure already chosen
for that end, and we extend this upper structure over the compact part of $V$.
Outside the rectangle we take the product of the standard planar
structure and a compatible vertical structure depending smoothly
on the planar point and on time. The vertical structure is constant in the planar
variable near every generator fiber, where it is the chosen
regular structure for the corresponding pair $(P',L_\ell)$, with $L_0=L$. These
prescriptions are made on disjoint neighborhoods, so interpolation of compatible
metrics extends them while preserving the fixed structures at the two time
boundaries. Inside the rectangle we allow arbitrary compatible
variations supported at interior times. With these data the
projection of a strip is holomorphic outside the rectangle.

\emph{The planar exclusions.} All generators of the resulting strip modules lie
in fibers of the cylindrical ends. We apply \Cref{lem:planar-image-barrier} to
the unbounded planar regions cut out by the test curves and the projected ends,
and obtain the projection exclusions proved in \citep[Lemma~4.4.1]{BC13}. Above
$\gamma_0$ the only parts of the projected boundary are the
portions of the two left rays before they meet the graph.
Every complementary region there is unbounded, since one can
move horizontally to the left off the heights of the rays. Below
$\gamma_1$ the same argument applies with motion to the right. The operator of
the test curve $\gamma_1$, which meets the outgoing ray, is therefore $Q_0$ on
$E_0$. After ordering the incoming ends, the operator of $\gamma_0$ is
\begin{equation}\label{eq:two-block}
 D(u,w)=(Q_1u+aw,Q_2w)
 \quad\text{on }E_1\oplus E_2,
\end{equation}
where the cross block $a:E_2\to E_1$ is the weighted count of the rigid strips
from generators in the fiber of the second incoming end to generators in the
fiber of the first.

\emph{The triangular form and the diagonal blocks.} To justify these two
descriptions, write the test curve at the lower time boundary
as $y=\sigma(x)$, with $\sigma=\sigma_0$ or $\sigma=\sigma_1$, and the
projected strip as $v=x+iy$. The planar exclusions put the
image of $v$ on one specified side of this graph, because any remaining
value on an end ray on the excluded side is ruled out by the local
open mapping theorem. On the lower
boundary the Cauchy--Riemann equations give
\[
 \partial_t\bigl(y-\sigma(x)\bigr)
   =\bigl(1+\sigma'(x)^2\bigr)\partial_s x.
\]
Since $y-\sigma(x)$ vanishes on the lower boundary and has one sign on the strip,
the left-hand side has one sign, and $x$ is monotone along the lower boundary.
The direction of this monotonicity gives the asserted
triangular order of the end fibers. For two generators in
the same fiber the two limits of the monotone function $x$
coincide, so the projected lower boundary is constant, and
\Cref{lem:planar-fibre-rigidity} makes the whole
projection constant. With the chosen split data, the
remaining equation is exactly that of the corresponding end
pair. We choose the evaluation and the reference bases of that pair by
restricting the common labeled evaluation. The diagonal weights then
agree as well, and the diagonal blocks are the operators $Q_\ell$.

\emph{Regularity.} It remains to check that the data can be made regular within
this restricted class of variations. We treat separately the strips contained in
a generator fiber and the strips between different incoming fibers.

In a generator fiber the linearization is the sum of the vertical
operator and the planar operator with constant transverse line
conditions. The planar operator is invertible by \citep[Theorem~21]{Ca22}
and the weight argument in \Cref{par:chain-index}. Hence the solutions in the
fiber have exactly their vertical indices and are regular.

A strip between different incoming fibers has an upper boundary path in $V$
joining distinct ends. That path must enter the open rectangle,
since outside the rectangle the corresponding cylinders are disjoint, and
consequently an open subset of the interior strip maps over the rectangle as
well. The regular points of a nonstationary strip are dense in the strip, and a
nonzero adjoint solution cannot vanish on an open set. The injective-point
theorem therefore gives, for any prescribed nonzero adjoint solution, a point of
this open subset at which the longitudinal derivative is nonzero and at which a
variation localized in time and in the target pairs nontrivially with the adjoint
solution. For this last assertion we use that the localized compatible variations
applied to a nonzero vector span the tangent space, as one sees in unitary
coordinates using symmetric complex matrices. The universal
derivative is therefore onto. We conclude with a separable parameter space
of smooth variations and the Sard--Smale theorem as in
\Cref{par:reg-comparison}, now using compatible structures in a Cayley chart. The
variation is zero on the fixed neighborhoods of the chords. This
proves regularity simultaneously for both test curves and
preserves the identification of the diagonal blocks.

\emph{Confinement and weights.} For uniform confinement, we enlarge the rectangle
to one common rectangle while
retaining the projection properties on the previously chosen regions.
Outside it the horizontal ends of the cobordism and
the entire moving family of test curves introduced in
\Cref{subsec:moving-boundary} lie at a fixed finite set of heights.
The projections of the asymptotic chords lie inside the rectangle.
\Cref{lem:horizontal-window} therefore confines all the ordinary strips
and all the continuation strips with moving boundary to this fixed window.

For the moving lower boundary, we choose the ambient cocycle on
$\mathbb C\times M$ as the pullback of a cocycle on $M$.
Every lower side is evaluated using the fixed primitive on $P'$,
after projection to $P'$, and every upper side using the fixed
primitive on $V$. Thus the lower boundary has the single label
$\mathbb C\times P'$ throughout the isotopy. For area and Maslov index we instead
use the collared strips with fixed lower Lagrangian
$\gamma_0\times P'$. The cone-cocycle
identity of \Cref{subsec:weights} proves multiplicativity of the weights under
gluing, and restriction to the end fibers gives the weights of the auxiliary end
operators $Q_j$.

\emph{The relation between the blocks.} From the index-two strip counts we need
one relation, between the cross block $a$ and the two diagonal blocks:
\begin{equation}\label{eq:cross-block}
 Q_1a+aQ_2=0.
\end{equation}
To prove it, fix a generator in the fiber of the second incoming end and a
generator in the fiber of the first, and compactify the one-dimensional moduli
space of ordinary index-two strips with these ends. We show that broken strips
are the only boundary points of the compactification. If the moduli space is
nonempty, \eqref{eq:fixed-index-energy} shows that all its strips have one common
energy $E_\ast$.

Suppose that bubbling occurs, and retain from the limit a nonempty finite matched
chain of strips $v_1,\ldots,v_m$ with the prescribed exterior generators,
in which stationary levels may be kept. Every nonconstant disc or sphere bubble
costs energy at least $2\pi$. The energy bound and the chain form of
\eqref{eq:relative-index-area} (see \Cref{par:chain-index}), with cancellation at
the matched intermediate generators, therefore give
\[
 2\pi\le E_\ast-\sum_{i=1}^m E(v_i)
 =\pi\left(2-\sum_{i=1}^m\operatorname{ind}D_{v_i}\right),
\]
so the total strip index of the chain is nonpositive. On the other hand,
regularity makes the index of every level
nonnegative, and at every nonconstant level translation gives a nonzero kernel
vector, which makes the index of that level positive. At least one level is
nonconstant, because matching a chain of constant strips would equate the
exterior generators, which lie in different end fibers. The total index of this
same chain is therefore positive. This contradiction excludes both disc
and sphere bubbling, so the boundary points of the compactification are exactly
the broken strips. The two outer chords are distinct, so by
\Cref{prop:ordinary-ends} each broken strip is approached by one curve of
glued strips, and these curves satisfy the two conditions of
\Cref{lem:cutting}. The weights are locally constant and multiplicative under
gluing, so the lemma gives \eqref{eq:cross-block}.

\subsection{The moving boundary and its collar}\label{subsec:moving-boundary}

To compare the operators of the two test curves, we move the lower boundary of a
strip from one curve to the other. This subsection describes the isotopy, attaches
to each comparison strip a planar collar that restores a fixed boundary
condition, and derives bounds for the area and the energy that are uniform in the
length of the neck.

\emph{The isotopy.} The two graphs $\gamma_0$ and $\gamma_1$ are related by the
following Hamiltonian isotopy. Write
\[
 \dot\sigma(x)=\sigma_1(x)-\sigma_0(x),\qquad
 F(x)=\int_0^x \dot\sigma(q)\,dq,\qquad
 \sigma_r(x)=\sigma_0(x)+r\,\dot\sigma(x).
\]
For $r=0$ and $r=1$ the last formula returns the two given functions.
The maps $\Phi_r(x,y)=(x,y+r\,\dot\sigma(x))$ form the
Hamiltonian flow of $F(x)$, since their velocity is $(0,\dot\sigma(x))$
and
\[
 \iota_{(0,\dot\sigma(x))}(dx\wedge dy)=-\dot\sigma(x)\,dx=-dF .
\]
They preserve the horizontal tails, so the whole family of graphs
uses the same confinement window.

\emph{The collar and its area.} Let $\rho:\mathbb R\to[0,1]$ be a smooth cutoff,
and let the lower boundary of a comparison strip project to
$(x(s),\sigma_{\rho(s)}(x(s)))$. We attach the planar collar
\[
 C(s,t)=\bigl(x(s),\sigma_0(x(s))+t\rho(s)\dot\sigma(x(s))\bigr),
 \qquad 0\le t\le1.
\]
Its upper side is the moving boundary and its lower side lies on
$\gamma_0$. The $P'$ coordinate is kept constant in $t$, so the
$M$ component contributes no area to the collar. Direct differentiation
gives $C^*(dx\wedge dy)=x'(s)\rho(s)\dot\sigma(x(s))\,ds\wedge dt$.
Since $F'=\dot\sigma$, the fundamental theorem of calculus yields, on every finite
interval $[s_0,s_1]$,
\begin{equation}\label{eq:planar-collar-area}
 \int_{[s_0,s_1]\times[0,1]}C^*(dx\wedge dy)
 =\bigl[\rho(s)F(x(s))\bigr]_{s_0}^{s_1}
       -\int_{s_0}^{s_1}\rho'(s)F(x(s))\,ds.
\end{equation}
The same formula results from integrating over the boundary the primitive
$-y\,dx$, for which $d(-y\,dx)=dx\wedge dy$.

\emph{A uniform bound for the collar.} Let $R$ be the half-width of the common
confinement window and set $c_F=\max_{[-R,R]}|F|$. The last term in
\eqref{eq:planar-collar-area} is bounded by
$c_F\int_{s_0}^{s_1}|\rho'|$, independently of the variation of $x$.
A monotone comparison cutoff has total variation at most one.
For the comparison followed by its reverse, we use
\[
 \rho_\tau(s)=\eta(s+\tau)-\eta(s-\tau),\qquad \tau\ge0,
\]
where $\eta$ is a fixed smooth nondecreasing cutoff, equal to zero on
$(-\infty,0]$ and to one on $[1,\infty)$.
Then $0\le\rho_\tau\le1$ and
$\int_{s_0}^{s_1}|\rho_\tau'|\le2$, uniformly in both $\tau$ and the finite
interval $[s_0,s_1]$. At $\tau=0$ the moving boundary is stationary, and
as $\tau\to\infty$ the two comparison transitions separate.
Formula~\eqref{eq:planar-collar-area} therefore bounds the area of every
collar by $4c_F$ in absolute value, including arbitrarily long necks.
We apply this identity on finite intervals and pass to the asymptotic ends
using the convergence of the strips at their ends and fixed caps there.

\emph{Index and area of the collared strips.} Adjoining the collar
replaces the moving lower boundary by the fixed Lagrangian
$\gamma_0\times P'$. For each comparison problem, the limiting values of $\rho$
and the ordered ends are fixed. The planar change of variables
$\Phi_{-(1-t)\rho(s)}$ fixes the upper boundary and straightens the
lower boundary to $\gamma_0$. Its limiting parametrized paths at the two ends
and the corresponding identifications of the boundary planes depend only on those
fixed data. The fiber maps $d\Phi$ conjugate the linearizations and preserve
their Fredholm indices. Thus the terms at the two ends cancel in the
relative index formula.
Let $u$ and $v$ be two strips of one comparison problem with the same ordered
ends, and write $\widetilde u$ and $\widetilde v$ for these strips with their
collars. Homotopy invariance of the Maslov index gives
\[
 \operatorname{ind}D_u-\operatorname{ind}D_v
 =\mu([\widetilde u]-[\widetilde v]).
\]
Both boundaries of the collared strips lie on fixed
Lagrangians, $\gamma_0\times P'$ and $V$, of monotonicity constant
$\pi$, and the exact contractible graph $\gamma_0$ contributes no
relative area or Maslov index. Equation~\eqref{eq:closed-labelled-area} then
shows that all collared strips of a prescribed index and with the same ends
have the same area. Subtracting the area of the collar, whose absolute
value is at most $4c_F$, gives a common upper bound for the geometric area of $u$.

\emph{From area to energy.} For the unperturbed comparison equation the
Hamiltonian is zero, and energy equals area. To regularize the comparisons while
retaining the equations selected at the two ends, we allow auxiliary Hamiltonians
supported in an interior source window and in one enlarged compact target window.
They vanish on the end regions of the strip and near the two time boundaries.
The entire selected almost complex structure is retained, including its
possibly nonsplit central region; the confinement argument uses its planar
splitting in the exterior region. The enlarged target window is fixed before the
auxiliary parameters, and both test curves and the data at both ends stay as
chosen. For these perturbed equations, the continuation energy identity
\eqref{eq:continuation-energy} becomes
\[
 E(u)=\operatorname{Area}(u)
       +\int_{\mathbb R\times(0,1)}\kappa_H(s,t,u(s,t))\,ds\,dt,
 \qquad \kappa_H=\partial_sH .
\]
We call $\kappa_H$ the \emph{curvature} of the Hamiltonian family $H$ in this
convention. The Hamiltonian terms at the two ends vanish
because the Hamiltonians there are zero.

The auxiliary Hamiltonians form a family depending on a parameter $b$ in a
Hilbert space, which is constructed in \Cref{par:reg-comparison}. On the common
target window the integral of the absolute curvature is
bounded by $B_0+B_1\lVert b\rVert$ with constants $B_0$ and $B_1$. A
fixed bounded ball of parameters $b$ thus gives
one upper bound for the curvature term, which is added to the geometric area
bound.

\emph{The exponential weight.} We choose the common exponential weight $\delta$
with $0<\delta<1$, and also below all spectral gaps and decay bounds at the ends,
before selecting the comparison members and their auxiliary parameters.
The admissibility conditions at the ends hold for every positive weight
below a common cap, so imposing this extra bound preserves the
order of the selections. This one weight is kept throughout the argument.

\subsection{Uniform curvature along the relative homotopies}\label{par:curvature}

This subsection writes down the Hamiltonians of the homotopies that connect
a comparison followed by its reverse to the constant family, and bounds the
integral of their curvature $\kappa_H=\partial_sH$ uniformly in the neck
parameter $\tau$. Together with the area bounds of
\Cref{subsec:moving-boundary}, the curvature bound gives the energy bounds on
which the compactness arguments of \Cref{sec:compactness} rest. The decay
estimate \eqref{eq:relative-decay} for the relative perturbation enters the
weighted estimates of \Cref{sec:gluing}.

We begin with the moving boundary. There are two moving comparisons, the
forward one from $\gamma_0$ to $\gamma_1$ and the reverse one, which we
distinguish by the signs $+$ and $-$. Their auxiliary Hamiltonians, introduced
in \Cref{subsec:moving-boundary}, form two families $\mathfrak h^+_b$ and
$\mathfrak h^-_b$. The parameter $b$ ranges over a small ball in a Hilbert
space of perturbations, which is constructed in \Cref{par:reg-comparison}; the
Hamiltonian depends linearly on $b$, and $b=0$ is the unperturbed comparison.
One regular member of each family is selected there. We denote the two selected
parameters by $b_+$ and $b_-$ and keep them fixed from now on. The homotopy has
a further parameter $c=(c_+,c_-)$, called the \emph{relative parameter}, whose
components lie in the same two Hilbert spaces and displace $b_+$ and $b_-$.

The size of the perturbation and of this displacement is controlled by two
smooth functions $g,\alpha$ of the neck parameter with
\[
\begin{gathered}
 0\le g(\tau),\alpha(\tau)\le1,\qquad g(0)=\alpha(0)=0,\\
 g(\tau)=1\ (\tau\ge1),\qquad \alpha(\tau)\longrightarrow0
 \quad(\tau\to\infty).
\end{gathered}
\]
We take $g(\tau)=\beta_0(\tau)$ and $\alpha(\tau)=\beta_0(\tau)e^{-\tau}$,
where $\beta_0$ is a smooth transition from zero to one on $[0,1]$ that is
positive for $\tau>0$. Both multipliers are then positive at every positive
finite neck. The relative moving comparison is defined by the Hamiltonian
\[
 H_{\tau,c}(s,t,p)=g(\tau)\bigl(\mathfrak h^+_{b_++\alpha(\tau)c_+}(s+\tau,t,p)
                      +\mathfrak h^-_{b_-+\alpha(\tau)c_-}(s-\tau,t,p)\bigr).
\]
At $\tau=0$ this Hamiltonian is zero for every $c$. For each fixed relative
parameter $c$, its two translated limits as $\tau\to\infty$ are exactly the
selected comparisons $\mathfrak h^\pm_{b_\pm}$, because the displacements
$\alpha(\tau)c_\pm$ tend to zero.

The rate at which these displacements vanish is compatible with the
exponential weight $\delta<1$ fixed in \Cref{subsec:moving-boundary}. The two
translated windows have fixed width, so $|s|\le\tau+C$ on either of them for a
constant $C$, and therefore
\begin{equation}\label{eq:relative-decay}
 e^{\delta|s|}\alpha(\tau)
 \le e^{\delta C}e^{-(1-\delta)\tau}\qquad(\tau\ge1).
\end{equation}
The positive rate $1-\delta$ is the contribution of the relative parameter to
the weighted estimates, and it is obtained with the weight chosen initially.

We now bound the curvature of $H_{\tau,c}$. The derivative
$\partial_sH_{\tau,c}$ is taken with the neck parameter fixed, so $g(\tau)$ and
$\alpha(\tau)$ enter it as constants. For any corresponding strip $u$, the
translated maps $(r,t)\mapsto u(r\mp\tau,t)$ remain in the same compact
confinement window. On that window, the estimate of
\Cref{subsec:moving-boundary} bounds the absolute curvature integral of
$\mathfrak h^\epsilon_b$ by $B_{0,\epsilon}+B_{1,\epsilon}\|b\|$ for
$\epsilon\in\{+,-\}$. Since the strip measure is invariant under translation
and $g,\alpha\le1$, the triangle inequality gives
\[
 \int_{\mathbb R\times(0,1)}
   |\kappa_{H_{\tau,c}}(s,t,u(s,t))|\,ds\,dt
 \le \sum_{\epsilon\in\{+,-\}}
   \bigl(B_{0,\epsilon}
       +B_{1,\epsilon}(\|b_\epsilon\|+\|c_\epsilon\|)\bigr).
\]
The estimate holds for every $\tau\ge0$: at zero neck, for all necks at which
the two translated supports overlap, and for arbitrarily long necks. Once the
norms of $c_+$ and $c_-$ are bounded, its right-hand side is thus bounded by
one constant, chosen before the neck length, the strip and its full chords
at the two ends. Because the end Hamiltonians are still zero, this constant
also bounds the whole Hamiltonian correction in the energy identity.

It remains to treat the comparisons with fixed boundary. For each
$\ell\in\{0,1,2\}$ these are the two continuation problems, one in each
direction, between the data defining $d_\ell$ and the data defining $Q_\ell$, transported
to the same pair as in \Cref{subsec:proof-cone}; we
call them the six \emph{compact comparisons}. A \emph{round trip} consists of a
forward comparison followed by the return comparison. The data at which it
starts and finishes are its \emph{base} data, and the data at the far end of the
forward comparison are its \emph{middle} data. For the compact comparisons we
first form the round trip through the two selected members, as described in
\Cref{par:reg-comparison}. For
$0\le\tau\le1$ the round trip is a compact smooth family that is stationary
outside one common longitudinal interval, so its curvature integrals are
uniformly bounded. For $\tau\ge1$ its Hamiltonian is locally one of the two
translated selected Hamiltonians, which agree with the middle data on their
overlap, and the translation argument above bounds its total
curvature. The homotopy also contains an additional relative Hamiltonian with
coefficient $\alpha(\tau)\le1$, for which the affine bound on the curvature
integral obtained above is therefore uniform in $\tau$. Finally, the fixed end Hamiltonians
have bounded integrals on the compact target. Adding these bounds for the
Hamiltonian terms to the geometric area bounds gives the required energy bounds.
There are finitely many comparison problems, and the maximum of the bounds
serves for all of them.

\subsection{Regularity of the comparisons}\label{par:reg-comparison}

This subsection selects regular data for the fixed-boundary comparisons and
the moving ones together, in three stages: first the data at the ends, then
one member of each comparison family, and last the homotopies. The later
sections take from it the surjectivity of all linearized operators, including
the derivative in $\tau$ at every positive finite neck, on which the index
classification of \Cref{par:low-index} and the gluing constructions of
\Cref{sec:gluing} depend. They also take from it the common weight $\delta$ and
decay rate $\kappa>\delta$.

\emph{The end data.}
Keep prescribed regular end data. Where choices remain, choose end
Hamiltonians with nondegenerate chords. For compact products we
use generic small linear heights on the spheres. The
time-one map of a linear height is a rotation, and varying the height vector at
zero moves the image of a given point in every tangent direction. By
compactness this property persists for all height vectors in a small ball, and
transversality to a finite list of upper Lagrangians then follows from Sard's
theorem. In the proof of the main theorem (\Cref{sec:proof}), the initial
vertex stage uses the split heights specified there, and a terminal stage at
which the two Lagrangians are disjoint uses the zero Hamiltonian. In the
proof of \Cref{cor:gauge} the terminal stage uses a sum of linear heights
that has no chords. For an end without chords the nondegeneracy condition
is empty, and the size of the heights is not restricted. A round trip
through such an end has no solutions at long necks, by the matching argument
of \Cref{par:matching}. The test
curves use the transverse ends of \Cref{subsec:test-curves}. We keep the almost
complex structures fixed near the chord graphs in $[0,1]\times M$ and at the
two time boundaries.

Choose a common weight $\delta>0$ smaller than one and all the
spectral gaps, decreasing it if necessary as follows. On an autonomous
tail apply the inverse Hamiltonian flow, and at a negative end also
replace $(s,t)$ by $(-s,1-t)$. The transformed map $w$ is holomorphic
for a time-dependent compatible structure. By finite energy and the
local estimates of \Cref{par:extract-all}, its translates converge
smoothly on bounded windows to its limiting intersection point. These
local estimates use no exponential weight.

For clarity, we give the uniform rate argument also for the confined
noncompact target. In a chart centered at the intersection the two
boundary pieces become complementary planes. A local primitive of the
symplectic form vanishing at the center has primitives of order
$O(|w|^2)$ on both planes. By transversality,
$\|w(s,\cdot)\|_\infty\le C\|\partial_t w(s,\cdot)\|_2$.
Stokes' theorem on the tail, using convergence at infinity, thus gives
for its energy $E_s$
\[
 E_s\le C\|\partial_t w(s,\cdot)\|_2^2\le -C' \frac{dE_s}{ds}.
\]
The constants depend only on the fixed chord neighborhoods, and there
are finitely many chords. Hence $E_s$ decays exponentially at a common
positive rate. The same slice bound gives exponential decay in $L^2$
on translated unit windows. Interpolating with the bounded $H^8$
norms on these windows from local elliptic estimates gives exponential
decay in $H^4$ and hence in $C^2$. Choose $\delta$ below this last
common rate $\kappa$. Restoring the flow gives the corresponding
estimates relative to the full chords. For compact targets see also
\citep[Theorems~A and~B]{RS01}.

At the ordinary compact stages we choose compatible structures that are regular
for nonstationary strips, using variations in interior time. The small disjoint
tubes about the chords can be held fixed during these variations, for the
following reason. A strip contained in the union of the tubes stays in one tube
and has the same limit at both ends. In the flow coordinates it lies in a ball
where the two boundary pieces are discs, on which the ambient primitive
restricts to forms that have primitives, and Stokes' theorem gives zero energy.
A nonstationary strip therefore has an open set outside the closed tubes, which
can first be chosen slightly smaller. On this open set we apply the
injective-point and cokernel argument of \citep[Sections~4--5]{FHS95}. The
structure may be varied at all interior times, with variations vanishing to all
orders at $t=0,1$. For the symmetric initial stage we use the construction in
\Cref{lem:vertex} and the product argument of \Cref{subsec:products}. The
stationary operators are invertible by the index calculation of
\Cref{par:chain-index}. These end data are fixed from now on.

\emph{The comparison families.}
For each of the six compact comparisons we interpolate the two end
Hamiltonians by a smooth step that is constant off $[0,1]$. We also interpolate
the compatible structures with the same behavior at the ends, keeping their
common boundary values; for example, one interpolates the metrics and takes the
compatible structure obtained by polar decomposition with the symplectic form.
In the moving case the data before perturbation are the prescribed isotopy, the
selected structure and the zero Hamiltonian. To each comparison we then allow
additions to the Hamiltonian from a small ball of smooth functions supported in
the source rectangle $[1/4,3/4]^2$ and vanishing to all orders along its
boundary. On the noncompact target the perturbations have compact support.

The transversality argument requires the following property of these
perturbations: for every solution there is an open subset of the source at whose
image their first spatial derivatives span the cotangent directions. On a
compact target there is no target cutoff, so variations are available at every
point. On the noncompact target we obtain the property by a suitable choice of
the cutoff. We place the target cutoff beyond
the confinement rectangle for the unperturbed equations, taking it identically
one on a neighborhood of that rectangle, and we confine
the solutions of the perturbed equations by a larger fixed rectangle, outside
which the perturbations vanish. Suppose that a solution missed the open region of possible
variation throughout the interior of the source window. It would then solve the
unperturbed equation everywhere, and so would lie over the smaller rectangle,
where the cutoff is one and variations are possible. This is a contradiction. The same argument
applies to two translated windows even when they overlap.

The parameter space is built from the linear span of a countable dense
collection of smooth bumps with support in the open region of variation. We
multiply the $j$-th bump by a positive constant that makes its $C^j$ norm at
most $2^{-j}$, and we sum with $\ell^2$ coefficients. The resulting Hilbert
space of parameters $b$ has bounded maps into every $C^k$, with the same density
in $C^1$.

\emph{Transversality.}
We show that the derivative of the equation in the state and the parameter
together is surjective at every zero. The variation by a bump $f$ contributes
$-JX_f(s,t,u)$ to the equation. A cokernel vector that annihilates all
parameter directions annihilates all these variations, by density. On the open
subset found above we choose arbitrary local target differentials and localize
in $(s,t)$; since the perturbations depend on $s$, these tests separate source
points directly. Nondegeneracy of the symplectic form then forces the cokernel
vector to vanish on this open subset, and interior elliptic regularity and
unique continuation for the adjoint equation make it zero everywhere. As the
state derivative is Fredholm, the universal derivative is split surjective.

The spaces of sections with the fixed chord limits have separable
$W^{1,4}_\delta$ charts, given by the boundary coordinates of
\Cref{par:frames}. The moving boundary is identified with a fixed one by the
planar shear of \Cref{subsec:moving-boundary}. In these charts the equation is
smooth, by Sobolev multiplication and the compact support of the varying
coefficients. The universal zero set is consequently a separable Banach
manifold, and its projection to the parameters is Fredholm. The Sard--Smale
theorem gives a residual set of regular parameters, simultaneously for the
finitely many pairs of end chords. We fix one such member for each comparison;
for the two moving comparisons these are the parameters $b_+$ and $b_-$ of
\Cref{par:curvature}.

\emph{The homotopies.}
For a round trip of compact comparisons we place the selected forward and return
transitions at
$-\tau$ and $\tau$, respectively. We splice their data by a fixed smooth step
in $s$ that changes only on $[0,1]$, and we interpolate from the constant base
data to this splice by the function $g(\tau)$ of \Cref{par:curvature}. For the
almost complex structures we use the same interpolation of metrics as before.
For $\tau\ge1$ the splice then agrees exactly with the common middle data on the
overlap. To the result we add $\alpha(\tau)$ times an independent Hamiltonian
perturbation on the same unshifted rectangle $(1/4,3/4)^2$, using the
perturbation directions of the forward family. For the moving comparison we use
the two translated perturbations in the Hamiltonian $H_{\tau,c}$ of
\Cref{par:curvature}, in which the relative parameter $c$ has the coefficient
$g(\tau)\alpha(\tau)$.

The coefficients $\alpha(\tau)$ and $g(\tau)\alpha(\tau)$ are nonzero for all
$0<\tau<\infty$. The cokernel test above therefore works at each positive finite
$\tau$, with the extra real variable $\tau$ in the derivative. For the two
moving windows, the support condition follows from the confinement argument
above after removing the perturbations on both windows; in the compact case
there is no target cutoff. We apply the Sard--Smale theorem on the open
parameter interval, using a countable exhaustion and all chord pairs, and so
obtain a regular relative parameter.

At the two ends of the parameter interval the equations are already regular. At
$\tau=0$ the equation is the unperturbed base equation, which is regular. In the
identifications given by the relative shear
$\Phi_{(1-t)\rho_\tau(s)}$, which carries $\gamma_0$ to the moving lower graph
and fixes the upper boundary, the data extend smoothly through zero. At every
zero there whose derivative in the state has index zero, this derivative is
invertible, and the
implicit function theorem with parameter gives a half-interval of solutions. At
infinity the two equations are the selected comparisons.

This order of choices permits any prescribed open parameter balls, including
the ones for \eqref{eq:small-trip} in \Cref{subsec:order}, and every end
operator stays the same once the comparisons are selected.

\Needspace{8\baselineskip}
\section{Compactness}\label{sec:compactness}

This section proves the compactness statements for the comparison families
of \Cref{subsec:cobordism}. Every sequence of solutions with fixed ends and
bounded index has a subsequence that converges to an ordered chain of strips
with matching Hamiltonian chords, and for the indices that occur in the
comparison argument we list all possible chains. We use the terminology of
\Cref{par:energy-defect} for the levels of a limiting chain: an autonomous
level is a strip for one of the end equations, whose data are independent of
the longitudinal coordinate $s$, and the remaining levels solve a continuation
equation.

The section begins with convergence on bounded windows
(\Cref{par:local-convergence}). \Cref{par:correction-limits} supplies the
limit of the difference between energy and area, which was used in
\Cref{par:energy-defect} to exclude loss of energy.
\Cref{par:extract-all,par:matching} construct the chain and match the chords
of its consecutive levels; the same extraction is applied to ordinary strips
in \Cref{par:ordinary-ends}, and the uniform control of gaps and tails enters
the converse gluing of \Cref{par:coverage}. The classification in
\Cref{par:low-index} determines the configurations that are glued in
\Cref{sec:gluing}, beginning with the uniform inverse of
\Cref{par:uniform-inverse}, and the ends that are counted in
\Cref{par:cutting-ends}.

\subsection{Local convergence for the homotopy}\label{par:local-convergence}

We show that suitably translated solutions converge with all derivatives on
bounded windows, away from finitely many points of energy concentration, even
though the neck parameter and the boundary condition vary along the sequence.
Fix the selected relative parameter $c_*$, and write $H_\tau=H_{\tau,c_*}$
and $\Sigma=\mathbb R\times[0,1]$.

\emph{The concentration threshold.} The small-energy constants are fixed
before any sequence is chosen. After the moving boundary has been
straightened, the local forms used for the uniform estimate are compact
families of graph equations. For each form $i$ there are a graph threshold
$\varepsilon^{\mathrm{gr}}_i>0$ and an energy comparison constant $C_i>0$
such that, on a relative disc of radius $r$,
\[
 r^2+E_{\mathrm{graph},i}
 \le (1+4C_i)r^2+C_iE_{\mathrm{strip}}.
\]
Let $\varepsilon_{\mathrm{SE}}>0$ be a common small-energy threshold for the
mass $r^2+E_{\mathrm{strip}}$, and choose $\hbar$ with
\begin{equation}\label{eq:concentration-threshold}
 0<\hbar\le\tfrac12\varepsilon_{\mathrm{SE}},\qquad
 \hbar\le\min_i\frac{\varepsilon^{\mathrm{gr}}_i}{1+4C_i}.
\end{equation}
This one concentration threshold is used for every extraction below.

\emph{The limiting data.} Consider parameters $\tau_n\ge0$ and shifts
$a_n\in\mathbb R$. We list the limits of the data of $H_{\tau_n}$, translated
by $a_n$, after passage to a subsequence. We say that a limiting datum is
\emph{exact} on a window if the translated data coincide with it on that
window for all sufficiently large $n$. The limits described here include the
boundary conditions.

Suppose first that $\tau_n\to\tau_\infty<\infty$, where $\tau_\infty=0$ is
allowed. If $a_n\to a$ is finite, the limit is $H_{\tau_\infty}(s+a,t)$. If
$a_n\to\pm\infty$, the limit is an exterior autonomous datum, and it is exact
on each bounded window.

Suppose next that $\tau_n\to\infty$. The positions of the window relative to
the two transitions are recorded by the offsets
\[
 \ell_n=a_n+\tau_n,\qquad r_n=a_n-\tau_n .
\]
\begin{itemize}
\item If one of the offsets has a finite limit, the limiting datum is the
corresponding translated selected comparison. In the moving round trip, the
equation before the limit is the member of the affine family at
$\lambda_n=\alpha(\tau_n)$, with $\alpha$ the function of \Cref{par:curvature};
this value equals $e^{-\tau_n}$ as soon as
$\tau_n\ge1$; at $\lambda=0$ this family gives the selected member.
For the compact fixed-boundary comparisons, the data on a transition
window are eventually the selected data translated by the actual
offset $\ell_n$ or $r_n$. The offset need only converge.
\item If neither offset has a finite limit, the identity
$\ell_n-r_n=2\tau_n$ leaves three regimes: the left exterior, the right
exterior and the middle. For the moving round trip, the equations and the
boundary labels are then autonomous and exact on every bounded window. For the
compact fixed-boundary comparisons, a bounded middle window retains the
affine perturbation at $\lambda_n=\alpha(\tau_n)\to0$, and its limit
is the intermediate autonomous datum. Outside the fixed support of the
relative perturbation, the equation in the middle is exact.
\end{itemize}

The next lemma gives the convergence of the maps themselves. Its last
assertion allows us to fix a subsequence by uniform convergence alone, after
which all derivatives converge without a further choice.

\Needspace{5\baselineskip}
\begin{lemma}[Local convergence]\label{lem:local-convergence}
Let $u_n$ be strips of uniformly bounded energy in one of the comparison
families, with parameters $\tau_n\ge0$ and the prescribed chords at the two
ends, and let $v_n(s,t)=u_n(s+a_n,t)$. Suppose that the shifted coefficients
and boundary conditions converge smoothly on bounded windows, and that outside
a finite set $Z\subset\mathbb C$ every point has a disc on which the energy of
$v_n$ is eventually less than $\hbar$. Then a subsequence of $v_n$ converges
locally uniformly on $\Sigma\setminus Z$. Every subsequence that converges
locally uniformly on $\Sigma\setminus Z$ converges there with all local chart
derivatives, including those at the boundary, and its limit solves the
limiting equation with the limiting boundary conditions.
\end{lemma}

\begin{proof}
We first bound the first derivatives by the small-energy estimates. We then
rewrite the equation, with its varying real parameter, as a holomorphic
equation for one fixed almost complex structure and fixed boundary conditions,
and apply elliptic estimates up to the boundary. Finally we return to the
maps $v_n$.

\emph{First derivatives and uniform convergence.} Around a point outside $Z$,
shrink the radius $r$ of the given disc, keeping it at most $1/4$, so that
$(1+4C_i)r^2<\varepsilon^{\mathrm{gr}}_i/4$ for every $i$ and
$r^2<\varepsilon_{\mathrm{SE}}/2$. Since the energy density is nonnegative,
the energy on every smaller concentric disc is also eventually less than
$\hbar$, and \eqref{eq:concentration-threshold} gives the strict bound
$r^2+E_{\mathrm{strip}}<\varepsilon_{\mathrm{SE}}$ for its mass. The same
choice of $\hbar$ gives
$C_iE_{\mathrm{strip}}<\varepsilon^{\mathrm{gr}}_i/4$, so the graph mass is
below its threshold as well. The small-energy estimates therefore
bound the derivatives of the maps $v_n$ and of their graphs locally, even if
the energies approach $\hbar$ from below. By compact confinement and the
Arzel\`a--Ascoli theorem, one subsequence converges locally uniformly on
$\Sigma\setminus Z$.

\emph{Straightening the boundary.} Pass to a further subsequence for which the
limiting data are classified as above. To obtain all derivatives at the
boundary, we regard the varying real scalar as a constant coordinate in an
auxiliary complex line. In each case of the classification, let
$\mathcal D_\lambda$ be the corresponding smooth local family of data, and let
$X$ be the target manifold. Let $\Psi_\lambda$ be the map that preserves the
source coordinate and applies the prescribed planar boundary shear with
parameter $(1-t)\rho_\lambda(s)$. It carries one fixed lower Lagrangian
$\Lambda_0$ to the lower boundary condition and fixes the upper Lagrangian
$\Lambda_1$, so its inverse straightens the boundary. For fixed boundaries we
take $\Psi_\lambda$ to be the identity. With $b_n$ the bounded source offset,
set
\[
 g_n(z)=\Psi_{\lambda_n}^{-1}(z+b_n,v_n(z)),\qquad
 \widehat g_n(z)=(\lambda_n,g_n(z)).
\]
At a finite neck $(\lambda_n,b_n)=(\tau_n,a_n)$, and near the moving
transitions $(\lambda_n,b_n)$ is $(\alpha(\tau_n),\ell_n)$ or
$(\alpha(\tau_n),r_n)$. Use the actual offset also for a selected
fixed-boundary transition. For a bounded middle shift in the compact
case take $(\lambda_n,b_n)=(\alpha(\tau_n),a_n)$. On an exact autonomous
window we use the constant family with zero offset. All families may
be extended smoothly a little past the limiting parameter.

\emph{One almost complex structure.} Let $J^{\mathrm{gr}}_\lambda$ be the
almost complex structure of the straightened source graph. On the product of
the auxiliary line with the graph space, define the fixed structure
\[
 \widehat J_{(\zeta,q)}(\xi,Y)
   =\bigl(i\xi,J^{\mathrm{gr}}_{\operatorname{Re}\zeta}(q)Y\bigr).
\]
By the exact equation for $\mathcal D_{\lambda_n}$ and the chain rule for the
translation, $\widehat g_n$ is $\widehat J$-holomorphic on every relevant
window. Its auxiliary coordinate is constant and adds neither derivative nor
area. The two boundary conditions of $\widehat g_n$ are the fixed closed
product Lagrangians
\[
 \mathbb R\times\mathbb R\times \Lambda_0,\qquad
 \mathbb R\times(\mathbb R+i)\times \Lambda_1,
\]
whose auxiliary factor is the real axis on both sides.

\emph{Elliptic estimates.} On a bounded source window all parameters, source
coordinates and values of the maps $v_n$ lie in compact sets. Since the inverse
maps $\Psi_\lambda^{-1}$ depend smoothly on $\lambda$, the images of the
$\widehat g_n$ lie in one compact set, and local uniform convergence is
preserved. By positivity on the vertical subspace, tangent to $X$, and by
compactness, there is one sufficiently large $C_{\mathrm{src}}>0$ for which
\[
 \widehat\omega
   =\omega_{\mathrm{aux}}+C_{\mathrm{src}}\,\omega_{\mathrm{src}}+\omega_X
\]
tames $\widehat J$ near that compact set. Here $\omega_{\mathrm{aux}}$ and
$\omega_{\mathrm{src}}$ are the standard area forms on the auxiliary and source
lines, and $\omega_X$ is the symplectic form of the target. The two displayed
boundary conditions are Lagrangian for $\widehat\omega$. The chain rule for
$\Psi_{\lambda_n}^{-1}$ transfers the derivative bound from $v_n$ to
$\widehat g_n$. On each side separately the boundary is totally real.
Apply Theorem~B.4.2 of McDuff and Salamon \bothcite{MS12} on a smaller window, using the
compact image and the local $L^4$ derivative bound. This gives
subsequential smooth convergence by a diagonal argument. Uniqueness
of the uniform limit gives smooth convergence along the classified
sequence. See also the local estimates in \citep[Lemma~C.3]{RS01}.
On each window, finitely many
terms may have to be discarded before the exact family equation holds.

\emph{Return to the strips.} The smooth projection
\[
 \Pi(\zeta,q)=\operatorname{pr}_X\Psi_{\operatorname{Re}\zeta}(q)
\]
satisfies $\Pi\circ\widehat g_n=v_n$. It therefore recovers every
chart derivative of $v_n$, taken within the closed strip. Convergence of the first
derivatives and of the coefficients passes the Floer equation to the
limit, and since the boundary labels are closed, the limit satisfies the
limiting boundary conditions. The local conclusions agree on
overlaps. When the source offset has a finite limit $b$, the limit $v$ becomes
a solution for the unshifted datum after $v(s,t)$ is replaced by $v(s-b,t)$;
this is the only place where the offset is removed.

\emph{Every uniformly convergent subsequence.} Suppose that a subsequence
converges locally uniformly but that some derivative fails to converge
to the derivative of the limit. A subsequence along which this failure
persists has a refinement with classified limiting data. By the preceding
steps the refinement converges smoothly to the same uniform limit, which is a
contradiction. Thus all local chart derivatives converge along the entire
given subsequence.
\end{proof}

\subsection{Limits of the transition integrals}\label{par:correction-limits}

We now prove the convergence $\mathcal B(u_n)\to\sum_j\mathcal B(v_j)$ that was
used in \Cref{par:energy-defect}. Recall that $\mathcal A(v)$ is the symplectic
area of $v$, including the planar collar when the lower boundary moves, and
that $\mathcal B(v)=E(v)-\mathcal A(v)$. Finitely many points of concentration
are still allowed on each level. The next lemma says that the difference
$\mathcal B$, which consists of Hamiltonian and collar terms, is not lost when
a sequence breaks.

\Needspace{5\baselineskip}
\begin{lemma}[Limits of the transition integrals]\label{lem:transition-limits}
Let $u_n$ be a sequence for a fixed comparison or for one of the comparison
homotopies, and let $v_1,\dots,v_l$ be an ordered chain extracted from it, with
matching chords that include the prescribed outer chords, and with the
convergence of \Cref{lem:local-convergence} on each level off a finite set.
Then $\mathcal B(u_n)\to\sum_j\mathcal B(v_j)$.
\end{lemma}

\begin{proof}
We separate $\mathcal B$ into terms at the ends, which telescope along the
chain, and integrals over the transition regions, to which dominated
convergence applies.

\emph{Terms at the ends.} In \eqref{eq:continuation-energy} the Hamiltonian end
terms cancel at every matched path. For a moving boundary, forming
$E-\mathcal A$ subtracts the collar area from the right-hand side. By
\eqref{eq:planar-collar-area} the contribution of the collar to $\mathcal B$ is
\[
   -[\rho F(x)]_{-\infty}^{+\infty}
       +\int_{\R}\rho'(s)F(x(s))\,ds .
\]
The first term again telescopes along the chain. This sum includes the
autonomous levels on the second graph. There $\rho=1$ is constant
and both ends lie over the same outgoing crossing, so the difference
of the values of $F$ vanishes. It remains to treat the integrals
containing $\rho'$ and $\partial_sH$.

\emph{Bounded neck parameters.} For a fixed comparison, or for a bounded
convergent sequence of neck parameters, the remaining integrals are supported
in a common bounded interval. Their integrands are bounded, by confinement and
smoothness of the data. The strip maps converge pointwise away from finitely
many points, and the lower boundary values converge away from a finite subset
of the boundary, which has one-dimensional measure zero. Dominated convergence
therefore applies to the area integral and to the line integral separately.
Only the central level contributes to their limits.

\emph{Necks of unbounded length.} When $\tau\to\infty$, translate each moving
transition back to its fixed interval. In the two transition windows
the multiplier $g(\tau)$ of \Cref{par:curvature} is eventually equal to one, and the parameter displacements $\alpha(\tau)c_\pm$
tend to zero. The two summands of
the derivative of the cutoff $\rho_\tau$ of \Cref{subsec:moving-boundary},
\[
 \rho_\tau'(s)=\eta'(s+\tau)-\eta'(s-\tau),
\]
have the signs of the forward and the reverse motion, and dominated
convergence on each interval gives exactly the integrals of the two comparison
levels. In the fixed-boundary family, the translated comparison Hamiltonians
give the same conclusion for the curvature integral. The additional relative
term has absolute curvature integral at most $C\alpha(\tau)$ on its bounded
middle interval, so it contributes zero in the limit. The remaining autonomous
levels have no transition integrals.

In each case the limits of the integrals and the telescoping of the terms at
the ends give $\mathcal B(u_n)\to\sum_j\mathcal B(v_j)$. The integrands contain
the values of the maps and no derivatives of them, so the argument applies
across the exceptional points.
\end{proof}

\subsection{Extracting all the levels}\label{par:extract-all}

This subsection constructs the levels of the limiting chain. The argument is
the same for autonomous and for continuation equations, and it takes place in
the fixed compact image supplied by confinement. We first turn the strip
equation into a holomorphic graph equation, for which local estimates are
available. We then describe the limit on one sequence of translated windows,
bound the energy of a nonstationary level from below, and use this bound to
show that finitely many levels account for all windows of nonvanishing energy.

\emph{The graph equation.} After passage to subsequences, the translates of the
data have smooth local limits, as classified in \Cref{par:local-convergence}.
This includes the translated graphs of the moving boundary, which become fixed
under the shears used there. On bounded windows, the graph $z\mapsto(z,u(z))$
is holomorphic for the following structure. The vertical bundle carries the
chosen almost complex structure, and the horizontal lift $\partial_s$ is sent
to $\partial_t+X_H$, which in turn is sent to $-\partial_s$. With this choice
the graph equation is the strip equation.

The boundary conditions are totally real for the graph structure. Indeed, the
projection to the source is holomorphic, so a complex line tangent to the
boundary condition would project into the real boundary line. It would then be
vertical, which contradicts total reality of the Lagrangian in that fiber. The
form $C_{\mathrm{hor}}\,ds\wedge dt+\omega$ tames the graph structure for one
sufficiently large $C_{\mathrm{hor}}$: the horizontal lifts are uniformly
bounded in product coordinates and the vertical structures are uniformly
compatible, so the mixed terms are absorbed by the vertical quadratic term and
a multiple of the squared horizontal norm. Since $u_t=X_H+Ju_s$, the graph
energy on a relative disc of radius $r$ is bounded by a fixed multiple of the
strip energy plus $O(r^2)$.

For the local mean value bound, removal of singularities and convergence away
from concentrations we use \citep[Sections~2.2--2.5]{FZ15}. The mean value
estimate is local, and its constants can be chosen uniformly on our smoothly
compact families by taking the same metric bounds, tubular radii and bounds for
the first two derivatives of the coefficients in finitely many charts. Each
boundary chart meets one of the two sides of the strip at a time.

\emph{The limit on one sequence of windows.} On each translated window, pass to
a weak limit of the energy measures, using a diagonal subsequence. The limit
has finitely many atoms of mass at least $\hbar$. Away from these
atoms choose relatively compact discs whose closures have limiting
mass less than $\hbar$. Weak convergence then gives the strict
small-energy bound for all large indices. The local estimates give
smooth convergence there, and the removal theorem for finite-energy
graphs fills all punctures.

Conversely, an unbounded derivative on a compact window produces a bubble. To
see this, take a slightly larger relative disc and maximize over it the
derivative norm times the distance to the circular part of its boundary.
Dividing lengths by the inverse of the derivative norm at a maximizing point
gives maps on expanding discs whose derivative has norm at most two on each
fixed compact set and norm one at the origin. If the rescaled distance to a
strip boundary is bounded, we recenter in the normal direction at
that boundary, retaining a convergent sequence of marked points
where the derivative has norm one. In the straightened graph
description the rescaled source component has derivative tending to
zero. The local elliptic estimates give a nonconstant finite-energy
limit on the plane or a half-plane. In this limit the Hamiltonian term
has acquired the
inverse scale as a factor, and the boundary condition and the almost complex
structure are frozen at the limiting source point. Removal of the singularity
at infinity gives a sphere or a disc. This argument uses a single rescaling.
The energy of the bubble and the energies on any finite number of disjoint
compact windows away from it are bounded in sum by the limit of the original
energy, as one sees by integrating over the disjoint regions before exhausting
them.

\emph{Limits at the ends of a level.} Every completed strip limit converges to
chords at its two ends. On its autonomous tails, finite energy and the local
estimates show that any sequence of escaping translates has a subsequence
converging on compact sets to a strip of zero energy, and such a limit is a
chord. Since the set of chords is finite and the path of slices is continuous,
each tail converges to a single chord. The exponential estimate at a
nondegenerate end, recalled in \Cref{par:reg-comparison}, then applies.

\emph{A lower bound for the energy.} There is a common $\epsilon_0>0$ below the
energy of every nonstationary autonomous limit. Otherwise there would be a
sequence of such limits with energy tending to zero, and every sequence of
their translated unit windows would have a stationary subsequential limit. All
slices would then lie near the finite set of chords, and hence near one fixed
chord on each strip. In the flow coordinates, the argument with local
primitives in \Cref{par:reg-comparison} would force the energy of these strips
to be zero. We decrease $\epsilon_0$ so that it is also smaller than the bubble
threshold.

\emph{Choosing the centers.} For a continuation equation we begin with the
transition centers, combining centers at bounded separation. For an autonomous
equation we begin with no centers. Suppose that for some $\epsilon>0$ there are
windows of radius two whose energy is at least $\epsilon$ and whose distances
from all centers chosen so far tend to infinity. We take such a sequence of
windows, add their centers to the list, and extract a limit there too. The
limiting equation is autonomous. Either the energy concentrates on a slightly
larger window, or smooth convergence gives a nonstationary strip. In the first
case we retain the principal limit as well, even if it is stationary.

In either case the new center accounts for energy at least $\epsilon_0$ in the
limit. This lower bound holds simultaneously for all added centers on disjoint
windows: for the finitely many centers under consideration, first fix a
sufficiently large window around each of them. The bound on the total energy
therefore terminates the procedure, and a further subsequence orders the
centers. When the procedure stops, the extraction has the following property,
which we call \emph{exhaustion}: for every $\epsilon>0$, outside a fixed
distance from the level centers and transition windows, each window of radius
two eventually has energy less than $\epsilon$. For a sequence of nonstationary
autonomous strips the list of centers is nonempty, by the same argument in a
small tube around a chord that gave $\epsilon_0$. The chords on the regions
between consecutive centers and outside the extreme ones are identified in
\Cref{par:matching}.

\subsection{Matching the extracted levels}\label{par:matching}

We show that consecutive levels of an extraction share a chord and that the
outermost chords are the prescribed ones. We also show uniform
convergence on the compactified strip when the limiting parameter is
finite, only the central level remains and there is no concentration.
Retain one ordered extraction from \Cref{par:extract-all},
together with all its maps and centers. Its exhaustion property bounds the
energy of each window of radius two separately, at every positive tolerance
$\epsilon$. This is a local statement: it does not assert that the total
energy on a gap of increasing length tends to zero. The total energy is
controlled by the argument of \Cref{par:energy-defect}, which is applied after
the matching. By a \emph{full chord} we mean a chord
with its whole parametrized path.

\emph{The equations in the gaps.} In the moving case, the coefficients and both
boundary conditions in each gap are exactly those of the corresponding
autonomous end equation. For a compact fixed-boundary comparison, a slice in
the middle that escapes from the level centers can still meet the perturbation
on $[0,1]$. If the shifts of such slices are bounded, we take a convergent
subsequence of shifts and pass to the limit in the equation on the unshifted
middle, where the coefficients converge smoothly to the intermediate datum. If
the shifts tend to either infinity, every fixed window eventually misses
$[0,1]$, and the equation in the gap is exactly autonomous.

\emph{Slices in the gaps are close to chords.} Suppose that some slices
escaping every chosen window stay at a fixed distance from the finite set of
full chords of the gap in which they lie. The local compactness theorem for the
autonomous end equation applies to the maps shifted to these slices, although
their original data vary with $n$. By exhaustion, the energy of the shifted
maps on each fixed compact window tends to zero. Smooth local convergence of
the energy density and Fatou's lemma give an autonomous limit of zero energy,
which is a stationary full chord. This contradicts the assumed distance, so all
sufficiently remote slices are uniformly close to the finite set of full
chords. When the equation of a gap has no chords, the same argument shows
that the gap contains no slices escaping every chosen window. Consequently, a
round trip whose middle data have no chords has no sequence of solutions with
fixed ends, bounded index and neck parameters tending to infinity.

\emph{Consecutive levels match.} Choose disjoint small neighborhoods of the
full chords. For each strip the path of transverse slices is continuous, so the
chord near which the slices lie is constant across a gap. Local convergence at
fixed cuts in the completed levels then identifies the chords of adjacent
levels, and it identifies the two outer chords with the prescribed ones. The
auxiliary subsequences in the argument by contradiction leave the extraction
subsequence unchanged.

\emph{A single central level.} Suppose now that there is no
concentration, that the limiting parameter is finite and that only one
unshifted central level remains. On two fixed exterior rays
all the equations of the sequence have the same coefficients and boundary
conditions.
The same argument places every sufficiently remote slice in the neighborhood of
its prescribed full chord, because each individual strip converges to that
chord farther along the ray. This gives uniform control of both entire tails.
We combine it with uniform convergence on one compact central rectangle and
with the equality of the full chords at the two ends. The maps of the sequence
therefore converge uniformly on the compactified strip, and the parameter
converges as well. Weighted coordinates for such maps are constructed in
\Cref{sec:gluing}.

\subsection{The low-index possibilities for the relative family}\label{par:low-index}

We combine the extraction with the index and energy argument of
\Cref{par:energy-defect} to list the limits of sequences whose index is $-1$ or
zero. For a solution of one of the comparison homotopies, let $k$ denote the Fredholm
index of its linearization with $\tau$ fixed; we call $k$ the
\emph{fixed-parameter index}. The derivative that includes the
real parameter $\tau$ has index $k+1$. At a positive finite value of $\tau$,
regularity of this joint derivative implies $k\ge-1$. Every nonstationary
autonomous level has positive index, and a stationary level has index zero.
These indices are those of the end equations, taken in the chosen
positive weight.

Only redundant stationary autonomous levels are suppressed. We keep
the distinguished central or comparison levels even if their maps are
independent of $s$. The following proposition contains the classification for the
moving-boundary family and for the compact fixed-boundary families, and it
accounts for the identity, composition and breaking ends used in
\Cref{sec:gluing,sec:counting}.

\Needspace{5\baselineskip}
\begin{proposition}[Limits of low index]\label{prop:low-index}
Consider a sequence of solutions in one of the comparison homotopies, with
fixed ends, with parameters $\tau_n\to\tau_\infty\in[0,\infty]$ and with
fixed-parameter index $k\in\{-1,0\}$. Its limiting chain has no concentration
points, and after stationary autonomous repetitions are suppressed the possibilities are as
follows.
\begin{enumerate}
\item If $0<\tau_\infty<\infty$ and $k=-1$, there is only the central level, and
it has index $-1$.
\item If $0<\tau_\infty<\infty$ and $k=0$, there is either a single central level
of index zero, or a central level of index $-1$ and exactly one nonstationary
autonomous level, of index one.
\item If $\tau_\infty=\infty$, then $k=0$, and the chain consists of two
continuation levels of index zero.
\item If $\tau_\infty=0$, then $k=0$, and the limit is stationary.
\end{enumerate}
\end{proposition}

\begin{proof}
By \Cref{par:energy-defect}, applied to the matched chain, there is no
concentration and the indices of the levels sum to $k$.

At a positive finite parameter the central level has index at least $-1$, and
every nonstationary autonomous level has index at least one. If $k=-1$, the
central level therefore has index $-1$ and is the only level. If $k=0$, either
the central level has index zero and is the only one, or it has index $-1$ and
there is exactly one nonstationary autonomous level, of index one.

At infinite neck the two distinguished levels solve the selected continuation
equations, and each has nonnegative index. A configuration of total index $-1$
is therefore impossible. A configuration of total index zero consists of two
continuation levels of index zero, without nonstationary autonomous levels or
bubbles.

At $\tau=0$ the equation is the regular identity equation, so index $-1$ is
impossible. A solution of index zero is stationary, since translation would
give a nonzero kernel vector for any nonstationary autonomous solution.
\end{proof}

We draw two consequences for the counts. The first is finiteness: the solutions
of fixed-parameter index $-1$ in a homotopy form a finite set. By
\Cref{prop:low-index}, a sequence of them can converge only to one unbroken strip
at a positive finite parameter. The joint derivative there is onto and has index
zero, hence it is invertible, and the limit is an isolated solution. An infinite
set would contain a sequence of distinct solutions with a subsequence
converging to such an isolated solution, which is
impossible. The same argument proves finiteness of the solutions of index zero
for a fixed comparison. The possible broken ends of each one-dimensional space
then form a finite set as well, since they are products of finite counts over
finitely many intermediate chords.

The second consequence is the form in which compactness enters the count of ends
in \Cref{par:cutting-ends}: every sequence with no subsequence converging in the
interior has a subsequence approaching one of the listed ends. In
\Cref{par:coverage} we place such a subsequence in the corresponding gluing
family, and the integral class of that family can then be read from its splice.

\Needspace{8\baselineskip}
\section{Gluing}\label{sec:gluing}

\Cref{sec:compactness} describes the broken configurations of regular strips
that occur as limits in our moduli spaces. In this section we show that the
solutions near such a configuration form one curve, parametrized by the length
of the neck. We join the components of the configuration to a preglued map on a
long neck and correct this map to a solution; conversely, every solution
sufficiently close to the configuration lies on the resulting curve. The
analytic basis is a uniform inverse for the linearized equation on a long strip
(\Cref{par:uniform-inverse}), which yields the correction by a contraction
argument (\Cref{par:contraction}). In
\Cref{par:physical,par:frames,par:homotopy-preglue-coordinates,par:uniqueness,par:recovered}
we return from the weighted coordinates to the strip equation: we identify the
zeros with solutions, fix the frames, construct coordinates near the preglued
maps, prove uniqueness when only the coordinate values are small, and compute
the index at a corrected strip. The composition of two comparison strips is
glued in \Cref{par:composition} and the end breakings of a homotopy in
\Cref{par:phase-test}. The converse is proved in \Cref{par:coverage},
\Cref{par:topology-zero} describes the topology of the solution spaces at their
unbroken points, and \Cref{par:ordinary-ends} treats ordinary strips.

\subsection{A uniform inverse on a long strip}\label{par:uniform-inverse}

We show that the linearized operator at a preglued map, restricted by one phase
condition for each autonomous component, has an inverse whose norm is bounded
independently of the length of the neck. We also estimate the failure of the
preglued map to solve the equation. As before, a strip is called autonomous when
its equation is independent of the longitudinal coordinate~$s$.

\emph{The configurations.} All components are regular strips, and consecutive
components share their full matching chord. The configurations are of four kinds.
\begin{enumerate}
\item[(a)] A fixed comparison breaks into an index-zero strip and an autonomous
strip of index one.
\item[(b)] A homotopy breaks at a positive finite parameter into a central strip
of fixed-parameter index $-1$, whose linearization includes the variation of that
parameter, and an autonomous strip of index one. We call this separation of an
autonomous strip at either end of the central homotopy strip an \emph{end
breaking}.
\item[(c)] In a composition, the two components are comparison strips of index
zero, and the homotopy parameter is prescribed.
\item[(d)] A strip of an autonomous equation breaks into two autonomous strips
of index one.
\end{enumerate}
In cases (a) and (b) we translate only the autonomous strip and place its center
at $R$ or $-R$, while the other component stays at the origin. In cases (c) and
(d) the two components have centers $-R$ and $R$.

The estimate is needed for a finite list of such configurations, so it is enough
to prove it at a single one and to take the largest of the resulting constants.
The list is finite by the low-index classification in \Cref{par:low-index} and by
the compactness of the rigid translation quotients in \Cref{par:ordinary-ends}.
The arguments that give this finiteness rest on extraction, on regularity and on
the topology at unbroken solutions, and they are therefore independent of the
estimate proved here.

\emph{The phase conditions.} For each translated autonomous strip $v$ we fix a
smooth compactly supported covector density in the interior of its domain whose
pairing with $\partial_s v$ is one. Such a density exists because $v$ is
nonstationary. The phase functional of $v$ is integration against this density in
the coordinates based at $v$. It is a continuous linear normalization that fixes
the translation of the component. In cases (a) and (b) there is one phase
functional $\lambda_R$ on the source space at neck $R$, and we call its kernel
$\ker\lambda_R$ the \emph{phase slice}. In case (d) there is one functional for
each component, and the slice is their common kernel. In case (c) the slice
is the whole source space.

\emph{The preglued maps.} We put the cut halfway between the centers of the two
components. Near the matching chord we apply the inverse Hamiltonian flow at time
$t$, which turns the two boundary conditions into fixed transverse submanifolds
through one point. By transversality there is a chart that sends both of them to
their tangent planes. In the moving problem the lower graph has already become
constant on this region, so the same description applies. In this chart we
interpolate the coordinates of the two components across a band of width two
about the cut by a fixed smooth cutoff, as in the formula of
\Cref{par:composition}; outside the band the preglued map is the translated
component itself. The differential of the chart, with the flow restored, gives
the frames on the overlap both for the source and for the vector-valued equation,
and it identifies the boundary traces exactly. Outside the band we use the
identifications given by the component wherever the maps coincide.

We work in $W^{1,4}$ with target $L^4$, and in all four cases both spaces carry
the actual weight $e^{\delta|s|}$ on the glued strip. The first result of this
section is the following uniform bound in these norms.

\Needspace{5\baselineskip}
\begin{proposition}[Uniform inverse]\label{prop:uniform-inverse}
For each of the configurations \textup{(a)--(d)} in the finite list there are
constants $R_0$ and $C_Q$ such that, for every $R\ge R_0$, the derivative of the
equation at the preglued map with neck $R$ is a bijection from the prescribed
slice onto the target space, and its inverse has norm at most $C_Q$. At an end
breaking the source includes the variation of the homotopy parameter.
\end{proposition}

\begin{proof}
We first replace the weight by a zeroth-order term and assign to each part of the
glued strip a model operator that is an isomorphism. We then patch the inverses
of the models with slowly varying cutoffs and show that the result is an inverse
of the glued operator up to an error tending to zero.

\emph{Conjugation by the weight.} Let $\theta_\delta(s)=e^{\delta r(s)}$, with
the function $r(s)$ of \Cref{par:chain-index}, and conjugate the state and the
equation by $\theta_\delta$. In these coordinates the operator on a component at
the origin acquires the term $-\delta r'(s)$. For a component with center
$\epsilon R$, where $\epsilon\in\{-1,1\}$, we use on its whole infinite strip the
operator with the constant term $-\epsilon\delta$. In the component coordinate
$z=s-\epsilon R$ this is conjugation by $e^{\epsilon\delta z}$. On the half-strip
$\epsilon s>1$ it agrees with conjugation by $\theta_\delta$, since the two
weights differ there by the constant factor $e^{\delta R}$.

\emph{The model operators are isomorphisms.} Every operator specified so far is
onto. For a component at the origin this is regularity. For a translated
component, a solution in the space with the original growing weight on the
component also belongs to the space with the one-sided weight. By regularity in
the original norm, the range in the latter space therefore contains every
compactly supported smooth right-hand side; it is also closed, by the Fredholm
argument of \Cref{par:chain-index}, and hence it is everything.
For the index use the norm-continuous conjugated paths from each
weight to zero in \Cref{par:chain-index}. No limiting eigenvalue
crosses zero along either path.

An index-zero comparison strip consequently gives an isomorphism. For an
autonomous component of index one, the kernel is spanned by the infinitesimal
translation, which in conjugated coordinates is $e^{\epsilon\delta z}\partial_s v$.
We adjoin the phase as a real output, applying the test density to
$e^{-\epsilon\delta z}$ times the input. This output takes the value one on the
generator of the kernel, so the enlarged operator is again an isomorphism. On the
glued strip the adjoined row is the original phase multiplied by $e^{\delta R}$.
It has the same kernel as the original phase, and in conjugated coordinates its
norm is bounded independently of $R$. On the central component of an end breaking
the parameter column, which includes the variation of the boundary coordinates,
is supported on a fixed window, and the joint derivative is an isomorphism by
regularity and its index.

When both centers move apart, as in cases (c) and (d), we use a third operator
for the middle of the strip, namely the operator of the stationary intermediate
chord conjugated by $\theta_\delta$. It is invertible by \Cref{par:chain-index}.
This model retains the full time-dependent chord, even if the two ends of the
chord coincide.

\emph{Uniform equivalence of the norms.} From now on we compute in the
coordinates on the overlaps described before the proposition, and we check that
the norms in these coordinates are equivalent to the norms in the original tubes
with constants independent of $R$. On each component the map at the center of
the tube and its first derivatives are bounded and converge on the matching end
to those of the chord. In the band the same assertion follows by differentiating
the interpolation. The coordinate derivatives and their inverses thus range over
a compact set of invertible matrices in finitely many local frames, and by the
chain rule their first spatial derivatives are bounded. In the tails we may use
the chord charts throughout, and in the remaining fixed windows we use smooth
frames on compact rectangles. The product rule now gives the asserted bounds for
$W^{1,4}$, also after multiplication by $\theta_\delta$. After this
multiplication the comparison takes place in the ordinary norms, for which
translations in $s$ are isometries.

\emph{The cutoffs.} For one escaping component we use two cutoffs on the
$s$-axis, which change from the central to the translated model at distances
between $R/3$ and $2R/3$ from the origin. For two escaping components we use
three cutoffs, which change on each of the two corresponding bands from the
middle stationary model to the translated one. Taking the cosine and sine of a
rescaled smooth step from $0$ to $\pi/2$, we obtain cutoffs $\beta_j$ with
\[
  \sum_j\beta_j^2=1,\qquad
  \max_j\|\beta_j'\|_\infty\le C/R .
\]
On the support of its cutoff, each model has the same weight term as the
conjugated glued operator. Each phase test and the parameter column lie wholly in
the region where the cutoff of their own component is one and all others vanish.

\emph{Comparison of the models with the glued operator.} Denote the local
isomorphisms by $\mathsf L_j$ and the conjugated glued derivative, with the
scaled phase rows adjoined, by $\mathcal D_R$. Let $\mathsf T_j$ and $\mathsf S_j$,
for the source and the target respectively, insert local sections into the glued
strip by means of the identifications, translation and multiplication by
$\beta_j$. Let $\mathsf P_j$ and $\mathsf V_j$ go in the opposite direction, using
the inverse identifications and the same cutoff. All sections are extended by
zero off the support, and real entries are copied on their own component only. The
four families are uniformly bounded, and
\[
 \sum_j \mathsf T_j\mathsf P_j=1,\qquad \sum_j \mathsf S_j\mathsf V_j=1.
\]
We claim that
\[
 \max_j\Bigl(\|\mathcal D_R\mathsf T_j-\mathsf S_j\mathsf L_j\|
             +\|\mathsf L_j\mathsf P_j-\mathsf V_j\mathcal D_R\|\Bigr)
 \longrightarrow0 .
\]

To prove the claim, we work in the common chord coordinates wherever the glued
map and the map of the model differ. There the first-order operator is obtained
by differentiating an expression that is smooth in the map and affine in its
first derivatives. Its leading and zeroth-order coefficients are therefore smooth
functions of the value and first jet of the map at the center of the tube and of
the equation data. This includes the derivative of the coordinate identification,
which is the differential of the same smooth chart evaluated along that map. If
the equation is written in a different target frame, differentiating the frame
adds a bounded matrix times the residual of the equation at the preglued map,
which tends uniformly to zero by the estimates that follow.

It remains to compare the first jets. Let $\kappa>\delta$ be the
common exponential rate. For one escaping component the two cutoffs
overlap between distances $R/3$ and $2R/3$ from the origin. Throughout
that band \emph{both} components are at least $R/3$ from their centers.
In common chord coordinates each first jet, and that of the splice,
differs from the chord jet by $O(e^{-\kappa R/3})$. This includes the
parts of the overlap on which the splice equals the other component.
Outside the long band the comparison with the active model is exact.
For two escaping components the middle model is compared with the
corresponding tails on $|s|\le2R/3$, where their distance from the
respective centers is at least $R/3$. For a composition, the
relative Hamiltonian and its first two target derivatives are $O(e^{-R})$ on
their supports by the choice of the function $\alpha$ in \Cref{par:curvature};
the other coefficients are those of the selected transitions or of the
intermediate equation. These bounds hold on the entire supports as $R$ varies.

Consequently the errors in the coefficients are $o(1)$ in the supremum norm,
which bounds the norms of the corresponding operators from $W^{1,4}$ to $L^4$.
Differentiating a cutoff adds at most $C/R$, and the finite-dimensional rows and
the parameter column are intertwined exactly. This proves the claim in both
directions.

\emph{The inverse.} The operator
$\mathsf B_R=\sum_j \mathsf T_j \mathsf L_j^{-1}\mathsf V_j$ is uniformly bounded.
Subtracting the two partition identities gives
\begin{align*}
 \mathcal D_R\mathsf B_R-1
  &=\sum_j(\mathcal D_R\mathsf T_j-\mathsf S_j\mathsf L_j)
          \mathsf L_j^{-1}\mathsf V_j,\\
 \mathsf B_R\mathcal D_R-1
  &=\sum_j\mathsf T_j\mathsf L_j^{-1}
          (\mathsf V_j\mathcal D_R-\mathsf L_j\mathsf P_j),
\end{align*}
and the claim yields
\[
 \|\mathcal D_R\mathsf B_R-1\|+\|\mathsf B_R\mathcal D_R-1\|=o(1).
\]
For sufficiently large $R$ the Neumann series give both a left and a right
inverse of $\mathcal D_R$, hence an inverse of norm at most
$2\sup_R\|\mathsf B_R\|$. Setting the phase outputs to zero and undoing the
conjugation, we obtain bijectivity on the prescribed slice with a uniform bound
in the original norms.
\end{proof}

\emph{The residual of the preglued map.} The same charts show that the preglued
map solves the equation up to a small error. They are built from the limiting
Hamiltonian flow, so for the limiting equation the residual of the reference chord is zero even when
the chord depends on $t$, and only the deviation of the components from the chord
contributes to the splice error in the band. For a single escaping component the only error lies in
the band of width two at distance $R/2$ from the origin, and the first-jet
estimate there gives a residual of weighted norm $O(e^{-(\kappa-\delta)R/2})$.
With two translated components the band is at the origin, and the splice alone
contributes $O(e^{-\kappa R})$. In a composition the extra perturbation
contributes a further $O(e^{-(1-\delta)R})$ on the bounded windows, including the
translated ones; this term decays because $\delta<1$.

\subsection{Correction by contraction}\label{par:contraction}

We now correct the preglued maps to solutions. One quantitative contraction
argument covers all the configurations of \Cref{par:uniform-inverse}: the breaking
of a continuation strip, the composition, the breakings at either end of a
homotopy strip, and the pairs of autonomous strips. It follows the standard scheme
of pregluing, right inverse and quadratic estimate; see
\citep[Section~3.3]{Sa99}. After setting up the equation we state the result and
prove it, and we then show that the corrected maps depend continuously on the
neck.

\emph{The equation in weighted coordinates.} Fix the required finite set of
configurations, including their full matching chords and the chosen
representatives of their components. For each of them, write
$\mathcal F_R:E_R\to Y_R$ for the equation in its weighted coordinates about the
preglued map, and $D_R$ for its derivative at zero. The Banach spaces $E_R$ and
$Y_R$ may depend on the configuration. At an end breaking the source $E_R$ also
contains the real displacement of the homotopy parameter, in its prescribed
interval. An element of $E_R$ represents a strip map, which we call its
\emph{physical map} to distinguish it from the weighted coordinate. In the
same way, the \emph{physical equation} is the strip equation for this map,
and the \emph{physical residual} is the left-hand side of that equation.
The map $\mathcal F_R$ is defined on the \emph{coordinate region}, the open
subset of $E_R$ whose elements have their values in the tube about the
preglued map (\Cref{par:frames}); we continue to write
$\mathcal F_R:E_R\to Y_R$. We also
fix a closed ball $\mathsf K$ in the fibers of the tube, of radius smaller
than that of the tube and common to all the configurations.

Let $\lambda_R:E_R\to\R$ be the phase functional of
\Cref{par:uniform-inverse}. For a composition we set $\lambda_R=0$, so that the
slice $\ker\lambda_R$ is all of $E_R$. For two autonomous strips we take the two
functionals together as one map $\lambda_R$ to $\R^2$, whose kernel is their
common kernel. At an end breaking $\lambda_R$ depends only on the state, so
the slice consists of the pairs of a state annihilated by $\lambda_R$ and an
arbitrary displacement; in \Cref{par:phase-test} it is written
$\ker\lambda_R\times\R$, and the zero of the proposition below is written as
a pair $(x_R,\sigma_R)$. Let $Q_R$ be the inverse on the slice given by
\Cref{prop:uniform-inverse}, followed by the inclusion of the slice in $E_R$. Then
\[
 D_RQ_R=\id,\qquad \|Q_R\|\le C_Q,\qquad
 \im Q_R=\ker\lambda_R.
\]
We denote the nonlinear remainder by
\[
 N_R(x)=\mathcal F_R(x)-\mathcal F_R(0)-D_Rx .
\]

\emph{Values and jets.} The estimate for $N_R$ is obtained pointwise, and for this
we separate the values of an element of $E_R$ from its derivatives. At an end
breaking write $p=(y,\sigma)$, where $y$ is the state and $\sigma$ the increment
of the parameter; for the other gluings $\sigma$ is omitted. Let
$\mathbf v_p=(V_Ry,\sigma)$ be the pointwise values, where $V_Ry$ is the
continuous representative of~$y$. Identify $Y_R$ isometrically with ordinary $L^4$ by multiplication by $e^{\delta|s|}$ for the pointwise formulas below. Let $\mathbf j_p$ consist of the weighted first
jet of $y$ and the additional component $e^{\delta|s|}\mathbf1_W\sigma$. Here $W$
is a fixed bounded window of the strip about the transition at the given finite
parameter; outside $W$ the equation, including the boundary shear, is independent
of $\sigma$. The first-jet norm and the fixed size of $W$ give
$\|\mathbf j_p\|_4\le C\|p\|$.

With this notation, the second main result of the section gives the correction
together with an estimate of $N_R$ in which each term contains one factor
measured only by its values.

\Needspace{5\baselineskip}
\begin{proposition}[Correction]\label{prop:correction}
There are constants $r_0>0$ and $C$, common to the finite set of configurations
and to all sufficiently large $R$, with the following properties. The closed
ball of radius $r_0$ in $E_R$ lies in the coordinate region, and the values of
its elements lie in $\mathsf K$. For all $p$ and $q$ in the coordinate region
with values in $\mathsf K$, whatever their norms in $E_R$,
\begin{equation}\label{eq:mixed-jet}
 \|N_R(p)-N_R(q)\|_4
 \le C\bigl(\|\mathbf v_p\|_\infty\|\mathbf j_{p-q}\|_4+
              \|\mathbf v_{p-q}\|_\infty\|\mathbf j_q\|_4\bigr).
\end{equation}
Moreover, there are a radius $0<r_1<r_0$, a threshold $R_1$ and a rate
$\kappa_0>0$, again common to these configurations, such that for every
$R\ge R_1$ the map $\mathcal F_R$ has a unique zero $x_R$ in the closed
$r_1$-ball of the slice $\ker\lambda_R$, and
\[
 \|x_R\|\le2C_Q\|\mathcal F_R(0)\|<r_1/2,\qquad
 \|x_R\|\le Ce^{-\kappa_0R}.
\]
\end{proposition}

\begin{proof}
We write the equation as a matrix, depending only on the values $\mathbf v_p$,
applied to the jet $\mathbf j_p$. A Lipschitz bound for this matrix gives
\eqref{eq:mixed-jet}, and the correction then follows by Newton iteration.

\emph{A pointwise formula.} In the chosen frames the equation is affine in the
derivatives of $y$. From the term $b$ that contains no derivatives we subtract
$b(0)$, and we write the difference as the integral of the fiber derivative of
$b$ along the segment $\ell\,\mathbf v_p$, $0\le\ell\le1$. This includes the
parameter derivative of the zeroth-order term, even at a preglued map with nonzero
residual. The resulting coefficient matrix $\mathsf A_R$ satisfies the exact
pointwise formula
\begin{equation}\label{eq:first-jet}
 \mathcal F_R(p)=\mathcal F_R(0)+\mathsf A_R(\mathbf v_p)\,\mathbf j_p ,
\end{equation}
in which the source variables are suppressed. The column of $\mathsf A_R$ that
multiplies the increment may be taken to be zero off $W$.

\emph{The Lipschitz bound for the coefficients.} We next show that, for values in
the closed fiber ball $\mathsf K$ and independently of the size of the first jet,
\begin{equation}\label{eq:jet-lipschitz}
 |\mathsf A_R(\mathbf v)-\mathsf A_R(\mathbf v')|\le C|\mathbf v-\mathbf v'|.
\end{equation}
For each boundary geometry the coefficients are given by a smooth function of the
point value, the parameter increment and the bounded first jets of the preglued
map and of the frame. Before inserting a particular preglued map, we allow all
such jets in the fixed compact coordinate set. In the translated cutoff functions the
arguments $s$, $s+\tau$ and $s-\tau$ can be truncated where these functions
become constant. A displacement replaces the latter two by $s+\tau+\sigma$ and
$s-\tau-\sigma$, so for $|\sigma|\le1$ we enlarge the truncation intervals by one.
The scalar functions $g$ and $\alpha$ of \Cref{par:curvature} have bounded
derivatives through order two, and the same is true of the relative shear on the
confined window. The chain rule therefore bounds the first fiber derivative of
$\mathsf A_R$, including the integral of the second derivative of $b$, and this
gives \eqref{eq:jet-lipschitz} in the chosen frames. For a composition we restrict
to zero displacement. The column multiplying the increment occurs only at an end
breaking; it is estimated in the weighted norm, and the finite limiting parameter
fixes $W$.

\emph{The mixed estimate.} Since $D_Rp=\mathsf A_R(0)\mathbf j_p$ and $\mathbf j_p$
is linear in $p$, subtraction gives
\[
 N_R(p)-N_R(q)
 =\bigl(\mathsf A_R(\mathbf v_p)-\mathsf A_R(0)\bigr)\mathbf j_{p-q}
  +\bigl(\mathsf A_R(\mathbf v_p)-\mathsf A_R(\mathbf v_q)\bigr)\mathbf j_q ,
\]
and \eqref{eq:mixed-jet} follows from \eqref{eq:jet-lipschitz} and H\"older's
inequality. By the uniform Sobolev bound for the values and the bound
$\|\mathbf j_p\|_4\le C\|p\|$, there is a constant $c_N$ such that on the common
closed ball of radius $r_0$
\[
 \|N_R(x)-N_R(x')\|\le c_N(\|x\|+\|x'\|)\|x-x'\|.
\]

\emph{The Newton iteration.} Choose $0<r_1<r_0$ with $4C_Qc_Nr_1<1$, and increase
the threshold for $R$ until $C_Q\|\mathcal F_R(0)\|<r_1/4$; this is possible by
the residual estimates at the end of \Cref{par:uniform-inverse}. A point $x$ of
the slice is a zero of $\mathcal F_R$ if and only if it is a fixed point of the
Newton map
\[
 x\longmapsto -Q_R\bigl(\mathcal F_R(0)+N_R(x)\bigr).
\]
By the preceding estimate and the choice of $r_1$, this map sends the closed
$r_1$-ball in the slice to itself and contracts distances there by a factor less
than $1/2$. It therefore has a unique fixed point $x_R$ in that ball, with
\[
 \|x_R\|\le2C_Q\|\mathcal F_R(0)\|<r_1/2.
\]

Finally, we take a common minimum of the finitely many positive radii and decay
rates and a common maximum of the bounds, and then increase the final threshold
for those common constants. The residual estimates give
$\|x_R\|\le Ce^{-\kappa_0R}$ with $\kappa_0>0$ for every required configuration.
\end{proof}

Taking $q=0$ in \eqref{eq:mixed-jet} preserves the small factor
$\|\mathbf v_p\|_\infty$ even for a state of large weighted norm; this is the form
used for uniqueness in \Cref{par:uniqueness}. The proposition constructs one
family of corrections. Every later use keeps this
choice, and increasing a threshold only restricts the family.

\emph{Continuity in the neck: the weighted coordinates.} For a breaking of a fixed
continuation equation we show that $x_R$ depends continuously on $R$ near a given
neck $a$. We use the local source maps constructed in \Cref{par:frames}. They are
isomorphisms $G_R:E_a\to E_R$ with corresponding identifications of the targets,
and their weighted coefficient fields, the inverses of these fields and their
first spatial derivatives depend continuously on $R$ in the supremum norm. Hence
the induced maps into the fixed ambient space of weighted first jets vary
continuously in operator norm, and $G_R^{-1}$ is locally bounded. In these
coordinates the full equation, including the residual of the preglued map, is
jointly continuous near the pair $(a,x_a)$. This follows by evaluating the
continuous coefficient fields and the residual on the coordinate
region, of which the chosen correction is an interior point. For the homotopy
gluings, continuity is proved in \Cref{par:composition,par:phase-test} by the
implicit function theorem in a chart fixed at one corrected strip.

We first move $x_a$ into the slices at nearby necks. For a configuration with a
phase, the functional $\lambda_R\circ G_R$ is nonzero and continuous in $R$ in the
dual norm. A fixed right inverse of the phase functional at $a$ therefore gives
projections of $x_a$ onto the kernels of $\lambda_R\circ G_R$. Equivalently, we
transport $x_a$ by $G_R$ and subtract its phase using a transported vector whose
phase stays nonzero. In this way we obtain points $z_R$ in the slices with
$G_R^{-1}z_R\to x_a$ as $R\to a$. Continuity of $(R,x)\mapsto\|G_Rx\|$ and the
strict interior estimate $\|x_a\|<r_1/2$ keep $z_R$ in the closed
$r_1$-ball. Joint continuity of the equation gives $\|\mathcal F_R(z_R)\|\to0$, and the
same contraction estimate gives
\[
 \|x_R-z_R\|\le2C_Q\|\mathcal F_R(z_R)\|.
\]
Since $G_R^{-1}$ is locally bounded, it follows that $G_R^{-1}x_R\to x_a$, which is
the continuity of the zeros already chosen. The argument rests on the continuity of
the equation and of the maps $G_R$ in $R$, together with the uniform bound $C_Q$.

\emph{Continuity in the neck: the physical maps.} The corresponding statement for
the physical maps $g_R$ of the corrections $x_R$ concerns the uniform topology on
maps of the compactified square. To obtain it, we choose the tubes from
one smooth coordinate formula before choosing the corrections. Let $\iota$ be an
embedding of the compact confinement window in a Euclidean space. After applying
$\iota$, the formula depends on the source time, the preglued map, its transport
matrix and the fiber coordinate. For a moving boundary we first straighten the
boundary by its prescribed planar shear and then undo the same shear, and we
include the scalar parameter of the shear among these finite-dimensional
variables. One common positive radius works for the compact set of data
of the preglued maps and frames. Thus, on the full compactified square,
\[
 \iota\circ g_R=\mathsf N\circ(f_R,\zeta_R)
\]
with one smooth function $\mathsf N$, where $f_R$ denotes those geometric data
and $\zeta_R$ the continuous values of the same weighted state.

The source identifications make $\zeta_R$ continuous in $R$ in the
uniform norm, and the estimates for the preglued maps and frames give the same
continuity for $f_R$. Near any finite neck the scalar parameter of the shear is
constant on common neighborhoods of the two ends, so this continuity includes the
end faces of the compactified square. The formula and the ambient embedding
therefore give continuity of $R\mapsto g_R$ in the uniform topology on maps of the
square for the fixed-continuation construction. In all the constructions the same
formula also gives a uniform bound on the displacement of the physical map caused by small
coordinate values. With these choices the full residual of the preglued map
remains in the equation.

\subsection{Zeros and the physical equation}\label{par:physical}

The contraction of \Cref{par:contraction} produces zeros of the equation
$\mathcal F_R$ in weighted coordinates. We now show that these zeros
correspond to the smooth solutions of the strip equation that are
represented in the same coordinate neighborhood. This correspondence is used
in both directions: in \Cref{par:composition,par:phase-test} it turns the
corrected states into strips, and in \Cref{par:coverage} it turns given strips
into zeros of $\mathcal F_R$.

We begin with a zero in the coordinate neighborhood. The equation in weighted
coordinates retains the full residual of the preglued map, including its
possibly nonzero constant term $\mathcal F_R(0)$. The physical map of the zero is
therefore a weak solution of the continuation equation. After
straightening the moving boundary its graph is a weak $W^{1,4}$
holomorphic map with totally real boundary, so
\citep[Theorem~B.4.1]{MS12} gives smoothness up to the boundary.
For this straightening we choose
a smooth function $\beta_\ast:[0,1]\to[0,1]$ equal to one near $t=0$ and zero near
$t=1$, and consider the map
\[
 (s,t,x,y)\longmapsto
 \bigl(s,t,x,y-\beta_\ast(t)\rho(s)F'(x)\bigr),
\]
where $F$ is the Hamiltonian of the planar isotopy in
\Cref{subsec:moving-boundary}.
It is a smooth diffeomorphism, whose inverse is obtained by changing the sign
of the last summand. It sends the moving lower graph to the fixed graph
$\gamma_0$ and is the identity near the upper boundary. These properties hold
for any smooth parameter function $\rho$, including the function for the
reversed comparison. The asymptotic chord paths are transported with this
change of coordinates, and its inverse recovers the same physical map
together with its boundary values and prescribed full chords.

The smooth representative has the same first weak derivatives as
the physical map recovered by the tube formula. By the Sobolev chain
rule, substituting it in the full
residual therefore gives the physical equation at every interior point, and
continuity identifies the boundary values. Conversely, if a smooth map
represented in this same coordinate neighborhood satisfies the physical
equation, then its completed residual, that is, the value of $\mathcal F_R$ at
its weighted state, is zero. Both implications apply at each prescribed
preglued center, whether or not that center solves the equation.

For an end breaking at the homotopy parameter $\tau_0$, we fix the displacement
$\sigma$ of the parameter and use the datum $H_{\tau_0+\sigma}$, together with
the same source and target identifications. The recovery of a smooth map
and both implications then hold with that value of $\sigma$ and with the given
preglued center.

\subsection{Choice of the frames}\label{par:frames}

This subsection fixes the tubes around the preglued maps, the frames along
them, and the identifications between nearby necks. The tubes and frames enter
the estimates of \Cref{par:uniform-inverse,par:contraction}, the
identifications enter the proof of continuity in \Cref{par:contraction}, and
the behavior of the frames under translation is used for the phase condition in
\Cref{par:phase-test}.

\emph{The tubes.} We take a smooth family of auxiliary Riemannian metrics
depending on $t$ and on the parameter of the lower graph, such that the lower
Lagrangian is totally geodesic at $t=0$ and the upper one is totally geodesic
at $t=1$. To obtain such metrics, we choose for each of the two Lagrangians a
metric in a tubular neighborhood that is invariant under reflection in the zero
section, and extend it by a cutoff. For a varying lower graph we push the lower
metric forward by the shear of the graph, and we then interpolate the lower and
upper metrics in $t$. The role of these metrics is confined to the choice of
coordinates. The tube is given by the exponential map of this metric at the
center, where the vector at each boundary point is restricted to the tangent
plane of the Lagrangian there. For the output we use parallel transport back to
the center along the radial geodesic. When the homotopy parameter changes at a
breaking, we apply the relative shear of \Cref{par:phase-test} to the whole tube
and its differential to the output vectors. All the necessary radii can be
chosen uniformly on the compact sets in question.

\emph{The frames.} Along each component we use an orthonormal frame. On a
matching end we take a frame along the common chord and transport it along the
short geodesics to the map. This choice can be imposed on both ends at once. To
see this, we start with an oriented frame on the compact rectangle between the
tails. In each overlap this frame and the prescribed tail frame differ by a
smooth map to the special orthogonal group. On a smaller band we deform this map
to the identity, first by contracting the rectangle of its arguments to one
point and then by a path in the group, with smooth cutoffs that are constant
near the ends of the band. The resulting frame agrees with the prescribed tail
frames. The boundary trace planes, expressed in these frames, are allowed to
vary. On a splice band we transport the same chord frame to the interpolated
map. The result agrees with the component frames where the maps agree, and its
first derivatives are uniformly bounded by the end estimates. In particular, on
each translated phase window the tube and the frame are exactly the chosen ones
after translation.

\emph{Identifications near a fixed neck.} In the autonomous and fixed comparison
problems we also compare the necks $R$ near a fixed neck $a$. We transport
vectors from the center at $a$ to the center at $R$ along the short geodesics of
the same auxiliary metric at $(s,t)$. This defines the source map $G_R$ of
\Cref{par:contraction} and the corresponding target map. At both boundaries the
geodesics lie in the prescribed submanifold, and transport along them carries
its tangent spaces onto each other. The centers vary continuously in the uniform
$C^1$ norm by the cutoff formulas and the derivative bounds on the translated
ends. By smooth dependence of the transport on its two arguments, the transport
matrices and their inverses therefore vary continuously in this norm.

It remains to see that the equation itself varies continuously in these
identifications. For the fixed comparison and autonomous equations, the residual
of the center varies continuously in weighted $L^4$, since it is supported in a
common bounded window for $R$ near $a$. The other terms are continuous by the
first-jet formula \eqref{eq:first-jet} and the Lipschitz bound
\eqref{eq:jet-lipschitz}. This supplies the identifications and
the continuity used in the contraction argument of \Cref{par:contraction}.

\subsection{Coordinates near the homotopy preglued maps}
\label{par:homotopy-preglue-coordinates}

We show here that every solution uniformly close to a preglued map $U$ of the
composition or end-breaking construction is represented by a state in the
weighted source, with pointwise values bounded by the uniform distance from $U$.
This is used in \Cref{par:composition,par:phase-test} to prove that the
corrected strips depend continuously on the neck, and in \Cref{par:coverage} for
converse gluing.

\emph{A common tube formula.} The tubes in the two constructions are chosen from
one smooth coordinate formula, fixed before the neck and the correction are
chosen. Its arguments are the center, the spliced orthogonal transport, the
boundary parameter and the fiber variable. The first three arguments lie in a
fixed compact set: the component maps have compact images, translation leaves
those images unchanged, and the orthogonal transport lies in a compact
orthogonal group. The moving boundary is straightened and restored by means of
the bounded scalar function that prescribes the lower boundary. The
fiber derivative at zero identifies the coordinate space with the tangent space
of the target.

\emph{Pointwise coordinates.} The inverse function theorem, applied uniformly on
this compact set, gives a radius $r>0$ and a constant $C$ that are fixed before
the neck. Let $d_\infty$ denote the uniform distance on the compactified
strip. Here $U$ is the zero section's physical map at the given
parameter, hence $U=\Theta_{R,\sigma}(0)$ at an end breaking.
Its distance from the undisplaced center is at most $C|\sigma|$.
Every solution $u$ within uniform distance $r$ of $U$ has
unique pointwise coordinates $\xi$ in a smaller ball of the same tube, with
\[
 \|\xi\|_\infty
 \le C\,d_\infty(u,U).
\]
These coordinates satisfy the boundary conditions on the traces. Indeed, on each boundary
component the tube maps the specified trace plane into the Lagrangian, and its
derivative identifies that full plane with the tangent space of the Lagrangian.
The inverse function theorem on the Lagrangian therefore gives the converse
inclusion near the center: a point of the Lagrangian close to the center has its
coordinate in the trace plane. Compactness of the boundary data makes the radius
for this inclusion uniform as well. Undoing the same boundary straightening
recovers the moving traces.

\emph{Membership in the weighted source.} We now fix the neck and, for an end
breaking, the displacement $\sigma$ of the given solution. Both $u$ and the
center $U$ have the prescribed full end chords. Their difference and its first
derivatives decay at a rate greater than the chosen weight $\delta$, because the
solution satisfies the autonomous end estimates and the preglued map is
exactly a translated component on each exterior tail, where the relative
boundary shear is the identity. The first jet of this difference therefore lies
in the weighted $L^4$ space. The smooth inverse coordinate map vanishes
on the zero difference. Differentiating this identity bounds the first jet of
$\xi$ by the first jet of the difference, with every term of the bound decaying.
Hence $\xi$ belongs to the $W^{1,4}$ source of weight $\delta$ and to
the same coordinate region, and its tube map is $u$ on the whole compactified
strip.

This gives weighted coordinates in both constructions. The uniform bound on
$d_\infty(u,U)$ controls the coordinate values, while the decay at the ends gives
membership in the weighted space. For an end breaking, let $\Theta_{R,\sigma}$
denote the tube map of \Cref{par:phase-test}, which sends a state to its physical
map in the tube at neck $R$ after the relative boundary shear for the
displacement $\sigma$ has been applied. Every step above then uses
$\Theta_{R,\sigma}$ at the displacement $\sigma$ of the given solution.

\subsection{Uniqueness from small coordinate values}\label{par:uniqueness}

The coordinates just obtained are small in the uniform norm, whereas the
uniqueness statement of \Cref{par:contraction} concerns states of small weighted
norm. We show that a zero with small coordinate values automatically has small
weighted norm, and hence coincides with the correction already constructed. The
converse gluing in \Cref{par:coverage} and the continuity arguments in
\Cref{par:composition,par:phase-test} rest on this step. The hypothesis on the
competing zero concerns only its pointwise values and its parameter increment;
its weighted norm may be arbitrary.

We write a point of the source as $(y,\sigma)$, where $y$ is the state and
$\sigma$ the parameter increment at an end breaking, and $V_Ry$ for the
continuous representative of $y$, as in \Cref{par:contraction}. For the other
gluings $\sigma$ is omitted. The estimate \eqref{eq:mixed-jet} with $q=0$ gives a constant $c_N'$ such
that, for every point $(y,\sigma)$ of the coordinate region with values in
$\mathsf K$, whatever its norm,
\[
 \|N_R(y,\sigma)\|
 \le c_N'\bigl(\|V_Ry\|_\infty+|\sigma|\bigr)
             \|(y,\sigma)\|.
\]
Let $e_R=\mathcal F_R(0)$ denote the residual of the preglued map. Suppose that a
zero $(y,\sigma)$ in the coordinate region lies in the phase slice and
that $\|V_Ry\|_\infty\le\nu$ and $|\sigma|\le\nu$, where $2\nu$ is at most the
radius of $\mathsf K$ and satisfies $2C_Qc_N'\nu<1/2$. The equation $\mathcal F_R(y,\sigma)=0$ reads
$D_R(y,\sigma)=-e_R-N_R(y,\sigma)$. Applying the slice inverse $Q_R$,
whose norm is at most $C_Q$, we obtain
\[
 \|(y,\sigma)\|
 \le C_Q\|e_R\|+2C_Qc_N'\nu\,\|(y,\sigma)\|,
\]
and absorbing the last term in the left-hand side gives
\[
 \|(y,\sigma)\|\le2C_Q\|e_R\|.
\]
By the decay of the residual $e_R$ established in \Cref{par:uniform-inverse},
this very zero lies in the Newton ball already chosen in \Cref{par:contraction}
for all sufficiently late necks. The uniqueness of the zero in that ball then
identifies both its state and its increment with those of the same correction.

\subsection{Linearizations at a recovered strip}\label{par:recovered}
The correction of \Cref{par:contraction} produces a strip together with
gluing coordinates around a preglued map. The index of this strip is,
however, defined by the linearization in the weighted chart of the
continuation problem. In this subsection we compare the two linearizations at
one fixed strip and show that they have the same Fredholm index. The
comparison is used in \Cref{par:composition,par:phase-test} to compute the
indices of the glued strips.

Let $g$ be a solution recovered from a zero of the gluing equation. Near $g$
we have two coordinate systems, the gluing coordinates and the weighted
solution chart for the same continuation problem. At a point $z$ of
the strip, let $\mathsf E_1(z)$ and $\mathsf E_2(z)$ be their respective fiber
derivatives. Each of them identifies the corresponding coordinate fiber with
the tangent space $T_{g(z)}M$ of the target, where $M$ is replaced by
$\CC\times M$ in the moving-boundary comparison. Hence
\[
 \mathsf A(z)=\mathsf E_2(z)^{-1}\mathsf E_1(z)
\]
is pointwise invertible, and it carries the boundary trace planes of the first
system onto those of the second. Each system also has an output frame, which
identifies the fiber in which the equation takes its values with the same
tangent space. Let $\mathsf O_1(z)$ and $\mathsf O_2(z)$ be these frames at
the coordinates of $g$, and put
$\mathsf C(z)=\mathsf O_2(z)^{-1}\mathsf O_1(z)$. The fiber data lie in
a compact subset of their domains, and the first
derivatives of the center and frame data are controlled on the tails by the
end estimates of this same $g$. Consequently $\mathsf A$, $\mathsf A^{-1}$ and
their first derivatives in the source variables are bounded, and so are
$\mathsf C$ and $\mathsf C^{-1}$. The bounds may
depend on $g$, since the comparison is made for one strip at a time.

It follows that multiplication by $\mathsf A$ gives a bounded isomorphism
between the weight-$\delta$ $W^{1,4}$ sources of the two systems, and
multiplication by $\mathsf C$ gives one between their
$L^4$ targets, because the scalar weight commutes with these matrices. Let
$\mathsf D_1$ and $\mathsf D_2$ be the derivatives at $g$ of the equation in
the two coordinate systems. In each system the equation is the physical
residual read in the output frame. Differentiating these two expressions at
$g$ gives
\[
 \mathsf D_2\,\mathsf A=\mathsf C\,\mathsf D_1 .
\]
In this computation the product rule retains the source derivatives of
$\mathsf A$, while the derivative of the output frame multiplies the physical
residual, which is zero at $g$. The identity therefore holds for the full
weighted operators, including their terms of order zero, and the Fredholm
indices of $\mathsf D_1$ and $\mathsf D_2$ agree.

The index of $\mathsf D_1$ is read from the gluing construction. For a
breaking of a fixed comparison, the derivative at the corrected zero is
invertible on the phase slice, by the quadratic estimate and the Neumann
series; restoring the one phase direction gives index one. For two autonomous
components the same argument restores two phase directions and gives index
two. By the preceding identity, these are also the indices of the recovered
strips in the continuation problem.

\subsection{Composition pregluing and correction}\label{par:composition}
We now glue two index-zero comparison strips with a common matching chord
into a family of strips $g_\tau$ of the relative homotopy, parametrized by all
sufficiently large necks $\tau$. We define the preglued map, show that its
correction is a strip of finite energy and index zero, and prove that $g_\tau$
depends continuously on $\tau$. \Cref{par:coverage} shows that every sequence
approaching the broken pair eventually lies in this family, and
\Cref{par:cutting-ends} uses the family as an end of the one-dimensional
solution space.

\emph{The preglued map.}
Fix a pair $(u_1,u_2)$ of index-zero strips for the selected comparison data
which have the same full matching chord $z$. Choose one flow chart about this
common chord, using the transverse Lagrangian pair. In the
moving-boundary comparison the Hamiltonian of the intermediate equation is
zero, so $z(t)=z_*$ is a constant intersection point, and its flow and the
inverse flow are the identity. Write $\psi$ for the chart centered at $z_*$,
which sends both boundary Lagrangians to linear subspaces. Fix a smooth cutoff
$\beta$ on $\R$ equal to one for $s\le-1$ and to zero for $s\ge1$. For
$-1<s<1$ put
\[
 \xi_\tau(s,t)
   =\beta(s)\,\psi\bigl(u_1(s+\tau,t)\bigr)
     +\beta(-s)\,\psi\bigl(u_2(s-\tau,t)\bigr),
\]
and define the preglued map by
\[
 U_\tau(s,t)=
 \begin{cases}
  u_1(s+\tau,t),&s\le-1,\\
  \psi^{-1}\bigl(\xi_\tau(s,t)\bigr),&-1<s<1,\\
  u_2(s-\tau,t),&s\ge1.
 \end{cases}
\]
For compact fixed-boundary comparisons we retain the full, possibly
nonconstant chord: the same formula is applied to the component maps in the
straightened coordinates of the chord flow, and the same flow is restored
afterward. In this case, too, the two exterior formulas are the
translated maps.

We check that $U_\tau$ is well defined, smooth and has the right boundary
values once $\tau$ is large. By uniform convergence at the ends, both
translated maps take the larger band $|s|\le2$ into the chart, and their
coordinate values there tend uniformly to zero. The sum $\xi_\tau$ therefore
lies in a fixed ball in the chart image. On the band $|s|\le2$ the three
formulas agree, wherever they overlap, with the smooth formula
$\psi^{-1}\circ\xi_\tau$, which proves smoothness at both seams and along both
boundary lines. For $\tau\ge3$ the moving lower boundary is equal to the common
intermediate Lagrangian on this band. The sum preserves the linear boundary
plane of this Lagrangian and that of the fixed upper Lagrangian. Outside the
band the translated component maps keep their boundary conditions and their full
outer chords. Since the set of matched pairs is finite, taking a maximum
over it fixes one threshold for $\tau$ before the pair is chosen. The same
maps $U_\tau$ are used in every estimate and correction below.

\emph{Finite energy of the corrected map.}
Let $g_\tau$ be the physical map of the correction which \Cref{par:contraction}
associates with the center $U_\tau$. We show that $g_\tau$ has finite energy, by
proving that its longitudinal derivative is square integrable. Let $\iota$ be
a fixed ambient embedding of the confinement window. The exponential end
estimates give $\partial_s(\iota\circ u_i)\in L^2$. Translation preserves this
property, and the smooth compact middle part of $U_\tau$ has finite $L^2$
norm, so the preglued map has a square-integrable longitudinal derivative. The
correction belongs to the positively weighted $W^{1,4}$ space.
H\"older's inequality, applied with the decaying inverse weight, puts its value
and its first derivatives in unweighted $L^2$. Combined with the bounds on the
coordinate map and its first derivatives, this gives
\[
 \partial_s(\iota\circ g_\tau)\in L^2
\]
for the corrected physical map.

In the moving-boundary family the almost complex structure is the selected
structure of the comparison, which we denote by $J_A(t)$. It is fixed: it
depends neither on the longitudinal coordinate nor on the neck parameter. On
the compact image of each $g_\tau$, the equation and the comparison of the
ambient norm with the norm of the target give a finite constant $B_\tau$ such
that the energy density $e(g_\tau)$ satisfies
\begin{equation}\label{eq:compact-image-energy}
 0\le e(g_\tau)
   =\omega\bigl(\partial_sg_\tau,J_A(t)\partial_sg_\tau\bigr)
   \le B_\tau
       \bigl|\partial_s(\iota\circ g_\tau)\bigr|^2 .
\end{equation}
Integration shows that every corrected map has finite energy; the constant
$B_\tau$ may depend on $\tau$. For fixed-boundary comparisons the almost
complex structure varies. It is bounded on the compact middle source window
and equals the fixed structures of the end equations on the two tails, so the
same weighted $L^2$ argument proves finite energy. Together with the equation,
the boundary conditions and the full chord limits, finite energy places
$g_\tau$ in the moduli space of the continuation problem.

\emph{Class and index.}
The coefficient class of the glued strip, before the coefficient character is
applied, is the sum of the labeled classes of its two components. The index is computed
from the operators. By the quadratic estimate and the strict bound on the
correction, the derivative of the gluing equation at its selected zero is
invertible, by Neumann inversion starting from the derivative at the
center. \Cref{par:recovered} identifies the index of this derivative with that
of the fixed-parameter continuation operator at $g_\tau$, taken with
the weight $\delta$ and the full chords at the ends. Hence
\[
 \ind D_{g_\tau}=0
\]
for all $\tau$ beyond the same threshold.

\emph{A local branch through a given neck.}
We turn to continuity in $\tau$. The plan is to solve the equation near a
fixed neck $a$ by the implicit function theorem in one fixed chart, and then
to identify the resulting branch with the family $g_\tau$ already chosen.

Fix a sufficiently late neck $a$ with its tube, source and target,
and let $x_a$ be the chosen correction at $a$. For $\tau$ near $a$ we express
the equation for $H_{\tau,c_*}$ in this fixed tube by means of the relative
boundary shear and the coefficients of $H_{\tau,c_*}$. The differences between
these coefficients and those at $a$ vanish outside a fixed source window.
Add the change of the residual at the state $x$ to the full
original residual $\mathcal F_a(x)$, including its constant term.
This gives a smooth local equation $\mathcal G_a(x,\tau)=0$ with
\[
 \mathcal G_a(x,a)=\mathcal F_a(x)
\]
on an open neighborhood of $x_a$. Near $x_a$ the arguments of the coefficients
lie in a compact subset of their open domain, so the tubes can be restricted
locally while the full residual is kept. For fixed-boundary comparisons the
same construction applies without a shear and with the varying almost complex
structure.

Every zero of $\mathcal G_a$ near $(x_a,a)$ satisfies
the weak equation for $H_{\tau,c_*}$. Interior and boundary regularity, the
unchanged full chords at the ends and the positive-weight $L^2$ estimate
proved above recover it as a continuation strip. The derivative of
$\mathcal G_a$ in $x$ at $(x_a,a)$ is the invertible derivative at the
correction considered above. The implicit function theorem therefore gives a
local branch of strips $h(\tau)$, parametrized by $\tau$, with $h(a)=g_a$.

\emph{The branch is the chosen family.}
Let $r$ be the uniform radius of coordinate recovery and $C$ the constant of
the coordinate bound, both from \Cref{par:homotopy-preglue-coordinates}, and let
$\nu$ be the tolerance on coordinate values in \Cref{par:uniqueness}. Choose
$r_\ast>0$ with $r_\ast<r$ and $Cr_\ast<\nu$. Before $a$ is chosen, we make the
common threshold large enough that $d_\infty(g_a,U_a)<r_\ast/3$ for every $a$
beyond it. In the triangle inequality
\[
 d_\infty(h(\tau),U_\tau)
 \le d_\infty(h(\tau),g_a)+d_\infty(g_a,U_a)+d_\infty(U_a,U_\tau),
\]
continuity of $h(\tau)$ and of the splice $U_\tau$ makes the first and the last
term smaller than $r_\ast/3$ for $\tau$ near $a$. Thus $h(\tau)$ has
coordinates about $U_\tau$, with values smaller than $\nu$. Since $h(\tau)$
satisfies the physical equation, the full residual at these coordinates is
zero, and the uniqueness estimate of \Cref{par:uniqueness} identifies them with
the correction at $\tau$. Therefore $h(\tau)=g_\tau$ on an interval about $a$.

Hence $\tau\mapsto(\tau,g_\tau)$ is continuous in the parametrized solution
space. Its two recentered limits are $u_1$ and $u_2$, by the uniform smallness
of the correction and the formula for the splice.

\subsection{End breaking}\label{par:phase-test}
In an end breaking an autonomous strip separates at one end of a central strip
of the homotopy. In this subsection we glue such a pair at a finite positive
parameter $\tau_0$. The result is a continuous family $(\tau_R,g_R)$, indexed by
the neck length $R$, in which the parameter $\tau_R$ is one of the unknowns.
The translation of the autonomous strip is fixed by a phase condition, which we
construct so that it can be evaluated on maps independently of the gluing
coordinates. The phase condition is used again in
\Cref{par:coverage,par:topology-zero}, and the family is an end of the
one-dimensional solution space in \Cref{par:cutting-ends}.

\emph{The parameter-dependent tube.}
Fix the pair $(v,w)$, where $v$ is an autonomous strip of index one, $w$ is a
strip of $H_{\tau_0}$ of fixed-parameter index $-1$, and $\tau_0>0$. We write
$\sigma=\tau-\tau_0$ for the increment of the homotopy parameter and restrict
it to $|\sigma|<\varepsilon$, where $\varepsilon\le\min(1/2,\tau_0/2)$. The
tube at the parameter $\tau_0+\sigma$ is obtained by applying the relative
boundary shear to the tube at $\tau_0$. The planar part of this shear
is
\[
 (x,y)\longmapsto
 \bigl(x,\;y+(1-t)\bigl(\rho_{\tau_0+\sigma}(s)-\rho_{\tau_0}(s)\bigr)
                    F'(x)\bigr),
\]
where $F$ is the Hamiltonian of the planar isotopy in
\Cref{subsec:moving-boundary}, so that $F'$ is the difference of the two
functions whose graphs are $\gamma_1$ and $\gamma_0$. The shear fixes the sphere coordinates, the
upper boundary and both full chords. The source space, its
weight $e^{\delta|s|}$ and its radius are unchanged. The inverse shear has the
opposite sign. On the fixed parameter interval both shears are the identity for
$|s|\ge\tau_0+3$, and smoothness on the remaining compact interval of $s$,
for the bounded range of the parameter, gives derivative bounds independent of $R$. After an increase of the
lower bound on $R$, the translated phase test of the autonomous strip lies in
the region where the shears are the identity, so its normalization is
retained.

\emph{The phase test.}
Since $v$ is nonstationary, we can choose a smooth covector field $\varkappa$
along $v$, with compact support in the open strip, such that
\[
 \int\varkappa(\partial_s v)=1.
\]
Fix a reference tube about $v$ on this compact window. For a map near $v$ on
the window, let $\mathfrak p$ be the integral of $\varkappa$ against its
coordinates in the reference tube. We call $\mathfrak p$ the physical phase
test, since it is evaluated on the map itself. For every sufficiently large
neck, the frame on the translated window agrees with the reference
frame after recentering, by the choice of the frames in \Cref{par:frames}. The
two exponential tubes therefore coincide on the whole fiber ball. The relative
boundary shear is the identity on the same window for every admitted $\sigma$.
Let $\Theta_{R,\sigma}$ denote the tube map of the end-breaking construction at
neck $R$ and parameter increment $\sigma$; it sends a state $x$ to its physical
map. For every state $x$ in the coordinate region we then have
\begin{equation}\label{eq:phase-pullback}
 \mathfrak p\bigl(\text{recentered }\Theta_{R,\sigma}(x)\bigr)
 =\lambda_R(x),
\end{equation}
where $\lambda_R$ is a nonzero continuous linear functional on the
weighted source. Its kernel is a closed slice of codimension one. The
autonomous strip is the only component that carries a phase condition.

\emph{Phase normalization of a sequence.}
We show next that the centers of the escaping level in a convergent sequence
can be adjusted so that the phase vanishes. This step uses the maps only on
compact windows at the escaping end. Suppose that the signed centers
$a_k$ of this level escape to one end and that $w_k(s+a_k,t)\to v(s,t)$ uniformly on every
compact window. Take the physical phase test $\mathfrak p$ of this same
representative $v$; it satisfies $\mathfrak p(v)=0$, and its derivative under
shifts of $v$ is one at zero. The continuous functions
\[
 b\longmapsto\mathfrak p\bigl(w_k(s+a_k+b,t)\bigr)
\]
converge uniformly on a small interval to the corresponding function for $v$.
The derivative of the limit function at zero is positive, so this function has
opposite signs at sufficiently small negative and positive arguments, and for
large $k$ the same signs occur for $w_k$. Applying the intermediate value
theorem on successively smaller symmetric intervals, each from the index on at
which these signs hold, we obtain shifts $b_k\to0$ for which the phase vanishes
for all sufficiently large $k$, along the original sequence. Set
$R_k=|a_k+b_k|$. Then $R_k\to\infty$ and $R_k-|a_k|\to0$, and the
convention for attachment at the negative or positive end is kept. All
subsequent statements about closeness and coordinates concern this tail of the
sequence.

The argument applies to a fixed continuation equation and to the varying
equations $H_{\tau_k}$ at an end breaking, since both cases provide the
phase and convergence on compact windows. The central continuation map
stays unshifted, and the parameter increment remains
$\sigma_k=\tau_k-\tau_0$.

\emph{The corrected map is a strip.}
Write $(\tau_R,g_R)$ for the correction in this tube, given by
\Cref{par:contraction}. Thus $\tau_R=\tau_0+\sigma_R$ and
$g_R=\Theta_{R,\sigma_R}(x_R)$, where $(x_R,\sigma_R)$ is the zero found there.
We show that $g_R$ has finite energy. Let $g_R^0$ be the physical map of the
same state $x_R$ in the tube at $\tau_0$. It is the image of $g_R$ under the
inverse shear and is therefore smooth. The preglued map has a square-integrable
longitudinal derivative, by the end estimates for $v$ and $w$ and because the
splice is compact. The positive weight then gives
$\partial_s(\iota\circ g_R^0)\in L^2$, by the weighted estimate used for
composition in \Cref{par:composition}. Since $g_R=g_R^0$ on both exterior
regions and $g_R$ is smooth on the compact middle region, it follows that
$\partial_s(\iota\circ g_R)\in L^2$.

For the moving family the equation has the same almost complex structure
$J_A(t)$, so the bound \eqref{eq:compact-image-energy} on a compact image,
applied to $g_R$, proves that this map has finite energy. For fixed-boundary
comparisons the specified varying structure is bounded on the compact middle
window and equal to the fixed structures of the end equations on the two tails,
and the same $L^2$ argument applies. Thus $g_R$ is a strip for the
datum $H_{\tau_R}$.

\emph{Index and limits.}
At the corrected pair, the joint derivative restricted to
$\ker\lambda_R\times\R$ remains invertible by the same Neumann estimate. Since
this slice has codimension one, the full derivative in the state and the
increment has index one. The state block is Fredholm by the comparison in
\Cref{par:recovered} with the continuation operator. Adding one real
parameter raises its index by one, so the fixed-parameter index of $g_R$ is
zero.

As $R\to\infty$, the unshifted maps converge on compact sets to $w$, the
translated maps converge on compact sets to $v$, and $\tau_R\to\tau_0$. Indeed,
on each such set the splice eventually agrees with the corresponding component,
the correction tends uniformly to zero, and the relative shear tends uniformly
to the identity.

\emph{Continuity in the neck length.}
As for composition, we solve the equation near a fixed neck in one fixed chart
and identify the solution with the chosen family. Here the homotopy parameter
is an unknown, and the neck length enters only through the phase condition. Fix
a large neck $a$ and keep the smooth equation $\mathcal F_a(x,\sigma)$
on its product source. For $R$ near $a$, let $\mathfrak p_R$ be the
phase test with the same compact window, evaluated after the recentering that
belongs to the neck $R$. At $R=a$ its exact pullback is
$\mathfrak p_a(\Theta_{a,\sigma}(x))=\lambda_a(x)$ for every state and every
admitted $\sigma$, by \eqref{eq:phase-pullback}. The derivative of
\[
 (x,\sigma)\longmapsto
 \bigl(\mathcal F_a(x,\sigma),\,
       \mathfrak p_a(\Theta_{a,\sigma}(x))\bigr)
\]
at the chosen correction is invertible: the first component has invertible
derivative on $\ker\lambda_a\times\R$, and the second has derivative
$(\lambda_a,0)$ with $\lambda_a\ne0$.

The function $\mathfrak p_R(\Theta_{a,\sigma}(x))$ is smooth jointly in
$R$, $x$ and $\sigma$. To see this, change the integration variable so that $R$
acts on the smooth compactly supported kernel, while the section of coordinates
is evaluated at fixed source points. Since the support is compact and the
domain of the inverse chart is open, there is a neighborhood on which smooth
composition and bounded integration apply.

The implicit function theorem now gives a local branch at $a$, parametrized by
$R$, with the homotopy parameter among the unknowns. Every zero on this branch
is a continuation strip, by the weak equation at the displaced parameter and
boundary regularity. It remains to identify the branch with the chosen family.
The common threshold for the necks is chosen before $a$, in terms of the
coordinate radius, the tolerance on coordinate values and a strict margin for
the interval of increments. Near $a$ the preglued map and the relative
shear are continuous in the uniform distance. The recovery of coordinates in
\Cref{par:homotopy-preglue-coordinates} therefore puts the local branch in the
tube at the neck $R$, with small values and small increment.
By the exact pullback \eqref{eq:phase-pullback} of the phase, the state lies in
$\ker\lambda_R$, and the full physical residual vanishes. The uniqueness
estimate of \Cref{par:uniqueness}, applied jointly to values and increment,
identifies both coordinates with the chosen pair $(x_R,\sigma_R)$. Hence
$R\mapsto(\tau_R,g_R)$ is continuous.

\subsection{Converse gluing and collar tails}\label{par:coverage}
The preceding subsections attach a continuous family of corrected strips to
each broken configuration. We now prove the converse: a sequence of unbroken
strips which approaches a broken configuration eventually consists of members
of the corresponding family. In \Cref{par:cutting-ends} this identifies each
end of a one-dimensional solution space with the tail of one gluing family,
which we call the \emph{collar} of that end; it is a different notion from
the planar collar of \Cref{subsec:moving-boundary}.

We say that a sequence \emph{approaches} a broken configuration if
the matched convergence and exhaustion of
\Cref{par:extract-all,par:matching} hold along that sequence itself
with the indicated levels. If an extraction required taking a
subsequence, we use only that subsequence here. After redundant
stationary autonomous levels are suppressed, the remaining levels are the components of the
configuration. For a composition pair the neck parameters then satisfy
$\tau_k\to\infty$, and for an end breaking at $\tau_0>0$ they satisfy
$\tau_k\to\tau_0$. The strips of the sequence have the index of the
one-dimensional problem under consideration: fixed-parameter index zero for a
homotopy, and index one for a fixed continuation equation. The next proposition
treats the three kinds of breaking that occur in these problems.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:converse-gluing}
The following statements hold for the families of corrected strips chosen in
\Cref{par:contraction}.
\begin{enumerate}
\item If $(\tau_k,w_k)$ approaches a composition pair, then
$w_k=g_{\tau_k}$ for all sufficiently large $k$.
\item If $(\tau_k,w_k)$ approaches an end breaking at a finite positive
parameter $\tau_0$, let $R_k\to\infty$ be the phase-normalized necks of
\Cref{par:phase-test}. Then $(\tau_k,w_k)=(\tau_{R_k},g_{R_k})$ for all
sufficiently large $k$.
\item If $w_k$ are strips of a fixed continuation equation which approach a
broken configuration, and $R_k\to\infty$ are their phase-normalized necks,
then $w_k=g_{R_k}$ for all sufficiently large $k$.
\end{enumerate}
In each case the sequence eventually belongs to every prescribed tail of the
corresponding family.
\end{proposition}

\begin{proof}
We first show that the strips of the sequence are uniformly close to the
preglued maps on the whole compactified strip. We then represent them by states
in the weighted source and apply the uniqueness estimate of
\Cref{par:uniqueness}.

\emph{Uniform comparison with the splice.}
By the energy argument of \Cref{par:energy-defect}, the energy tends to zero on
every window of fixed size that escapes the centers of the components. The
argument of \Cref{par:matching} for slices remote from the centers then shows
that the maps are uniformly close to the prescribed chord on each intervening
gap and on each outer tail. We compare the maps with the splice on the two
component windows by local convergence, and on the gaps and tails through this
same chord, to which the splice is close by the identical estimates. This gives
uniform comparison on the entire compactified strip.

The same comparison holds when the equation varies with $k$. At an end breaking
the splice is formed with the normalized neck length and with the parameter increment
$\tau_k-\tau_0$. The relative shear between the parameters $\tau_0$ and
$\tau_k$ tends uniformly to the identity, since the difference
$\rho_{\tau_k}-\rho_{\tau_0}$ of the cutoff functions tends uniformly to zero
and the planar factor $F'$ is bounded on the window. For a composition of
fixed-boundary comparisons the coefficients converge on the compact middle
region, since the coefficient $\alpha(\tau_k)$ of the relative perturbation
tends to zero. Passing to the limit in the equation there gives
the zero-energy limit on which the comparison with the chord rests.

The uniform comparison controls the values of the coordinates about the
preglued map. Membership in the weighted source is a separate property, which
is supplied by \Cref{par:homotopy-preglue-coordinates}.

\emph{Composition.}
Let $(\tau_k,w_k)$ approach a composition pair. The uniform comparison with the
preglued map gives
\[
 d_\infty(w_k,U_{\tau_k})\longrightarrow0,\qquad \tau_k\longrightarrow\infty .
\]
By \Cref{par:homotopy-preglue-coordinates}, the map $w_k$ is represented by a
state $y_k$ in the coordinate region about $U_{\tau_k}$. The continuous
representative $\zeta_k$ of its coordinates satisfies
\[
 \|\zeta_k\|_\infty
 \le C\,d_\infty(w_k,U_{\tau_k})\longrightarrow0.
\]
The full weighted residual at $y_k$, including its value at the center of the
coordinate region, expresses the physical equation of $w_k$ by \Cref{par:physical}, and
hence vanishes. The uniqueness estimate of \Cref{par:uniqueness} applies to
every zero in the coordinate region whose continuous coordinate values are
sufficiently small. It therefore identifies $y_k$ with the correction already
chosen at the neck $\tau_k$, so that every sufficiently late point of the
sequence is exactly $(\tau_k,g_{\tau_k})$. Since $\tau_k\to\infty$, these points
lie in every prescribed tail of the family.

\emph{End breaking.}
Let $(\tau_k,w_k)$ approach an end breaking at $\tau_0$. We use the
phase-normalized necks $R_k\to\infty$ and the unchanged displacements
$\sigma_k=\tau_k-\tau_0\to0$. By the uniform comparison and
\Cref{par:homotopy-preglue-coordinates}, the map $w_k$ is represented by a state
$y_k$ in the tube with displacement $\sigma_k$, that is,
$w_k=\Theta_{R_k,\sigma_k}(y_k)$, and its coordinate values tend uniformly to
zero. By \Cref{par:phase-test} the physical phase test $\mathfrak p$ pulls back
under $\Theta_{R_k,\sigma_k}$ to the linear phase $\lambda_{R_k}$.
Since the phase of the recentered map $w_k$ vanishes by the choice of $R_k$, the
state $y_k$ lies in $\ker\lambda_{R_k}$.

It remains to see that the full weighted residual vanishes at
$(y_k,\sigma_k)$. To read this residual on a smooth state, we apply the inverse
shear to $w_k$. The result is a smooth map in the tube at $\tau_0$, so
its coordinate representative is smooth on the closed strip, and the relative
shear leaves these coordinates unchanged. The physical equation of $w_k$ at the
parameter $\tau_k$ therefore gives the vanishing of the residual at $\sigma_k$,
by \Cref{par:physical}. Uniqueness for small coordinate values and small
increment now identifies both the state $y_k$ and the displacement $\sigma_k$
with those of the correction at $R_k$. Hence
$(\tau_k,w_k)=(\tau_{R_k},g_{R_k})$ for all sufficiently large $k$.

\emph{Breaking of a fixed continuation equation.}
Here the same argument on coordinates and uniqueness applies with the
single phase; the displacement coordinate is absent.
\end{proof}

\subsection{Local topology of the zeros}\label{par:topology-zero}
We give the space of unbroken solutions the uniform topology on maps of the
compactified strip, together with the topology of the parameter when a
parameter is present. The implicit function theorem, on the other hand,
describes the solutions near a given one in a regular chart of the weighted
space. In this subsection we show that the two descriptions agree, first for
the solution spaces themselves and then for the quotient of the autonomous
strips by translation. As a result, the solution spaces cut in
\Cref{par:cutting-ends} are one-dimensional manifolds in the uniform topology,
and the quotients of index-one autonomous strips in \Cref{par:ordinary-ends}
are discrete.

The first lemma compares the two topologies at an unbroken solution; its proof
is an absorption argument based on the mixed estimate \eqref{eq:mixed-jet}.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:zero-topology}
Let $u$ be an unbroken solution of one of the regular problems considered
above, at a finite parameter value when a parameter is present. In the regular
weighted chart centered at this solution, a sequence of solutions converges to
$u$ in the uniform topology, with convergence of the parameters, if and only if
its weighted coordinates, including the parameter increment, converge to zero.
Consequently the implicit function theorem in the chart describes a neighborhood
of $u$ in the solution space with the uniform topology, including the
half-interval of parameters when the parameter value is zero. The index is
locally constant on the solution space.
\end{lemma}

\begin{proof}
Suppose first that a sequence of solutions converges to $u$ uniformly on the
compactified strip and that its parameters converge. In a tube based at $u$,
every sufficiently close solution has weighted coordinates, by the argument
given for the preglued maps in \Cref{par:homotopy-preglue-coordinates}: on each
tail the two maps converge exponentially to the same chord, which gives
membership in the weighted source for each map separately. When the parameter
varies near a finite value, the relative shear is supported on a fixed window.
The coordinate values and the parameter difference tend uniformly to zero. We
must show that the weighted norms of the coordinates tend to zero as well.

Let $\mathsf D$ be the derivative of the equation at $u$, including the
parameter when present. We choose finitely many smooth compactly supported tests
on the state, together with the projection to the real parameter when present,
which jointly separate the points of $\ker\mathsf D$. A finite choice suffices,
since the kernel is finite-dimensional and the collection of all these tests
separates points. Let $\mathsf t$ be the resulting map to a finite-dimensional
space. Since $\mathsf D$ has closed range, the bounded inverse theorem on a
complement of the kernel gives
\[
  \|x\|\le C\bigl(\|\mathsf Dx\|+\|\mathsf t(x)\|\bigr).
\]
Now let $x$ be the coordinates of a solution in the sequence. The center $u$ is
itself a solution, so the equation for $x$ expresses $\mathsf Dx$ as minus the
nonlinear remainder. The pointwise argument that gives the mixed estimate
\eqref{eq:mixed-jet} applies equally in the chart at the fixed center $u$,
and with second input zero it bounds this remainder. The bound
is a multiple of $\|x\|$ whose coefficient is controlled by the coordinate
values and the parameter increment, and hence tends to zero along the sequence.
Also $\|\mathsf t(x)\|\to0$. Absorbing the term with $\|x\|$ in the left-hand
side proves $\|x\|\to0$, which is convergence in the chart.

Conversely, convergence in the chart implies uniform convergence by the Sobolev
embedding. The chart is therefore compatible with the uniform topology, and the
implicit function theorem describes the actual local topology of the solution
space, including the half-interval at parameter zero. Finally, in each chart the
derivatives vary continuously in operator norm, which proves that the index is
locally constant.
\end{proof}

For autonomous equations translation in $s$ acts on the solutions, and the
strip counts use the quotient. Its local slices are given by the phase test of
\Cref{par:phase-test}. The next lemma shows that the quotient has the
properties required for the cutting argument.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:translation-quotient}
The action of $\R$ by translation on the space of nonstationary autonomous
strips of a regular problem is free and proper. The quotient is Hausdorff and
second-countable, and it is locally described by the slices on which the phase
test of a reference strip vanishes. Its dimension at the class of $u$ is
$\ind D_u-1$.
\end{lemma}

\begin{proof}
The action is free, since a strip that is periodic in $s$ and has limits at both
ends is constant in $s$. For properness, suppose that a sequence of maps and a
sequence of their translates both converge uniformly to nonstationary maps. If
the shifts were unbounded, a subsequence of the translates would converge on
each compact window to one limiting chord, contradicting the assumption that
their limit is nonstationary. The shifts are therefore bounded, the action is
proper, and the quotient is Hausdorff.

Local slices are given by the phase test at a reference strip. In the integral
defining the phase of a translated map, we move the translation onto the smooth
compactly supported test and its coordinate function. The phase is therefore
differentiable in the shift, with derivative one at the reference strip, and the
implicit function theorem gives a local normalization of the phase to zero.
This also shows that the dimension of the quotient is one less than the index.
Finally, the quotient is second-countable, since the space of maps is
second-countable and the quotient map is open.
\end{proof}

\subsection{Ordinary strips}\label{par:ordinary-ends}
We now apply the compactness and gluing arguments to ordinary strips, that is,
to the autonomous moduli spaces modulo translation. For index one we prove that
the quotient is finite. This supplies the finite list of configurations for
which the inverse of \Cref{par:uniform-inverse} is constructed, and its proof
uses extraction, regularity and the topology at unbroken solutions. For index
two we describe the ends of the quotient, which are counted in
\Cref{par:diagonal-support} by means of \Cref{par:cutting-ends}.

Let $k\in\{1,2\}$ be the index of the strips under consideration, with regular
data and fixed ends. When $k=2$, we assume either that the two outer
chords are distinct or that the strips are diagonal strips in the
vertex calculation of \Cref{par:diagonal-support} of a degree outside
the six exceptional degrees listed there. In a prescribed class we
include only pairs whose labeled classes sum to that class.
The following proposition collects the conclusions for both values of $k$.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:ordinary-ends}
Under these assumptions the following hold for the quotient by translation.
\begin{enumerate}
\item If $k=1$, the quotient is compact and discrete, hence finite.
\item If $k=2$, every sequence has a subsequence which either converges in the
quotient or approaches an ordered pair of index-one strips with a common
intermediate chord.
\item For each such ordered pair, the corrected strips of \Cref{par:contraction}
give a continuous curve in the quotient, parametrized by the neck $R$, which
leaves every compact set. Every sequence approaching the pair eventually lies
in every prescribed tail of this curve. The curves of pairs that differ by more
than translations of their components have disjoint sufficiently late tails.
\end{enumerate}
\end{proposition}

\begin{proof}
The first step determines the possible limits by comparing index and energy.
We then treat limits with one level and limits with two levels.

\emph{The possible levels.}
Let $u_n$ be a sequence of strips of index $k$. The extraction of
\Cref{par:extract-all} works as before, with no transition windows. Let $v_i$ be
the nonstationary levels and $k_i$ the index of $v_i$. Matching and
\eqref{eq:chain-index} give
\[
  E(u_n)-\sum_i E(v_i)=\pi\Bigl(k-\sum_i k_i\Bigr).
\]
The left side is nonnegative, by passage to the limit on disjoint compact
windows. Every nonstationary level has positive index, by regularity and because
its translation vector lies in the kernel. Moreover, the difference
$k-\sum_ik_i$ is even.

Let $k=1$. At most one unit of index is available, and $\sum_ik_i$ cannot be
zero by parity. There is therefore exactly one nonstationary level, it has index
one, and no energy is lost.

Let $k=2$. If energy concentrates at a point, the concentration costs at least
$2\pi$, so the displayed identity leaves only stationary levels and the two outer
chords agree. For distinct outer chords this is impossible. In the vertex
calculation the single disc would consume all $2\pi$ of energy.
By \Cref{par:degrees} the strip degrees then agree eventually with
its degree, one of the six listed in the first part of the proof of
\Cref{lem:pair-square}. Hence there is no concentration.
There is also at least one nonstationary level. For distinct outer chords this
follows from matching. When the outer chords agree, an extraction with no
nonstationary levels and no concentration would put the entire strip in the tube
of one chord, by exhaustion and matching, and would force its energy to be zero.
Since $\sum_ik_i$ is positive, even and at most two, the difference of indices is
zero. Consequently the only alternatives are a single index-two strip and two
index-one strips.

\emph{One level.}
When there is a single level, we translate it to its center and apply the
uniform tail argument of \Cref{par:unbroken}. The translated subsequence
converges uniformly on the compactified strip, so the corresponding classes
converge in the quotient. For $k=1$ this is the only case, and the quotient is
compact. It is discrete, since its dimension is zero by
\Cref{lem:translation-quotient}, and hence it is finite. For $k=2$ the remaining
case is that of two index-one levels, which match at a common intermediate
chord. This proves the first two assertions.

\emph{Two levels: the collar.}
For an ordered pair of index-one strips we use the construction of
\Cref{par:uniform-inverse} with one phase condition on each component. Let a
sequence approach the pair. By the sign-change argument of
\Cref{par:phase-test}, the two independent translations of the reference windows
can be normalized along the sequence so that both phases vanish. We remove the
mean of the two translations by a common translation of the strip and take half
their difference as the neck $R$. The uniform comparison in the proof of
\Cref{prop:converse-gluing} and the mixed estimate \eqref{eq:mixed-jet}, in the
form of the uniqueness statement of \Cref{par:uniqueness}, then identify each
sufficiently late strip with the chosen correction for that $R$.

This correction depends continuously on $R$, by the projection argument used for
one phase in \Cref{par:contraction}, now with separate test vectors on the two
disjoint phase windows. To see that the resulting curve leaves every compact
set, suppose that a sequence on it with unbounded necks converged in the
quotient. By a local slice, its representatives could be translated so as to
converge uniformly. At least one of the two test windows would then escape, and
the uniform limit would force convergence to a chord there. This contradicts
convergence on that window to a nonstationary strip.

\emph{Two levels: separation of the collars.}
Finally, we show that two different ordered pairs cannot have the same
approaching sequence; two curves whose tails met arbitrarily late would provide
one. Around each center of a pair the limit is nonstationary, whereas on every
window escaping both centers the limit has zero energy. For a sequence
approaching two pairs, each center of one pair is therefore at bounded distance
from a center of the other pair, in the same order, and the corresponding limits
differ only by translation. The two ordered pairs thus agree up to translation
of their components.
\end{proof}

With these properties of the curves, the replacement of a curve by a cofinal
proper ray in \Cref{lem:cofinal-rays} and the cutting argument of
\Cref{par:cutting-ends} apply to the quotient of ordinary strips as well.

\Needspace{8\baselineskip}
\section{Counting ends and the proof of the cobordism comparison}
\label{sec:counting}

The compactness results of \Cref{sec:compactness} list the possible ends of
the one-dimensional solution spaces, and the gluing results of
\Cref{sec:gluing} produce a curve of solutions approaching each of them. In
this section we turn this information into algebraic identities. We first
prove a general counting statement for one-dimensional spaces whose ends are
described by curves (\Cref{lem:cutting}), then verify its hypotheses for the
continuation problems and compute the weights of their ends. The resulting
identities between strip operators, combined with \Cref{lem:retract} and the
block operator \eqref{eq:two-block}, prove \Cref{prop:cone}.

\subsection{Cofinal rays}

The gluing construction provides a continuous curve that escapes to an end of
a one-dimensional space, but such a curve may turn back and pass repeatedly
through the same points. To cut off the end we want an injective curve. The
following lemma replaces an arbitrary escaping curve by a proper injective ray
with the same tails.

\Needspace{5\baselineskip}
\begin{lemma}[Cofinal rays]\label{lem:cofinal-rays}
Let $X$ be a Hausdorff space locally homeomorphic to open intervals in $\R$,
and let $c:[0,\infty)\to X$ be continuous and eventually leave every compact
subset. There are a continuous injective proper ray $\gamma:[0,\infty)\to X$
and times $t_0,t_1,\ldots$ with $t_{n+1}\ge t_n+1$ such that
\[
 \gamma((n,\infty))=c((t_n,\infty))\qquad(n=0,1,\ldots).
\]
The restriction of $\gamma$ to $(0,\infty)$ is an open embedding. Thus the two
families of tails are \emph{cofinal}: each sufficiently late tail image of one
curve contains a tail image of the other. Moreover, there is a possibly
discontinuous function $\theta:[0,\infty)\to[0,\infty)$ selecting original
times, with
\[
 \gamma(r)=c(\theta(r)),\qquad \theta(n)=t_n,\qquad
 \theta(r)\in[t_n,t_n+1]\quad(n<r<n+1).
\]
It is bounded on bounded parameter intervals and, for every sequence
$r_j\ge0$,
\[
 r_j\longrightarrow\infty
 \quad\Longleftrightarrow\quad
 \theta(r_j)\longrightarrow\infty.
\]
\end{lemma}

\begin{proof}
We join suitable points of $c$ by simple arcs contained in the image of $c$,
show that two of these arcs meet only if they are consecutive, and then only
in their common point, and concatenate them. The
comparison of the tails then follows from a connectedness argument.

\emph{Simple arcs inside a path.} We first show that the image of a continuous
path on a compact interval, whose values at the two ends of the interval are
distinct, contains a simple arc between these two values. In a real coordinate
chart, the intermediate value theorem gives such an arc inside the image of
each sufficiently short path segment. Two compact simple arcs, the second
starting where the first one ends, can be joined without introducing a
self-intersection. If the final point of the second arc lies on the first arc,
we truncate the first arc there. Otherwise we truncate the first arc at its
last intersection with the second, where \emph{last} refers to the order of
the second arc, and append the remaining part of the second arc. The last
intersection exists because compact arcs are closed in $X$. Now consider the
set of source times whose value can be reached from the initial point by a
simple arc contained in the whole path image, where a single point is allowed
as a degenerate arc. This set contains the initial time, and the local
construction shows that both the set and its complement are relatively open.
Since the source interval is connected, the set is the whole interval, which
proves the claim.

\emph{Choice of the arcs.} Every point visited by $c$ has a last visit, since
its inverse image is closed and bounded. Let $t_0$ be the last visit to
$c(0)$, let $t_{n+1}$ be the last visit to $c(t_n+1)$, and set $p_n=c(t_n)$.
Then $t_{n+1}\ge t_n+1$, and $p_{n+1}=c(t_n+1)\ne p_n$ because $t_n$ is the
last visit to $p_n$. By the first step there is a simple arc $A_n$ from $p_n$
to $p_{n+1}$ inside $c([t_n,t_n+1])$.

\emph{Intersections of the arcs.} The interior of an embedded arc
is open in $X$, since in a real chart a continuous injective function on an
interval is strictly monotone. The arc $A_n$ without its two ends is therefore
open and closed in $X\setminus\{p_n,p_{n+1}\}$. The future image
$c((t_{n+1},\infty))$ is connected, misses both $p_n$ and $p_{n+1}$, and
eventually leaves the compact arc $A_n$, so it misses $A_n$ entirely. Since
every later arc lies in this future image, except possibly for the common
point $p_{n+1}$, two arcs meet only if they are consecutive, and then only in
their common point.

\emph{The ray.} We parametrize $A_n$ on $[n,n+1]$ and concatenate. The cover
of $[0,\infty)$ by these intervals is locally finite, so the resulting map
$\gamma$ is continuous, and it is injective by the preceding step. Since
$A_n\subset c([t_n,t_n+1])$ and $t_n\to\infty$, the ray $\gamma$ also leaves
every compact set. The inverse image of a compact set is thus closed and
bounded, hence compact, and $\gamma$ is proper. Each closed tail of $\gamma$
has closed image. Indeed, a convergent sequence in that image, together with
its limit, is compact, and properness gives a convergent subsequence of its
parameters; this sequential criterion suffices because $X$ is first countable.
The monotonicity argument in a chart shows that $\gamma$ maps open subsets of
$(0,\infty)$ to open subsets of $X$. In particular each open tail has open
image, and $\gamma$ restricts to an open embedding of $(0,\infty)$.

\emph{Comparison of the tails.} By the preceding step, $\gamma((n,\infty))$ is
open and closed in $X\setminus\{p_n\}$. It is a nonempty subset of
$c((t_n,\infty))$, which is connected and also avoids $p_n$. Hence the two
tail images agree. To define $\theta$, we choose for each point in the
interior of $A_n$ a preimage under $c$ in $[t_n,t_n+1]$, and we choose the
time $t_n$ at the initial end $p_n$ of $A_n$. The bounds
$\theta(r)\in[t_n,t_n+1]$ for $n<r<n+1$ show that $\theta$ is bounded on
bounded intervals and, since $t_n\to\infty$, they also give the stated
equivalence for divergent sequences.
\end{proof}

\subsection{Counting ends by cutting off tails}\label{par:cutting-ends}

We now describe the topology of the solution spaces and prove the counting
statement. Fix the two outer chord paths and let $X$ be the unbroken
one-dimensional solution space with its usual topology. For a homotopy, $X$
contains only the solutions with parameter $0<\tau<\infty$. For the autonomous
vertex problem of \Cref{sec:vertex}, $X$ is the quotient by translation.

The regular charts make $X$ locally homeomorphic to an open interval, and its
topology is Hausdorff and second countable. For continuation strips it is the
subspace topology on maps of the compactified strip, together with the
parameter when there is one. For the translation quotient it is given by the
slice charts. Second countability holds because the space of continuous maps
from the compactified strip to our target is second countable in the uniform
topology. The translation quotient inherits this property, since the
saturation of each open set is a union of translates and hence open.

An \emph{end} of $X$ means here a prescribed limiting configuration. The next
lemma shows that the weights of the ends sum to zero as soon as each end is
approached by a curve and these curves account for all sequences without a
limit in $X$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:cutting}
Let $X$ be a Hausdorff, second countable space locally homeomorphic to open
intervals, and let $\mathsf B$ be a finite set of ends. Suppose that for each
$b\in\mathsf B$ there is a continuous curve $c_b:[0,\infty)\to X$ which
eventually leaves every compact set, and that the following two conditions
hold.
\begin{enumerate}
\item Distinct curves have disjoint sufficiently late tails.
\item Every sequence in $X$ has a subsequence which either converges in $X$ or
eventually belongs to every prescribed tail of one curve $c_b$.
\end{enumerate}
Let $K$ be a field of characteristic two and let $w:X\to K$ be locally
constant, with value $w_b$ on a sufficiently late tail of $c_b$ for each
$b\in\mathsf B$. Then
\[
 \sum_{b\in\mathsf B}w_b=0.
\]
\end{lemma}

\begin{proof}
We cut off a tail at each end and show that a compact one-dimensional manifold
remains, whose boundary points are the cuts.

By \Cref{lem:cofinal-rays} we may replace each curve $c_b$ by a proper
injective ray $\gamma_b$ with cofinal tail images. Choose $t_b>0$ so that the
closed tails $\gamma_b([t_b,\infty))$ are pairwise disjoint and $w=w_b$ on
$\gamma_b([t_b,\infty))$. We cut the rays at these parameters and keep the cut
points $\gamma_b(t_b)$. The resulting space
\[
  Y=X\setminus\bigcup_{b\in\mathsf B}\gamma_b((t_b,\infty))
\]
is closed in $X$, since each $\gamma_b$ restricts to an open embedding of
$(0,\infty)$.

The space $Y$ is compact. Indeed, a sequence in $Y$ cannot have a subsequence
that eventually belongs to every tail of one curve, because the tails of $c_b$
and $\gamma_b$ are cofinal. By the second condition it has a subsequence
converging in $X$, and the limit lies in the closed set $Y$. Second
countability now gives compactness.

It remains to describe $Y$ locally. Since $\gamma_b$ is proper, the image of
each $[t_b,\infty)$ is closed in $X$. Near a cut point, the open ray through
it therefore gives a coordinate in which $Y$ is a half-interval, and the other
closed tails are absent from a small neighborhood. Away from the cut points,
$Y$ is locally an open interval. Hence $Y$ is a compact one-dimensional
manifold whose boundary consists of the cut points. Each interval component of
$Y$ contains two cut points, which have equal weight because $w$ is constant
on the component, and each circle component contains none. The weights $w_b$
therefore cancel in pairs in characteristic two.
\end{proof}

\subsection{The ends of the solution spaces}\label{subsec:ends-continuation}

We verify the hypotheses of \Cref{lem:cutting} on the curves $c_b$ for the
solution spaces introduced in \Cref{par:cutting-ends}. By
\Cref{par:low-index}, the set of ends of each continuation space is finite.
For a homotopy the ends are the \emph{identity ends} at $\tau=0$, the
\emph{composition ends} at $\tau=\infty$ and the \emph{breaking ends} at
positive finite parameters. For a fixed continuation equation every end is a
breaking end. We first choose the curves and show that they escape, then
estimate their distance from the limiting configurations, and finally prove
that distinct curves have disjoint tails.

\emph{The curves and their escape.} At $\tau=0$ the operator of the regular
equation in index zero is invertible, so the implicit function theorem gives a
unique local solution graph over a half-interval of parameters. Its part with
$\tau>0$, traversed toward zero, is the curve of the identity end, and it
leaves every compact subset of $X$. For a composition end we take the curve
$\tau\mapsto(\tau,g_\tau)$ of \Cref{par:composition}, which escapes as
$\tau\to\infty$. For a breaking end we take the curve of \Cref{par:phase-test}.
If arbitrarily late points of this curve belonged to one compact subset of
$X$, their maps would have a uniformly convergent subsequence. Every escaping
translated window would then have a limit independent of $s$, in contradiction
to the nonstationary autonomous component of the breaking. The same argument
applies to a fixed continuation equation.

\emph{The vertex calculation.} Here we restrict to strips whose degree is
none of the six exceptional degrees listed in the proof of
\Cref{lem:pair-square}. Uniformly close strips with the same ends are homotopic
through maps with the same boundary conditions, and such a homotopy preserves
the full labeled class and hence the degree. The gluing curves
with two phases, constructed in \Cref{par:ordinary-ends}, escape compact sets
because they converge to their two levels, and the uniqueness of the limit up
to translation separates their tails. The compactness alternative in this
degree and the coverage by these collars give the subsequences required in
\Cref{lem:cutting}. The same uniqueness makes the slice quotient Hausdorff:
since its local bases are countable, two inseparable points would be limits of
one sequence.

\emph{Distance from the splice.} For the continuation problems a single
estimate describes all the splices. Let $u$ and $v$ be continuous on the
compactified strip with a common intermediate chord. Let $l_n<r_n$ be their
centers and $m_n$ the cut between them, with $m_n-l_n\to\infty$ and
$r_n-m_n\to\infty$, and let $g_n$ be the corrected map of \Cref{sec:gluing}
glued from $u$ and $v$ with these centers. We claim that
\begin{equation}\label{eq:splice-distance}
 \sup_{s\le m_n,\,t}d\bigl(g_n(s,t),u(s-l_n,t)\bigr)
 +\sup_{s\ge m_n,\,t}d\bigl(g_n(s,t),v(s-r_n,t)\bigr)\longrightarrow0,
\end{equation}
where $d(\cdot,\cdot)$ is the distance in the target. Outside a bounded band
about the cut, the preglued map equals the indicated translated component. On
the band both components converge uniformly to the same full chord. In the
straightened chart of this chord both coordinates tend to zero, and hence so
does their cutoff sum. Restoring the chord flow is uniformly continuous on a
smaller closed tube, so the preglued map satisfies the estimate. The
correction and any relative shear tend uniformly to zero, which proves
\eqref{eq:splice-distance}.

\emph{Separation of the tails.} Suppose that the tails of two of the curves
meet arbitrarily late. We show that the two ends coincide. For homotopies the
limit of the parameter distinguishes the three cases of zero, positive finite
and infinite limits.

At zero, the limiting stationary strip determines its chord uniquely. At
infinity, both centers are prescribed by the parameter, so translation to each
center identifies the corresponding maps.

At a breaking, the fixed window identifies the central map. For the autonomous
component, choose two points of the strip with the same time coordinate $t$
and different longitudinal coordinates at which the autonomous map takes
distinct values. If the two escaping centers were arbitrarily far apart, we
could pass to a subsequence on which their distance diverges. In the other
description both test values would then approach the same point of one chord by
\eqref{eq:splice-distance}, even if the cut lies between the two points, which
is impossible. The differences of the two shifts are therefore bounded, and a
convergent subsequence of them identifies the autonomous maps up to
translation. The complete intermediate chords agree, since they are the
limits of these maps at their ends. This proves the separation for both fixed
and varying equations.

\emph{The subsequence alternative.} The extraction of levels
(\Cref{par:extract-all,par:matching,par:low-index}) shows that a sequence
without a subsequence converging in $X$ has a subsequence approaching one of
the listed ends. At zero the local solution graph and \Cref{lem:zero-topology}
give the required tail. At the other ends converse gluing (\Cref{par:coverage}) places this subsequence
in every prescribed tail of the corresponding curve. This is the second
condition of \Cref{lem:cutting}.

\subsection{The weights of the ends}\label{subsec:ends-weights}

It remains to treat the hypothesis of \Cref{lem:cutting} on the weights. We
show that the weight is locally constant on the unbroken parametrized solution
space, and that on a late tail of the curve approaching a broken configuration
it is the product of the weights of the two components.

\emph{Local constancy.} Fix a local solution chart at $(\tau_0,u)$. A nearby
solution at $\tau$ is the physical map of a small weighted state in the same
reference tube, followed by the relative planar shear. We contract these two
ingredients one after the other. Radial contraction of the state stays in the
tube, keeps both full chord paths and respects the reference boundary labels.
For the second homotopy we hold $\tau$ fixed and multiply the relative scalar
shear parameter
\[
 (1-t)\bigl(\rho_\tau(s)-\rho_{\tau_0}(s)\bigr)
\]
by a parameter in $[0,1]$. This shear fixes the upper boundary and both
asymptotic faces and leaves every sphere coordinate unchanged, so the lower
boundary remains on the same boundary label $\CC\times P'$. The two
homotopies therefore preserve the integral labeled class, before the
evaluation of its character. They apply also in the relative local solution
chart at $\tau_0=0$.

\emph{Addition of classes.} Consider the maps $g_n$ of
\eqref{eq:splice-distance}, and take half the smaller distance from the cut to
the two centers as window radius. By \eqref{eq:splice-distance} the maps $g_n$
approach their respective components on both growing windows. On the gap and
the two exterior regions they approach the corresponding chords by uniform end
convergence. Equivalently, we may reparametrize each component so that it
reaches the common chord across the gap, leaving the two central windows
unchanged, and the resulting continuous concatenation is uniformly close to
$g_n$.

Uniformly close squares with the prescribed sides and full chord paths are
homotopic relative to those paths through maps with the same boundary labels.
Such a homotopy is obtained from a neighborhood retraction onto each label
along its own side, by extending the side homotopies over a thin collar; the
images of the two components form a compact reference set for this
construction. By subdivision, the labeled class of $g_n$ is thus eventually the
sum of the classes of the two components. This gives the product weight on each tail, including
the moving case with lower label $\CC\times P'$. At an identity end, local
constancy in the identity chart shows that the weight on the tail is the
weight of the solution at $\tau=0$.

\subsection{Proof of the cobordism comparison}\label{subsec:proof-cone}

All hypotheses of \Cref{lem:cutting} are now established for the continuation
problems, and we can assemble the proof. Recall from \Cref{subsec:test-curves}
the modules and operators $(C_\ell,d_\ell)$ of the three original pairs, the
modules and operators $(E_\ell,Q_\ell)$ of the auxiliary ends, for
$\ell\in\{0,1,2\}$, and the block operator $D$ on $E_1\oplus E_2$ in
\eqref{eq:two-block}.

\begin{proof}[Proof of \Cref{prop:cone}]
The proof transfers the kernel-image condition \eqref{eq:kernel-image} in four
steps. It passes from $d_0$ and $d_j$ to $Q_0$ and $Q_j$, from $Q_0$ to $D$,
from $D$ and $Q_j$ to $Q_k$, and from $Q_k$ to $d_k$. The first, second and
fourth steps use \Cref{lem:retract}. The third step is linear algebra with
the block operator. We begin with the identities needed for
\Cref{lem:retract}.

\emph{The moving comparison.} Let
$\mathsf F:E_1\oplus E_2\to E_0$ and $\mathsf G:E_0\to E_1\oplus E_2$ be the
two moving-boundary continuation maps. We use the round trip based at
$\gamma_0$, the test curve with the two incoming ends. Its identity,
composition and breaking ends give an operator $\mathsf H$ on
$E_1\oplus E_2$ satisfying
\begin{equation}\label{eq:test-curve-retract}
 Q_0\mathsf F=\mathsf FD,\qquad D\mathsf G=\mathsf GQ_0,\qquad
 \id_{E_1\oplus E_2}=\mathsf G\mathsf F+D\mathsf H+\mathsf HD.
\end{equation}

\emph{The compact comparisons.} We keep $D$ and $Q_0$ on their chosen
test-curve modules. For each $\ell\in\{0,1,2\}$ we pull the auxiliary end back
to the original compact pair by the Hamiltonian change of variables of
\Cref{subsec:boundary-identities}, and we choose the reference bases on these
ends by the same transport, using the diagonal changes of bases there. Then $Q_\ell$ is the operator of the
transported data on that compact pair, and it can be compared with $d_\ell$ by
continuation. We count the index-zero solutions in both directions. By the
energy bound of \Cref{par:energy-defect} and the converse gluing of
\Cref{par:coverage}, the compactified index-one spaces have only the two types
of broken ends, in which an autonomous strip of index one breaks off at the
input or at the output. \Cref{lem:cutting}, applied with the product weights,
gives maps defined by finite sums, with the identities
\[
 I_\ell:C_\ell\longrightarrow E_\ell,\qquad
 R_\ell:E_\ell\longrightarrow C_\ell,
 \qquad
 Q_\ell I_\ell=I_\ell d_\ell,\qquad
 d_\ell R_\ell=R_\ell Q_\ell.
\]
All these maps use the full sets of Hamiltonian chords, reference caps,
labeled classes and coefficient character, and they count the solutions of the
comparison families selected in \Cref{par:reg-comparison}.

\emph{The compact homotopies.} The proof uses three based round trips between
these ends, which give the identities
\begin{equation}\label{eq:compact-one-sided-retracts}
\begin{aligned}
 \id_{E_0}
   &=I_0R_0+Q_0\mathsf g_0+\mathsf g_0Q_0,\\
 \id_{E_j}
   &=I_jR_j+Q_j\mathsf g_j+\mathsf g_jQ_j,\\
 \id_{C_k}
   &=R_kI_k+d_k\mathsf h_k+\mathsf h_kd_k.
\end{aligned}
\end{equation}
Here $\mathsf g_0$, $\mathsf g_j$ and $\mathsf h_k$ count the parametrized
solutions on the respective base ends for which the index at fixed parameter
is $-1$.

To verify the first formula we start at $E_0$, take $R_0$ followed by $I_0$,
and use the compact family of \Cref{par:reg-comparison}. At $\tau=0$ the only
strips of index zero are the stationary strips, one of weight one on each
generator, and they contribute $\id_{E_0}$. At $\tau=\infty$ the pairs of
comparison strips contribute $I_0R_0$. The two kinds of autonomous breakings
give $Q_0\mathsf g_0$ and $\mathsf g_0Q_0$. These are all the ends by
\Cref{par:low-index}. The hypotheses of \Cref{lem:cutting} were verified for
these ends in \Cref{par:cutting-ends,subsec:ends-weights}, so the lemma gives
the first identity. For the round
trip based at $E_j$ the two transitions are $R_j$ and then $I_j$, and for the
one based at $C_k$ they are $I_k$ and then $R_k$. The same four contributions
give the other two formulas with the indicated base operators.

\emph{From $d_0$ and $d_j$ to $Q_0$ and $Q_j$.} Apply \Cref{lem:retract} first
with
\[
 (d,d',i,p,h)=(Q_0,d_0,R_0,I_0,\mathsf g_0)
\]
and then with $(d,d',i,p,h)=(Q_j,d_j,R_j,I_j,\mathsf g_j)$. The assumed
inclusions $\ker d_0\subseteq\im d_0$ and $\ker d_j\subseteq\im d_j$ give
$\ker Q_0\subseteq\im Q_0$ and $\ker Q_j\subseteq\im Q_j$.

\emph{From $Q_0$ to $D$.} By \eqref{eq:test-curve-retract},
\Cref{lem:retract} applies with
\[
 (d,d',i,p,h)=(D,Q_0,\mathsf F,\mathsf G,\mathsf H),
\]
and it gives $\ker D\subseteq\im D$.

\emph{From $D$ and $Q_j$ to $Q_k$.} We use the block form
$D(u,w)=(Q_1u+aw,\,Q_2w)$ of \eqref{eq:two-block} and the cross identity
$Q_1a+aQ_2=0$ of \eqref{eq:cross-block}.

Suppose first that $j=1$, so that $k=2$, and let $Q_2w=0$. The cross identity
gives $Q_1aw=0$. Since $\ker Q_1\subseteq\im Q_1$, there is $u\in E_1$ with
$Q_1u=aw$. Then $D(-u,w)=(-Q_1u+aw,\,Q_2w)=0$, so $(-u,w)$ has a preimage
under $D$. The second coordinate of this preimage is mapped to $w$ by $Q_2$,
and hence $w\in\im Q_2$.

Suppose now that $j=2$, so that $k=1$, and let $Q_1u=0$. Then $D(u,0)=0$, so
there is $(u',w')$ with $D(u',w')=(u,0)$. The second coordinate gives
$Q_2w'=0$, and since $\ker Q_2\subseteq\im Q_2$ we have $w'=Q_2z$ for some
$z\in E_2$. By the cross identity,
\[
 Q_1(u'-az)=Q_1u'+aQ_2z=Q_1u'+aw'=u,
\]
and hence $u\in\im Q_1$. In both cases $\ker Q_k\subseteq\im Q_k$.

\emph{From $Q_k$ to $d_k$.} The third identity of
\eqref{eq:compact-one-sided-retracts} allows us to apply \Cref{lem:retract}
with
\[
 (d,d',i,p,h)=(d_k,Q_k,I_k,R_k,\mathsf h_k),
\]
which gives $\ker d_k\subseteq\im d_k$.

\emph{The order of the choices.} The argument uses four based round trips,
namely the moving one on $E_1\oplus E_2$ and the three compact ones in
\eqref{eq:compact-one-sided-retracts}. Their data are chosen in the following
order. We first fix the finitely many ordinary pairs and the auxiliary
transverse images. We then fix all structures on the chord neighborhoods and
choose a common smaller weight. Next we make the ordinary and test-curve data
regular as in \Cref{subsec:test-curves,par:reg-comparison}, including the
common first torus end in the proof of \Cref{lem:order}. The
comparison perturbations are chosen after this, and their homotopies last. The
tests for regularity use the open balls already restricted by the size bounds
in the proof of that lemma. These last choices leave the full chord sets and
both ordinary operators at a shared stage unchanged. In particular, different
edge replacements may use different transverse heights while the ordinary data
at a shared stage stay the same.
\end{proof}

\Needspace{8\baselineskip}
\section{The edge factor}\label{sec:edge}

This section treats the factor of the ambient product that belongs to one
edge of the graph. We first compute the disc weights of a product of
equators and of the antidiagonal. We then construct a Lagrangian cobordism
that replaces a torus factor by an antidiagonal, starting from the trace of
a surgery of two curves on a surface. Finally, we apply \Cref{prop:cone} to
this cobordism and deduce that the kernel-image condition
\eqref{eq:kernel-image} passes from the antidiagonal stage to the torus
stage (\Cref{lem:edge-triangle}). Throughout, $\mathcal E\subset S^2$
denotes the equator.

\subsection{Torus weights and the antidiagonal}\label{subsec:torus-weights}

The disc weights on a product of equators are determined by the Maslov
indices of the coordinate projections of a disc. The following lemma defines
these weights and records the degrees of the discs of Maslov index two.

\Needspace{5\baselineskip}
\begin{lemma}[Torus weights]\label{lem:torus-potential}
Let $T=\mathcal E^N\subset(S^2)^N$ and choose $\lambda_i\in K^\times$ for
$1\leq i\leq N$. For a relative disc $B=(B_i)$ put $\mu_i(B)=\mu(B_i)$, where
the latter is the Maslov index for the equator in the $i$th sphere.
Each $\mu_i(B)$ is even, $T$ is monotone, and
\[
 \delta_T(B)=\prod_i\lambda_i^{\mu_i(B)/2}
\]
is a disc weight with sphere values $q_i=\lambda_i^2$ and weight
$\lambda_i$ on either hemisphere in factor $i$. If $B$ is a disc of Maslov
index two that is holomorphic for the round product structure, then
$(\mu_i(B)/2)_i$ is a coordinate vector.
\end{lemma}

\begin{proof}
We compare all the homomorphisms in the statement on generators of the
relative homology group, and then classify the holomorphic discs of Maslov
index two.

The boundaries of the coordinate upper hemispheres generate
$H_1(T;\mathbb Z)$, and the factor spheres generate
$H_2((S^2)^N;\mathbb Z)$. By the exact sequence of the pair, these
hemisphere and sphere classes together generate
$H_2((S^2)^N,T;\mathbb Z)$.
In a product complex chart containing a hemisphere, the tangent
boundary basis is constant in the inactive factors and makes
one positive turn in the active factor, so its squared determinant
has degree two. A coordinate hemisphere consequently has area
$2\pi$ and coordinate Maslov index two, while a factor sphere has
area $4\pi$ and coordinate Maslov index four. Comparing these
values on the generators proves that every $\mu_i$ is even, that
$\mu=\sum_i\mu_i$, and that $\omega=\pi\mu$. In particular, $T$ is monotone.

The character $\delta_T$ also has a homological description.
Let $p_-,p_+$ be the two poles. The maps of pairs
\[
 ((S^2)^N,T)\longrightarrow
 (S^2\times S^2,(S^2\times S^2)\setminus\Delta),
 \qquad u\longmapsto(p_\pm,u_i),
\]
are defined because the points of the equator avoid the poles. We compose them
with the relative intersection degree with the diagonal $\Delta$ and obtain
homomorphisms $I_{i,-}$ and $I_{i,+}$. Each hemisphere in factor $i$ meets its
corresponding pole once and avoids the other, while a positive factor sphere
has degree one at each pole. Comparison on the relative generators above gives
\[
 I_{i,-}+I_{i,+}=\mu_i/2.
\]
Thus $\delta_T$ is a character of relative integral homology
and has the stated sphere and hemisphere values.

For the round product structure, a holomorphic disc of Maslov index two has
exactly one nonconstant coordinate. In that coordinate it parametrizes
one of the two hemispheres biholomorphically, and the remaining
coordinates are constant. This is the product-equator case of the index
formula and the classification of discs in
\citep[Theorems~5.1 and~5.2]{CO06}. It also follows by
reflecting each coordinate across the equator: the Maslov index of a
coordinate is twice the degree of the resulting holomorphic sphere, so the
nonnegative coordinate degrees sum to one. In either description the vector
$(\mu_i(B)/2)_i$ has one entry equal to one and all others equal to zero.
\end{proof}

We now turn to the factor of a single edge. Take $X_e=S^2\times S^2$, with
equal weights $q=\lambda^2$ on its two sphere classes, and let
\[
 A=\{(a,-a):a\in S^2\},\qquad T^e_\lambda=(\mathcal E\times\mathcal E,\lambda),
\]
where the second notation assigns weight $\lambda$ to all four
hemisphere classes. By \Cref{lem:torus-potential}, $T^e_\lambda$ is a weighted
Lagrangian with the prescribed sphere values. The next lemma shows that the
antidiagonal carries exactly one disc weight with these sphere values, and
that the equality of the two sphere weights is what makes it well defined.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:edge}
The antidiagonal $A$ is a monotone Lagrangian sphere with minimal
Maslov number four. It has a unique disc weight whose value on both sphere
classes of $X_e$ is $q$.
\end{lemma}

\begin{proof}
The antipodal map negates the sphere area form, so its graph $A$ is
Lagrangian. The remaining claims follow by closing discs to spheres. Given a
disc $B$ with boundary on $A\cong S^2$, fill that
boundary inside $A$ and attach the filling with opposite orientation.
The resulting sphere $S$, with components $S_1$ and $S_2$ in the two factors,
satisfies
\[
 \omega(B)=\omega(S),\qquad \mu(B)=\mu(S)
             =4\bigl(\deg S_1+\deg S_2\bigr).
\]
Thus $A$ is monotone and all its Maslov indices are divisible by four; in
particular, it has no Maslov-two discs. The value four is attained by a
positive factor sphere through a point of $A$, regarded as a disc whose whole
boundary is mapped to that point. The minimal Maslov number is therefore four.

Define $\delta_A(B)=\chi(S)$. Two fillings differ by a sphere
in $A$, whose two component degrees are $(d,-d)$ for some integer $d$. Since
the two sphere weights are equal, this sphere has weight $q^dq^{-d}=1$, and
the definition is independent of the filling. It is the
unique disc weight with the prescribed sphere values, since every
relative disc can be capped in $A$.
\end{proof}

\subsection{The trace of curve surgery}\label{subsec:trace}

The cobordism for an edge is built from a cobordism between curves on a
surface, which this subsection constructs in explicit coordinates. We begin
with the functions that describe the smoothing of a crossing.

Let $\vartheta:\mathbb R\to[0,1]$ be a standard smooth step, equal to
zero for $t\leq0$, to one for $t\geq1$, strictly between these values
for $0<t<1$, and satisfying
\[
 \vartheta(1-t)=1-\vartheta(t).
\]
For example, if $a(t)=e^{-1/t}$ for $t>0$ and $a(t)=0$ otherwise, we may take
$\vartheta(t)=a(t)/(a(t)+a(1-t))$.
Define
\[
 \begin{aligned}
 g_0(t)&=\vartheta(t)-\vartheta(-t),\\
 F_0(t)&=\tfrac12+\int_0^t g_0(u)\,du,
 &\widehat F_0(t)&=\int_0^t F_0(u)\,du.
 \end{aligned}
\]
The reflection identity gives $\int_0^1\vartheta=1/2$.
The slope $g_0$ is smooth and odd, is nonnegative for $t\geq0$,
and equals $1$ for $t\geq1$. Hence $F_0$ is smooth and even,
$F_0\geq1/2$, and $F_0(t)=|t|$ for $|t|\geq1$.
For $0\leq t\leq1$ we have
\[
 F_0(t)-t=\int_t^1(1-\vartheta(u))\,du\geq0,
\]
and evenness gives $F_0\geq|t|$ everywhere. Moreover $|F_0'|\leq1$, with
strict inequality for $|t|<1$. The primitive $\widehat F_0$ is smooth
and odd, with $\widehat F_0(0)=0$.

For $R>0$ we rescale these functions to
\[
 F(t)=R F_0(t/R),\qquad \widehat F(t)=R^2\widehat F_0(t/R).
\]
Then $\widehat F'=F$, $\widehat F(0)=0$, and
\begin{equation}\label{eq:profile-bounds}
 \begin{gathered}
 F(t)\geq R/2>0,\qquad F(t)\geq|t|,\qquad |F'(t)|\leq1,\\
 F(t)=|t|\ (|t|\geq R),\qquad |F'(t)|<1\ (|t|<R).
 \end{gathered}
\end{equation}
Let
\begin{equation}\label{eq:smoothing-arc}
 \nu=\frac{-1+i}{\sqrt2},\qquad h(t)=\nu\bigl(F(t)-it\bigr).
\end{equation}
The curve $h$ runs from the negative real axis to the positive imaginary
axis, with both real and imaginary parts strictly increasing in its
curved part $|t|<R$. Since $h(t)$ lies on a coordinate axis at distance
$\sqrt2\,|t|$ from the origin when $|t|\geq R$, the union $h\cup(-h)$
coincides with the union of the two axes outside the disc of radius $\sqrt2R$.
It is therefore a smoothing of their crossing.

The trace of Lagrangian surgery of Biran and Cornea
\citep[Section~6.1]{BC13} realizes such a smoothing by a Lagrangian cobordism.
For two curves on a surface we need it in an explicit form, which gives the
ends of the cobordism and its product structure away from the crossing; in
\Cref{subsec:edge-triangle} these are used to lift the cobordism to
$\CC\times X_e$ and to complete the lift at the poles. The next lemma
provides this explicit form.

\Needspace{5\baselineskip}
\begin{lemma}[The Lagrangian trace of curve surgery]\label{lem:elementary-curve-trace}
Let $(\mathcal S,\omega_{\mathcal S})$ be a symplectic surface and let
$\alpha_{-1},\alpha_{1}\subset\mathcal S$ be properly embedded curves that meet
in a single point. Suppose that $w=x+iy$ is a coordinate on an open
neighborhood $\mathcal U$ of this point, with value $0$ there, such that
$\omega_{\mathcal S}=dx\wedge dy$ on $\mathcal U$ and such that
$\alpha_{-1}\cap\mathcal U$ and $\alpha_{1}\cap\mathcal U$ are given by $y=0$
and $x=0$, respectively. Let $R>0$ be so small that $w(\mathcal U)$ contains
the closed disc $\{|w|\leq3R\}$, and let $\alpha^R\subset\mathcal S$ be the
(possibly disconnected) curve obtained from $\alpha_{-1}\cup\alpha_{1}$ by replacing its part in
$\{|w|\leq3R\}$ by the part of $h\cup(-h)$ in this disc, where $h$ is the
curve \eqref{eq:smoothing-arc}. Then there are proper smooth embeddings
$\Gamma_{-1},\Gamma_1:\mathbb R\to\CC$ and an embedded Lagrangian
submanifold
\[
 W:\alpha^R\leadsto(\alpha_{-1},\alpha_{1}),\qquad
 W\subset(\CC\times\mathcal S,\ \omega_{\CC}\oplus\omega_{\mathcal S}),
\]
with the following properties.
\begin{enumerate}
\item[(i)] The arcs satisfy $\Re(\overline\nu\,\Gamma_\kappa(q))=q$ for all
$q\in\mathbb R$ and $\kappa\in\{1,-1\}$, and $\Gamma_1(q)=\Gamma_{-1}(q)$ for
$q<R/32$. For $q<-5R$ they trace a horizontal ray pointing to the right at
height $-2\sqrt2R$. For $q>5R$ the arcs $\Gamma_{-1}$ and $\Gamma_1$ trace
horizontal rays pointing to the left at heights $0$ and $4\sqrt2R$,
respectively.
\item[(ii)] The part of $W$ over $\{z\in\CC:\Re(\overline\nu z)<R/32\}$ is
$\Gamma_1((-\infty,R/32))\times\alpha^R$, and the part over
$\{z\in\CC:\Re(\overline\nu z)>2R\}$ is the disjoint union of
$\Gamma_{-1}((2R,\infty))\times\alpha_{-1}$ and
$\Gamma_{1}((2R,\infty))\times\alpha_{1}$. These are the three
cylindrical products in the planar direction.
\item[(iii)] Outside the chart $W$ is a product: its part in
$\CC\times(\mathcal S\setminus\mathcal U)$ is the union of the sets
$\Gamma_\kappa(\mathbb R)\times(\alpha_\kappa\setminus\mathcal U)$ for
$\kappa\in\{1,-1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first construct a local model of the trace in
$\mathbb C_z\times\mathbb C_w$ and glue it to the exterior products at the
end. The local construction starts from a round Lagrangian handle, whose
boundary consists of the two smoothed curves $h$ and $-h$ over $z=0$. In symplectic
coordinates adapted to these curves a collar of the boundary is the graph of
an exact one-form. We use its primitive to flatten the collar into a product
and to extend it over two half-planes, which form the outgoing part. On the
four arms along the coordinate axes the result is a product with planar arcs,
and we bend these arcs until their ends are horizontal. A single
parametrization of the completed surface then shows that it is properly
embedded.

\emph{The round handle.}
In $\mathbb C_z\times\mathbb C_w$ take
\[
 (z,w)=\bigl(h(\tau)\cos\theta,h(\tau)\sin\theta\bigr),
 \qquad -\pi/2\le\theta\le\pi/2.
\]
For a global parametrization we allow $c=(r,s)$ to range over the
whole unit circle and write
\[
 \iota(\tau,c)=\bigl(rh(\tau),sh(\tau)\bigr).
\]
The handle above is the restriction of $\iota$ to $r\geq0$. To see that
$\iota$ is an embedding, put
$Z=\overline\nu z$, $Z'=\overline\nu w$, and
\[
 X=(\Re Z,\Re Z'),\qquad Y=(\Im Z,\Im Z'),\qquad \rho=|X|.
\]
On the image we have $\rho=F(\tau)>0$, and the inverse is
\[
 \tau=-\frac{\langle X,Y\rangle}{\rho},\qquad c=\frac{X}{\rho}.
\]
This inverse is smooth wherever $\rho>0$, so $\iota$ is a smooth embedding.
The two tangent directions $\partial_\tau$ and $\partial_\theta$ are Hermitian
orthogonal, since
\[
 \overline{h'}h
   \bigl(-\cos\theta\sin\theta+\sin\theta\cos\theta\bigr)=0,
\]
and the image is therefore Lagrangian. The restriction to the semicircle
$r\geq0$ has boundary $\{z=0\}\times(h\cup(-h))$, and its other ends are
products with the two coordinate axes.

\emph{Area-preserving coordinates near the outgoing curves.}
The two outgoing curve components are indexed by
$\sigma\in\{1,-1\}$. For each of them we use one global map from the
cotangent coordinates to $\mathbb C^2$:
\begin{equation}\label{eq:graph-trace-area-chart}
 \begin{aligned}
 \mathcal A_\sigma\bigl((q,t),p\,dq+\eta\,dt\bigr)
   &=\bigl(\nu(q+ip),\Psi_\sigma(t,\eta)\bigr),\\
 \Psi_\sigma(t,\eta)
   &=\nu\bigl(\sigma F(t)+\eta-it\bigr).
 \end{aligned}
\end{equation}
Its inverse is given by
\[
 \begin{gathered}
 q=\Re(\overline\nu z),\qquad p=\Im(\overline\nu z),\\
 t=-\Im(\overline\nu w),\qquad
 \eta=\Re(\overline\nu w)-\sigma F(t).
 \end{gathered}
\]
Thus $\mathcal A_\sigma$ is a global smooth diffeomorphism for
any smooth $F$. Since $|\nu|=1$, its pullback of the product
area form is
\[
 \mathcal A_\sigma^*(\omega_{\mathbb C}\oplus\omega_{\mathbb C})
   =dq\wedge dp+d(\sigma F(t)+\eta)\wedge d(-t)
   =dq\wedge dp+dt\wedge d\eta,
\]
because the derivative of $F$ cancels. The images of the zero section
$\eta=0$ under $\Psi_1$ and $\Psi_{-1}$ are $h$ and $-h$. Set $m=R/2$. Since
$F\geq m>0$, the bands $|\eta|<m/2$ around these two curves are disjoint.

\emph{The collar as a graph.}
We show that near each outgoing boundary component the handle is a graph over
the coordinates $(q,t)$. Write $z=\nu(q+ip)$. Near the boundary component
indexed by $\sigma$, put $r=\cos\theta$ and $S=\sqrt{1-r^2}$. In the
coordinates \eqref{eq:graph-trace-area-chart} the handle is given by
\begin{equation}\label{eq:graph-trace-collar}
 q=rF(\tau),\quad p=-r\tau,\quad
 t=\sigma S\tau,\quad
 \eta=\sigma S F(\tau)-\sigma F(t).
\end{equation}
Fix $q$ with $|q|<m/2$ and substitute $r=q/F(\tau)$, so that $r^2<1/4$.
The base projection satisfies
\[
 S\frac{\partial(\sigma t)}{\partial\tau}
   =1-r^2+r^2\frac{\tau F'(\tau)}{F(\tau)}
   \geq1-2r^2>\tfrac12,
\]
where the first inequality holds because $F\geq|\tau|$ and $|F'|\leq1$ imply
$\tau F'(\tau)/F(\tau)\geq-1$. Thus $\sigma t$ is strictly
increasing in $\tau$. Since $S\geq1/2$,
it tends to $\pm\infty$ at the two ends of the $\tau$-axis.
By the intermediate value theorem there is a unique inverse for every
$(q,t)$ in the collar. The parametrized implicit function theorem
gives local smooth inverses, and uniqueness identifies all of them
with this global inverse. Hence the collar is a smooth graph
over $(q,t)$ in the area coordinates
$dq\wedge dp+dt\wedge d\eta$.

\emph{The primitive of the collar.}
With $t$ as in \eqref{eq:graph-trace-collar}, set
\begin{equation}\label{eq:graph-trace-primitive}
 \Phi(r,\tau)=\widehat F(\tau)-r^2\tau F(\tau)-\sigma\widehat F(t).
\end{equation}
Differentiation, using $S^2=1-r^2$, gives
\[
 d\Phi=p\,dq+\eta\,dt.
\]
Let $f(q,t)$ be this function in the graph coordinates; the collar is then the
graph of $df$. At $q=0$ we have $t=\sigma\tau$, so the oddness of $\widehat F$
gives $f(0,t)=0$.

\emph{Flattening the collar.}
We deform the collar into a product within the two disjoint graph bands.
Put
\[
 \begin{gathered}
 b(q)=\vartheta\!\left(\frac{256q^2-R^2}{3R^2}\right),
 \\[2pt]
 f_v(q,t)=\bigl(1-v+v b(q)\bigr)f(q,t),
 \quad 0\leq v\leq1.
 \end{gathered}
\]
The cutoff $b$ vanishes for $|q|\leq R/16$ and equals one for $|q|\geq R/8$.
The deformed collar is parametrized by
\[
 j_{\sigma,v}(q,t)
   =\mathcal A_\sigma\bigl((q,t),df_v(q,t)\bigr),
 \qquad |q|<R/4.
\]
This map is jointly smooth in $(v,q,t)$. Applying $\mathcal A_\sigma^{-1}$ and
projecting to the base is a left inverse, so $j_{\sigma,v}$ is an embedding
and its derivative is injective. The graph of $df_v$ is isotropic
by symmetry of the Hessian, and $\mathcal A_\sigma$ preserves the
area forms. As its real dimension is two, the image of $j_{\sigma,v}$ is
Lagrangian in $\mathbb C^2$.

The multiplier $1-v+vb(q)$ lies in $[0,1]$. At $v=0$, substituting
\eqref{eq:graph-trace-collar} into $\mathcal A_\sigma$ gives
\[
 j_{\sigma,0}(q,t)=\bigl(rh(\tau),\sigma S h(\tau)\bigr),
\]
which is the round handle. The same equality holds throughout
the open overlap $R/8<|q|<R/4$ for every $v$, since $b=1$ there. At $v=1$ the
inner collar is the product
\[
 j_{\sigma,1}(q,t)
   =\bigl(\nu q,\nu(\sigma F(t)-it)\bigr),
 \qquad |q|<R/16.
\]

It remains to check that the deformation stays in the graph bands.
Since the cutoff depends only on $q$, the transverse coordinate of the
deformed collar is
\[
 \eta_v=\partial_t f_v
       =\bigl(1-v+v b(q)\bigr)\eta.
\]
The original coordinate satisfies
\[
 |\eta|\leq(1-S)\bigl(F(\tau)+|\tau|\bigr)
       \leq\frac{2q^2}{m}.
\]
Here the first inequality uses $|F'|\leq1$, and the second uses
$1-S\leq r^2$, $|\tau|\leq F(\tau)$, $q=rF(\tau)$ and $F\geq m$.
Consequently $|\eta_v|<m/2$ throughout $|q|<m/2$, and
the entire deformation stays in the two disjoint graph bands.

\emph{The flattened handle.}
We now perform both replacements, for $\sigma=1$ and $\sigma=-1$, by one map
on the source of $\iota$. For $c=(r,s)\in S^1$ set
\[
 q=rF(\tau),\qquad t=s\tau,
\]
and define
\[
 \iota_v(\tau,c)=
 \begin{cases}
 j_{\sigma,v}(q,t),& |q|<R/6,\quad \sigma=\operatorname{sgn}(s),\\
 \iota(\tau,c),& |q|\geq R/6.
 \end{cases}
\]
When $|q|<R/6$, we have $|r|<1/2$ and hence $s\ne0$, so $\sigma$ is defined.
The switching locus $|q|=R/6$ lies inside the unchanged overlap
$R/8<|q|<R/4$. The formulas therefore define a jointly smooth
family with $\iota_0=\iota$, and each member is Lagrangian.

To prove that $\iota_v$ is injective, we observe that both pieces retain the
same ambient coordinates:
\[
 \bigl(\Re(\overline\nu z),-\Im(\overline\nu w)\bigr)=(q,t).
\]
The coordinate $q$ distinguishes the modified region from its complement. Within
the modified region, the sign of $\Re(\overline\nu w)$ is $\sigma$, since
$F(t)\geq R/2$ and $|\eta_v|<R/4$. The sign and the base coordinates
then recover the source point through the inverse of the collar projection.
Consequently every $\iota_v$ is injective. Its differential is
injective in each collar and on the unchanged part, so it is an
immersion.

Properness follows from an estimate on the base map
$(\tau,c)\mapsto(q,t)$, which is independent of $v$:
\[
 |\tau|\leq (|r|+|s|)|\tau|
       \leq |r|F(\tau)+|s\tau|=|q|+|t|.
\]
Here $|r|+|s|\geq1$ because $r^2+s^2=1$. By compactness of the circle,
$\iota_v$ is proper, uniformly for $v$ in a compact
interval. In particular, its restriction to $r\geq0$ gives a proper
embedded deformation of the original handle.

\emph{Extension over the outgoing half-planes.}
The flattened collar extends beyond the boundary $q=0$ because its primitive
extends by zero. For $q<R/4$, put
\[
 \widehat f_\sigma(q,t)=
 \begin{cases}
 0,&q<R/32,\\
 f_1(q,t),&q\geq R/32.
 \end{cases}
\]
Since $f_1=0$ on $|q|<R/16$, this function is smooth.
Its graph in the coordinates $\mathcal A_\sigma$ is an embedded
Lagrangian over the entire half-plane $q<R/4$. It agrees with the
flattened handle on the positive overlap and is the product
\[
 (q,t)\longmapsto
 \bigl(\nu q,\nu(\sigma F(t)-it)\bigr)
 \qquad(q<R/32).
\]
The base coordinates give a continuous left inverse and
prove properness relative to the ambient half-space $q<R/4$.
The two graph bands remain disjoint. The two graphs therefore extend the
semicircle trace across both outgoing boundary components.

\emph{The product structure on the four arms.}
We next show that for $|t|>R$ the trace is a product, with one planar arc for
each coordinate axis. Let $|t|>R$, write $\varepsilon=\operatorname{sgn}(t)$,
and put $\kappa=\sigma\varepsilon$. Since
$t=\sigma\sqrt{1-r^2}\,\tau$, we have
$|\tau|\geq|t|>R$ and $\operatorname{sgn}(\tau)=\kappa$.
Consequently \eqref{eq:graph-trace-collar} gives
\[
 p=-\kappa q,\qquad \eta=0.
\]
The normalization $f(0,t)=0$ now determines the primitive:
\begin{equation}\label{eq:straight-tail-primitive}
 f(q,t)=-\frac{\kappa q^2}{2},\qquad
 f_v(q,t)=-\frac{\kappa}{2}
               \bigl(1-v+v b(q)\bigr)q^2.
\end{equation}
The first identity follows by integrating
$\partial_q f=-\kappa q$ from $0$ to $q$, and the second is the
definition of $f_v$.

Define a smooth function on the whole real axis by
\[
 \beta(q)=
 \begin{cases}
 0,&q<R/32,\\
 b(q)q^2/2,&q\geq R/32,
 \end{cases}
\]
with the cutoff $b$ introduced above, and set
\begin{equation}\label{eq:incoming-planar-arcs}
 \gamma_\kappa(q)=\nu\bigl(q-i\kappa\beta'(q)\bigr),
 \qquad \kappa\in\{1,-1\}.
\end{equation}
The function $\beta$ is smooth at the splice because $b=0$ on
$|q|<R/16$. The identity
$\Re(\overline\nu\gamma_\kappa(q))=q$ shows that
$\gamma_\kappa$ is a proper smooth embedding. Its two ends are
\[
 \gamma_\kappa(q)=\nu q\quad(q<R/32),\qquad
 \gamma_\kappa(q)=\nu(1-i\kappa)q\quad(q>R/8).
\]
Equation~\eqref{eq:straight-tail-primitive} gives the
product formula
\begin{equation}\label{eq:straight-tail-product}
 \mathcal A_\sigma\bigl((q,t),d\widehat f_\sigma(q,t)\bigr)
  =\bigl(\gamma_{\sigma\varepsilon}(q),
          \nu(\sigma|t|-it)\bigr),
 \qquad \varepsilon t>R.
\end{equation}
On the unchanged outer handle, the same formula follows
from $F(\tau)=|\tau|$. The two tails belonging to a fixed
original coordinate axis have the same value of
$\kappa=\sigma\varepsilon$. Thus their planar factors agree,
including their parametrizations.

\emph{Planar arcs with horizontal ends.}
The arcs $\gamma_\kappa$ have straight ends in three directions. We now bend
these ends until they are horizontal, by means of two scalar functions. Put
\[
 \ell(x)=\frac{F(x)+x}{2},\qquad
 y_\kappa(q)=-\kappa\beta'(q)-\ell(-q-4R)
                      +(\kappa+1)\ell(q-4R),
\]
and define the completed planar arcs by
\begin{equation}\label{eq:horizontal-planar-arcs}
 \Gamma_\kappa(q)=\nu\bigl(q+iy_\kappa(q)\bigr).
\end{equation}
The function $\ell$ is smooth, vanishes on $(-\infty,-R]$, and satisfies
$\ell(x)=x$ on $[R,\infty)$. Hence $\Gamma_\kappa=\gamma_\kappa$ for
$|q|\leq3R$, and the two completed arcs still agree for $q<R/32$.
The identity $\Re(\overline\nu\Gamma_\kappa(q))=q$ again proves
that each of them is a proper smooth embedding.

The modification keeps the two incoming arcs disjoint. Since
$F(0)=R/2$ and $|F'|\leq1$, we have
$F(x)\leq|x|+R/2$. Consequently
\[
 \ell(q-4R)\leq\max\{q-4R,0\}+R/4<q\qquad(q>3R),
\]
so $y_1(q)<y_{-1}(q)$ throughout the incoming modifications, which take place
where $q>3R$. The coordinate $q$ separates them from the outgoing modification,
where $q<-3R$. The end formulas are
\[
 \Gamma_\kappa(q)=
 \begin{cases}
 -\sqrt2(q+2R)-2\sqrt2 R i,&q<-5R,\\
 -\sqrt2\bigl(q-2R(\kappa+1)\bigr)
       +2\sqrt2 R(\kappa+1)i,&q>5R.
 \end{cases}
\]
Thus the outgoing ray points to the right at height $-2\sqrt2 R$,
and the incoming rays point to the left at heights $0$ for $\kappa=-1$ and
$4\sqrt2 R$ for $\kappa=1$. The incoming arc with $\kappa=-1$ was already
horizontal. This proves (i).

\emph{Completion of the outgoing graphs.}
We realize the bending of the outgoing end by adding a function of the base
coordinate $q$ to the primitive. Define
\[
 \phi(q)=\frac12\left(\widehat F(-q-4R)+\frac{(-q-4R)^2}{2}\right),
 \qquad \widetilde f_\sigma(q,t)=\widehat f_\sigma(q,t)+\phi(q).
\]
Since $\phi'(q)=-\ell(-q-4R)$, the graph of $d\widetilde f_\sigma$ agrees with
the graph of $d\widehat f_\sigma$ for $q\geq-3R$. Its $w$ coordinate is
unchanged, so the two graph bands remain disjoint. On $q<R/32$ it is
\[
 (q,t)\longmapsto
 \bigl(\Gamma_\kappa(q),\nu(\sigma F(t)-it)\bigr),
\]
independently of $\kappa$. On $\varepsilon t>R$, its product
formula is \eqref{eq:straight-tail-product} with
$\gamma_{\sigma\varepsilon}$ replaced by
$\Gamma_{\sigma\varepsilon}$. Its base coordinates
still prove properness relative to $q<R/4$.

\emph{Completion of the incoming ends.}
The incoming bending can also be made on the source of $\iota$.
For $q=rF(\tau)$ and $t=s\tau$, set
\[
 \widetilde\iota(\tau,c)=
 \begin{cases}
  \bigl(\Gamma_\kappa(q),\nu(\kappa t-it)\bigr),
       &q>2R,\quad\kappa=\operatorname{sgn}(\tau),\\
  \iota_1(\tau,c),&q\leq2R.
 \end{cases}
\]
The sign $\kappa$ is well defined: the inequalities $q\leq F(\tau)$ and
$F(\tau)\leq|\tau|+R/2$ show that $q>3R/2$ implies
$|\tau|>R$. On $3R/2<q<3R$, the original handle is already the
product with $\gamma_\kappa$, and
$\Gamma_\kappa=\gamma_\kappa$. The two formulas therefore agree
on an open neighborhood of the switching locus $q=2R$ and define one
smooth Lagrangian map. On the modified ends, the base coordinates
and the disjoint planar arcs recover $\kappa$ and then the original
source point. Indeed, for $q>2R$ and $t\in\R$ the inverse is
$\tau=\kappa\sqrt{q^2+t^2}$, $r=q/|\tau|$, $s=t/\tau$. They also show that the differential is injective,
by the corresponding product factorization of the original
handle. Properness follows from the estimate
$|\tau|\leq|q|+|t|$ on the base map, as for $\iota_v$.
Thus $\widetilde\iota$ is a proper Lagrangian embedding and agrees
with $\iota_1$ wherever $q\leq3R$.

\emph{One parametrization of the completed local trace.}
We now combine the incoming half of $\widetilde\iota$ with the two outgoing
graphs in a map defined on one open surface. Write
\[
 \ell_0(x)=\frac{F_0(x)+x}{2},\qquad
 \psi(r)=r-\frac{\ell_0(-4r-2)}{1+r}\quad(r>-1).
\]
Since $\ell_0\geq0$ and $0\leq \ell_0'\leq1$, the function $\psi$
is smooth, $\psi'\geq1$, and $\psi(r)\leq r$.
Moreover, $\psi(r)=r$ for $r\geq-1/4$, whereas
$\psi(r)\to-\infty$ as $r\downarrow-1$.
Let
\[
 D=\{(\tau,c)\in\mathbb R\times S^1:c=(r,s),\ r>-1\},
 \qquad q_*=F(\tau)\psi(r),\quad t=s\tau,
\]
and denote the completed outgoing graph by
\[
 \mathcal G_\sigma(q,t)
 =\mathcal A_\sigma\bigl((q,t),d\widetilde f_\sigma(q,t)\bigr).
\]
Define $\widehat\iota:D\to\CC^2$ by
\[
 \widehat\iota(\tau,c)=
 \begin{cases}
  \widetilde\iota(\tau,c),&r\geq0,\\
  \mathcal G_{\operatorname{sgn}(s)}(q_*,t),&r<0.
 \end{cases}
\]
For $r<0$ one has $s\ne0$ and $q_*<0$, so this formula is
well defined. Near either line $r=0$, one has $q_*=rF(\tau)$, and
for $|rF(\tau)|<R/32$ both expressions are equal to
\[
 \bigl(\nu rF(\tau),\nu(\operatorname{sgn}(s)F(s\tau)-is\tau)\bigr).
\]
Thus they agree on an open neighborhood of each attaching line, and
$\widehat\iota$ is smooth.

We claim that each of the two components of $\{(\tau,c)\in D:r<0\}$
parametrizes the entire outgoing half-plane.
Fix $t$ and put $S(r)=\sqrt{1-r^2}$. By evenness of $F$,
the first coordinate on either branch reduces to
\[
 q_t(r)=\psi(r)F\!\left(\frac{t}{S(r)}\right),\qquad -1<r<0.
\]
Writing $u=t/S(r)$, we obtain
\[
 q_t'(r)=F(u)\psi'(r)
       +\frac{uF'(u)\,r\psi(r)}{1-r^2}>0,
\]
because $uF'(u)\geq0$, $r\psi(r)>0$, and $F(u)>0$.
Also $q_t(r)\to-\infty$ as $r\to-1$ and $q_t(r)\to0$ as $r\to0$.
Consequently $(\tau,r)\mapsto(q_*,t)$ is a diffeomorphism
from each negative semicircle branch onto $\{q<0\}$, which proves the claim.
The map $\widehat\iota$ is therefore a smooth Lagrangian immersion.

It remains to prove that $\widehat\iota$ is injective and proper.
For $\widehat\iota(\tau,c)=(z,w)$, the coordinates are
\[
 q_*=\Re(\overline\nu z),\qquad
 t=-\Im(\overline\nu w).
\]
The sign of the coordinate $q_*$ separates the incoming
half from the outgoing charts, and the disjoint graph bands distinguish
the two outgoing branches. On each outgoing branch the coordinates $(q_*,t)$
determine the source point by the diffeomorphism above, and on the incoming
half $\widetilde\iota$ is injective. This proves global injectivity.
Finally,
\[
 \tau^2\leq q_*^2+t^2,
\]
since $F(\tau)\geq|\tau|$ and $|\psi(r)|\geq|r|$.
Bounded coordinates thus bound $\tau$, and the lower bound
$F\geq R/2$ keeps $r$ away from $-1$. Together with the compactness of $S^1$
this proves properness. Hence $\widehat\iota:D\to\mathbb C^2$ is a
proper Lagrangian embedding whose image consists of the incoming
semicircle trace and the two outgoing half-planes $q<0$.

\emph{Gluing to the exterior products.}
The formulas for the completed outgoing graphs and for $\widetilde\iota$ show
that, where $|t|>R$, the local trace is the product of the planar arc
$\Gamma_\kappa$ with an arm of a coordinate axis: the real axis for
$\kappa=-1$ and the imaginary axis for $\kappa=1$. The local formulas also
give the bound
\begin{equation}\label{eq:local-trace-transverse-bound}
 |\operatorname{pr}_{\mathbb C_w}\widehat\iota(\tau,c)|
 \leq 2|s\tau|+R.
\end{equation}
Indeed, on the unchanged handle this follows from
$F(\tau)\leq|\tau|+R/2$, and in an outgoing graph it follows from
$F(t)\leq|t|+R/2$ and $|\eta|<R/4$, while the horizontal completions leave
the $w$ coordinate unchanged. The remaining part $|t|\leq R$ of the local
trace therefore lies in $\{|w|\leq3R\}$, and hence in the given chart.
On the exterior overlaps, the local trace thus has the planar factor
$\Gamma_\kappa$ with the same parameter $q$ as the product
$\Gamma_\kappa\times\alpha_\kappa$. We restrict it to
$\CC\times w(\mathcal U)$, extend it by the products of $\Gamma_\kappa$ with
the part of the original curve $\alpha_\kappa$ outside $\{|w|\leq3R\}$, and
call the result $W$, which gives (iii). The equal formulas
give smooth Lagrangian charts across these overlaps, and the separated graph
bands and the same base coordinates preserve embeddedness.

On $q<R/32$ the local trace is the product of the common arc
$\Gamma_1=\Gamma_{-1}$ with the curves $\nu(\sigma F(t)-it)$, that is, with
$h\cup(-h)$. On $q>2R$ it is the product of $\Gamma_\kappa$ with the axis
belonging to $\kappa$, by the definition of $\widetilde\iota$. Together with
the exterior products this gives (ii), and the end formulas for
$\Gamma_\kappa$ give the three cylindrical ends.
\end{proof}

\subsection{Replacing one torus factor}\label{subsec:edge-triangle}

We now compare two boundary conditions that differ in a single edge
factor $X_e=S^2\times S^2$: the antidiagonal $A$ and the weighted torus
$T^e_\lambda=(\mathcal E\times\mathcal E,\lambda)$ of
\Cref{subsec:torus-weights}. The comparison is made by a Lagrangian
cobordism in $\CC\times X_e$ whose
outgoing end is a Hamiltonian image $A''$ of $A$ and whose incoming ends
are $T=\mathcal E\times\mathcal E$ and $A$. The product of this cobordism
with the unchanged factors satisfies the hypotheses of \Cref{prop:cone},
and two of its three ends carry the operator of the $A$-stage up to a
Hamiltonian change of variables. The lemma of this subsection states the
result: the kernel-image condition \eqref{eq:kernel-image} passes from the
stage with $A$ in the factor $X_e$ to the stage with $T^e_\lambda$ in that
factor.

\Needspace{5\baselineskip}
\begin{lemma}[Replacing one torus factor]\label{lem:edge-triangle}
Let $M=X_e\times M'$, where $M'$ is a finite product of round spheres of
area $4\pi$, and let $\lambda\in K^\times$. Fix a sphere character $\chi$
on $M$ whose value on each of the two sphere classes of $X_e$ is
$\lambda^2$. Let $Y'\subset M'$ be a product of equators and
antidiagonals, and let $P\subset M$ be a product of triangle Lagrangians,
where the sphere factors of $M$ may be grouped differently for $P$ and for
$Y'$. Equip these Lagrangians with the round product structures and with
disc weights that take the values prescribed by $\chi$ on sphere classes. Give $A\times Y'$
the product of the disc weight of $A$ from \Cref{lem:edge} with the weight
of $Y'$, and give $T^e_\lambda\times Y'$ the product of the disc weight
with value $\lambda$ on all four hemisphere classes with the same weight
of $Y'$. Let $d_A$ and $d_T$ be the strip-counting operators of regular
strip data on the pairs
\[
 (P,A\times Y')\qquad\text{and}\qquad(P,T^e_\lambda\times Y'),
\]
respectively. Then
\[
 \ker d_A\subseteq\im d_A
 \quad\Longrightarrow\quad
 \ker d_T\subseteq\im d_T.
\]
\end{lemma}

\begin{proof}
We first describe the level set $h_1+h_2=0$ in
$X_e$, with two points removed, as a circle bundle over an annulus, in which $A$ and $T$ lie over an
arc and a circle that meet once. We then lift the trace of the surgery of
these two curves, given by \Cref{lem:elementary-curve-trace}, to a
cobordism $V_e$ in $\CC\times X_e$ and complete it at the poles. The third
step shows that the outgoing end $A''$ of $V_e$ is Hamiltonian isotopic to
$A$. The fourth step proves that $H_1(T;\mathbb Z)$ surjects onto
$H_1(V_e;\mathbb Z)$, and in the fifth step this surjection yields the
monotonicity of $V_e$ and a disc character on $V_e$ with the prescribed
restrictions to its ends. We then check the hypotheses of \Cref{prop:cone}
for $V_e\times Y'$ and conclude.

\emph{Explicit coordinates for the reduced annulus.}
For $-1<h<1$ and $u\in S^1\subset\CC$, put
\[
 \mathbf s(h,u)=\bigl(\sqrt{1-h^2}\,\Re u,
               \sqrt{1-h^2}\,\Im u,h\bigr)\in S^2.
\]
The map $\mathbf s$ is a homeomorphism from $(-1,1)\times S^1$ onto the
sphere minus its poles. Its inverse is given by the height together with
the continuous normalized horizontal coordinate
\[
 \zeta(a)=\frac{a_1+i a_2}{\sqrt{1-a_3^2}}\in S^1,
\]
and these formulas show that $\mathbf s$ is a diffeomorphism.

Let $n=(0,0,1)$, let $h_1,h_2$ be the heights on the two factors of
$S^2\times S^2$, and let $Z^\circ$ be the zero level of $h_1+h_2$ with the
points $(n,-n)$ and $(-n,n)$ removed. The map
\begin{equation}\label{eq:explicit-edge-lift}
 \Lambda(h,u,v)=\bigl(\mathbf s(h,uv),\mathbf s(-h,v)\bigr)
\end{equation}
is a diffeomorphism from $(-1,1)\times S^1\times S^1$ onto
$Z^\circ$, with inverse
\[
 (a,b)\longmapsto\bigl(a_3,\zeta(a)/\zeta(b),\zeta(b)\bigr).
\]
Write $\theta_1,\theta_2$ for the angles of the horizontal coordinates in
the two factors. Then $v=e^{i\theta_2}$ and $u=e^{i\theta}$ with
$\theta=\theta_1-\theta_2$, and
\[
 \Lambda^*(\omega_{S^2}\oplus\omega_{S^2})
   =d(\theta+\theta_2)\wedge dh+d\theta_2\wedge d(-h)
   =d\theta\wedge dh.
\]
On the annulus
\[
 \Omega=(-2,2)\times\R/\pi\Z
\]
we use the coordinates
\[
 y=2h=h_1-h_2,\qquad \varphi=\theta/2=(\theta_1-\theta_2)/2,
\]
in which the form $d\theta\wedge dh$ becomes $d\varphi\wedge dy$.
Projection to $(h,u)$, followed by this identification of
$(-1,1)\times S^1$ with $\Omega$, defines a map $\operatorname{pr}_\Omega:Z^\circ\to\Omega$.

The arc $\alpha=\{\varphi=\pi/2\}$ corresponds to $u=-1$, and its lift
$\operatorname{pr}_\Omega^{-1}(\alpha)$ is the antidiagonal $A$ minus its poles. The circle
$\mathfrak c=\{y=0\}$ corresponds to $h=0$, and its lift is
$T=\mathcal E\times\mathcal E$. The two curves meet once.

\emph{The trace and its sphere end.}
Write $x=\varphi-\pi/2$ in the rectangle $|x|<5/4$, $|y|<3/2$ about
$\alpha\cap\mathfrak c$. The coordinate $w=x+iy$ has area form
$dx\wedge dy$ and makes the two curves the coordinate axes, so
\Cref{lem:elementary-curve-trace}, applied with a radius $0<R<1/8$, gives a
Lagrangian cobordism
\[
 W:\alpha''\leadsto(\mathfrak c,\alpha)\subset\CC\times\Omega,
 \qquad \alpha''=\mathfrak c\#\alpha,
\]
which outside that rectangle is a product with planar curves. We write its
embedding as $\iota_W(p)=(z(p),y(p),\varphi(p))$, and we put
$h(p)=y(p)/2$ and $u(p)=e^{2i\varphi(p)}$. The lift of $W$ is the map
\[
 \widetilde\iota_W(p,v)=
 \bigl(z(p),\mathbf s(h(p),u(p)v),\mathbf s(-h(p),v)\bigr),
 \qquad (p,v)\in W\times S^1.
\]
It is the composite of $\iota_W\times\id_{S^1}$ with
$\id_{\CC}\times\Lambda$, after the identification of $\Omega$ with
$(-1,1)\times S^1$. Both of these maps are smooth embeddings, and
\[
 \widetilde\iota_W^{\,*}
  (\omega_{\CC}\oplus\omega_{S^2}\oplus\omega_{S^2})
  =\operatorname{pr}_W^*
    \iota_W^*(\omega_{\CC}+d\varphi\wedge dy)=0.
\]
The lifted image is therefore a Lagrangian three-manifold in the
six-dimensional manifold $\CC\times X_e$. The same argument applies to
every collar deformation in \Cref{lem:elementary-curve-trace}, and the
deformed lifts agree with the unchanged pieces wherever the reduced maps
agree.

It remains to complete the lift at the poles. For this we use the product
embedding
\[
 \mathfrak a:\CC\times S^2\longrightarrow\CC\times X_e,
 \qquad \mathfrak a(z,b)=(z,-b,b).
\]
Since the antipodal map reverses the sphere area form,
\[
 \mathfrak a^*(\omega_{\CC}\oplus\omega_{S^2}\oplus\omega_{S^2})
   =\operatorname{pr}_{\CC}^*\omega_{\CC},
\]
and consequently the restriction of $\mathfrak a$ to $\gamma\times S^2$
is Lagrangian for every smooth embedded planar curve $\gamma$.
Let $\Gamma_\alpha$ denote the completed planar factor belonging
to $\alpha$; it is the arc $\Gamma_1$ of
\eqref{eq:horizontal-planar-arcs}. Near either missing pole, $W$ agrees
with $\Gamma_\alpha\times\alpha$. On $\alpha$, where $u=-1$, the identity
\[
 \bigl(z,\Lambda(h,-1,v)\bigr)
   =\mathfrak a\bigl(z,\mathbf s(-h,v)\bigr)
\]
identifies the lifted product with the corresponding part of
$\Gamma_\alpha\times A$, and the map $(h,v)\mapsto\mathbf s(-h,v)$ is a
diffeomorphism onto $S^2\setminus\{n,-n\}$. We choose polar caps within
these product regions and extend the lift by $\mathfrak a$ on each full
cap. The parametrizations agree on their open overlaps, so together they
give a smooth embedded Lagrangian cobordism
\begin{equation}\label{eq:edge-cobordism}
 V_e:A''\leadsto(T,A)\subset\mathbb C\times X_e,
\end{equation}
where $A''$ is the sphere to which the lift of the smoothed arc $\alpha''$
completes. Over $|q|\le5R$ the local part with $|w|\le3R$ is
compact by properness of $\widehat\iota$ and compactness of the
circle fiber there. The closures of the exterior products on this
interval are compact after adjoining the polar caps. Outside
this interval only the horizontal cylindrical products remain.

\emph{An explicit Hamiltonian sphere end.}
We show that $A''$ is the image of $A$ under two explicit Hamiltonian
flows: the first flow makes the smoothed arc a graph over the height
coordinate $y$, and the second one carries $\alpha$ to this graph. Here
$x=\varphi-\pi/2$ is taken modulo $\pi$ on the whole annulus.

When $\alpha''$ is followed
from $y=-2$ to $y=2$, its lifted angle increases from $x=0$ to $x=\pi$ and
both $y$ and $x$ are nondecreasing. Indeed, the two corners are rounded by
the arc of \eqref{eq:smoothing-arc} and by its negative, along each of which
the two coordinates are strictly monotone in the same sense, and the vertical
ends and the horizontal part of the circle $\mathfrak c$ outside the crossing
chart are unchanged. Let
$\ell\mapsto(x(\ell),y(\ell))$ be a regular parametrization of the lifted
arc, with $x',y'\ge0$. At either vertical end $y'>0$. The horizontal part
stops short of the crossing on both sides, so there is a small symmetric
neighborhood $I$ of $0\pmod\pi$ such that $y'>0$ wherever
$x(\ell)\in\overline I$.

Put $c_0=\max_{x\notin I}\cos(2x)<1$ and $a=2-c_0>1$, and consider the
smooth $\pi$-periodic Hamiltonian $\epsilon\,\Xi_a(x)$, where
\[
 \Xi_a(x)=-\tfrac12\log\frac{a-\cos(2x)}{a-1},\qquad
 \xi_a(x)=\Xi_a'(x)=\frac{-\sin(2x)}{a-\cos(2x)}.
\]
On the infinite cylinder its time-one map is $(y,x)\mapsto(y+\epsilon\,\xi_a(x),x)$. We claim that
for small $\epsilon>0$ the height has positive derivative along the image
of the arc. Outside $I$,
\[
 \xi_a'(x)=\frac{2(1-a\cos(2x))}{(a-\cos(2x))^2}>0,
\]
since $1-ac_0=(1-c_0)^2>0$, and there the new height derivative
$y'+\epsilon\,\xi_a'x'$ is positive. On the compact rounded part over
$\overline I$, the derivative $y'$ has a positive minimum and $\xi_a'x'$
is bounded, so a sufficiently small $\epsilon>0$ preserves positivity. On
the vertical ends $x'=0$, and the height derivative is unchanged.

Take a smooth cutoff $\rho(y)$ equal to one for $|y|\le1/2$ and
zero for $|y|\ge1$, and a smooth cutoff $\eta(m)$ equal to one near
$m=0$ and zero for $|m|\ge1/2$. Reduce $\epsilon$ further so that
$\sqrt2 R+\epsilon\|\xi_a\|_\infty<1/2$. The nonvertical part
of the arc then stays in $|y|<1/2$ throughout the shear, and on
the vertical ends both $\Xi_a$ and $\Xi_a'$ vanish. On $X_e$ use
\[
 \epsilon\,\rho(h_1-h_2)\eta(h_1+h_2)\Xi_a(x).
\]
On the support both $|h_i|\le3/4$, so extension by zero is smooth.
The Hamiltonian is invariant under simultaneous rotations, preserves
$h_1+h_2$, and on its zero level induces the stated shear along
the arc. Write $\Psi_\epsilon$ for its time-one map.

The transformed arc is now a graph $x=\mathfrak b'(y)$, with
$\mathfrak b'=0$ near $-2$ and $\mathfrak b'=\pi$ near $2$. Extend $\mathfrak b$ affinely past both ends. The globally
smooth Hamiltonian $-\mathfrak b(h_1-h_2)$ rotates the two sphere factors
in opposite directions and satisfies $\dot\varphi=\mathfrak b'(y)$ on the
level set $h_1+h_2=0$. Its time-one map therefore sends $A$ to the
completed lift of this graph, which is $\Psi_\epsilon(A'')$. Composing
with $\Psi_\epsilon^{-1}$ sends $A$ to $A''$, so $A''$ is Hamiltonian
isotopic to $A$.

\emph{First homology of the trace.}
An \emph{incoming torus section} is the copy of $T$ in the cylindrical end
of $V_e$ over a point of the planar ray of the torus end. We show that the
inclusion of such a section induces a
surjection $H_1(T;\mathbb Z)\to H_1(V_e;\mathbb Z)$. We cover $W$ by a
central set and three exterior products, compute the first homology of the
part of $V_e$ over a central height band by comparing Mayer--Vietoris
sequences, and then add the two pieces of $V_e$ that contain the poles.

Recall that $R<1/8$ in the application of
\Cref{lem:elementary-curve-trace}, and put
\[
 t_0=\frac1{2\sqrt2},\qquad t_1=\frac12.
\]
Recall that the completed local trace
$\widehat\iota:D\to\mathbb C_z\times\mathbb C_w$ has the source $D$ and the
transverse coordinate $t$ given by
\[
 D=\{(\tau,c):\tau\in\R,\ c=(r,s)\in S^1,\ r>-1\},\qquad t=s\tau.
\]
For $t_\ast>0$, set $D_{t_\ast}=\{(\tau,c)\in D:|s\tau|<t_\ast\}$.
This set is contractible: the homotopy that replaces $\tau$ by
$(1-\ell)\tau$, $0\le\ell\le1$, and keeps $c$ fixed remains in
$D_{t_\ast}$ and retracts it onto
$\{0\}\times(S^1\setminus\{(-1,0)\})$, which is an open interval and
contracts to the point $(0,(1,0))$.

By the bound \eqref{eq:local-trace-transverse-bound} in the proof of
\Cref{lem:elementary-curve-trace}, the image of $D_{t_1}$ lies in
$|w|<9/8<\pi/2$, inside the injective annulus chart. Denote the
corresponding open, contractible subset of $W$ by $U_0$.

For $|t|>R$, write $\varepsilon=\operatorname{sgn}(t)$ and
$\sigma=\operatorname{sgn}(s)$. The exact tail formula is
\begin{equation}\label{eq:local-trace-four-arms}
 (z,w)=\bigl(\Gamma_{\sigma\varepsilon}(q),
              \nu(\sigma|t|-it)\bigr).
\end{equation}
Before restriction to the annulus chart, each of these four arms
has product coordinates $(q,t)$, with $q\in\mathbb R$ and
the indicated sign of $t$. To check this, fix $|t|>R$ and its branch
$\sigma$. Then $s=\sigma\sqrt{1-r^2}$ and
\[
 \tau=\frac{t}{\sigma\sqrt{1-r^2}},\qquad
 q=\frac{|t|\psi(r)}{\sqrt{1-r^2}},\qquad -1<r<1.
\]
Here $\psi$ is the function from the completion of the outgoing ends. It
satisfies $\psi(r)=r$ for $r\geq-1/4$, while $\psi'(r)\geq1$ and
$r\psi(r)>0$ for $r<0$. The derivative of $q$ in $r$ has the sign of
\[
 (1-r^2)\psi'(r)+r\psi(r)>0,
\]
so $q$ increases from $-\infty$ to $+\infty$ with $r$. Thus $(q,t)$ are
product coordinates on every overlap.

Let $U_{\mathfrak c}$ be the product of $\Gamma_{-1}$ with the open arc
of $\mathfrak c$ outside $|x|\leq\sqrt2\,t_0=1/2$. This arc is connected,
since $x$ is taken modulo $\pi$. Let $U_+$ and $U_-$ be the
products of $\Gamma_1$ with the two parts of $\alpha$ on which
$y>1/2$ and $y<-1/2$, respectively. These three sets are the exterior
products of \Cref{lem:elementary-curve-trace} outside the closed disc of
radius $1/2$ in the chart. The sets $U_0,U_{\mathfrak c},U_+,U_-$ form an
open cover of $W$, and the three exterior members are pairwise disjoint
and contractible. By \eqref{eq:local-trace-four-arms},
$U_0\cap U_{\mathfrak c}$ consists of two strips, whereas each of
$U_0\cap U_+$ and $U_0\cap U_-$ is one strip. Each strip has coordinates
$(q,|t|)\in\mathbb R\times(t_0,t_1)$, with the sign of $t$ fixed.

On the straight $\alpha$-arms, \eqref{eq:local-trace-four-arms}
gives $y=\sqrt2\,t$, whereas $y=0$ on the $\mathfrak c$-arms.
On the rounded part, $|t|\le R$ and
\eqref{eq:local-trace-transverse-bound} gives $|y|\le3R<1/\sqrt2$.
Consequently
\[
 U_0\cup U_{\mathfrak c}=\{p\in W:|y(p)|<1/\sqrt2\}.
\]
Let
\[
 \widehat U=(U_0\cup U_{\mathfrak c})\times S^1
\]
be the corresponding central height band of the lifted trace, and take an
incoming torus section at any planar coordinate $q_0>5R$. Its reduced
circle meets $U_0$ in one open interval and $U_{\mathfrak c}$ in another,
and the intersection of these intervals has two components. The inclusion
of the reduced circle into $U_0\cup U_{\mathfrak c}$ restricts to a
homotopy equivalence on both cover members and on their intersection. For
$U_0$ this holds because both spaces are contractible. The exterior member
$U_{\mathfrak c}$ and its overlap with $U_0$ are products with the planar
coordinate $q$, and contracting $q$ to $q_0$ gives the other two homotopy
equivalences. All of them are preserved by taking the product with the
unchanged fiber circle. The Mayer--Vietoris sequence
\citep[Section~2.2, pp.~149--150]{Ha02} is natural for maps of such
decompositions, so the five lemma gives an isomorphism
\[
 H_1(T;\mathbb Z)\xrightarrow{\ \cong\ }H_1(\widehat U;\mathbb Z)
\]
induced by the incoming inclusion.

We now include the poles. The completions of $U_+\times S^1$ and
$U_-\times S^1$ are the product sets
\[
 \widehat U_\pm=\Gamma_1\times
   \{(a,-a)\in A:\ \pm(h_1-h_2)>\sqrt2\,t_0\}.
\]
Each is contractible, by contracting the planar coordinate and by
contracting the spherical cap toward its pole along normalized straight
segments. Hence $H_1(\widehat U_\pm;\mathbb Z)=0$. The two sets are
disjoint, and the height coordinate gives
\[
 \widehat U_\pm\cap\widehat U\cong
 \mathbb R\times(1/2,1/\sqrt2)\times S^1,
\]
where the interval coordinate is $\pm y$. These overlaps are path
connected, and $\widehat U,\widehat U_+,\widehat U_-$ cover the
entire trace $V_e$. Applying the Mayer--Vietoris sequence successively to
the two polar products shows that
$H_1(\widehat U;\mathbb Z)\to H_1(V_e;\mathbb Z)$ is surjective. Together
with the isomorphism above, this gives the surjection
\begin{equation}\label{eq:edge-homology-one-surjection}
 H_1(T;\mathbb Z)\twoheadrightarrow H_1(V_e;\mathbb Z).
\end{equation}

\emph{Monotonicity and the coefficient character.}
We use \eqref{eq:edge-homology-one-surjection} to compute the area and the
Maslov index on $V_e$ from their values on $T$. Put $N_e=\CC\times X_e$,
with $T$ in a fixed fiber of its incoming end. Naturality and exactness of
the homology sequences of the two pairs imply
\begin{equation}\label{eq:edge-relative-surjection}
 \jmath_*:H_2(N_e,T;\mathbb Z)\twoheadrightarrow
          H_2(N_e,V_e;\mathbb Z).
\end{equation}
Indeed, given a class on the right, lift its boundary to $H_1(T)$ by
\eqref{eq:edge-homology-one-surjection}. The image of this lift in
$H_1(N_e)$ vanishes by naturality, so exactness lifts it further to
$H_2(N_e,T)$. Subtracting the image of the lifted class from the given one
leaves a relative class with zero boundary, which comes from $H_2(N_e)$
and can therefore be added to the chosen lift.

The area and the Maslov index of a Lagrangian define homomorphisms on
relative second homology, and their pullbacks along $\jmath_*$ are the
corresponding homomorphisms for the torus. For the Maslov index, this
follows from the splitting of the tangent bundle at the cylindrical
end as the sum of the fixed real line in $\CC$ and $TT$, since the fixed
line has zero Maslov index. Contracting the planar factor identifies the
source of \eqref{eq:edge-relative-surjection} with $H_2(X_e,T)$.
This group is generated by the four coordinate hemispheres: their
boundaries generate $H_1(T)$, and the two hemispheres
in either factor add to its positive sphere class. Each
hemisphere has area $2\pi$ and Maslov index two, by the
tangent-line calculation in \Cref{lem:torus-potential}.
Consequently
\[
 \omega=\pi\mu,\qquad \mu\in2\mathbb Z
 \quad\text{on }H_2(N_e,T),
\]
and surjectivity of $\jmath_*$ proves the same statements on
$H_2(N_e,V_e)$. In particular $V_e$ is monotone. Its minimal Maslov
number is two, because the image of a torus hemisphere has Maslov index
two.

It follows that $m_e=\mu_{V_e}/2$ is an integer-valued homomorphism
on $H_2(N_e,V_e;\mathbb Z)$, and we define
\begin{equation}\label{eq:canonical-edge-lift}
 \delta_{V_e}(B)=\lambda^{m_e(B)}=\lambda^{\mu(B)/2}.
\end{equation}
This character is multiplicative under gluing. A factor sphere
has $m_e=2$ and weight $\lambda^2$, the prescribed sphere value, while
each torus hemisphere has $m_e=1$ and weight $\lambda$, as for
$T^e_\lambda$. On each sphere end, $H_1(A)=0$, so the relative second
homology is generated by absolute sphere classes. The restriction of
$\delta_{V_e}$ to a sphere end is therefore uniquely determined by the
sphere weights and agrees with the prescribed character of that end.

\emph{The hypotheses of the cobordism comparison.}
Consider the product cobordism
\[
 V_e\times Y':A''\times Y'\leadsto
   (T^e_\lambda\times Y',A\times Y')
\]
with the product character. It is monotone of minimal Maslov number two,
and its character restricts to the prescribed characters on the three
ends. We apply \Cref{prop:cone} to it and to the test Lagrangian $P$, with
\[
 L=A''\times Y',\qquad L_1=T^e_\lambda\times Y',\qquad
 L_2=A\times Y',
\]
and with $j=2$, the index of the incoming sphere end, so that $k=1$. For
the two incoming ends we take the given data, so that $d_1=d_T$ and
$d_2=d_A$. The hypothesis on $d_2$ is then the assumption
$\ker d_A\subseteq\im d_A$ of the lemma. For the outgoing end we choose
regular data on $(P,A''\times Y')$ for which the hypothesis on $d_0$
follows from the same assumption.

These data are the image of the data on $(P,A\times Y')$ under the version
for the upper boundary of the Hamiltonian change of variables in
\Cref{subsec:boundary-identities}. Let $\phi_t$ be the isotopy of $X_e$
constructed above, starting at the identity and with $\phi_1(A)=A''$, and
put
\[
 v(s,t)=(\phi_t\times\id)\bigl(u(s,t)\bigr).
\]
This change of variables fixes $P$ at $t=0$ and transports $A\times Y'$ to
$A''\times Y'$ at $t=1$, together with its boundary structure and
coefficient character. It gives bijections on chords and on rigid strips.
Let $C_A$ be the module on which $d_A$ acts, and let $C_0$ and $d_0$ be the
module and the operator of the transported data. By the annulus
argument of \Cref{subsec:boundary-identities} with the upper
boundary transported, the two weights of a strip $u:x_-\to x_+$
differ by endpoint factors,
\[
 w(v)=g_{x_-}\,g_{x_+}^{-1}\,w(u),\qquad g_x\in K^\times,
\]
where $g_x$ is the weight of a reference square from the base path
to $x$ divided by the weight of its transported square.
Let $\Upsilon:C_A\to C_0$ be the matrix
$\operatorname{diag}(g_x^{-1})$ followed by the relabeling of the chords
$x(t)\mapsto(\phi_t\times\id)(x(t))$. Since the entry of a strip-counting
operator in row $x_+$ and column $x_-$ is the sum of the weights of the
rigid strips $x_-\to x_+$, the displayed formula gives
\[
 d_0=\Upsilon\circ d_A\circ\Upsilon^{-1},\qquad
 d_0\circ\Upsilon=\Upsilon\circ d_A .
\]
The matrix $\Upsilon$ is invertible because its diagonal part has units as
entries. Hence $\ker d_A\subseteq\im d_A$ implies
$\ker d_0\subseteq\im d_0$. The transported data, with their boundary
conditions and character, are regular and have the boundary structures
required in \Cref{prop:cone}, so they are admissible at the outgoing end.

\emph{Conclusion.}
Both hypotheses of \Cref{prop:cone} hold, with the incoming sphere end as
the known end and the incoming torus end as the other one, and the
proposition gives $\ker d_T\subseteq\im d_T$.
\end{proof}

\Needspace{8\baselineskip}
\section{The vertex factor}\label{sec:vertex}

Each vertex of the graph contributes to $L_V$ a factor $L_\triangle$ in a
product of three spheres. This section studies
the pair $(L_\triangle,T_\lambda)$, where $T_\lambda$ is the product of
three equators with its weights. We first compute the relative classes and
the weights of discs with boundary on $L_\triangle$. The two Lagrangians
intersect cleanly in two circles, and a small Hamiltonian perturbation
replaces these circles by four chords. For regular data that respect two
commuting symmetries of the pair, and for coefficients with a suitable
involution, the strip operator $D$ on the resulting four-dimensional module
satisfies $D^2=q\,\id$ and vanishes when $q=0$; this is \Cref{lem:vertex}.
The last two subsections, \Cref{par:diagonal-support,par:degrees}, restrict
the classes that can contribute to the scalar $q$.

Throughout the section let $X=(\CP^1)^3\cong(S^2)^3$, with its product complex
structure $J_{\mathrm{prod}}$, which is the round product structure of
\Cref{subsec:strip-operators}, and write
\[
 L=L_\triangle=\{(u_1,u_2,u_3)\in X:u_1+u_2+u_3=0\}.
\]
As in \Cref{sec:reduction}, the diagonal action of $\SO(3)$ on $L$ is simply
transitive, so $L\cong\SO(3)\cong\RP^3$. The tangent vectors to $L$ at
$(u_1,u_2,u_3)$ are therefore those induced by vectors $\xi\in\R^3$, with
components $\xi\times u_i$. For $\xi,\zeta\in\R^3$ they satisfy
\[
 \sum_i\omega_{u_i}(\xi\times u_i,\zeta\times u_i)
     =\Bigl(\sum_i u_i\Bigr)\cdot(\xi\times\zeta)=0,
\]
which shows that $L$ is Lagrangian. It is a homogeneous Lagrangian in the
sense of \citep[Definition~1.1.1]{EL15}. The possible classes of holomorphic
discs with boundary on $L$ can be read off from their intersections with
three diagonals, which we introduce next.

\subsection{Relative classes of the triangle Lagrangian}
\label{subsec:triangle-classes}

We describe a class in $H_2(X,L;\mathbb Z)$ by two triples of integers. The
first consists of its intersection numbers with the three diagonals of $X$,
which are nonnegative for holomorphic discs. The second consists of the
degrees of the three projections of an absolute class that represents twice
the given class; these degrees define the disc weight. The two lemmas of this
subsection relate the triples to the Maslov index, the area and the weight.

For $\{i,j,k\}=\{1,2,3\}$ let
\[
 \Delta_i=\{(u_1,u_2,u_3)\in X:u_j=u_k\},
\]
and let $\Delta$ be the diagonal of $S^2\times S^2$. Two different entries of
a point of $L$ have scalar product $-1/2$, so $L\cap\Delta_i=\varnothing$, and
the projection to the factors $j$ and $k$ is a map of pairs
\[
 (X,L)\longrightarrow
 \bigl(S^2\times S^2,(S^2\times S^2)\setminus\Delta\bigr).
\]
On the target we use the relative degree, normalized to take the value one on
either positively oriented factor sphere. To see that this normalization
defines a homomorphism on relative homology, consider the sum of the two
sphere degrees on $H_2(S^2\times S^2;\mathbb Z)$. The complement of the
diagonal retracts onto the antidiagonal: for $b\ne a$ we keep $a$ fixed and
normalize $(1-t)b-ta$, which moves $b$ to $-a$. The sum of the two sphere
degrees vanishes on the antidiagonal, and by the
relative homology sequence the sum therefore factors through the relative
group. The pullback of the
relative degree to $(X,L)$ is an integer homomorphism
\[
 I_i:H_2(X,L;\mathbb Z)\longrightarrow\mathbb Z.
\]
Equivalently, $I_i$ is the relative intersection number with $\Delta_i$, taken
with its complex normal orientation. In particular, if $S_i$ denotes the $i$th
factor sphere, then
\begin{equation}\label{eq:triangle-sphere-coordinates}
 I_i(S_i)=0,\qquad I_j(S_i)=I_k(S_i)=1.
\end{equation}

For a disc $B=(B_1,B_2,B_3)$ that is holomorphic for $J_{\mathrm{prod}}$, these
coordinates are given by the usual local formula
\begin{equation}\label{eq:triangle-intersection-positivity}
 I_i(B)=\sum_{a:B_j(a)=B_k(a)}
       \operatorname{ord}_a(z\circ B_j-z\circ B_k)\ge0,
\end{equation}
in which $z$ is a holomorphic coordinate near the common value
$B_j(a)=B_k(a)$. The sum is finite, because $B_j$ and $B_k$ are separated along
the boundary and the identity theorem then makes their coincidence set finite.
Excision expresses the relative degree as the sum of the local indices at the
coincidence points, and in a holomorphic coordinate the local index is the
vanishing order of the difference. Zeros of any multiplicity are allowed.

We now pass to the second triple. Write
\[
 \jmath:H_2(X;\mathbb Z)\longrightarrow H_2(X,L;\mathbb Z)
\]
for the absolute-to-relative map. It is injective by exactness, since
$H_2(L;\mathbb Z)=0$. For a relative class $B$, the boundary of $2B$ vanishes
because $H_1(L;\mathbb Z)=\mathbb Z/2$. Exactness and the injectivity of
$\jmath$ therefore give a unique absolute class $S(B)$, the \emph{doubled
class} of $B$, with
\[
 \jmath(S(B))=2B.
\]
Let $p_i:X\to S^2$ be the projection to the $i$th factor, and let
$\deg:H_2(S^2;\mathbb Z)\to\mathbb Z$ send the oriented fundamental class to
one. The \emph{doubled projection degrees} of $B$ are
\[
 d_i(B)=\deg\bigl((p_i)_*S(B)\bigr),\qquad i=1,2,3.
\]
The injectivity of $\jmath$ makes $S$ additive and natural under maps of the
pair $(X,L)$, so each $d_i$ is a homomorphism. On the factor spheres the
projections give
\[
 d_i(S_j)=2\,\mathbf1_{i=j}.
\]
Let $\rho:X\to X$, $\rho(u_1,u_2,u_3)=(-u_1,-u_2,-u_3)$, be the simultaneous
antipodal map; it preserves $L$. It commutes with each projection when the
antipodal map acts on the target $S^2$, and the latter has degree $-1$.
Consequently
\[
 d_i(\rho_*B)=-d_i(B).
\]
In the same way, a permutation of the factors of $X$ permutes the three
degrees.

The next lemma expresses the Maslov index and the area through the
intersection numbers. It shows in particular that $L$ is monotone with the
constant $\pi$, and it leaves three possible intersection vectors for
holomorphic discs of Maslov index two.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:triangle-classes}
Every relative class $B\in H_2(X,L;\mathbb Z)$ satisfies
\[
 \mu(B)=2\sum_i I_i(B),\qquad \omega(B)=\pi\mu(B).
\]
Every disc of Maslov index two with boundary on $L$ that is holomorphic for
the product complex structure $J_{\mathrm{prod}}$ has intersection vector
$(I_1,I_2,I_3)$ equal to $e_1$, $e_2$ or $e_3$.
\end{lemma}

\begin{proof}
We compute $I_i$, $\mu$ and $\omega$ on absolute classes and then apply the
result to the doubled class. For every $s\in H_2(X;\mathbb Z)$, the
normalization of the relative intersection number gives
\[
 I_i(\jmath(s))=\deg((p_j)_*s)+\deg((p_k)_*s).
\]
Indeed, the diagonal class on $S^2\times S^2$ is the sum of the two degree
classes, and $I_i$ is its pullback followed by the descent to the relative
group. The product tangent bundle and the product area form likewise give
\[
 \begin{aligned}
 \mu(\jmath(s))&=2\langle c_1(TX),s\rangle
           =4\sum_i\deg((p_i)_*s),\\
 \omega(\jmath(s))&=4\pi\sum_i\deg((p_i)_*s).
 \end{aligned}
\]
We apply these identities to $s=S(B)$. Since $\jmath(S(B))=2B$, canceling a
factor two gives
\[
 \begin{gathered}
 2I_i(B)=d_j(B)+d_k(B),\\
 \mu(B)=2\sum_i d_i(B),\qquad
 \omega(B)=2\pi\sum_i d_i(B).
 \end{gathered}
\]
Summing the first identity over $i$ yields $\sum_i I_i(B)=\sum_i d_i(B)$, and
therefore $\mu(B)=2\sum_iI_i(B)$ and $\omega(B)=\pi\mu(B)$.

For a holomorphic disc of Maslov index two, the three intersection numbers are
nonnegative by \eqref{eq:triangle-intersection-positivity} and sum to one by
the formula for $\mu$. Their vector is therefore a coordinate vector.
\end{proof}

The boundary of a disc on $L$ can represent the nonzero element of
$H_1(L;\mathbb Z)=\mathbb Z/2$, so a sphere character extends to relative
classes once a square root of it is chosen. The doubled projection degrees
provide such an extension, and the following lemma records its values on the
three types of discs just found.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:triangle-lift}
For nonzero elements $f_1,f_2,f_3$ of a field of characteristic two put
\begin{equation}\label{eq:triangle-lift}
 \begin{gathered}
 \lambda_i=f_i^{-1},\qquad
 b_i=\frac{\lambda_j\lambda_k}{\lambda_i}
     =\frac{f_i}{f_jf_k},\\
 \delta_L(B)=\prod_i\lambda_i^{d_i(B)}.
 \end{gathered}
\end{equation}
The character $\delta_L$ extends
$\chi(s)=\prod_i(\lambda_i^2)^{\deg((p_i)_*s)}$ on absolute classes.
Its value on a disc of intersection type $e_i$ is $b_i$,
and $\delta_L(\rho_*B)=\delta_L(B)^{-1}$.
\end{lemma}

\begin{proof}
Let $r(s)=\prod_i\lambda_i^{\deg((p_i)_*s)}$ be the prescribed square-root
character on absolute homology, so that the sphere character is
$\chi(s)=r(s)^2$. By the definition of the degrees $d_i$,
\[
 \delta_L(B)=r(S(B))=\prod_i\lambda_i^{d_i(B)}.
\]
Both $S$ and $r$ are homomorphisms, hence $\delta_L$ is a character of
$H_2(X,L;\mathbb Z)$. The uniqueness of the doubled class gives
$S(\jmath(s))=2s$, and therefore $\delta_L(\jmath(s))=r(s)^2=\chi(s)$ for every
absolute class $s$.

To evaluate $\delta_L$ on a disc of intersection type $e_i$, we use the
identities found in the proof of \Cref{lem:triangle-classes},
\[
 2I_i(B)=d_j(B)+d_k(B),\qquad
 d_i(B)=I_j(B)+I_k(B)-I_i(B),
\]
where the second follows from the first and the equality
$\sum_iI_i(B)=\sum_id_i(B)$. A disc of intersection type $e_i$ thus has
doubled projection degrees $-e_i+e_j+e_k$, and its weight is
$\lambda_i^{-1}\lambda_j\lambda_k=b_i$. Finally, the naturality of the doubled
class under $\rho$ gives $d_i(\rho_*B)=-d_i(B)$ for every $i$, which inverts
the weight.
\end{proof}

\subsection{The two intersection circles}\label{subsec:real-torus}

We determine the intersection of $L$ with the product of equators and the
action of two symmetries on it. Let $T=\mathcal E^3\subset X$, and let
$T_\lambda$ denote $T$ with the disc weight of \Cref{lem:torus-potential}
that assigns $\lambda_i$ to each of the two hemispheres in factor $i$.

We write points of the equator as unit complex numbers and put
$\eta=e^{2\pi i/3}$. The intersection $L\cap T$ is the union of the two circles
\[
 C_+(\theta)=(e^{i\theta},\eta e^{i\theta},\eta^2e^{i\theta}),\qquad
 C_-(\theta)=(e^{i\theta},\eta^2e^{i\theta},\eta e^{i\theta}).
\]
Both circles lie in $L\cap T$. To see that they exhaust it, let $a,b,c$ be unit
complex numbers with $a+b+c=0$. Conjugation gives $a^{-1}+b^{-1}+c^{-1}=0$.
Clearing denominators and eliminating $c$ yields
\[
 b^2+ab+a^2=(b-a\eta)(b-a\eta^2)=0,
\]
so $b=a\eta$ or $b=a\eta^2$, and the third entry is then forced. The two circles
are disjoint. The intersection is clean, because an infinitesimal rotation of an
equilateral triple of equatorial points is tangent to all three equators only
when its axis is vertical, and the rotations about the vertical axis move the
triple along its circle.

The simultaneous antipodal map $\rho$ preserves both circles and sends $\theta$
to $\theta+\pi$ on each of them. The symplectic involution
\[
 \varsigma(u_1,u_2,u_3)=(u_1,u_3,u_2)
\]
exchanges $C_+$ and $C_-$ and preserves $\theta$. The maps $\varsigma$ and
$\rho$ commute.

\subsection{A height perturbation}\label{subsec:height}

We now perturb the clean intersection by a small multiple of a linear height
function on the first sphere. We use coordinates $(x,y,z)$ on $\R^3$ in which
the equator $\mathcal E$ is $\{z=0\}$ and the unit complex number $1$ is the
point $(1,0,0)$, and we write $(u_1)_x$ for the $x$-coordinate of $u_1$.
On each of the two circles this function is $\cos\theta$, and the following
lemma shows that one chord remains at its maximum and one at its minimum. It also
records how the perturbation behaves under the two symmetries.

\Needspace{5\baselineskip}
\begin{lemma}[Four constant chords]\label{lem:local-clean-circle}
For $0<\varepsilon<\pi$, the Hamiltonian
\[
 H_\varepsilon(u_1,u_2,u_3)=\varepsilon(u_1)_x
\]
has exactly four chords from $L$ to $T$. They are the constant
chords at
\[
 M_\pm=C_\pm(0),\qquad m_\pm=C_\pm(\pi),
\]
and they are nondegenerate. Moreover
$H_\varepsilon\circ\varsigma=H_\varepsilon$ and
$H_\varepsilon\circ\rho=-H_\varepsilon$.
\end{lemma}

\begin{proof}
The flow of $H_\varepsilon$ rotates the first sphere about its $x$-axis through
the angle $-\varepsilon t$ and fixes the other two factors. We first find all
chords and then show that the linearized boundary problem at each of them has
zero kernel.

Consider a chord that starts at $(u_1,u_2,u_3)\in L$ and ends on $T$. The
flow fixes $u_2$ and $u_3$, so the condition at the final end makes these two
vectors equatorial, and the triangle equation $u_1=-u_2-u_3$ then makes $u_1$
equatorial as well. Write $u_1=(a,b,0)$. The $z$-coordinate of the first
component of the final point is $-b\sin\varepsilon$, and it must vanish. Since
$\sin\varepsilon\ne0$, we obtain $b=0$ and $u_1=\pm(1,0,0)$. These two points
are fixed by the flow, so the chord is constant. For either choice of sign
there are two ordered pairs of equatorial unit vectors with sum $-u_1$, and
they give the points $C_\pm(0)$ when $u_1=(1,0,0)$ and $C_\pm(\pi)$ when
$u_1=-(1,0,0)$. The four constant chords of the statement are therefore all the
chords.

For the nondegeneracy, let $(\xi\times u_1,\xi\times u_2,\xi\times u_3)$ be a
tangent vector to $L$ at one of these four points, and suppose that its image
under the time-one flow is tangent to $T$. The last two components are
unchanged by the flow, so they have zero $z$-coordinate. Since $u_2$ and $u_3$
are linearly independent in the horizontal plane, $\xi$ must be vertical. The
first component $\xi\times u_1$ is then a multiple of the horizontal
$y$-direction, and the rotation through $-\varepsilon$ makes its $z$-coordinate
nonzero unless this multiple vanishes. Hence $\xi=0$, the linearized chord
boundary problem has zero kernel, and the chord is nondegenerate.

The two symmetry identities follow from the definition of $H_\varepsilon$,
since $\varsigma$ fixes the first factor and $\rho$ negates $(u_1)_x$.
\end{proof}

\subsection{Two commuting symmetries}\label{sec:antipodal-vertex}

The maps $\varsigma$ and $\rho$ act on the four chords of
\Cref{lem:local-clean-circle}, and this subsection uses them to determine the
form of the strip operator on the module that the chords generate. The factor
swap $\varsigma$ exchanges the weights of the second and third factors, so we
combine it with an involution of the coefficients. Let $K$ be a field of
characteristic two, and let $f_1,f_2,f_3\in K^\times$ satisfy $f_1+f_2+f_3=0$.
Suppose that $K$ has an involutive automorphism $\sigma$ such that
\begin{equation}\label{eq:vertex-coefficient-involution}
 \sigma(f_1)=f_1,\qquad
 \sigma(f_2)=f_3,\qquad
 \sigma(f_3)=f_2.
\end{equation}
We equip $L$ and $T$ with the disc weights of \Cref{lem:triangle-lift} and
\Cref{lem:torus-potential}, where $\lambda_i=f_i^{-1}$ in both cases.

The symmetries will be applied to strips whose translation classes are
isolated, and we shall need to know that such strips have index one. The next
lemma is the general form of this step. It computes the index of a surjective
Fredholm linearization from the isolation of a zero in a slice transverse to
one kernel direction, which for strips will be the direction of translation.

\Needspace{5\baselineskip}
\begin{lemma}[An isolated orbit criterion]\label{lem:isolated-forward-slice}
Let $W$ and $Y$ be real Banach spaces, let $U\subset W$ be an open
neighborhood of $0$, and let $\mathcal F:U\to Y$ be $C^1$, with
$\mathcal F(0)=0$. Suppose that $\mathsf D=d\mathcal F(0)$ is Fredholm and
surjective. Let $\ell_0\in W^*$ and $v\in\ker\mathsf D$ satisfy $\ell_0(v)=1$.
If a continuous injection
\[
 \kappa:\{b\in U:\mathcal F(b)=0,\ \ell_0(b)=0\}\longrightarrow Z
\]
sends $0$ to an isolated point of a topological space $Z$, then
$\ind\mathsf D=1$.
\end{lemma}

\begin{proof}
We show that the zero set in the slice $\{\ell_0=0\}$ is a manifold of dimension
$\ind\mathsf D-1$ near $0$ and that this dimension is zero. The restriction
$\mathsf D|_{\ker\ell_0}$ is surjective: if $\mathsf Dw=y$, then
$w-\ell_0(w)v\in\ker\ell_0$ and $\mathsf D(w-\ell_0(w)v)=y$. Its Fredholm index
is $\ind\mathsf D-1$, because $\ker\ell_0$ has codimension one in $W$. By the
implicit function theorem, the zero set of $\mathcal F|_{U\cap\ker\ell_0}$ near
$0$ is a manifold of this dimension. Since $\kappa$ is continuous and injective
and $\kappa(0)$ is isolated in $Z$, the point $0$ is isolated in this zero set.
The dimension is therefore zero, and $\ind\mathsf D=1$.
\end{proof}

We now apply the two symmetries $\varsigma$ and $\rho$ to the strips that
connect the four chords of \Cref{lem:local-clean-circle}. They act on the
solutions of the strip equation when the almost complex structures are chosen
compatibly with them, so we first describe the admissible structures. Let
$\mathcal N\subset X$ be the union of four disjoint closed neighborhoods of
the chord points $M_\pm,m_\pm$, each containing its chord point in its
interior. We choose them so that $\varsigma$ and $\rho$ permute them, and so
small that on a neighborhood of each component the
form $\omega$ has a primitive whose restrictions to $L$ and $T$ are exact. We
consider smooth families $J_t$, $0\le t\le1$, of $\omega$-compatible almost
complex structures on $X$ such that
\begin{equation}\label{eq:vertex-structures}
 \varsigma_*J_t=J_t,\qquad \rho_*J_t=-J_t,\qquad
 J_0=J_1=J_{\mathrm{prod}},\qquad
 J_t|_{\mathcal N}=J_{\mathrm{prod}}|_{\mathcal N}.
\end{equation}
The constant family $J_{\mathrm{prod}}$ satisfies all these conditions. We
call a family \emph{regular} if the linearized operator of every
nonstationary strip from $L$ to $T$ for $(H_\varepsilon,J_t)$ is surjective.
The next lemma shows that the resulting strip-counting operator on the four
generators squares to a scalar, and that the vanishing of this scalar forces
the operator itself to vanish.

\Needspace{8\baselineskip}
\Needspace{5\baselineskip}
\begin{lemma}\label{lem:vertex}
Let $0<\varepsilon<\pi$, let $K$, $f_1,f_2,f_3$ and $\sigma$ be as at the
beginning of this subsection, so that
\eqref{eq:vertex-coefficient-involution} holds, and put
$\lambda_i=f_i^{-1}$. Equip $L$ with the disc weight $\delta_L$ of
\Cref{lem:triangle-lift} and $T$ with the disc weight $\delta_T$ of
\Cref{lem:torus-potential}. Then regular families $J_t$ satisfying
\eqref{eq:vertex-structures} exist. For every such family, let $D$ be the
operator on the four-dimensional space $\CF_\chi(L,T_\lambda)$ with basis
$M_+,M_-,m_+,m_-$ that counts the rigid strips for $(H_\varepsilon,J_t)$ with
their weights $w(u)$. These counts are finite, and
\[
 D^2=q\,\id,\qquad q=(D^2)_{M_+M_+}.
\]
If $q=0$, then $D=0$.
\end{lemma}

\begin{proof}
The proof has six steps. We first show that regular families exist within the
symmetric class \eqref{eq:vertex-structures}. We then determine the mod-two
grading of the four generators and prove that both symmetries carry rigid
strips to rigid strips. The third step proves that the counts are finite, and
the fourth fixes the weights. In the fifth step the antipodal symmetry cancels
all counts between two chords on the same circle, which leaves four matrix
entries. In the last step the antipodal symmetry and the factor swap give the
relations among these entries from which the lemma follows.

\emph{The counting data.}
Fix $H=H_\varepsilon$ from \Cref{lem:local-clean-circle}. Both $\varsigma$ and
$\rho$ commute with its flow, so they preserve the ordered transverse pair
$(L,T_\varepsilon)$, where $T_\varepsilon=(\phi_H^1)^{-1}(T)$. We use the
Hamiltonian equation with boundary on $L$ and $T$.

We first show that a strip contained in $\mathcal N$ is stationary. Such a
strip $u$ lies in one component of $\mathcal N$ and therefore has the same
constant chord $x$ at both ends. Let $\alpha$ be a primitive of $\omega$ on a
neighborhood of this component, and let $g_L$ and $g_T$ be local primitives of
its restrictions to the two boundary Lagrangians. Finite energy gives
sequences of transverse slices, going to the two ends, on which
$\|\partial_su\|_{L^2}$ tends to zero. Since $u$ tends uniformly to $x$ and
$X_H(x)=0$, the Floer equation makes $\|\partial_tu\|_{L^2}$ tend to zero along
the same slices, and hence the integrals of the bounded form $\alpha$ over
these slices tend to zero. The two remaining boundary integrals are separately
$g_L(x)-g_L(x)$ and $g_T(x)-g_T(x)$, so the area of $u$ is zero. The
Hamiltonian correction coming from the two ends is also zero, and the energy
identity shows that $u$ is stationary. The same local exactness excludes
nonconstant discs contained in $\mathcal N$.

It follows that every nonstationary strip leaves $\mathcal N$. We show that
perturbations of $J_t$ at interior times, supported outside $\mathcal N$ and
subject to \eqref{eq:vertex-structures}, suffice for regularity. The main
step separates a strip from its images under the symmetries.
We remove the Hamiltonian by putting $v(s,t)=\phi_H^{-t}(u(s,t))$. For a
nonstationary strip, the four maps
\[
 v(s,t),\quad \varsigma v(s,t),\quad
 \rho v(-s,t),\quad \varsigma\rho v(-s,t)
\]
solve the same unperturbed equation, and we claim that they lie in distinct
translation classes. An equality between $v$ and a translate of $\varsigma v$
would make $\varsigma$ fix an asymptotic chord. This is impossible because
$\Fix(\varsigma)\cap L=\varnothing$: the equations $u_2=u_3$ and
$u_1+u_2+u_3=0$ would give $\norm{u_1}=2$. An equality $gv(-s,t)=v(s-a,t)$, for
$g=\rho$ or $g=\varsigma\rho$, would give a fixed point of $g$ at $s=a/2$.
Both of these maps negate the first sphere coordinate, so neither has a fixed
point. Every other pair of the four maps is reduced to one of these cases by
applying a group element.

Properties~(J4)--(J5) in the proof of \citep[Lemma~5.12]{KS02} concern any two
nonconstant solutions of the same strip equation that are not translates of
each other. For each of the three companions of $v$ and each positive integer
$N$, property~(J5) gives an open dense set of points at which $v$ avoids the
same-time image of the companion on $[-N,N]$. We intersect these sets with the
ordinary time-slice-injective set and exclude all asymptotic values of the
four maps. The resulting set is dense by Baire's theorem. It is also open,
because asymptotic convergence controls the two tails of each companion and
compactness controls the remaining finite window. Its points therefore have
neighborhoods in time and target that are disjoint from all three companion
images. We transport this separating set back to $u$ by the Hamiltonian change
of variables. Since $u$ leaves $\mathcal N$, we can choose a separating
interior point whose value lies outside $\mathcal N$.

Let $Y$ be a variation of the compatible structure localized near this time
and target value. The variation
\[
 Y+\varsigma_*Y-\rho_*Y-(\varsigma\rho)_*Y
\]
preserves the two symmetries and the prescribed round values. The supports of
its last three terms miss the strip, so its pairing with a cokernel element is
the same as that of $Y$. Elliptic regularity and unique continuation therefore
show that no nonzero cokernel element annihilates all such variations. This is
the localized argument of \citep[Proposition~5.13]{KS02}, applied to $v$ and
its three companions; the ordinary injective-point argument is given in
\citep[Sections~4--5]{FHS95}.

Next we arrange these variations into a family of structures parametrized by a
Hilbert space. We use the Cayley chart
\[
 \begin{gathered}
 J_C=J_{\mathrm{prod}}(I+C)(I-C)^{-1},\\
 C=C^*,\qquad CJ_{\mathrm{prod}}+J_{\mathrm{prod}}C=0,\qquad \|C\|<1,
 \end{gathered}
\]
where the adjoint and the norm are those of the round product metric. Among
the smooth self-adjoint fields that anticommute with $J_{\mathrm{prod}}$ and
have the prescribed support, choose a countable family that is dense in the
uniform norm, and form a weighted $\ell^2$-sum whose weights ensure
convergence in every $C^k$ norm. We average the coefficient fields $C$ under the four pushforwards
$1,\varsigma_*,\rho_*,(\varsigma\rho)_*$, with all signs positive.
Since $\rho_*J_{\mathrm{prod}}=-J_{\mathrm{prod}}$, the resulting
invariant $C$ gives $\rho_*J_C=-J_C$, while
$\varsigma_*J_C=J_C$. Restricting the parameters to a small ball
therefore gives a smooth family with the required symmetries and
fixed values.
The differential of
the Cayley chart is a fiberwise isomorphism. Thus, at every parameter, uniform
density of the coefficient fields gives uniform density of the allowed
structure variations.

Every member of the family is round near the same four constant chords. The
asymptotic operators at these chords are therefore independent of the
parameter and have a common positive spectral gap. We choose one exponential
weight $\delta$ with $0<\delta<1$, below this gap and below the end-decay
bounds, and keep it fixed for the whole family. For a strip $u$, write
$D_u:W^{1,4}_\delta\to L^4_\delta$ for its Fredholm linearization.

We claim that a single compact window contains all differences between the
structures throughout a neighborhood of $u$. Choose $r_\circ>0$ so that the closed
$3r_\circ$-ball about each chord point lies in the interior of $\mathcal N$.
Uniform convergence gives $S>0$ such that $u(s,t)$ lies within distance $r_\circ$
of the limiting chord of the corresponding tail for $|s|>S$. If a nearby map
$v$ satisfies $\sup_{s,t}d(v(s,t),u(s,t))<r_\circ$, its tails also lie in
$\mathcal N$. Sobolev embedding and the local tubular coordinates ensure this
uniform bound after the $W^{1,4}_\delta$ chart is shrunk. All members of the
parameter family agree with $J_{\mathrm{prod}}$ on these tails. Consequently
the physical residuals for the parametrized structure and for the reference
structure differ only on $[-S,S]\times[0,1]$, throughout this same chart, and
multiplying their difference by a smooth longitudinal cutoff equal to one on
$[-S,S]$ leaves the equation unchanged. A structure variation $Y$ contributes
$\mathsf A_u(Y)=Y_t(u)(\partial_tu-X_H)$, and
\[
 \|\mathsf A_u(Y)\|_{L^4_\delta}\le C_{u,\delta}\|Y\|_{C^0}.
\]

If $Y_p$ is the structure variation associated to a parameter direction $p$,
its derivative in the strip equation is $B_up=\mathsf A_u(Y_p)$. By the last
estimate, uniform approximation of structure variations gives approximation of
their contributions in $L^4_\delta$. The range of $D_u$ is closed, and its
cokernel $Q_u$ is finite-dimensional. The annihilator argument above and the
density of the parameter directions show that no nonzero functional on $Q_u$
vanishes on all parameter directions. The image of $B_u$ in $Q_u$ is a linear
subspace, so it is all of $Q_u$, and the universal linearization is surjective.
We apply the Sard--Smale theorem in a countable cover by the usual
exponentially weighted strip charts and obtain regularity for all
nonstationary strips within the prescribed class of data.

The stationary strips are regular as well. The height rotation preserves the
round complex structure. Near each stationary strip, pulling back by this
rotation therefore reduces the linearized equation to a constant strip
operator with two transverse Lagrangian boundary planes. After a unitary
change of coordinates this operator splits into scalar strip operators with
nonzero boundary angles, whose Fourier expansions give bounded inverses, also
for exponential weights smaller than the least angular gap. Thus the
stationary strips are regular of index zero. For the rest of the proof we fix
a regular family $J_t$.

\emph{The grading and the symmetry maps.}
We compute the mod-two degrees of the four generators from oriented
intersection signs. Orient $L$ by its identification with $\SO(3)$, orient $T$
as a product of circles, and transport the latter orientation to
$T_\varepsilon$. On $L$, the factor swap is right multiplication by a half-turn
about the first vector of a reference triangle, and the antipode is right
multiplication by a half-turn about its normal; both preserve orientation. On
$T$, the map $\varsigma$ reverses orientation by exchanging two circle
factors, whereas $\rho$ is a translation and preserves orientation. Since both
maps commute with the flow, they have the same signs on $T_\varepsilon$.
Finally, $\varsigma$ preserves the ambient orientation and $\rho$ reverses it.
Hence each of the two maps reverses the oriented intersection sign. The
mod-two Fredholm index is the difference of the oriented intersection
gradings \citep[Remark~7.45]{RS95}. Since $\varsigma$ exchanges $M_+$ with $M_-$ and $m_+$ with
$m_-$, while $\rho$ exchanges $M_\pm$ with $m_\pm$, the four degrees are, after
an overall shift,
\[
 \deg M_+=\deg m_-=0,\qquad
 \deg m_+=\deg M_-=1.
\]

We next prove that both symmetries preserve the set of rigid strips. Give the
strip maps the compact-open topology on the compactified strip square. Both
symmetries act continuously on the space of nonstationary strips. The factor
swap commutes with longitudinal translation, and the antipodal reversal
\begin{equation}\label{eq:antipodal-strip-reversal}
 r(u)(s,t)=\rho\bigl(u(-s,t)\bigr)
\end{equation}
changes a translation by $a$ into a translation by $-a$. Their inverses have
the same continuity properties, so both maps induce homeomorphisms of the
translation quotients and therefore preserve the isolated orbits. By
\Cref{lem:translation-quotient} every index-one class is isolated,
since the quotient near it is a zero-dimensional manifold. It remains
to show that a nonstationary strip whose translation class is isolated has
index one, which we deduce from \Cref{lem:isolated-forward-slice}.

Fix a nonstationary strip $u$ whose translation class is isolated, and use a
boundary-adapted chart $b\mapsto u_b$ in the weighted space
$W^{1,4}_\delta$, at the positive weight $\delta$ fixed above. Exponential
decay \citep{RS01} puts the translation vector $\partial_su$ in this space, and
differentiating the equation gives $D_u\partial_su=0$. Choose a smooth covector
field $\varkappa$ along $u$, supported in a compact subset of the strip
interior, such that the functional
\[
 \ell_0(b)=\int_{\R\times[0,1]}\varkappa(b)\,ds\,dt
 \qquad\text{satisfies}\qquad \ell_0(\partial_su)=1.
\]
The fiberwise inverse of the tubular coordinates on the support of $\varkappa$
defines a continuous phase $\mathfrak p$ on nearby strip maps, with
$\mathfrak p(u_b)=\ell_0(b)$.

We show that the zeros of the strip section with $\ell_0(b)=0$ and $b$ small
represent distinct translation classes. For $u^a(s,t)=u(s+a,t)$, the shift
derivative satisfies
$\left.\frac{d}{da}\mathfrak p(u^a)\right|_{a=0}=1$. This derivative remains
continuous in the compact-open topology of maps: after the integration
variable is translated, it falls on the smooth compactly supported kernel that
defines the phase. The shift derivative is therefore positive on a smaller
neighborhood, and strict monotonicity together with the intermediate value
theorem gives a unique small shift to the phase-zero slice, depending
continuously on the map. Larger shifts are excluded in two ranges. Translation
acts freely on nonstationary strips, so by continuity and compactness shifts
in any fixed compact interval away from zero cannot identify two sufficiently
close maps. Uniform closeness on the compactified square excludes sufficiently
large shifts: on a fixed interior window the shifted map approaches an end
chord, whereas $u$ has two distinct values at the same transverse time.
Elliptic regularity and the weighted end estimates show that nearby zeros of
the strip section define finite-energy strips. The zeros with $\ell_0(b)=0$
therefore map continuously and injectively to the translation quotient, and
$b=0$ goes to the isolated class of $u$.

We can now apply \Cref{lem:isolated-forward-slice} to the strip section in this
chart, with the surjective operator $D_u$, the functional $\ell_0$, the kernel
vector $\partial_su$ and the translation quotient as the target space. It gives
$\ind D_u=1$. Both symmetries therefore preserve the sets of isolated strips with fixed
ends, and every strip in those sets has the required index and grading.

\emph{Finite vertex counts.}
Every rigid strip has index one. The index-one conclusion of
\Cref{prop:ordinary-ends} gives finiteness for each pair of ends.
The operator $D$ is therefore given by the finite count
\eqref{eq:finite-strip-count} over $K$. The same data and weights are kept
fixed when the diagonal entry of $D^2$ is studied in
\Cref{par:diagonal-support}.

\emph{The weights.}
We write the weights as monomials with integral exponents. Consider the three
doubled projection degrees on $L$ and the three coordinate half-Maslov indices
on $T$. Their restrictions to absolute classes are the same doubled sphere
degrees. The labeled-chain construction of \Cref{subsec:weights}, with
coefficient group $\Z^3$, therefore gives one evaluation
$\mathscr E_{\mathbb Z}$ with these restrictions. For an open labeled class $a$
we define
\[
 w(a)=\prod_{i=1}^3 f_i^{-\mathscr E_{\mathbb Z}(a)_i}.
\]
Since $\lambda_i=f_i^{-1}$, this evaluation restricts to $\delta_L$ and
$\delta_T$ on the two kinds of disc classes. A different choice of evaluation
conjugates the matrix of $D$ by diagonal units. Such a conjugation leaves the
scalar square unchanged and preserves the vanishing of $D$, so it suffices to
prove the lemma for these weights.

\emph{Antipodal cancellation on each circle.}
We compare the weights of $u$ and $r(u)$. Antipodal composition negates the
sphere degrees and both relative degree characters. For the triangle this is
naturality of the doubled absolute class; for the torus it is the sign change
of the coordinate Maslov indices. Longitudinal reversal also reverses the
oriented labeled class, so $[r(u)]=-\rho_*[u]$. Consequently
$a\mapsto w(-\rho_*a)$ and $a\mapsto w(a)$ have the same sphere and disc
restrictions, and their ratio is constant on classes with the same end chain.
For every ordered pair $x,y$ of generators there is therefore a unit
$c_{xy}\in K^\times$, independent of $u$, such that
\begin{equation}\label{eq:vertex-reversal-relation}
 w(r(u))=c_{xy}w(u)\qquad(u:x\to y).
\end{equation}

Suppose now that $y=\rho x$, so that $x$ and $y$ are the two chords on one
circle. The reversal sends a strip $x\to y$ to a strip
$\rho y\to\rho x$, that is, again to a strip $x\to y$, and is an involution of
this fiber. Its action on translation classes is free: a class fixed by the
reversal would have a representative with a fixed point of $\rho$ at its
longitudinal midpoint. If the fiber is empty, its count is zero. Otherwise we
apply \eqref{eq:vertex-reversal-relation} twice to one strip. Its weight is a
unit, so $c_{xy}^2=1$. In the characteristic-two field $K$ this gives
$(c_{xy}+1)^2=0$, hence $c_{xy}=1$. Reversal thus partitions the finite fiber
into pairs of equal weight, and its count is zero. This applies in both
directions on both intersection circles.

\emph{The factor swap.}
The automorphism $\sigma$ fixes $\lambda_1$ and exchanges $\lambda_2$ and
$\lambda_3$. Naturality of the doubled projection degrees and of the torus
half-Maslov indices gives
\[
 \delta_L(\varsigma_*B)=\sigma\bigl(\delta_L(B)\bigr),
 \qquad
 \delta_T(\varsigma_*B)=\sigma\bigl(\delta_T(B)\bigr).
\]
The same identity holds for the sphere character. Hence
$a\mapsto w(\varsigma_*a)$ and $a\mapsto\sigma(w(a))$ agree on closed labeled
classes, and on open classes their ratio depends only on the ends. For each
ordered pair $x,y$ of generators this gives a unit $b_{xy}\in K^\times$ such
that
\[
 w(\varsigma u)=b_{xy}\,\sigma(w(u))\qquad(u:x\to y).
\]
Summing over the finite strip fibers gives the same relation between their
counts.

We now compute $D$ and $D^2$. A rigid strip has index one, so $D$ changes the
mod-two degree. The coefficients between the two chords of one circle vanish by
the previous step. The image of $M_+$, which has degree zero, therefore has no
component along $M_+$ and $m_-$ by parity and none along $m_+$ by the
cancellation, and the other three generators are treated in the same way.
There remain four scalars $s_1,\dots,s_4\in K$, the weighted counts of the
rigid strips $m_+\to m_-$, $M_+\to M_-$, $m_-\to m_+$ and $M_-\to M_+$,
respectively, and
\begin{equation}\label{eq:vertex-central-differential}
 \begin{aligned}
 DM_+&=s_2M_-,&\qquad DM_-&=s_4M_+,\\
 Dm_+&=s_1m_-,&\qquad Dm_-&=s_3m_+.
 \end{aligned}
\end{equation}
Applying $D$ once more gives
\[
 \begin{aligned}
 D^2M_+&=s_2\,DM_-=s_2s_4M_+,&\qquad D^2M_-&=s_4\,DM_+=s_2s_4M_-,\\
 D^2m_+&=s_1\,Dm_-=s_1s_3m_+,&\qquad D^2m_-&=s_3\,Dm_+=s_1s_3m_-.
 \end{aligned}
\]
Thus $D^2$ is diagonal, its two entries on the generators $M_\pm$ are $s_2s_4$,
and its two entries on $m_\pm$ are $s_1s_3$.

To compare the two products, consider a closed pair of rigid strips
$u:M_+\to M_-$ and $v:M_-\to M_+$. Reversing both strips and their order gives
the pair $r(v):m_+\to m_-$ and $r(u):m_-\to m_+$, which is closed at $m_+$. The
sum of its labeled classes is $-\rho_*([u]+[v])$, and $-\rho_*$ preserves the
character on closed classes, so the two pairs have the same weight:
$w(r(v))\,w(r(u))=w(u)\,w(v)$. This correspondence is a bijection between the
pairs counted by $s_2s_4$ at $M_+$ and those counted by $s_1s_3$ at $m_+$.
Therefore
\begin{equation}\label{eq:vertex-cross-product}
 q=s_2s_4=s_1s_3,\qquad D^2=q\,\id .
\end{equation}

Finally, the swap exchanges $M_+$ with $M_-$ and $m_+$ with $m_-$. It therefore
interchanges the ends of each of the two kinds of crossing: it carries the
strips $M_+\to M_-$ bijectively to the strips $M_-\to M_+$, and the strips
$m_+\to m_-$ to the strips $m_-\to m_+$. Summing the weight identities over the
two complete fibers gives, with the units $b=b_{M_+M_-}$ and $b'=b_{m_+m_-}$,
\begin{equation}\label{eq:vertex-swap-relations}
 s_4=b\,\sigma(s_2),\qquad s_3=b'\,\sigma(s_1).
\end{equation}
If $q=0$, then $b\,s_2\,\sigma(s_2)=0$ and $b'\,s_1\,\sigma(s_1)=0$. Since $K$
is a field and $\sigma$ is injective, $s_2=0$ and $s_1=0$, and then $s_4=0$ and
$s_3=0$ by \eqref{eq:vertex-swap-relations}. Hence $D=0$.
\end{proof}

\subsection{The support of the diagonal entry}\label{par:diagonal-support}

In this subsection we determine which monomials in the coefficients
$f_1,f_2,f_3$ can occur in the scalar $q$ of \Cref{lem:vertex}. To separate the
monomials, we temporarily replace $f_1,f_2,f_3$ by three independent variables
$X_1,X_2,X_3$. We keep the Hamiltonian $H_\varepsilon$ and the regular
family $J_t$ of \Cref{lem:vertex} for the pair $(L,T_\lambda)$, and we write
$a=M_+$.

Let $\mathscr E_{\mathbb Z}$ be the $\Z^3$-valued evaluation from the proof of
\Cref{lem:vertex}. It is given by the doubled projection degrees on the
triangle and by the coordinate half-Maslov indices on the torus. On sphere
classes these give the same three integers, so capping the two boundary loops
gives a well-defined \emph{total degree} $d=(d_1,d_2,d_3)\in\Z^3$ for every
closed labeled class, in particular for every strip from $a$ to $a$ and for
every closed pair of strips $a\to z\to a$. We give an open labeled class $c$
the weight $X^{-\mathscr E_{\mathbb Z}(c)}$ in the field
$\Ftwo(X_1,X_2,X_3)$, where
\[
 X^{-d}=\prod_{i=1}^3X_i^{-d_i}.
\]
By \eqref{eq:pair-weight}, the product of the two open weights of a closed pair
of total degree $d$ is $X^{-d}$, independently of the reference caps. Let $D$
now denote the operator that counts rigid strips with these weights. The
coefficient of $X^{-d}$ in
\[
 q=(D^2)_{aa}=\sum_z D_{az}D_{za}
\]
is the parity of the number of all ordered pairs of rigid strips $a\to z\to a$
of total degree $d$, over the complete set of chords $z$.
All closed pair weights and their sum $q$ lie in the Laurent polynomial ring
$\Ftwo[X_1^{\pm1},X_2^{\pm1},X_3^{\pm1}]$. Evaluating this ring at the
units $X_i=f_i$ recovers the scalar of \Cref{lem:vertex}.
The following lemma shows
that at most six degrees contribute, namely those of the discs of Maslov index
two with boundary on one of the two Lagrangians.

\Needspace{8\baselineskip}
\Needspace{5\baselineskip}
\begin{lemma}\label{lem:pair-square}
Let $q=(D^2)_{M_+M_+}\in\Ftwo(X_1,X_2,X_3)$ be the diagonal entry computed with
the weights $X^{-d}$ for the data of \Cref{lem:vertex}. Then
\begin{equation}\label{eq:pair-square}
 X_1X_2X_3\,q
   =\sum_{i=1}^3 (\epsilon_i X_j X_k+\epsilon_i' X_i^2),
 \qquad \epsilon_i,\epsilon_i'\in\Ftwo,
\end{equation}
where $\{i,j,k\}=\{1,2,3\}$ in each summand.
\end{lemma}

\begin{proof}
We fix a degree $d$ and study the space of unbroken index-two strips from $a$ to
$a$ of total degree $d$, modulo translation. Its broken ends are the pairs
counted by the coefficient of $X^{-d}$. We show that for all but six values of
$d$ it has only broken ends, so that their number is even.

Comparison with the stationary strip at $a$ in \eqref{eq:fixed-index-energy}
shows that every index-two strip from $a$ to $a$ has energy $2\pi$. Consider a
sequence of such strips of degree $d$ along which energy concentrates. A sphere
costs at least $4\pi$, so a disc forms. The disc consumes all the energy, and
the strip component of the limit is stationary. By \Cref{par:degrees}, the degrees of the
approaching strips are eventually those of the disc, so $d$ is the degree of a
single disc of Maslov index two. For a disc with boundary on the torus the
possible degrees are the coordinate vectors $e_i$, by
\Cref{lem:torus-potential}. For a disc with boundary on the triangle they are
$-e_i+e_j+e_k$ with $\{i,j,k\}=\{1,2,3\}$, by
\Cref{lem:triangle-classes,lem:triangle-lift}.

Now fix any degree $d$ outside this list of six. The only possible ends of the
space are then two-level breakings. We treat each closed labeled class of
degree $d$ separately. A broken pair belongs to the class that is the sum of
the labeled classes of its two strips, and the ordinary broken-strip collars of
\Cref{par:ordinary-ends} give one end for each pair in that class. Since the
full labeled class is locally constant by \Cref{subsec:ends-weights},
the regular slice charts restrict to that class. The cutting
argument of \Cref{lem:cutting}, applied with
weight one, shows that the number of broken pairs in each full class of this
degree is even. Only finitely many classes contain a broken pair, since the
rigid fibers are finite. Summing over these classes shows that the coefficient
of $X^{-d}$ in $q$ is zero, also when several classes have the same degree.

Hence $q$ is a combination, with coefficients in $\Ftwo$, of the six monomials
$X^{-e_i}=X_i^{-1}$ and $X^{e_i-e_j-e_k}=X_i/(X_jX_k)$. Multiplication by
$X_1X_2X_3$ turns them into $X_jX_k$ and $X_i^2$, which gives
\eqref{eq:pair-square}. The coefficients $\epsilon_i$ and $\epsilon_i'$ count the broken pairs
of degrees $e_i$ and $-e_i+e_j+e_k$, respectively, modulo two.
\end{proof}

\subsection{Preservation of the vertex degrees}\label{par:degrees}

We prove the property of degrees used in the proof of \Cref{lem:pair-square}.
A \emph{diagonal strip} is a strip from a chord to itself, and its three degrees
are the components of the total degree $d$ defined in
\Cref{par:diagonal-support}. We show that these degrees are the integrals of
three closed two-forms $\Omega_1,\Omega_2,\Omega_3$ that vanish on both boundary
Lagrangians, and that along a sequence of diagonal strips of energy $2\pi$ on
which a disc forms the degrees of the strips are eventually those of the disc.

We work in the coordinates given by the inverse Hamiltonian flow, in which the
strip equation is holomorphic for a time-dependent compatible structure. The
lower boundary lies on $L$ and the upper boundary on the transported torus
$T_\varepsilon=(\phi_{H_\varepsilon}^1)^{-1}(T)$, and these submanifolds meet
transversely. We transport the upper degree by the same rotation. With this
convention the isotopy of coordinates, applied to the whole square, preserves
the labeled degree. To see this, cap the two boundary loops and move each cap by
the isotopy at its boundary time. The resulting sphere class is unchanged, as
are the two relative evaluations with transported labels. The two vertical paths
of a diagonal strip move identically and enter with opposite signs.

\emph{The closed two-forms.}
For each $i$ we construct a smooth closed two-form $\Omega_i$ on $(S^2)^3$ that
vanishes on both boundary submanifolds and whose integral is the $i$-th degree.
We start with $\omega_i/(2\pi)$, where $\omega_i$ is the pullback of the area
form on the $i$-th sphere. On the triangle this form has a primitive, since
$H^2(L;\R)=0$. On $T_\varepsilon$ it vanishes, and we take the zero primitive
there. We extend both one-forms to a single ambient one-form as follows. Near an
intersection point we use coordinates in which the two submanifolds are the
coordinate planes, and add the pullbacks of the primitives under the two
projections. Away from the intersections we use tubular projections. A partition
of unity preserves both specified restrictions. The form $\Omega_i$ is
$\omega_i/(2\pi)$ minus the exterior derivative of this extension.

We check that the integral of $\Omega_i$ is the $i$-th degree. On the triangle
the integral over a relative class is $d_i$, since it takes the doubled sphere
degrees on absolute classes and twice each relative class comes from a sphere.
On the torus the integrals over the coordinate hemispheres give the coordinate
half-Maslov index. Capping the boundary loops proves the assertion for the
closed labeled class of a diagonal strip. To apply this to a strip of infinite
length, one can first cut it at finite ends and join the short paths to the
limiting intersection point in the coordinate ball. The added integrals tend to
zero by exponential convergence.

\emph{Formation of a disc.}
Suppose now that a disc forms along diagonal strips of energy $2\pi$. Local
rescaling gives a nonconstant disc for the structure at the corresponding time
boundary. A sphere is impossible, and this one disc uses all of the energy
$2\pi$ by monotonicity. On compact subsets of the rescaled half-plane the
integrals of $\Omega_i$ over the strips converge to those over the disc. On any
remaining region $U$ we have
\[
  \left|\int_U v^*\Omega_i\right| \le C E(v;U)
\]
for the flow-transformed map $v$, since the equation gives $v_t=J_t(v)v_s$ and
all the structures are uniformly compatible on the compact target. We exhaust
the half-plane by compact half-discs. The energy outside the corresponding
regions tends to zero in the iterated limit, first along the sequence and then
in the exhaustion. The integrals of $\Omega_i$ over the strips therefore converge
to the integral over the disc. Since the degrees are integers, each of the three
degrees of the strips eventually equals that of the disc. This
argument also covers a disc whose center escapes to an end of the strip.

\Needspace{8\baselineskip}
\section{Proof of the main theorem}\label{sec:proof}

By \Cref{lem:cubic-reduction}, it suffices to construct an $S^2$-flow on a
nonempty loopless bridgeless cubic graph $G=(V,E)$, and by the encoding of
\Cref{sec:reduction} every point of $L_V\cap L_E$ gives such a flow. This section
proves that $L_V\cap L_E\ne\varnothing$. We first choose the coefficient field
$K$ and the weights from a nowhere-zero circulation of $G$ with values in $K$,
and we check that these weights are compatible on every Lagrangian and every
cobordism that occurs in the argument. We then show that the scalar $q$ of
\Cref{lem:vertex} vanishes at every vertex, so that the strip-counting operator
of $L_V$ and the product of equators is zero and violates the kernel-image
condition \eqref{eq:kernel-image}. Finally we pass from this stage, which has a
torus on every edge, to $L_E$, one edge at a time: by \Cref{lem:edge-triangle},
the failure of the kernel-image condition persists at each step, and at the last
stage it forces $L_V$ and $L_E$ to intersect.

\subsection{The coefficient field}\label{subsec:coefficients}

We construct the field $K$ together with a circulation $f:E\to K^\times$, and we
verify that $K$ has the symmetry which \Cref{lem:vertex} requires at each
vertex. Order the edges of $G$ as $e_0,\ldots,e_{m-1}$. For each $j$ choose a
circulation $z_j:E\to\Ftwo$, that is, a function whose values on the three edges
at every vertex sum to zero, such that $z_j(e_j)=1$. For example, $z_j$ can be
the indicator function of a circuit through $e_j$, which exists because $G$ is
bridgeless. Let $U_0,\ldots,U_{m-1}$ be independent variables and put
\[
 K=\Ftwo(U_0,\ldots,U_{m-1}),\qquad
 f_e=\sum_j z_j(e)U_j\quad(e\in E).
\]
Since every $z_j$ is a circulation, so is $e\mapsto f_e$: if $f_1,f_2,f_3$
denote the values of $f$ on the three edges at a vertex, then $f_1+f_2+f_3=0$.
Moreover, every $f_e$ is nonzero, because the coefficient of $U_j$ in $f_{e_j}$
is $z_j(e_j)=1$.

\Cref{lem:vertex} assumes that $K$ has an involutive automorphism $\sigma$ which
fixes $f_1$ and exchanges $f_2$ and $f_3$, as in
\eqref{eq:vertex-coefficient-involution}. We construct $\sigma$ at a given
vertex, with $f_1,f_2,f_3$ as above. Each $f_i$ is a linear form in the
variables $U_j$, and we regard it as a linear form on $\Ftwo^m$. There is a
vector $a=(a_0,\ldots,a_{m-1})\in\Ftwo^m$ such that
\[
 f_1(a)=0,\qquad f_2(a)=f_3(a)=1.
\]
Indeed, $f_1$ and $f_2$ are nonzero, and they are distinct since
$f_1+f_2=f_3\ne0$; over $\Ftwo$ they are therefore linearly independent. We can
thus prescribe $f_1(a)=0$ and $f_2(a)=1$, and then
$f_3(a)=f_1(a)+f_2(a)=1$.

Define a substitution on the polynomial ring $\Ftwo[U_0,\ldots,U_{m-1}]$ by
\[
 \sigma(U_j)=U_j+a_jf_1.
\]
By linearity, $\sigma(g)=g+g(a)f_1$ for every linear form $g$. Applied to
$f_1,f_2,f_3$, this formula gives
\[
 \sigma(f_1)=f_1,\qquad
 \sigma(f_2)=f_2+f_1=f_3,\qquad
 \sigma(f_3)=f_3+f_1=f_2,
\]
where the last two equalities use $f_1+f_2+f_3=0$ and characteristic two. Since
$\sigma$ fixes $f_1$, applying it twice adds the term $a_jf_1$ twice, so
\[
 \sigma^2(U_j)=\sigma(U_j)+a_j\sigma(f_1)=U_j+2a_jf_1=U_j.
\]
The substitution is therefore an involutive automorphism of the polynomial ring,
and it extends to an involution of its fraction field $K$. This involution
depends on the vertex. The characters of a vertex factor involve only the three
weights of the incident edges, so we may choose $\sigma$ separately at each
vertex and use it only in the argument at that vertex.

We now fix the weights. For every $e\in E$ put $\lambda_e=f_e^{-1}$.
On $M=(S^2)^{\mathcal H}$ assign the weight $\lambda_e^2$ to both
half-edge sphere factors of each edge $e$; this defines the sphere character
$\chi$. Grouping the half-edges by vertices and by edges gives two product
decompositions
\[
  M=\prod_{v\in V}X_v=\prod_{e\in E}X_e,\qquad
  X_v\cong(S^2)^3,\quad X_e\cong S^2\times S^2,
\]
and $\chi$ is the product of its restrictions to the factors in either
decomposition.

\subsection{Integral coefficient characters}\label{subsec:integral-characters}

The disc weights on the vertex and edge factors were defined separately, by
\Cref{lem:triangle-lift,lem:torus-potential,lem:edge}. The comparisons on $M$
require one labeled evaluation, in the sense of \Cref{subsec:weights}, that
restricts to all of them. We obtain it by constructing the integer exponents of
all the weights at once, with coefficient group $\mathbb Z^E$, and then
evaluating these exponents at the circulation $f$. We do this first for $L_V$
and the Lagrangians on the edge side, and then for the edge cobordisms and for
the moving lower boundary of the cobordism comparison.

The orientation of $G$ fixed in \Cref{sec:reduction} identifies $\mathcal H$
with $E\times\{0,1\}$, where $(e,0)$ is the half-edge at the tail of $e$ and
$(e,1)$ is the half-edge at its head. We write $p_{e,b}:M\to S^2$ for the
projection to the factor of $(e,b)$ and $x_{e,b}=p_{e,b}(x)$ for the
corresponding coordinate of $x\in M$. For $S\subseteq E$ let
\[
 Y_S=\prod_{e\in S}A_e\times\prod_{e\notin S}(\mathcal E\times\mathcal E)
\]
be the Lagrangian with the antidiagonal $A_e$ on the edges of $S$ and a product
of two equators on every other edge. In particular, $Y_\varnothing$ is the
product of equators and $Y_E=L_E$. For $s\in H_2(M;\mathbb Z)$ define
\[
 \mathfrak d_M(s)_e
   =2\bigl(\deg((p_{e,0})_*s)+\deg((p_{e,1})_*s)\bigr)\qquad(e\in E).
\]
This is a homomorphism $\mathfrak d_M:H_2(M;\mathbb Z)\to\mathbb Z^E$, and its
component at $e$ is the exponent of $\lambda_e$ in $\chi(s)$. The next lemma
extends it to relative classes on all these Lagrangians simultaneously and
recovers the weights of the local constructions from the extensions.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:graph-integral-weights}
The pairs $(M,L_V)$ and $(M,Y_S)$, for every $S\subseteq E$, have integral degree
characters $\mathfrak d_V$ and $\mathfrak d_S$, with values in $\mathbb Z^E$,
that extend $\mathfrak d_M$. They determine one common labeled-chain evaluation
$\mathscr E_{\mathbb Z}:\mathcal P\to\mathbb Z^E$. For every assignment
$f:E\to K^\times$, the weights
\begin{equation}\label{eq:graph-integer-weights}
 \mathbf n(u)=-\mathscr E_{\mathbb Z}([u]),\qquad
 w_f(u)=\prod_{e\in E}f_e^{\mathbf n(u)_e}
\end{equation}
restrict to the vertex, torus and antidiagonal characters of
\Cref{lem:triangle-lift,lem:torus-potential,lem:edge}, respectively. The
exponent vector $\mathbf n(u)$ is independent of $f$.
\end{lemma}

\begin{proof}
We define the relative characters from projection degrees and check that they
extend $\mathfrak d_M$. We then pass to cohomology classes to obtain the common
evaluation, and finally compare its restrictions to single factors with the
characters of the local constructions.

\emph{The character of $L_V$.}
At each vertex choose a numbering of its three incident half-edges. For
$h\in\mathcal H$, write $v(h)$ for its vertex and $i(h)\in\{1,2,3\}$ for its
number. Let $p_v:M\to X_v$ be the projection to the three coordinates at $v$,
and let $d_i$ be the doubled projection degree of \Cref{lem:triangle-lift}.
Define
\[
 \mathfrak d_V(B)_e=\sum_{b=0}^1
 d_{i(e,b)}\bigl((p_{v(e,b)})_*B\bigr),\qquad B\in H_2(M,L_V;\mathbb Z).
\]
This is defined because each $p_v$ is a map of pairs from $(M,L_V)$ to $X_v$
with its triangle Lagrangian. On an absolute class the doubled degree is twice
the corresponding sphere degree, so $\mathfrak d_V$ restricts to
$\mathfrak d_M$.

\emph{The characters of the Lagrangians $Y_S$.}
For $e\in S$, the assignment $x\mapsto(x_{e,0},x_{e,1})$ is a map of pairs
\[
 (M,Y_S)\longrightarrow
 (S^2\times S^2,(S^2\times S^2)\setminus\Delta),
\]
because antipodal unit vectors are distinct. Let $I_e$ be the relative diagonal
degree pulled back along this map. For $e\notin S$, let $I_{e,b,\pm}$ be the
relative degree obtained by fixing one of the two poles and projecting to
$x_{e,b}$, as in the proof of \Cref{lem:torus-potential}. Set
\[
 \mathfrak d_S(B)_e=
 \begin{cases}
  2I_e(B),& e\in S,\\
  \displaystyle\sum_{b=0}^1\bigl(I_{e,b,-}(B)+I_{e,b,+}(B)\bigr),&e\notin S.
 \end{cases}
\]
The diagonal degree of an absolute class is the sum of its two projection
degrees, and each pole degree of an absolute class is the corresponding sphere
degree. In both cases the $e$th component is therefore twice the sum of the two
sphere degrees on $e$, so $\mathfrak d_S$ restricts to $\mathfrak d_M$ for every
$S$.

\emph{The common evaluation.}
The Lagrangian $L_V$ is a product of connected triangle Lagrangians, and every
$Y_S$ is a product of spheres and circles. All of them are connected, and
$H_1(M;\mathbb Z)=0$, so the relative first homology groups of the pairs
$(M,L_V)$ and $(M,Y_S)$ vanish. The integral Kronecker isomorphisms of
\Cref{subsec:weights}, with coefficient group $\mathbb Z^E$, therefore turn
$\mathfrak d_V$ and the characters $\mathfrak d_S$ into relative cohomology
classes that lift one ambient class, the class of $\mathfrak d_M$. We keep all
the labels $L_V$ and $Y_S$, $S\subseteq E$, simultaneously and apply the
labeled-chain construction once. The result is $\mathscr E_{\mathbb Z}$.

\emph{Restriction to a single factor.}
We include a single factor in $M$ by holding all other coordinates at fixed
points of the corresponding Lagrangians. Every inactive projection of pairs then
factors through $(\{*\},\{*\})$, whose relative second homology is zero. What
remains of the disc character is the doubled projection degree on a vertex
factor, the sum of the two pole degrees on an equator factor, and twice the
diagonal degree on an antidiagonal factor. By \eqref{eq:graph-integer-weights},
the weight of a disc is obtained by raising $\lambda_e=f_e^{-1}$ to these
exponents, which gives the disc characters of
\Cref{lem:triangle-lift,lem:torus-potential,lem:edge}.

\emph{Comparison with the vertex factors.}
At the stage $S=\varnothing$, where every edge carries equators, grouping the
half-edges by vertices identifies both relative characters, $\mathfrak d_V$ and
$\mathfrak d_\varnothing$, with the products of the characters of the vertex
factors. We use these characters in the product comparison of
\Cref{subsec:products}; all weights and counts lie in $K$. For fixed ends, the
weight of a strip inserted in one vertex factor differs from its weight in that
factor by a unit common to all such strips. If the counts in the factors vanish,
the corresponding counts with the graph coefficients therefore vanish as well.

\emph{Additivity.}
Cutting a strip adds the labeled classes, so it adds the vectors $\mathbf n$ and
multiplies the weights. A stationary strip has zero labeled class, also when its
Hamiltonian chord is nonconstant, and hence $\mathbf n=0$. The vector
$\mathbf n(u)$ is determined by $[u]$ and $\mathscr E_{\mathbb Z}$ alone, so it
is independent of $f$.
\end{proof}

The comparison at one edge takes place in $N=\CC\times M$, and its weights come
from the same construction once the characters are extended to the two boundary
labels that occur there: the edge cobordism as upper label, and the product of
$\CC$ with a Hamiltonian image of $L_V$ as lower label. We treat them in turn.

\emph{The edge cobordism.}
Fix an edge $e$ and write $\mathcal V_e=V_e\times Y'$ for the product cobordism of
\Cref{subsec:edge-triangle}, where $Y'$ is the product of the equators and
antidiagonals on the remaining edges. By \eqref{eq:edge-relative-surjection},
$m_e=\mu_{V_e}/2$ is an integral character on
$H_2(\CC\times X_e,V_e;\mathbb Z)$. We define a character on
$H_2(N,\mathcal V_e;\mathbb Z)$ with values in $\mathbb Z^E$ as follows. Its
$e$th component is the map induced by the projection of pairs
$(N,\mathcal V_e)\to(\CC\times X_e,V_e)$ followed by $m_e$, and every other
component is given by the same diagonal or pole maps of pairs as for the
characters $\mathfrak d_S$. The resulting character restricts on absolute
classes to $\mathfrak d_M\circ(\pr_M)_*$, where $\pr_M:N\to M$ is the projection.
It has the required characters on all three ends; on the end $A''\times Y'$ we
use the Hamiltonian identification of $A$ with $A''$ from
\Cref{subsec:edge-triangle}.

Let $\alpha\in H^2(M;\mathbb Z^E)$ be the ambient class determined by
$\mathfrak d_M$, and let $\beta_V\in H^2(M,L_V;\mathbb Z^E)$ be its relative lift
determined by $\mathfrak d_V$, as in the proof of
\Cref{lem:graph-integral-weights}. The cobordism $\mathcal V_e$ is connected and
$H_1(N;\mathbb Z)=0$, so $H_1(N,\mathcal V_e;\mathbb Z)=0$. The integral
Kronecker isomorphism therefore turns the character on
$H_2(N,\mathcal V_e;\mathbb Z)$ into a relative lift $\beta_{\mathcal V_e}$ of
$\pr_M^*\alpha$.

\emph{The moving lower boundary.}
The cobordism comparison of \Cref{prop:cone}, applied with $P=L_V$, uses a fixed
Hamiltonian image $P'=\phi(L_V)$ that is transverse to the ends of the
cobordism. Put $\mathcal Q=\CC\times P'$ and pull back $\beta_V$ along the map of
pairs
\[
 \varrho:(N,\mathcal Q)\longrightarrow(M,L_V),\qquad
 \varrho(z,x)=\phi^{-1}(x).
\]
Since $\phi$ is homotopic to the identity, the class
$\beta_{\mathcal Q}=\varrho^*\beta_V$ also restricts to $\pr_M^*\alpha$. Its
character is $\mathfrak d_{\mathcal Q}(B)=\mathfrak d_V(\varrho_*B)$.

In a moving comparison of \Cref{subsec:moving-boundary}, the lower boundary at
the longitudinal coordinate $s$ is $\Phi_{\rho(s)}(\gamma_0)\times P'$, the
product of $P'$ with the member of the isotopy of test curves reached at $s$.
Every such product lies in
$\mathcal Q$, so one cocycle representative of $\beta_{\mathcal Q}$ provides the
primitive on the lower side throughout the comparison. This is an instance of
the labeled-chain construction of \Cref{subsec:weights}: what that construction
requires of a boundary label is a subset of the ambient space together with a
relative cohomology class that lifts the common ambient class, and
$(\mathcal Q,\beta_{\mathcal Q})$ is such a pair. For each $z\in\CC$, the fiber
inclusion $i_z(x)=(z,x)$ satisfies $\varrho\circ i_z=\phi^{-1}$, and hence
\[
 i_z^*\beta_{\mathcal Q}=(\phi^{-1})^*\beta_V.
\]
Thus every end recovers the vertex character transported by $\phi$.

\emph{The weights of the comparison.}
The two relative lifts $\beta_{\mathcal V_e}$ and $\beta_{\mathcal Q}$ of
$\pr_M^*\alpha$ provide one labeled evaluation on $N$, whose primitive on the
moving lower boundary is pulled back from $P'$. Evaluating its integer exponents
at the values $f_e$, as in \eqref{eq:graph-integer-weights}, gives the weights
used in \Cref{prop:cone}. These weights are multiplicative throughout the
comparison, by the same additivity of labeled classes as in
\Cref{subsec:weights}.

\subsection{Independence of the distinguished half-edge}\label{subsec:order}

The height of \Cref{lem:local-clean-circle} rotates the first of the
three spheres at a vertex, so the operator of \Cref{lem:vertex} depends
on an ordering of the three half-edges there. In this subsection we show
that its scalar square is the same for all orderings. The proof compares
the graph operators for different orderings with one auxiliary operator,
defined on the pair formed by $L_V$ and the product of equators.

We use the same small height and the same regular symmetric vertex data
at all vertices and for all orderings. An ordering
$\varpi=(\varpi_v)_{v\in V}$ consists of a bijection $\varpi_v$ from
$\{1,2,3\}$ to the set of half-edges at $v$, for every $v\in V$. It
identifies the three sphere factors at $v$ with those of the ordered model
$(S^2)^3$ of \Cref{sec:vertex}, and we pull back the data of the model,
including its almost complex structure, along this identification. Let
$C_\varpi$ be the module generated by the resulting chords from $L_V$ to
the product $T_\lambda\subset M$ of the equators of all the sphere factors,
weighted as in \Cref{lem:torus-potential}, and let $d_\varpi$ be its strip
operator. We call $d_\varpi$ the \emph{split} operator of $\varpi$. For
units $g_1,g_2,g_3$ as in \Cref{lem:vertex}, let $q(g_1,g_2,g_3)$ denote
the scalar $q$ of that lemma for the coefficients $f_i=g_i$; the half-edge
carrying $g_1$ is the distinguished one. The coefficient involution required
in \Cref{lem:vertex} is available for every numbering of the half-edges at a
vertex, by \Cref{subsec:coefficients}. For a half-edge $h$ let $f_h$ be
the value of $f$ on the edge containing $h$. We claim that, with the
product evaluation,
\begin{equation}\label{eq:split-square}
 d_\varpi^2=\left(\sum_{v\in V}q(f_{\varpi_v(1)},f_{\varpi_v(2)},
                                     f_{\varpi_v(3)})\right)\id .
\end{equation}
By the local exactness argument in the proof of \Cref{lem:vertex}, each
inactive stationary strip is isolated. Formula
\eqref{eq:product-differential} with the product evaluation therefore
expresses $d_\varpi$ as the sum of the vertex operators, each acting on
its own factor of the tensor product. Operators on distinct factors
commute, so the mixed terms in the square of this sum cancel in
characteristic two, and \eqref{eq:vertex-cross-product} evaluates the
square of each vertex operator. This proves \eqref{eq:split-square} for the
product evaluation. A change of evaluation conjugates the whole matrix of
$d_\varpi$ by a single diagonal matrix of units, which leaves a scalar
square unchanged, so the formula holds for every evaluation.

The right-hand side of \eqref{eq:split-square} is a sum over the vertices.
If two orderings differ at one vertex only, then comparing the squares of
their split operators compares the two values of $q$ at that vertex. The
next lemma uses this comparison to show that $q$ is a symmetric function of
the three values at a vertex.

\Needspace{5\baselineskip}
\begin{lemma}[Changing the distinguished half-edge]\label{lem:order}
Fix an ordering of the three half-edges at every vertex of $G$. The height
$\varepsilon$ and the regular symmetric vertex data of \Cref{lem:vertex}
can be chosen, the same at all vertices, so that the following holds for
the scalars $q$ formed with them. Let $v\in V$, and let $f_1,f_2,f_3$ be
the values of $f$ on the three edges at $v$, in the fixed order. Then
\[
 q(f_1,f_2,f_3)=q(f_2,f_1,f_3)=q(f_1,f_3,f_2),
\]
and more generally $q(f_{\pi(1)},f_{\pi(2)},f_{\pi(3)})=q(f_1,f_2,f_3)$ for every
permutation $\pi$ of $\{1,2,3\}$.
\end{lemma}

\begin{proof}
Let $\mathcal O$ be the finite set consisting of the fixed ordering and of
all orderings obtained from it by permuting the half-edges at a single
vertex. We construct one vector space $W\neq0$ with an endomorphism $Q$,
and for each $\varpi\in\mathcal O$ an isomorphism $I:C_\varpi\to W$ with
$Q\circ I=I\circ d_\varpi$. Then $Q^2$ is the scalar
\eqref{eq:split-square} for every $\varpi\in\mathcal O$, and the lemma
follows by comparing these scalars. The maps $I$ are continuation maps. To
see that they are isomorphisms, we bound the dimension of $W$ from above
and show, by an energy estimate, that $I$ has a left inverse up to a
nilpotent error.

\emph{The common end.}
Keep the first edge $e_0$ of the graph fixed. In the torus comparison of
\eqref{eq:compact-one-sided-retracts} for this edge, let $W$ be the
auxiliary incoming torus module and $Q$ its operator. We use the same $W$
and $Q$ for all $\varpi\in\mathcal O$. The modules $C_\varpi$ of the
ordinary torus stage all have dimension $4^{|V|}$, by
\Cref{lem:local-clean-circle}. We choose the data so that
\begin{equation}\label{eq:torus-chords}
 \dim W\le 4^{|V|}.
\end{equation}

A common end is possible because the lower Lagrangian, as a subset of the
half-edge product, is independent of the ordering, as are its character and
the equators. For the auxiliary end we use a Hamiltonian which is a sum of
small linear heights on the individual spheres; such a sum is given by a
height vector for each sphere. The split height of the fixed ordering is of
this form, and its torus chords are transverse by
\Cref{lem:local-clean-circle}. By the implicit function theorem, each of
these chords continues to a unique nearby chord for all height vectors near
the split one. For height vectors sufficiently close to the split one there
are no further chords. Otherwise there would be a sequence of height
vectors converging to the split one, together with chords whose initial
points lie outside fixed neighborhoods of the initial points of the
$4^{|V|}$ split chords. A subsequence of these initial points would
converge on the compact lower Lagrangian, and its limit would be the
initial point of a further chord at the split height. This proves
\eqref{eq:torus-chords} for all height vectors in a neighborhood of the
split one.

We next choose the height vector in that neighborhood so that the chords
are transverse for all the required upper ends. Near zero, variation of the
height axis on each sphere spans the tangent plane at the final point of
the rotated path; this follows by differentiating the rotation at zero and
from compactness. The universal map that sends an initial point and a
height vector to the final point is therefore a submersion there. Sard's
theorem, applied to the inverse images of the upper Lagrangians, excludes
a set of height vectors of measure zero for each of the finitely many upper
Lagrangians. We choose the
split height $\varepsilon$ small enough to lie in the range where the
submersion property holds.

The remaining choices are made in the following order. The nonempty
interval of admissible vertex heights is first restricted by the size
bounds of the next step. After choosing the split height and the auxiliary
height vector, we take a cylindrical collar contained in all the permitted
ones, and choose a positive exponential weight strictly below the minimum
of $1$ and the available spectral and decay bounds, including
those for the ordinary stages. An end without chords imposes no
spectral bound. We select the
symmetric local structure of \Cref{lem:vertex} at that weight and use its
pullbacks at every vertex. In the common space of auxiliary end
perturbations we take the finite intersection of the residual sets for the
orderings in $\mathcal O$, keeping the same full chord paths and reference
caps for all of them. A different compatible choice of reference surfaces
conjugates $Q$ by diagonal units. The comparisons out of the different
modules $C_\varpi$ may be selected separately.

\emph{The energy allowance.}
For each $\varpi\in\mathcal O$, let $H_\tau$ be the Hamiltonian of the
homotopy based at $C_\varpi$, with neck parameter $\tau\ge0$. We choose the
data so that
\begin{equation}\label{eq:small-trip}
 \sup_{\tau\ge0}\int_{\R\times[0,1]}
      \max_{p\in M}|\partial_sH_{\tau}(s,t,p)|\,ds\,dt<\pi .
\end{equation}
This bound is imposed on the torus round trip at the first edge. To see
that the sizes can be chosen in this way, interpolate between the two small
Hamiltonians at the ends with a fixed cutoff, and take the two perturbations
in small balls. For each resulting transition Hamiltonian $H'$ the quantity
\[
 \|H'\|_\infty+\int_{\R\times[0,1]}\max_M|\partial_sH'|\,ds\,dt
\]
is small, since the perturbation has bounded source support and bounded
$C^1$ norm per unit parameter. Translating the two transitions preserves
these bounds. Splicing the transitions $H'_1$ and $H'_2$ with a fixed
cutoff $\beta(s)$ costs at most
$\|\beta'\|_1(\|H'_1\|_\infty+\|H'_2\|_\infty)$ in addition to their two
derivative bounds, even where the windows overlap. The cutoff contracting
the splice to the base depends only on $\tau$. The relative perturbation has
bounded amplitude and fixed source support, so its contribution is also
arbitrarily small for a suitable choice of the parameter ball. These sizes
are set before the regular data are selected.

\emph{The comparison map.}
Fix $\varpi\in\mathcal O$ and abbreviate $d=d_\varpi$. The torus comparison
gives maps $I:C_\varpi\to W$, $R:W\to C_\varpi$ and
$h:C_\varpi\to C_\varpi$ with
\[
 Q\circ I=I\circ d,\qquad R\circ I=\id+d\circ h+h\circ d .
\]
We show that $d\circ h+h\circ d$ is nilpotent, by comparing the energy of
the strips counted by $d$ with that of the strips counted by $h$.

Every nonzero entry of $d$ is realized by a rigid strip of energy $\pi$.
Such a strip is nonstationary at one vertex only, and by
\eqref{eq:vertex-central-differential} its two ends at this vertex are
exchanged by the factor swap $\varsigma$ of \Cref{sec:vertex}. Applying
$\varsigma$ to the active factor gives a return strip of equal energy. The
strip and its return form a closed pair of total index two, whose class has
area $2\pi$ by \eqref{eq:closed-labelled-area} and the relative index
formula. The Hamiltonian terms at the ends cancel in the pair, so the two
energies add up to $2\pi$ and each equals $\pi$.

Consider now the directed graph on the generators of $C_\varpi$ that has an
arrow from $x$ to $y$ whenever the entry of $d\circ h+h\circ d$ in row $y$
and column $x$ is nonzero. We claim that this directed graph has no directed
cycle. Suppose that it has one, of length $r>0$. For each of its arrows we
choose a nonzero summand in the matrix product. This summand is given by one
rigid strip counted by $d$ and one strip counted by $h$, in one of the two
orders. Concatenating these strips along the cycle gives a closed string
with $r$ rigid strips and $r$ strips counted by $h$. The rigid strips have
index $1$, and the strips counted by $h$ have index $-1$ when the parameter
is held fixed, so the sum of the indices is zero. The index formula of
\Cref{par:chain-index}, in its form for closed strings, applies to this string: the finite parameters of its
components may differ, while the ends are always those of the base
$C_\varpi$. In the sum over the string the two occurrences of each reference
cap have opposite signs, so the total Maslov index is zero, and by
\eqref{eq:closed-labelled-area} the total area is zero.

We compute the total energy of the string in two ways. The energy of each
strip is its area plus the Hamiltonian terms at its two ends plus, for a
strip counted by $h$, the integral of the curvature term $\partial_sH_\tau$
along the strip. The areas sum to zero, and the Hamiltonian terms at the
ends telescope around the string. By \eqref{eq:small-trip} each of the $r$
curvature integrals is less than $\pi$, so the total energy is strictly
less than $r\pi$. On the other hand, the $r$ rigid strips alone contribute
$r\pi$, and the energies of the other strips are nonnegative. This
contradiction proves the claim.

A finite directed graph without directed cycles has bounded path length, so
$d\circ h+h\circ d$ is nilpotent. Hence $R\circ I$ is invertible and $I$ is
injective. Since $\dim C_\varpi=4^{|V|}$, the bound
\eqref{eq:torus-chords} makes $I$ an isomorphism. From
$Q\circ I=I\circ d_\varpi$ we obtain
$Q^2\circ I=Q\circ I\circ d_\varpi=I\circ d_\varpi^2$, that is,
\[
 Q^2=I\circ d_\varpi^2\circ I^{-1}\qquad(\varpi\in\mathcal O).
\]
By \eqref{eq:split-square} the right-hand side is a scalar multiple of the
identity of $W$, with the scalar of $d_\varpi^2$. The space $W$ is nonzero
and $Q$ is the same for all $\varpi\in\mathcal O$, so the scalars in
\eqref{eq:split-square} agree for all these orderings. For two orderings
that differ only at $v$, the summands of the other vertices coincide and
cancel, which leaves the equality of the two values of $q$ at $v$. The
orderings in $\mathcal O$ include the transpositions $(12)$ and $(23)$ of
the fixed order at $v$ and all other permutations of it, so the lemma is
proved.
\end{proof}

\subsection{The quadratic at a vertex}\label{subsec:quadratic}

We now determine the scalar $q$. The support statement of
\Cref{lem:pair-square} and the symmetry of \Cref{lem:order} leave a single
possible nonzero value, and a factorization of $q$ over closed classes
excludes it, so that $q$ vanishes, as the next lemma states.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:quadratic}
Let $f_e$, $e\in E$, be the coefficients of \Cref{subsec:coefficients}, and
use the vertex data of \Cref{lem:order}. At every vertex, with incident
values $f_1,f_2,f_3$, the scalar $q=q(f_1,f_2,f_3)$ of \Cref{lem:vertex}
is zero.
\end{lemma}

\begin{proof}
\emph{The possible values.}
Write $x=f_1$, $y=f_2$ and $z=f_3=x+y$. The linear forms $x,y$ are nonzero
and distinct, hence linearly independent over $\Ftwo$. Extending them to a
basis of the linear forms shows that $x,y$ are algebraically independent.
In \eqref{eq:pair-square} we substitute $X_1=x$, $X_2=y$, $X_3=z=x+y$. In
characteristic two,
\[
 yz=xy+y^2,\qquad xz=x^2+xy,\qquad z^2=x^2+y^2,
\]
so the right-hand side becomes a quadratic form in $x,y$:
\[
 xyz\,q(x,y,z)=\alpha_1x^2+\alpha_2xy+\alpha_3y^2,\qquad
 \alpha_1,\alpha_2,\alpha_3\in\Ftwo.
\]
By \Cref{lem:order}, $q(x,y,z)=q(y,x,z)=q(x,z,y)$, and the product $xyz$ is
symmetric, so the quadratic form is unchanged when $x,y$ are exchanged and
when $y$ is replaced by $z=x+y$. The first substitution gives
\[
 \alpha_1x^2+\alpha_2xy+\alpha_3y^2
 =\alpha_3x^2+\alpha_2xy+\alpha_1y^2,
\]
hence $\alpha_1=\alpha_3$. The second gives
\[
 \alpha_1x^2+\alpha_2x(x+y)+\alpha_3(x+y)^2
 =(\alpha_1+\alpha_2+\alpha_3)x^2+\alpha_2xy+\alpha_3y^2,
\]
and comparison of the coefficients of $x^2$ gives $\alpha_2=\alpha_3$.
Therefore $xyz\,q$ is either $0$ or $x^2+xy+y^2$.

\emph{A factorization over closed classes.}
To exclude the second possibility, we express $q$ through weights of closed
classes. By \eqref{eq:vertex-central-differential} and
\eqref{eq:vertex-cross-product}, $q$ is the product of the weighted count of
the rigid strips $M_+\to M_-$ and that of the rigid strips $M_-\to M_+$. If
the fiber $M_+\to M_-$ is empty, then $q=0$. Otherwise we fix one strip
$u_0$ in it and put
\[
 c=w(u_0)\,w(\varsigma u_0),\qquad
 \mathsf S=\sum_{[u]:M_+\to M_-}\frac{w(u)}{w(u_0)}.
\]
The product defining $c$ is the weight of a closed pair, and each summand of
$\mathsf S$ is the weight of a closed difference. These weights are
independent of the reference caps and are products of integral powers of
$x,y,z$. Thus $c$ is a unit of the ring $\Ftwo[x,y,1/(xyz)]$, and
$\mathsf S$ is an element of it. Let $\sigma$ be the coefficient involution
\eqref{eq:vertex-coefficient-involution}, which fixes $x$ and exchanges $y$
and $z$. By the proof of \Cref{lem:vertex}, the ratio
$w(\varsigma u)/w(\varsigma u_0)$ is the conjugate
$\sigma\bigl(w(u)/w(u_0)\bigr)$. The swap $\varsigma$ maps the fiber
$M_+\to M_-$ bijectively onto the fiber $M_-\to M_+$, so reindexing the
return sum by $\varsigma$ gives
$w(\varsigma u_0)\,\sigma(\mathsf S)$ for the count of the strips
$M_-\to M_+$. Multiplying by the count $w(u_0)\,\mathsf S$ of the strips
$M_+\to M_-$, we obtain
\begin{equation}\label{eq:closed-norm}
 q=c\,\mathsf S\,\sigma(\mathsf S).
\end{equation}

\emph{A substitution in dual numbers.}
Let $\zeta\in\mathbb F_4$ satisfy $\zeta^2+\zeta+1=0$. In the ring of dual
numbers $\mathbb F_4[\eta]/(\eta^2)$ we substitute
\[
 x=1,\qquad y=\zeta+\eta,\qquad z=x+y=\zeta^2+\eta .
\]
All three values are units, so the substitution is defined on
$\Ftwo[x,y,1/(xyz)]$. It intertwines $\sigma$ with the automorphism of
$\mathbb F_4[\eta]/(\eta^2)$ that acts on constants by the Frobenius map and
fixes $\eta$, because this automorphism fixes $1$ and exchanges
$\zeta+\eta$ and $\zeta^2+\eta$. The quadratic form becomes
\[
 x^2+xy+y^2=1+(\zeta+\eta)+(\zeta^2+\eta^2)=\eta .
\]

Suppose that $xyz\,q=x^2+xy+y^2$. After the substitution, $xyz\,q=\eta$.
Since $xyz$ is a unit, the constant term of $q$ vanishes. The constant term
of $c$ is nonzero, and the constant terms of $\mathsf S$ and
$\sigma(\mathsf S)$ are conjugate elements of $\mathbb F_4$, so by
\eqref{eq:closed-norm} both of them vanish. Then $\mathsf S$ and
$\sigma(\mathsf S)$ are multiples of $\eta$, and their product is zero
modulo $\eta^2$. This gives $q=0$ after the substitution, which contradicts
$xyz\,q=\eta$. Hence $xyz\,q=0$ and $q=0$.
\end{proof}

\subsection{The intersection theorem}\label{subsec:intersection}

We combine the vertex calculation with the edge replacement of
\Cref{lem:edge-triangle}. The vertex calculation makes the strip operator of
the pair $(L_V,T_\lambda)$ zero on a nonzero module, and replacing the
equators by antidiagonals one edge at a time carries the resulting failure
of the kernel-image condition \eqref{eq:kernel-image} to the pair
$(L_V,L_E)$. This gives the intersection statement to which
\Cref{sec:reduction} reduces the main theorem.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:intersection}
For every loopless bridgeless cubic graph,
\[
 L_V\cap L_E\ne\varnothing .
\]
\end{theorem}

\begin{proof}
If $E=\varnothing$, then $V=\varnothing$ by cubicity, and $M$, $L_V$
and $L_E$ are the same one-point empty product. We henceforth assume
that $E\ne\varnothing$.
\emph{The weighted Lagrangians.}
We use the characters of \Cref{lem:graph-integral-weights} on
$L_V=\prod_vL_{\triangle,v}$ and $L_E=\prod_eA_e$, where $L_{\triangle,v}$
and $A_e$ are the copies of $L_\triangle$ and $A$ at the vertex $v$ and at
the edge $e$. Both Lagrangians are compact, connected and orientable, since
$L_\triangle\cong\SO(3)$ and $A\cong S^2$, and by
\Cref{lem:triangle-classes,lem:edge}, applied to each factor, they are
monotone of minimal Maslov number at least two. As in \Cref{subsec:order},
$T_\lambda$ is the product of the equators with the weights
of \Cref{lem:torus-potential}. Grouping the half-edges by vertices or by
edges gives the same character on $T_\lambda$.

\emph{The strip operators at the graph stages.}
Recall that $E=\{e_0,\ldots,e_{m-1}\}$. For $0\le k\le m$ put
\[
  Y_k=\prod_{j<k}A_{e_j}\times
      \prod_{j\ge k}T^{e_j}_{\lambda_{e_j}},
\]
so that $Y_0=T_\lambda$ and $Y_m=L_E$. Each $Y_k$ is an orientable weighted
Lagrangian. We choose regular strip data for the pairs $(L_V,Y_k)$ at these
finitely many stages, and write $C_k$ and $d_k$ for their modules and
operators. At $k=0$ we use the split data formed from \Cref{lem:vertex},
with the vertex data of \Cref{lem:order}. By
\Cref{lem:vertex,lem:quadratic}, each vertex factor has four generators and
zero operator. Formula~\eqref{eq:product-differential} then gives $d_0=0$ on
the module $C_0$, whose generator set is a nonempty product of four-element
sets. Hence $\ker d_0=C_0\ne0$ while $\im d_0=0$, and
\begin{equation}\label{eq:torus-nonvanishing}
 \ker d_0\nsubseteq\im d_0.
\end{equation}

\emph{Propagation through the edge factors.}
For $k<m$ write $M=X_{e_k}\times M'$ and
\[
 Y_{k+1}=A_{e_k}\times Y',\qquad
 Y_k=T^{e_k}_{\lambda_{e_k}}\times Y' ,
\]
where $Y'\subset M'$ is the product of the remaining factors.
\Cref{lem:edge-triangle}, with $P=L_V$, gives
\[
 \ker d_{k+1}\subseteq\im d_{k+1}
 \quad\Longrightarrow\quad
 \ker d_k\subseteq\im d_k.
\]
If the inclusion held for $d_m$, descending induction on $k$ would give it
for $d_0$, contrary to \eqref{eq:torus-nonvanishing}. Therefore
\[
 \ker d_m\nsubseteq\im d_m,
\]
and in particular the generator module $C_m$ is nonzero.

It remains to conclude for the original Lagrangians. Suppose that
$L_V\cap L_E=\varnothing$. In the finite choice of regular data above we
take the terminal Hamiltonian, at stage $m$, to be zero. A chord of the zero
Hamiltonian is a constant path at a point of $L_V\cap L_E$, so there are no
terminal chords. The terminal strip moduli are then empty and the data are
regular. This choice leaves the split initial data and the continuation
comparisons available, so the induction applies to it. However, it gives
$C_m=0$, and then $\ker d_m\subseteq\im d_m$ because both spaces are zero.
This contradiction shows that $L_V\cap L_E\ne\varnothing$.
\end{proof}

The induction in this proof concerns the inclusion
$\ker d\subseteq\im d$. When the terminal operator squares to zero, its
conclusion is a nonvanishing statement for cohomology, which we record as a
corollary.

\Needspace{5\baselineskip}
\begin{corollary}[Cohomological interpretation]\label{cor:conditional-floer}
For any compatible regular stage data in the proof of
\Cref{thm:intersection}, if the terminal strip operator additionally
satisfies $d_m^2=0$, then
\[
 \ker d_m/\im d_m\ne0.
\]
\end{corollary}

\begin{proof}
The induction in the proof of \Cref{thm:intersection} gives
$\ker d_m\nsubseteq\im d_m$. The identity $d_m^2=0$ means that
$\im d_m\subseteq\ker d_m$, so the displayed quotient is well defined, and
it is therefore nonzero.
\end{proof}

The main theorem now follows from \Cref{thm:intersection} and the encoding
of flows by intersection points.

\begin{proof}[Proof of \Cref{thm:main}]
By \Cref{lem:cubic-reduction}, it suffices to construct an $S^2$-flow on a
nonempty loopless bridgeless cubic graph $G$. For such a graph,
$L_V\cap L_E\neq\varnothing$ by \Cref{thm:intersection}, and by the encoding
in \Cref{sec:reduction} any point of $L_V\cap L_E$ yields an $S^2$-flow
on $G$.
\end{proof}

\Needspace{8\baselineskip}
\section{Consequences}\label{sec:consequences}

This section draws two consequences. The first concerns conservation
equations in which the value of each edge is rotated at its head by a
prescribed rotation. The second gives $S^2$-flows with real algebraic
coordinates.

\subsection{Prescribed edge rotations}\label{subsec:rotations}

Let $G=(V,E)$ be a loopless bridgeless cubic graph with an orientation, and
assign a rotation $h_e\in\SO(3)$ to each edge $e$. For an edge $e$ oriented
from $v$ to $w$, with the sphere of the half-edge $(v,e)$ as the first
factor, put
\[
 A_{e,h}=\{(a,-h_ea):a\in S^2\},\qquad
 L_{E,h}=\prod_{e\in E}A_{e,h}.
\]
A point of $L_V\cap L_{E,h}$ gives a solution of the conservation equations
in which the value of each edge is rotated at its head. Every rotation of $S^2$ is the
time-one map of the flow of a linear height, so $L_{E,h}$ is the image of
$L_E$ under a Hamiltonian diffeomorphism of $M$. The proof of
\Cref{thm:intersection} leaves the Hamiltonian of the terminal stage free,
and for the sum of linear heights that generates the inverse rotations the
chords of that stage correspond to the points of $L_V\cap L_{E,h}$. The next
corollary states the result.

\Needspace{5\baselineskip}
\begin{corollary}\label{cor:gauge}
Let $G=(V,E)$ be a loopless bridgeless cubic graph with an orientation, and
let $h_e\in\SO(3)$ for $e\in E$. Then there exist unit vectors
$x(e)\in S^2$, $e\in E$, such that at every vertex $v$
\[
 \sum_{e\text{ out of }v}x(e)-\sum_{e\text{ into }v}h_ex(e)=0.
\]
\end{corollary}

\begin{proof}
The assertion is immediate when $E=\varnothing$, so let $G$ be nonempty. We
show that $L_V\cap L_{E,h}\ne\varnothing$.

\emph{The Hamiltonian.}
For a unit vector $n$ and a real number $c$, the flow of the linear height
$a\mapsto c\,(n\cdot a)$ on the round sphere rotates the sphere about
$n$ through the angle $-ct$, as in the proof of
\Cref{lem:local-clean-circle}. Every element of $\SO(3)$ is a rotation
about an axis. For each edge $e$ we can therefore choose a unit vector
$n_e$ and a real number $c_e$ such that the time-one map of the flow of
$a\mapsto c_e\,(n_e\cdot a)$ is $h_e^{-1}$. Write $w(e)$ for the head
of $e$, and put
\[
 H(u)=\sum_{e\in E}c_e\,\bigl(n_e\cdot u_{w(e),e}\bigr),\qquad u\in M.
\]
The summands of $H$ depend on different sphere factors of $M$. The flow
$\varphi_t$ of $H$ therefore acts on each factor separately: for every edge
$e$, the map $\varphi_1$ is $h_e^{-1}$ on the sphere of the half-edge at the
head of $e$ and the identity on the sphere of the half-edge at its tail.

\emph{The chords.}
A chord of $H$ from $L_V$ to $L_E$ is a path $t\mapsto\varphi_t(p)$,
$0\le t\le1$, with $p\in L_V$ and $\varphi_1(p)\in L_E$. For an edge $e$
oriented from $v$ to $w$, the equation of $L_E$ at $e$ for the point
$\varphi_1(p)$ reads $p_{v,e}+h_e^{-1}p_{w,e}=0$, that is,
$p_{w,e}=-h_ep_{v,e}$. Hence $\varphi_1(p)\in L_E$ if and only if
$p\in L_{E,h}$, and the initial points of the chords are the points of
$L_V\cap L_{E,h}$.

\emph{The terminal stage.}
Suppose that $L_V\cap L_{E,h}=\varnothing$. In the proof of
\Cref{thm:intersection} we keep the data of the stages $k<m$ and take, at
the terminal stage $m$, the Hamiltonian $H$ with any path of compatible
almost complex structures that satisfies
\eqref{eq:fixed-boundary-structures}. There are no terminal chords, so the
terminal strip moduli spaces are empty, the data are regular, and
$C_m=0$. \Cref{lem:edge-triangle} holds for all regular strip data on the
two pairs that it compares, and an end Hamiltonian without chords is
admitted in the comparisons of its proof (\Cref{par:reg-comparison}). The
propagation step in the proof of \Cref{thm:intersection} therefore applies
with these terminal data and gives $\ker d_m\nsubseteq\im d_m$. This is
impossible for an operator on the zero module, so
$L_V\cap L_{E,h}\ne\varnothing$.

\emph{The solution.}
Let $u$ be a point of $L_V\cap L_{E,h}$. For an edge $e$ oriented from $v$
to $w$ set $x(e)=u_{v,e}$, so that $u_{w,e}=-h_ex(e)$. The defining
equation of $L_V$ at each vertex is then the stated conservation equation.
\end{proof}

In \citep[Corollary~6.1]{AS26} the same conclusion follows from
invariance of Floer cohomology under Hamiltonian isotopy.
The conclusion can fail if arbitrary maps $h_e\in\operatorname{O}(3)$
are allowed, even when just one has determinant $-1$.
On the theta graph, which consists
of two vertices joined by three parallel edges, all oriented in the same
direction, the assignment $h_1=h_2=I$ and $h_3=-I$ gives the two equations
$x_1+x_2+x_3=0$ and $x_1+x_2-x_3=0$. They imply $x_3=0$, so they have no
solution in unit vectors.

\subsection{Real algebraic coordinates}\label{subsec:algebraic}

The conservation equations and the unit-length conditions are polynomial
equations with integer coefficients. We thus recover
\citep[Corollary~6.2]{AS26}.

\Needspace{5\baselineskip}
\begin{corollary}\label{cor:algebraic}
Every bridgeless graph has an $S^2$-flow whose values have coordinates in
the field $\overline{\Q}\cap\R$ of real algebraic numbers.
\end{corollary}

\begin{proof}
Let $G=(V,E)$ be a bridgeless graph with a fixed orientation, and for each
$e\in E$ write $x(e)=(x_{e,1},x_{e,2},x_{e,3})\in\R^3$. An $S^2$-flow is a
solution of the finite system of polynomial equations with integer
coefficients given by \eqref{eq:kirchhoff} together with
\[
  x_{e,1}^2+x_{e,2}^2+x_{e,3}^2=1\qquad(e\in E).
\]
By \Cref{thm:main}, this system has a solution in $\R^{3|E|}$. The field
$\overline{\Q}\cap\R$ is real closed, because it is algebraically closed
in the real closed field $\R$. By the Tarski transfer principle
\citep[Chapter~5]{BCR98}, a system of polynomial equations with
coefficients in a real closed field that has a solution in a real closed
extension has a solution in the field itself. Hence the system has a
solution in $(\overline{\Q}\cap\R)^{3|E|}$.
\end{proof}

The cylindrical algebraic decomposition of Collins \citep{Co75} computes a
sample point in every cell of the solution set of such a system. For each
bridgeless graph it therefore produces an $S^2$-flow with exactly
represented real algebraic coordinates.

\Needspace{8\baselineskip}
\section{Constructible coordinates}\label{sec:conjecture}

\Cref{cor:algebraic} raises the question of how small a subfield of
$\overline{\Q}\cap\R$ suffices for the coordinates of an $S^2$-flow. Let
$\mathcal{R}_{\surd}\subset\overline{\Q}\cap\R$ denote the smallest
subfield of $\R$ that contains $\sqrt a$ for each of its elements
$a\ge0$. It is the field of real constructible numbers, whose elements
lie in finite towers of real quadratic extensions of $\Q$. We recall
the conjecture and examples from \citep[Section~7]{AS26}.

\Needspace{5\baselineskip}
\begin{conjecture}[Constructible $S^2$-flow conjecture]\label{conj:constructible}
Every bridgeless graph has an $S^2$-flow with coordinates in
$\mathcal{R}_{\surd}$.
\end{conjecture}

By the proof of \Cref{lem:cubic-reduction}, with a rational unit vector
such as $(1,0,0)$ assigned to each loop, \Cref{conj:constructible} is
equivalent to its restriction to loopless bridgeless cubic graphs. Every
bridgeless graph with a nowhere-zero $4$-flow, and in particular every
$3$-edge-colorable cubic graph, satisfies the conjecture over
$\Q(\sqrt{2})$, by the $S^2$-flow $(c_1,c_2,c_3)/\sqrt{2}$ recalled in the
introduction. Here is an explicit construction for the Petersen graph
(compare \citep[Proposition~2]{HMM26}).
For the Petersen graph, orient the spokes $v_i\to w_i$ and the rim
edges $v_i\to v_{i+1}$ and $w_i\to w_{i+2}$, with indices modulo
five. Write $\zeta=e^{2\pi i/5}$ and identify the horizontal plane
with $\CC$. Give these three types of edges horizontal components
\[
  \zeta^i,\qquad -\frac{\zeta^i}{1-\zeta^{-1}},\qquad
                  \frac{\zeta^i}{1-\zeta^{-2}},
\]
respectively. For each type the common length $r$ is at most one.
Add the constant vertical component $\sqrt{1-r^2}$ on that type.
Successive differences along the two rims are $-\zeta^i$ and
$\zeta^i$, and the spokes have zero vertical component. This gives
conservation at every vertex. The regular pentagon and the indicated
square roots are constructible.
For the $S^5$-flows of \citep{Ul26b}, the single quadratic
field $\Q(\sqrt{3})$ serves all bridgeless graphs. In
\Cref{conj:constructible} the tower of real quadratic extensions and its
height may depend on the graph.

\paragraph{Formalization.}
The \href{https://github.com/gexahedron/unit-vector-flows-lean/tree/8d6ad53cf0b07b6a8b9f9c5be3e8a64e2575279e}{Lean~4 formalization}
of \Cref{thm:main} follows the earlier manuscript of this proof.
The final theorem uses only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}. The formalization does not include
\Cref{cor:gauge,cor:algebraic}.

\Needspace{12\baselineskip}
\begingroup
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{4pt}

\endgroup

\end{document}